\documentclass[reqno, 9pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathrsfs}
\usepackage{fullpage}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{makecell}
\usepackage{listings}
\usepackage{bbm}

\definecolor{codegreen}{rgb}{0,0.6,0}
\definecolor{codegray}{rgb}{0.5,0.5,0.5}
\definecolor{codepurple}{rgb}{0.58,0,0.82}
\definecolor{backcolour}{rgb}{0.95,0.95,0.92}

\lstdefinestyle{mystyle}{
  backgroundcolor=\color{backcolour},   commentstyle=\color{codegreen},
  keywordstyle=\color{magenta},
  numberstyle=\tiny\color{codegray},
  stringstyle=\color{codepurple},
  basicstyle=\ttfamily\footnotesize,
  breakatwhitespace=false,         
  breaklines=true,                 
  captionpos=b,                    
  keepspaces=true,                 
  numbers=left,                    
  numbersep=5pt,                  
  showspaces=false,                
  showstringspaces=false,
  showtabs=false,                  
  tabsize=2
}

\usepackage{listings}
\usepackage[colorlinks=true,
linkcolor=violet,
anchorcolor=blue,
citecolor=violet
]{hyperref}
\allowdisplaybreaks 

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{conjecture*}{Conjecture}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\cM}{\mathcal{M}}

\newcommand{\cB}{\mathcal{B}}

\newcommand{\fD}{\mathfrak{D}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\sC}{\mathsf{C}}
\newcommand{\sD}{\mathsf{D}}
\newcommand{\sN}{\mathsf{N}}
\newcommand{\sR}{\mathsf{R}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\sq}{\mathsf{q}}
\newcommand{\sK}{\mathsf{K}}
\DeclareMathOperator{\sm}{sm}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\on}{\operatorname}
\renewcommand{\Re}{\on{Re}}
\renewcommand{\Im}{\on{Im}}

\newcommand{\pmat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\usepackage{colonequals}
\author{\textbf{Runbo Li}}
\address{Department of Mathematics, Imperial College London, London SW7 2AZ, UK}
\email{runbo.li26@imperial.ac.uk, runbo.li.carey@gmail.com}

\makeatletter
\@namedef{subjclassname@2020}{\textup{}2020 Mathematics Subject Classification}
\makeatother

\title[]{Primes in arithmetic progressions to large moduli with multilinear weights 2}

\begin{document}

\begin{abstract}
We study the average distribution of primes up to $x$ in arithmetic progressions to moduli $q$ larger than $\sqrt{x}$, where $q = q_1 \cdots q_n$ ($n \geqslant 2$) with conveniently sized divisors $q_1, \ldots, q_n$ and the average is weighted by an arbitrary divisor-bounded weight. Specifically, we reach $x^{91/171 - \varepsilon}$ for $3$-factored moduli, $x^{491/921 - \varepsilon}$ for $4$-factored moduli, $x^{5557/10417 - \varepsilon}$ for $5$-factored moduli and $x^{4232/7927 - \varepsilon}$ for $6$-factored moduli. This generalizes the works of Myung to $k$-factored moduli with arbitrary divisors and improves the distribution level of $6$-factored moduli proved by Myung. As the number of divisors increases, the exponent approaches $107/200 = 0.535$. We also develop a level-averaged large sieve inequality for the exceptional spectrum, which was first studied by Pouly. Using the new large sieve, we refine the bilinear/trilinear Type-II estimates proved in the first paper of this series (\textit{Part 1}) and use it to improve two cases of Theorem 1.1 in \textit{Part 1}, reaching the results that method of \textit{Part 1} gives under Selberg's eigenvalue conjecture.
\end{abstract}

\maketitle

\tableofcontents

\section*{Author's note}
Very recently, Pouly (\cite{PoulyBV1}, Version 1) proved that for fixed $a \neq 0$,
$$
\sum_{\substack{q \leqslant x^{1/2 + \eta} \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}
$$
for some unspecified $\eta > 0$. The following table lists some acceptable values of $\eta$ proved later.
\begin{center}
\begin{tabular}{|c|c|}
\hline Pouly \cite{PoulyBV1} & $>0$ \\
Li \cite{LRBBV319} & $2^{-2^{319}}$ \\
Pouly \cite{PoulyBV2} \cite{PoulyBV1} & $2^{-2^{52}}$ \\
Pouly \cite{PoulyBV3} & $10^{-17}$ \\
Zhou \cite{WilliamZhouBV} & $10^{-8}$ \\
Pouly \cite{PoulyBV4} & $1/96000$ \\
Pouly \cite{PoulyBV5} & $1/19200$ \\
\hline
\end{tabular}
\end{center}
Dai and Li \cite{HuixiLiwellfactorable} improved the distribution level of primes in arithmetic progressions with well-factorable weights, triply well-factorable weights and linear sieve weights. In \cite{HuixiLiwellfactorable}, Dai and Li prove a new spectral large sieve inequality for products of two sums of Hecke eigenvalues and use it to estimate mixed moments at two cusps. Using their method, one should be able to improve several results in Sections~\ref{sec:PoulyLargesieve} and \ref{sec:improvedpart1} here.

\newpage
\section{Introduction}

\subsection{Background}
For coprime integers $a$ and $q > 1$, let $\pi(x; q, a)$ denote the number of primes $p \leqslant x$ with $p \equiv a \pmod q$. The famous Bombieri--Vinogradov theorem \cite{BombieriBV} \cite{VinogradovBV} states that for every $A > 0$ there is $B = B(A)$ such that
\begin{equation}\label{eq:BV}
\sum_{q \leqslant x^{1/2} (\log x)^{-B} } \max_{(a, q) = 1} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A}.
\end{equation}
The Elliott--Halberstam conjecture \cite{ElliottHalberstam} predicts that the range of summation may be extended to $q \leqslant x^{1 - \varepsilon}$, but no estimate of the strength of \eqref{eq:BV} is known with $x^{1/2}$ replaced by $x^{1/2 + \delta}$ for any $\delta > 0$.

Beginning with the work of Fouvry and Iwaniec \cite{FouvryIwaniec} \cite{FouvryA1} and of Bombieri, Friedlander and Iwaniec \cite{BFI} \cite{BFI2} \cite{BFI3}, one has nevertheless been able to go beyond $x^{1/2}$ for a fixed non-zero residue class $a$, provided that the absolute values in \eqref{eq:BV} are replaced by weights with suitable factorization properties, or that the moduli are restricted. Thus one knows such results for well-factorable weights \cite{FouvryIwaniec} \cite{BFI} \cite{HuixiLiwellfactorable}, for triply well-factorable weights \cite{MaynardLargeModuliII} \cite{Pascadi2} \cite{HuixiLiwellfactorable}, and for smooth moduli \cite{ZhangYitang} \cite{Polymath8a} \cite{Stadlmann525} \cite{Myung1} \cite{Myung2}.

In 2025, Maynard \cite{MaynardLargeModuliI} first proved a result for moduli with a conveniently sized divisor:
\begin{equation}\label{eq:Maynard}
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \left| \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right| \ll \frac{x}{(\log x)^A}
\end{equation}
whenever
\begin{equation}\label{eq:Maynard1121}
Q_1^2 Q_2 < x^{1 - \varepsilon}, \quad Q_1^7 Q_2^{12} < x^{4 - \varepsilon}, \quad Q_1^{19} Q_2^{20} < x^{10 - \varepsilon},
\end{equation}
which allows $Q_1 Q_2$ to be as large as $x^{11/21 - \varepsilon}$. Li \cite{LRBMultilinear1}, in the first part of this series (called \textit{Part 1} in the rest of this paper), relaxed the third condition in \eqref{eq:Maynard1121} and showed that \eqref{eq:Maynard} holds whenever
\begin{equation}\label{eq:Li1019}
Q_1^2 Q_2 < x^{1 - \varepsilon}, \quad Q_1^7 Q_2^{12} < x^{4 - \varepsilon}, \quad Q_1^{17} Q_2^{18} < x^{9 - \varepsilon},
\end{equation}
allowing $Q_1 Q_2$ to be as large as $x^{10/19 - \varepsilon}$. Myung \cite{Myung1} \cite{Myung2} proved further results for restricted $k$-factored moduli: Write $\cQ_k(x)$ as the set of $q = p_1 \cdots p_{k-1} q_0 \leqslant x^{\theta_k - \varepsilon}$, where $p_j$ are primes lie in ranges $I_j = [x^{\alpha_j}, x^{\beta_j}]$, and all prime factors of $q_0$ are not in $\cup I_j$. Then,
\begin{equation}\label{eq:Myung}
\sum_{\substack{q \in \cQ_{k}(x) \\ (q, a) = 1}} \left| \pi(x; q, a) - \frac{\pi(x)}{\varphi(q)} \right| \ll \frac{x}{(\log x)^A},
\end{equation}
where $\theta_3 = 91/171$, $\theta_4 = 491/921$ and $\theta_6 = 2151/4031$.

\subsection{Main Results}
One of the main purposes of this paper is to generalize the work of Myung \cite{Myung1} \cite{Myung2} to $k$-factored moduli with arbitrary divisors and improve the distribution level of $6$-factored moduli proved in \cite{Myung2}.
\begin{theorem}\label{thm:main}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$. Let $k \geqslant 3$ and $Q_1, \ldots, Q_k \geqslant 1$ satisfy one of the following conditions, after a permutation of the indices $1, \ldots, k$.

(I). $k = 3$, $Q_1 \geqslant Q_2 \geqslant Q_3$, and one of the following five systems of inequalities holds:
\begin{align}
& Q_1^2 Q_2 Q_3^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 \leqslant x^{4 - \varepsilon}, \qquad Q_1^{17} Q_2^{18} Q_3^{14} \leqslant x^{9 - \varepsilon}; \label{eq:N1} \\
& Q_1^2 Q_2^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^{19} Q_2^{20} Q_3^{16} \leqslant x^{10 - \varepsilon}; \label{eq:N2} \\
& Q_1^2 Q_2 Q_3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{14} Q_3^4 \leqslant x^{4 - \varepsilon}, \qquad Q_1^{19} Q_2^{16} Q_3^{20} \leqslant x^{10 - \varepsilon}; \label{eq:N3} \\
& Q_1^2 Q_3^3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^2 Q_2 Q_3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^{10} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{13} Q_3^8 \leqslant x^{4 - \varepsilon}; \label{eq:N4} \\
& Q_1^2 Q_2 Q_3^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^{17} Q_2^{18} Q_3^9 \leqslant x^{9 - \varepsilon}, \qquad Q_1^{19} Q_2^{19} Q_3^{20} \leqslant x^{10 - \varepsilon}. \label{eq:N5}
\end{align}

(II). $k = 4$, $Q_1 \geqslant Q_2 \geqslant Q_3 \geqslant Q_4$, one of the following seven systems of inequalities holds:
\begin{align}
& Q_1^2 Q_2 Q_3^2 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^2 Q_2^2 Q_3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^7 Q_3^{12} Q_4^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^7 Q_4^{12} \leqslant x^{4 - \varepsilon}; \label{eq:T1} \\
& Q_1^2 Q_2^2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^7 Q_3^{11} Q_4^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^7 Q_3^{12} Q_4^7 \leqslant x^{4 - \varepsilon}; \label{eq:T2} \\
& Q_1^2 Q_2 Q_3^2 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^7 Q_4^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 Q_4^7 \leqslant x^{4 - \varepsilon}; \label{eq:T3} \\
& Q_1^2 Q_3^3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^2 Q_2 Q_3 Q_4^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 Q_4^{11} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^{10} Q_4^7 \leqslant x^{4 - \varepsilon}; \label{eq:T4} \\
& Q_1^2 Q_2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^{11} Q_4^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^{12} Q_4^7 \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 Q_4^{12} \leqslant x^{4 - \varepsilon}; \label{eq:T5} \\
& Q_1^2 Q_2 Q_3 Q_4^3 \leqslant x^{1 - \varepsilon}, \qquad Q_1^2 Q_2^2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^7 Q_3^{12} Q_4^{10} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{12} Q_3^7 Q_4^7 \leqslant x^{4 - \varepsilon}; \label{eq:T6} \\
& Q_1^2 Q_2 Q_3 Q_4^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^2 Q_2^2 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^7 Q_3^{12} Q_4^{12} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{11} Q_3^{12} Q_4^7 \leqslant x^{4 - \varepsilon}. \label{eq:T7}
\end{align}
and one of the following five systems of inequalities holds:
\begin{align}
& Q_1^2 Q_2 Q_3^2 Q_4^2 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^7 Q_4^{13} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{12} Q_4^4 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^{17} Q_2^{18} Q_3^{14} Q_4^{17} \leqslant x^{9 - \varepsilon}, \qquad Q_1^{273} Q_2^{273} Q_3^{336} Q_4^{273} \leqslant x^{149 - \varepsilon}, \qquad Q_1^{497} Q_2^{497} Q_3^{336} Q_4^{497} \leqslant x^{261 - \varepsilon}; \label{eq:S1} \\
& Q_1^2 Q_2 Q_3^2 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{12} Q_4^8 \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{13} Q_3^4 Q_4^8 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^{19} Q_2^{16} Q_3^{19} Q_4^{20} \leqslant x^{10 - \varepsilon}, \qquad Q_1^{273} Q_2^{336} Q_3^{273} Q_4^{273} \leqslant x^{149 - \varepsilon}; \label{eq:S2} \\
& Q_1^2 Q_2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{10} Q_4^{13} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{13} Q_4^8 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^7 Q_2^{14} Q_3^4 Q_4^{10} \leqslant x^{4 - \varepsilon}, \qquad Q_1^{17} Q_2^{13} Q_3^{18} Q_4^{18} \leqslant x^{9 - \varepsilon}, \qquad Q_1^{19} Q_2^{16} Q_3^{20} Q_4^{16} \leqslant x^{10 - \varepsilon}; \label{eq:S3} \\
& Q_1^2 Q_2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{13} Q_4^{13} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{10} Q_3^{14} Q_4^7 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^7 Q_2^{14} Q_3^4 Q_4^4 \leqslant x^{4 - \varepsilon}, \qquad Q_1^{19} Q_2^{16} Q_3^{16} Q_4^{20} \leqslant x^{10 - \varepsilon}, \qquad Q_1^{19} Q_2^{20} Q_3^{10} Q_4^{16} \leqslant x^{10 - \varepsilon}; \label{eq:S4} \\
& Q_1^2 Q_2 Q_3 Q_4 \leqslant x^{1 - \varepsilon}, \qquad Q_1^7 Q_2^8 Q_3^{14} Q_4^{14} \leqslant x^{4 - \varepsilon}, \qquad Q_1^7 Q_2^{10} Q_3^{14} Q_4^8 \leqslant x^{4 - \varepsilon}, \nonumber \\
& Q_1^7 Q_2^{14} Q_3^4 Q_4^4 \leqslant x^{4 - \varepsilon}, \qquad Q_1^{19} Q_2^{16} Q_3^{16} Q_4^{20} \leqslant x^{10 - \varepsilon}, \qquad Q_1^{273} Q_2^{336} Q_3^{273} Q_4^{273} \leqslant x^{149 - \varepsilon}. \label{eq:S5}
\end{align}

(III). $k = 5$ and
\begin{align}
& Q_1 \leqslant x^{2926/10417 - \varepsilon}, \qquad Q_2 \leqslant x^{1934/10417 - \varepsilon}, \qquad Q_3 \leqslant x^{486/10417 - \varepsilon}, \nonumber \\
& Q_4 \leqslant x^{165/10417 - \varepsilon}, \qquad Q_5 \leqslant x^{46/10417 - \varepsilon}. \label{eq:point5}
\end{align}

(IV). $k = 6$ and
\begin{align}
& Q_1 \leqslant x^{1798/7927 - \varepsilon}, \qquad Q_2 \leqslant x^{1360/7927 - \varepsilon}, \qquad Q_3 \leqslant x^{537/7927 - \varepsilon}, \nonumber \\
& Q_4 \leqslant x^{394/7927 - \varepsilon}, \qquad Q_5 \leqslant x^{105/7927 - \varepsilon}, \qquad Q_6 \leqslant x^{38/7927 - \varepsilon}. \label{eq:point6}
\end{align}

(V). $k \geqslant 3$ and
\begin{equation}\label{eq:pointinfty}
Q_1 \leqslant x^{1/5}, \qquad Q_2, \ldots, Q_k \leqslant x^{\varepsilon/5000}, \qquad Q_1 \cdots Q_k \leqslant x^{107/200 - \varepsilon}.
\end{equation}

Then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right| \ll_{a, \varepsilon, A} \frac{x}{(\log x)^A}.
$$
\end{theorem}

Another main purpose of this paper is to develop a level-averaged large sieve inequality for the exceptional spectrum, which was first studied by Pouly \cite{Pouly9}. Using the new large sieve, we refine the bilinear/trilinear Type-II estimates proved in \textit{Part 1} and use it to improve two cases of Theorem 1.1 in \textit{Part 1}.
\begin{theorem}\label{thm:main2}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$.

(I). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:Part1region2}
Q_1^2 Q_2 \leqslant x^{1 - \varepsilon}, \qquad Q_1 Q_2^8 \leqslant x^{3/2 - \varepsilon}, \qquad Q_1 Q_2 \leqslant x^{8/15 - \varepsilon}.
\end{equation}

(II). Let $Q_1, Q_2 \geqslant 1$ satisfy
\begin{equation}\label{eq:Part1region3}
Q_1 \leqslant x^{1/3 - \varepsilon}, \qquad Q_2 \leqslant x^{1/5 - \varepsilon}.
\end{equation}
Let $\lambda_1, \lambda_2$ be complex sequences with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. Then
$$
\sum_{\substack{q_1 \leqslant Q_1 \\ q_2 \leqslant Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \left( \pi(x; q_1 q_2, a) - \frac{\pi(x)}{\varphi(q_1 q_2)} \right) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{theorem}
Note that the two cases of Theorem~\ref{thm:main2} improve the cases (II) and (III) of [\cite{LRBMultilinear1}, Theorem 1.1] respectively. Also, $Q_1 Q_2^8 \leqslant x^{3/2 - \varepsilon}$ is the condition on the Type-II range near $x^{1/2}$ which the method of \textit{Part 1} gives under Selberg's eigenvalue conjecture \cite{SelbergEigenvalue}.

Throughout the paper we put
$$
z_0 := x^{1/(\log\log x)^3}, \qquad y_0 := x^{1/\log\log x},
$$
and we say that a complex sequence $(\alpha_n)$ supported on $n \sim N$ satisfies the \textit{Siegel--Walfisz condition} if for every $d \geqslant 1$, $k \geqslant 1$, $(b, k) = 1$ and every $A > 1$ we have
\begin{equation}\label{eq:SW}
\left|\sum_{\substack{n \sim N \\ n \equiv b (\operatorname{mod} k) \\ (n, d) = 1 }} \alpha_n - \frac{1}{\varphi(k)} \sum_{\substack{n \sim N \\ (n, d k) = 1}} \alpha_n \right| \ll_A \frac{N \tau(d)^{B_0}}{(\log N)^A}.
\end{equation}
We note that $\alpha_n$ certainly satisfies the Siegel--Walfisz condition \eqref{eq:SW} if $\alpha_n = 1$, if $\alpha_n = \mu(n)$, or if
$$
\alpha_n = \sum_{\substack{p_1 \cdots p_j = n \\ p_i \sim P_i}} 1
$$
by the Siegel--Walfisz theorem.

For $q \in \mathbb{N}$, let $\mathit{\lambda_1} = \mathit{\lambda_1}(q)$ be the smallest positive eigenvalue of the hyperbolic Laplacian for the congruence subgroup $\Gamma_0(q)$, and put $\vartheta_q := \max(0, \sqrt{1 - 4 \mathit{\lambda_1}})$. We say that $\vartheta \in [0, 1/2]$ is \textit{admissible} if $\vartheta_q \leqslant \vartheta$ for all $q \in \mathbb{N}$. Selberg's eigenvalue conjecture \cite{SelbergEigenvalue} asserts that $\vartheta = 0$ is admissible, while his bound $\mathit{\lambda_1} \geqslant 3/16$ gives $\vartheta = 1/2$ is admissible. The best unconditional result now is due to Kim and Sarnak \cite{KimSarnak}, where they proved that $\vartheta = 7/32$ is admissible.

\subsection*{Notation}
Throughout this paper, we always suppose that $x$ is a sufficiently large real number, $a$ is a fixed non-zero integer and $\varepsilon$, $\varepsilon_0$, $\varepsilon'$ are sufficiently small positive real numbers. We use both Landau and Vinogradov notations, and implied constants may depend on $a$, $\varepsilon$, and on the exponents $A, B_0$. We write $e(t) := \exp(2 \pi i t)$, and $n \sim N$ for $N < n \leqslant 2N$. As usual, $\tau$, $\varphi$, $\mu$ denote the divisor function, Euler's totient function and the M\"obius function, $P^{-}(n)$ and $P^{+}(n)$ denote the least and the greatest prime factor of $n$, and $(m,n)$, $[m,n]$ denote the greatest common divisor and the least common multiple. If $(n,c)=1$, then $\ov{n}$ denotes an inverse of $n$ modulo $c$; for complex coefficients a bar denotes complex conjugation. A sequence is called \textit{$1$-bounded} if all its terms have modulus at most $1$. We write $\sm(n; z) := \prod_{p \leqslant z} p^{v_p(n)}$ for the $z$-smooth part of $n$. Following \cite{MaynardLargeModuliI}, we let $\psi_0: \R \to \R$ be the fixed smooth function in [\cite{MaynardLargeModuliI}, Chapter 6]; it is supported on $[1/2, 5/2]$ and equal to $1$ on $[1,2]$, and $\widehat{\psi}_0(\xi) = \int \psi_0(t) e(-\xi t) \dd t$ is its Fourier transform. Finally we fix a smooth function $\Psi: \R \to [0,1]$ supported on $[1/2,5/2]$ with $\Psi = 1$ on $[1,2]$.

\section{Outline}\label{subsec:outline}
\subsection{Paper structure}
Preliminary lemmas that will be used in the proof of our results are presented in Section~\ref{sec:prelim}. Sections~\ref{sec:TypeII}--\ref{sec:main} contain the proof of Theorem~\ref{thm:main}: In Sections~\ref{sec:TypeII} and \ref{sec:TypeI3} we prove some arithmetic information needed for the proof of Theorem~\ref{thm:main}, including some unpublished results of Myung \cite{Myung2}; In Section~\ref{sec:main} we deduce Theorem~\ref{thm:main}, following the architecture of \cite{MaynardLargeModuliI}. In Section~\ref{sec:PoulyLargesieve} we develop a level-averaged large sieve inequality for the exceptional spectrum and use it to refine the bilinear/trilinear Type-II estimates proved in \textit{Part 1}. In Section~\ref{sec:improvedpart1} we use the refined Type-II estimates in Section~\ref{sec:PoulyLargesieve} to improve two cases of Theorem 1.1 in \textit{Part 1}.

\section{Preliminary Lemmas}\label{sec:prelim}
In this section we establish various lemmas which will be used in later sections. Throughout the rest of this paper, $k \geqslant 2$ is fixed, $Q_1, \ldots, Q_k \geqslant 1$, and implied constants may also depend on $k$. As in \cite{LRBMultilinear1}, for complex sequences $(\alpha_n)$ supported on $n \sim N$ and $(\beta_m)$ supported on $m \sim M$ with $M N \asymp x$, we put
\begin{equation}\label{eq:Delta}
\Delta(q) = \Delta_{\alpha, \beta}(q; a) := \sum_{m \sim M} \sum_{n \sim N} \alpha_n \beta_m \left(\mathbbm{1}_{m n \equiv a (\operatorname{mod} q)}-\frac{\mathbbm{1}_{(m n, q) = 1}}{\varphi(q)} \right).
\end{equation}
For a subset $I \subseteq \{1, \ldots, k\}$ and positive integers $q_1, \ldots, q_k$ we write
$$
q_I := \prod_{i \in I} q_i, \qquad Q_I := \prod_{i \in I} Q_i,
$$
with $q_{\emptyset} = Q_{\emptyset} = 1$. We write $\tau_k(n)$ for the number of representations of $n$ as a product of $k$ positive integers, so that $\tau_k(n) \leqslant \tau(n)^{k}$, we put $E(x; q, a) := \pi(x; q, a) - \pi(x)/\varphi(q)$, and we write $\operatorname{sq}(q) := \prod_{p^2 \mid q} p^{v_p(q)}$ for the square-full part of $q$.

\subsection{Divisor-bounded multiplicities}
The estimates in the literature are usually stated for sums over integers $q$, while in this paper the moduli are $k$-tuples $(q_1, \ldots, q_k)$, and a modulus $q$ may arise from $\tau_k(q)$ tuples. The following lemma shows that such multiplicities are harmless.
\begin{lemma}\label{lem:mult}
Let $\rho < 1$ and let $\cQ \subseteq [1, x^{\rho}]$ be a set of integers coprime to $a$.

(i). If $\sum_{q \in \cQ} |E(x; q, a)| \ll_C x (\log x)^{-C}$ for every $C > 0$, then for every $A, B > 0$ we have
$$
\sum_{q \in \cQ} \tau(q)^{B} |E(x; q, a)| \ll_{A, B} \frac{x}{(\log x)^A}.
$$

(ii). Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$. If $\sum_{q \in \cQ} |\Delta(q)| \ll_C x (\log x)^{-C}$ for every $C > 0$, then for every $A, B > 0$ we have
$$
\sum_{q \in \cQ} \tau(q)^{B} |\Delta(q)| \ll_{A, B, B_0} \frac{x}{(\log x)^A}.
$$
The same holds if $q$ runs over a set of pairs $(q, r)$ with $q r \leqslant x^{\rho}$, and $\Delta(q)$, $\tau(q)$ are replaced by $\Delta(q r)$, $\tau(q r)$.
\end{lemma}
\begin{proof}
(i). By the Brun--Titchmarsh inequality we have $|E(x; q, a)| \ll_{\rho} x/(\varphi(q) \log x)$ for $q \leqslant x^{\rho}$. Since $q/\varphi(q) \leqslant \tau(q)$ and $\sum_{q \leqslant X} \tau(q)^{D} q^{-1} \ll_D (\log X)^{O_D(1)}$, we get
$$
\sum_{q \in \cQ} \tau(q)^{2B} |E(x; q, a)| \ll_{B} x (\log x)^{O_B(1)}.
$$
By Cauchy--Schwarz inequality,
$$
\sum_{q \in \cQ} \tau(q)^{B} |E(x; q, a)| \leqslant \left(\sum_{q \in \cQ} |E(x; q, a)| \right)^{1/2} \left(\sum_{q \in \cQ} \tau(q)^{2B} |E(x; q, a)| \right)^{1/2},
$$
and the claim follows by taking $C$ large in terms of $A$ and $B$.

(ii). For $m \sim M$ and $n \sim N$ the integer $m n - a$ is non-zero, and it has at most $\tau(|m n - a|)$ divisors. Hence
$$
\sum_{q \leqslant x^{\rho}} \tau(q)^{2B} |\Delta(q)| \leqslant \sum_{m \sim M} \sum_{n \sim N} |\alpha_n \beta_m| \left( \tau(|m n - a|)^{2B + 1} + \sum_{q \leqslant x^{\rho}} \frac{\tau(q)^{2B}}{\varphi(q)} \right).
$$
Since $|\alpha_n \beta_m| \leqslant \tau(m n)^{2 B_0}$, the number of pairs $(m, n)$ with $m n = b$ is at most $\tau(b)$, and $2 u v \leqslant u^2 + v^2$, the right-hand side is
$$
\ll \sum_{b \ll x} \left(\tau(b)^{4 B_0 + 2} + \tau(|b - a|)^{4 B + 2} \right) + x (\log x)^{O_{B, B_0}(1)} \ll x (\log x)^{O_{B, B_0}(1)}.
$$
Now the claim follows from Cauchy--Schwarz inequality as in (i). The same argument applies to pairs $(q, r)$, since the number of pairs $(q, r)$ with $q r = n$ is at most $\tau(n)$.
\end{proof}

\subsection{Preliminary reductions}\label{subsec:reductions}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and suppose that $Q_1 \cdots Q_k \leqslant x^{1 - \varepsilon}$. In Sections~\ref{sec:TypeII} and \ref{sec:TypeI3} we want to show that
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} c(q_1, \ldots, q_k) \Delta(q_1 \cdots q_k) \ll \frac{x}{(\log x)^A}
$$
for all complex coefficients $c(q_1, \ldots, q_k)$ with $|c(q_1, \ldots, q_k)| \leqslant 1$; taking $c(q_1, \ldots, q_k)$ to be the complex conjugate of the sign of $\Delta(q_1 \cdots q_k)$ gives the corresponding estimate with absolute values. Let $I \subseteq \{1, \ldots, k\}$ be the set of indices of the factors which will form the \textit{inner} part of the modulus. The following reductions, due to Maynard \cite{MaynardLargeModuliI}, will be used at the beginning of the proofs in Sections~\ref{sec:TypeII} and \ref{sec:TypeI3}.

\noindent \textit{(R1)} All the coefficients are bounded by $\tau(\cdot)^{O(1)} \leqslant x^{o(1)}$, and the same holds for all coefficients constructed from them below. Since all our estimates save a fixed power of $x$, we bound such coefficients by $x^{o(1)}$ whenever convenient.

\noindent \textit{(R2)} The coefficient $c_q := \sum_{q_1 \cdots q_k = q} c(q_1, \ldots, q_k)$ of a modulus $q$ is bounded by $\tau_k(q)$, and $\Delta(q)$ is a sum over $b \asymp x$ with the divisor-bounded coefficients $\gamma_b := \sum_{m n = b} \alpha_n \beta_m$. Splitting the range of $q = q_1 \cdots q_k$ into $O(1)$ dyadic intervals, we see that [\cite{MaynardLargeModuliI}, Lemma 13.9] shows that the tuples with $\operatorname{sq}(q_1 \cdots q_k) \geqslant (\log x)^{C_1}$ contribute $O(x/(\log x)^{A})$ if $C_1 = C_1(A, B_0, k)$ is large enough, and that [\cite{MaynardLargeModuliI}, Lemma 13.10] shows that the tuples with $\sm(q_1 \cdots q_k; z_0) > y_0$ contribute $O(x/(\log x)^{A})$. Hence we may assume that every $q_i$ with $i \in I$ factors as $q_i = s_i \rho_i$ with $s_i = \sm(q_i; z_0)$ and $P^{-}(\rho_i) > z_0$, and that $\prod_{i \in I} s_i \leqslant y_0$.

\noindent \textit{(R3)} Since $\operatorname{sq}(q_1 \cdots q_k) < (\log x)^{C_1} < z_0^2$, no prime $p > z_0$ divides $q_1 \cdots q_k$ twice. Hence the \textit{rough parts} $\rho_i$ ($i \in I$) are square-free and pairwise coprime, and they are coprime to $q_{\{1, \ldots, k\} \backslash I}$ and to all $s_j$.

\noindent \textit{(R4)} We split $d := \prod_{i \in I} s_i$ into $O(\log x)$ dyadic intervals $d \sim D \leqslant y_0$ and each $\rho_i$ into dyadic intervals $\rho_i \sim P_i$ with $P_i \leqslant Q_i$. There are $(\log x)^{O(1)}$ such intervals, and it suffices to save an arbitrary power of $\log x$ in each of them.

After these reductions the modulus is $q_1 \cdots q_k = q d \rho$, where $q = q_{\{1, \ldots, k\} \backslash I}$ is the \textit{outer} modulus, $d \leqslant y_0 = x^{o(1)}$ is $z_0$-smooth, and $\rho = \prod_{i \in I} \rho_i$ is the \textit{inner} modulus; the indices of the factors of $\rho$ are retained. All sizes change by at most a factor $x^{o(1)}$, which is absorbed by the power-saving margins in our hypotheses. To lighten notation we shall write $q_i$ instead of $\rho_i$ for $i \in I$, and $Q_i$ for its size.

\subsection{Reciprocity}
\begin{lemma}\label{lem:reciprocity} ([\cite{LRBMultilinear1}, Lemma 3.2]).
Let $\ell, r_1, r_2, n_1, n_2 \geqslant 1$ and $b$ be integers with
$$
(r_1, r_2) = (n_1, n_2) = (n_1, r_1) = (n_2, r_2) = 1 \qquad \text{and} \qquad n_1 \equiv n_2 \pmod{\ell},
$$
and put $f := (n_1 - n_2)/\ell$. Then $(n_1 n_2, \ell) = 1$, the system of congruences
$$
m n_1 \equiv b \pmod{\ell r_1}, \qquad m n_2 \equiv b \pmod{\ell r_2}
$$
has a unique solution $m \equiv \mu \pmod{\ell r_1 r_2}$, and
$$
\frac{\mu}{\ell r_1 r_2}\equiv b f \frac{\ov{n_2 r_1}}{n_1 r_2} + \frac{b}{\ell r_1 r_2 n_1} \pmod{1}.
$$
\end{lemma}

\subsection{Splitting into coprime sets}
\begin{lemma}\label{lem:coprime} ([\cite{MaynardLargeModuliI}, Lemma 13.2]).
Let $\fA$ be a set of pairs $(u, v)$ of positive integers with $u, v \leqslant x$, $(u, v) = 1$ and $P^{-}(uv) \geqslant z_0$. Then there is a partition $\fA = \fA_1 \sqcup \cdots \sqcup \fA_J$ with 
$$
J \ll \exp\left(O(\log \log x)^7\right)
$$
such that $(u,v')=(u',v)=1$ whenever $(u,v)$ and $(u',v')$ lie in the same class $\fA_j$.
\end{lemma}

The next lemma is elementary, but it allows us to apply the $q$-analogue of van der Corput's method to moduli whose factors have arbitrary common prime factors.
\begin{lemma}[Coprime allocation]\label{lem:alloc}
Let $\fD$ be a square-free integer and let $Y_1, \ldots, Y_J$ be positive integers with $\fD \mid Y_1 Y_2 \cdots Y_J$. Define successively
$$
h_J := (\fD, Y_J), \qquad h_j := \left(\frac{\fD}{h_J h_{J-1} \cdots h_{j+1}}, Y_j \right) \quad (J > j \geqslant 2), \qquad h_1 := \frac{\fD}{h_J \cdots h_2}.
$$
Then $\fD = h_1 \cdots h_J$, the integers $h_1, \ldots, h_J$ are pairwise coprime, and $h_j \mid Y_j$ for every $j$. In particular $h_j \leqslant Y_j$.
\end{lemma}
\begin{proof}
By construction $h_J \cdots h_2$ divides $\fD$, so $h_1$ is an integer and $\fD = h_1 \cdots h_J$. Since $\fD$ is square-free, the $h_j$ are pairwise coprime. For $j \geqslant 2$ we have $h_j \mid Y_j$ by definition. Let $p$ be a prime divisor of $h_1$. Then $p$ divides $\fD/(h_J \cdots h_2)$, and by the definition of $h_J, \ldots, h_2$ and since $\fD$ is square-free we have $p \nmid Y_J, \ldots, Y_2$. As $p \mid \fD \mid Y_1 \cdots Y_J$, we get $p \mid Y_1$. Since $h_1$ is square-free, we have $h_1 \mid Y_1$.
\end{proof}
No primality of the $Y_j$ and no disjointness of their size ranges is needed in Lemma~\ref{lem:alloc}. It will be applied with $\fD$ the part of the modulus of an incomplete exponential sum which has only large prime factors, and with $Y_j$ products of copies of the factors $q_i$ which occur in that modulus (see the proof of Proposition~\ref{prop:ZhangWX}).

\subsection{Kloosterman sums}
\begin{lemma}[Incomplete Kloosterman sums]\label{lem:weil} ([\cite{LRBMultilinear1}, Lemma 3.5]).
Let $C_0 > 0$ and let $f: \R \to \C$ be a smooth function supported on $[1/2, 5/2]$ with $\|f^{(j)}\|_{\infty} \ll_j (\log x)^{j C_0}$ for all $j \geqslant 0$. Then for all integers $b$ and $1 \leqslant c \leqslant x^{C_0}$ and all real $0 < Y \leqslant x^{C_0}$ we have
$$
\sum_{\substack{n \\ (n, c) = 1}} f\left(\frac{n}{Y}\right) e\left(\frac{b \ov{n}}{c}\right) \ll x^{o(1)} \left(c^{1/2} + \frac{Y}{c}(b,c)\right).
$$
\end{lemma}

\begin{lemma}[Weil bound for Kloosterman sums]\label{lem:weilcomplete} ([\cite{MaynardLargeModuliI}, Lemma 13.3]).
For integers $m, n$ and $c \geqslant 1$, let
$$
S(m, n; c) := \sum_{\substack{b (\operatorname{mod} c) \\ (b, c) = 1}} e\left(\frac{m b + n \ov{b}}{c}\right).
$$
Then we have $S(m, n; c) \ll \tau(c) c^{1/2} (m, n, c)^{1/2}$.
\end{lemma}

\subsection{The dispersion method}
We shall use the general dispersion estimate of Maynard [\cite{MaynardLargeModuliI}, Proposition 14.4] without the auxiliary modulus $e$ of [\cite{LRBMultilinear1}, Proposition 4.1]. Let $D \leqslant y_0$ and $Q, R \geqslant 1$, let $\lambda_{q,d,r}$ be complex numbers with $|\lambda_{q,d,r}| \leqslant \tau(q d r)^{B_0}$, supported on $q \sim Q$, $d \sim D$ with $P^{+}(d) \leqslant z_0$, and $r \sim R$ with $P^{-}(r) > z_0$, $(q d, r) = 1$ and $(q d r, a) = 1$, and put
$$
\cS := \sum_{q, d, r} \lambda_{q,d,r} \Delta(q d r).
$$
Let $C \geqslant 0$, and put
$$
H_1 := \frac{Q D R}{M} (\log x)^5, \qquad H_2 := \frac{Q D R^2}{M} (\log x)^5.
$$
We define
\begin{align}
\nonumber \cE_1 := \sum_{q} \psi_0 \left(\frac{q}{Q} \right) \sum_{d \sim D} \sum_{r_1, r_2} & \frac{\lambda_{q,d,r_1} \ov{\lambda_{q,d,r_2}}}{\varphi(q d r_2) q d r_1} \sum_{\substack{n_1, n_2 \\ (n_1, q d r_1) = (n_2, q d r_2) = 1}} \alpha_{n_1} \ov{\alpha_{n_2}} \sum_{1 \leqslant |h| \leqslant H_1} \widehat{\psi}_0 \left(\frac{h M}{q d r_1}\right) e\left(\frac{a h \ov{n_1}}{q d r_1}\right)
\end{align}
and
\begin{align}
\nonumber \cE_2 := \sum_{q} \psi_0 \left(\frac{q}{Q} \right) \sum_{d \sim D} & \sum_{\substack{r_1, r_2 \\ (r_1, r_2) = 1}} \frac{\lambda_{q,d,r_1} \ov{\lambda_{q,d,r_2}}}{q d r_1 r_2} \sum_{\substack{n_1, n_2 \\ n_1 \equiv n_2 (\operatorname{mod} q d) \\ (n_1, q d r_1) = (n_2, q d r_2) = (n_1, n_2) = 1 \\ |n_1 - n_2| \geqslant N/(\log x)^{C}}} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum_{1 \leqslant |h| \leqslant H_2} \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) e\left(\frac{a h \ov{n_1 r_2}}{q d r_1}\right) e\left(\frac{a h \ov{n_2 q d r_1}}{r_2}\right).
\end{align}
\begin{lemma}[Reduction to exponential sums]\label{lem:dispersion}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Let $A > 0$, and let $C = C(A, B_0)$ be sufficiently large. If
$$
N > Q D (\log x)^{C} \qquad \text{and} \qquad M > (\log x)^{C},
$$
then
$$
|\cS| \ll_{A, B_0} \frac{x}{(\log x)^{A}} + M Q^{1/2} D^{1/2} (\log x)^{O_{B_0}(1)} \left(|\cE_1|^{1/2} + |\cE_2|^{1/2}\right).
$$
\end{lemma}
\begin{proof}
This is [\cite{MaynardLargeModuliI}, Proposition 14.4] with the auxiliary modulus $e = 1$; see also [\cite{LRBMultilinear1}, Proposition 4.1], where divisor-bounded coefficients are allowed. In the sum $\mathscr{S}_3$ of [\cite{MaynardLargeModuliI}, Lemma 14.3], the two congruences $m \equiv a \ov{n_1} \pmod{q d r_1}$ and $m \equiv a \ov{n_2} \pmod{q d r_2}$ are, for $(r_1, r_2) = (q d, r_1 r_2) = 1$, equivalent to a single congruence $m \equiv \mu \pmod{q d r_1 r_2}$, and by the Chinese remainder theorem with the coprime moduli $q d r_1$ and $r_2$ we have
$$
\frac{\mu}{q d r_1 r_2} \equiv \frac{a \ov{n_1 r_2}}{q d r_1} + \frac{a \ov{n_2 q d r_1}}{r_2} \pmod{1}.
$$
Poisson summation in $m$ gives the phase in $\cE_2$. The restrictions $(r_1, r_2) = (n_1, n_2) = 1$ and $|n_1 - n_2| \geqslant N/(\log x)^{C}$ are introduced at the cost of an admissible error exactly as in [\cite{MaynardLargeModuliI}, Lemma 14.3].
\end{proof}
By Lemma~\ref{lem:reciprocity} with $\ell = q d$ and $b = a$, the phase in $\cE_2$ may also be written as
\begin{equation}\label{eq:phase2}
e\left(\frac{a h \ov{n_1 r_2}}{q d r_1}\right) e\left(\frac{a h \ov{n_2 q d r_1}}{r_2}\right) = e\left(a h f \frac{\ov{n_2 r_1}}{n_1 r_2}\right) e\left(\frac{a h}{q d r_1 r_2 n_1}\right), \qquad f := \frac{n_1 - n_2}{q d}.
\end{equation}

\subsection{The \texorpdfstring{$q$}{q}-analogue of van der Corput's method}
For a square-free modulus $c$ and a prime $p \mid c$ we consider the local functions
\begin{equation}\label{eq:Kp}
K_p(n) := \mathbbm{1}_{p \nmid n + b_p} e\left(\frac{c_p \ov{(n + b_p)}}{p} \right), \qquad c_p \not\equiv 0 \pmod{p}.
\end{equation}
The function $K_p$ is the trace function of the rank one middle extension sheaf $\mathcal{L}_{\psi(c_p/(X + b_p))}$, whose conductor is bounded and whose Fourier transform is a (shifted) Kloosterman sheaf of rank $2$. Both sheaves are geometrically irreducible and not geometrically isomorphic to an Artin--Schreier sheaf $\mathcal{L}_{\psi(P)}$ with a polynomial $P$, so that $K_p$ and its Fourier transform are $\infty$-amiable in the sense of [\cite{WuXi}, Definition 2.4] (see [\cite{WuXi}, Section 4]). For $c = \prod_{p \mid c} p$ we put $K := \prod_{p \mid c} K_p$, via the Chinese remainder theorem. The following $BA^{J-1}B$-estimate is due to Wu and Xi.
\begin{lemma}\label{lem:WuXi} ([\cite{WuXi}, Theorem 8.3]).
Let $J \geqslant 2$ and let $C_0(J)$ be a sufficiently large constant. Let $c = c_1 \cdots c_J$ be square-free, with pairwise coprime factors, and with $P^{-}(c) > C_0(J)$, and let $K$ be as above. Let $\delta \geqslant 1$ with $(\delta, c) = 1$, and let $W$ be a $\delta$-periodic function with $|W| \leqslant 1$. Then for every interval $\mathcal{I}$ with $|\mathcal{I}| \leqslant c \delta$ and $|\mathcal{I}| \ll (c \delta)^{O(1)}$, and every $\epsilon > 0$, we have
$$
\sum_{n \in \mathcal{I}} K(n) W(n) \ll_{J, \epsilon} \delta^{1/2} (c \delta)^{1/2 + \epsilon} \left( \left(\frac{|\mathcal{I}| c_J}{c}\right)^{1/2} + \sum_{j = 2}^{J - 1} \left(\frac{|\mathcal{I}| c_{J + 1 - j}}{c \delta}\right)^{2^{-j}} + \left(\frac{|\mathcal{I}|^2 c_1}{(c \delta)^2}\right)^{2^{-J}} \right).
$$
\end{lemma}
\begin{proof}
This is [\cite{WuXi}, Theorem 8.3]. The term with $\omega_0$ in [\cite{WuXi}, Theorem 8.3] vanishes because $|\mathcal{I}| \leqslant c \delta$, and the norm of the normalized Fourier transform of $W$ appearing there is at most $\delta^{1/2}$ because $|W| \leqslant 1$. The amiability hypothesis of [\cite{WuXi}, Theorem 8.3], which concerns the Fourier transform of $K$, was discussed above, and the condition $P^{-}(c) > C_0(J)$ ensures that the conductors of all sheaves appearing in the iterated $A$-process are smaller than the characteristic [\cite{WuXi}, Lemma 4.1].
\end{proof}

\subsection{Hyper-Kloosterman sums}
For $(b, c) = 1$ with $c$ square-free let
$$
\mathrm{Kl}_3(b; c) := \frac{1}{c} \sum_{\substack{x_1, x_2, x_3 (\operatorname{mod} c) \\ x_1 x_2 x_3 \equiv b (\operatorname{mod} c)}} e\left(\frac{x_1 + x_2 + x_3}{c}\right)
$$
be the normalized hyper-Kloosterman sum, so that $|\mathrm{Kl}_3(b; c)| \leqslant \tau_3(c)$ by Deligne's bound [\cite{MaynardLargeModuliI}, Lemma 20.1]. We shall use the following correlation estimate, which is a consequence of [\cite{Polymath8a}, Corollary 6.26].
\begin{lemma}\label{lem:kl3corr} ([\cite{MaynardLargeModuliI}, Lemma 20.2]).
Let $s, r_1, r_2$ be square-free with $(s, r_1) = (s, r_2) = 1$, let $b_1, b_2$ be integers with $(b_1, s r_1) = (b_2, s r_2) = 1$, let $H \geqslant 1$ and let $\psi$ be a fixed smooth function supported on $[1/2, 5/2]$. Then for every $\epsilon > 0$ we have
\begin{align}
\nonumber & \sum_{\substack{h \\ (h, s r_1 r_2) = 1}} \psi\left(\frac{h}{H}\right) \mathrm{Kl}_3(b_1 h; s r_1) \ov{\mathrm{Kl}_3(b_2 h; s r_2)} \\
\nonumber \ll_{\epsilon} &\ (H s r_1 r_2)^{\epsilon} \left(\frac{H}{s [r_1, r_2]} + 1\right) s^{1/2} [r_1, r_2]^{1/2} (b_1 - b_2, r_1, r_2)^{1/2} (b_1 r_2^3 - b_2 r_1^3, s)^{1/2}.
\end{align}
\end{lemma}

\section{Type-II estimates}\label{sec:TypeII}
In this section we collect the Type-II estimates for $k$-factored moduli which will be used in the proof of Theorem~\ref{thm:main}. The first one is the Fouvry-style Type-II range with absolute values proved by Li [\cite{LRBMultilinear1}, Proposition 8.1] and Myung [\cite{Myung1}, Proposition 2.1], which we use for small $N$.
\begin{proposition}[Fouvry-style Type-II estimates]\label{prop:Fouvry}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} < N, \qquad N Q R < x^{1 - \varepsilon}, \qquad Q R < x^{2/3 - \varepsilon}, \qquad Q R^2 N < x^{2 - \varepsilon}, \qquad Q R < x^{1/2 - \varepsilon} N^{1/2}, \label{eq:Fouvry1} \\
& N^6 Q^3 R^2 < x^{2 - \varepsilon}, \qquad N^6 Q^3 R^4 < x^{3 - \varepsilon}, \qquad N^{75} Q^{48} R^{39} < x^{32 - \varepsilon}, \label{eq:Fouvry2}
\end{align}
and suppose that at least one of the conditions
\begin{equation}\label{eq:Fouvry3}
N^{75} Q^{48} R^{64} < x^{89/2 - \varepsilon}, \qquad N^{75} Q^{48} R^{71} < x^{48 - \varepsilon}
\end{equation}
holds. Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \left| \Delta(q r) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, if $\{1, \ldots, k\} = I \sqcup J$, and the above conditions hold with $Q = Q_I$ and $R = Q_J$, then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:Fouvry}]
Let $\varepsilon' := \varepsilon/500$. With the admissible exponent $\vartheta = 7/32$, the conditions of [\cite{LRBMultilinear1}, Proposition 8.1] read
$$
Q x^{\varepsilon'} < N, \qquad N Q R < x^{1 - \varepsilon'}, \qquad Q R < x^{2/3 - \varepsilon'}, \qquad Q R^2 < x^{2 - 2 \varepsilon'} N^{-1}, \qquad Q R < x^{1/2 - 2 \varepsilon'} N^{1/2},
$$
$$
N^6 Q^3 R^2 < x^{2 - 15 \varepsilon'}, \qquad N^6 Q^3 R^4 < x^{3 - 15 \varepsilon'}, \qquad N^{75/16} Q^3 R^{39/16} < x^{2 - 15 \varepsilon'}, \qquad N^{75/16} Q^3 R^4 < x^{89/32 - 15 \varepsilon'},
$$
and the conditions of [\cite{Myung1}, Proposition 2.1] are the same, except that the last condition is replaced by $N^{75} Q^{48} R^{71} < x^{48 - 480 \varepsilon'}$. Raising the conditions involving $\vartheta$ to the power $16$, we see that \eqref{eq:Fouvry1}--\eqref{eq:Fouvry3} imply the conditions of one of these two results, and the first statement follows. For the second statement we write $q = q_I$ and $r = q_J$, and split the ranges of $q$ and $r$ into $O(1)$ dyadic intervals; the conditions \eqref{eq:Fouvry1}--\eqref{eq:Fouvry3} continue to hold with $\varepsilon/2$ in place of $\varepsilon$ for these intervals. Since the number of tuples $(q_1, \ldots, q_k)$ with $q_I = q$ and $q_J = r$ is at most $\tau_k(q r) \leqslant \tau(q r)^{k}$, the second statement follows from the first one and Lemma~\ref{lem:mult} (ii) (for pairs $(q, r)$).
\end{proof}

The next two results are generalizations of the Zhang-style Type-II estimate of Maynard [\cite{MaynardLargeModuliI}, Proposition 8.2] to $k$-factored moduli. Let $\{1, \ldots, k\} = I_Q \sqcup I_R$ with $I_R \neq \emptyset$, let $J_1, J_2 \subseteq I_R$, and put
$$
Q := Q_{I_Q}, \qquad R := Q_{I_R}, \qquad U_1 := Q_{J_1}, \qquad U_2 := Q_{J_2}, \qquad V_1 := \frac{R}{U_1}, \qquad V_2 := \frac{R}{U_2}.
$$
In the dispersion method the factor $q_{I_Q}$ of the modulus will be kept outside the first Cauchy--Schwarz inequality, and in the second Cauchy--Schwarz inequality the parts $q_{J_1}$ and $q_{J_2}$ of the first and the second copy of the inner modulus $q_{I_R}$ will be kept outside. For $J_1 = J_2 = \emptyset$ and $k = 2$, this is the situation of [\cite{MaynardLargeModuliI}, Proposition 8.2]; the case $J_1 = \emptyset \neq J_2$ is an asymmetric form of the second Cauchy--Schwarz inequality.

\begin{proposition}[Zhang-style Type-II estimate with Weil's bound]\label{prop:ZhangWeil} ([\cite{Myung2}, Proposition 2.1]).
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $Q, R, U_1, U_2$ be as above, and let $M, N \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} \leqslant N \leqslant x^{\varepsilon/10} Q R, \label{eq:Zhang1} \\
& N Q U_1 U_2 \leqslant x^{1 - \varepsilon}, \qquad N Q^{5/2} R^{3} \leqslant x^{2 - \varepsilon}, \qquad N^2 Q R \leqslant x^{2 - \varepsilon}, \label{eq:Zhang2} \\
& Q^{7} R^{12} \leqslant U_1 U_2 x^{4 - \varepsilon}. \label{eq:Zhang3}
\end{align}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $k = 2$, $I_Q = \{1\}$, $I_R = \{2\}$ and $J_1 = J_2 = \emptyset$, the condition \eqref{eq:Zhang3} becomes the condition $Q^{7} R^{12} < x^{4 - \varepsilon}$ of [\cite{MaynardLargeModuliI}, Proposition 8.2].
\end{proposition}

For the second estimate we need some more notation. Let $c_i := 1$ if $i \in I_Q$, and $c_i := 4 - \mathbbm{1}_{i \in J_1} - \mathbbm{1}_{i \in J_2}$ if $i \in I_R$, so that
$$
\prod_{i = 1}^{k} Q_i^{c_i} = G := \frac{Q R^4}{U_1 U_2}.
$$
For $J \geqslant 2$, a \textit{$J$-grouping} is a matrix $(m_{i j})_{1 \leqslant i \leqslant k, 1 \leqslant j \leqslant J}$ of non-negative integers with $\sum_{j = 1}^{J} m_{i j} = c_i$ for every $i$. Its \textit{group sizes} are $G_j := \prod_{i = 1}^{k} Q_i^{m_{i j}}$, so that $G_1 \cdots G_J = G$.

\begin{proposition}[Zhang-style Type-II estimate with the $q$-analogue of van der Corput's method]\label{prop:ZhangWX}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$ and $J \geqslant 2$. Let $Q, R, U_1, U_2$ be as above, let $(m_{i j})$ be a $J$-grouping with group sizes $G_1, \ldots, G_J$, and let $M, N \geqslant 1$ satisfy $M N \asymp x$, \eqref{eq:Zhang1}, \eqref{eq:Zhang2} and
\begin{equation}\label{eq:ZhangWX}
\left(Q^2 R^4\right)^{2^j} N^{2^j + 1 + \mathbbm{1}_{j = J}} G^{2^{j-1} - 1 - \mathbbm{1}_{j = J}} G_j \leqslant x^{2^{j+1} - \varepsilon} \qquad (1 \leqslant j \leqslant J).
\end{equation}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{remark}\label{rem:balanced}
For $J = 4$, the conditions \eqref{eq:ZhangWX} read
$$
Q^4 R^8 N^3 G_1 \leqslant x^{4 - \varepsilon}, \qquad Q^8 R^{16} N^5 G G_2 \leqslant x^{8 - \varepsilon}, \qquad Q^{16} R^{32} N^9 G^3 G_3 \leqslant x^{16 - \varepsilon}, \qquad Q^{32} R^{64} N^{18} G^6 G_4 \leqslant x^{32 - \varepsilon}.
$$
Multiplying the $J$ inequalities in \eqref{eq:ZhangWX} and using $G_1 \cdots G_J = G$, we obtain the necessary condition
$$
\left(Q^2 R^4\right)^{2^{J+1} - 2} N^{2^{J+1} + J - 1} G^{2^J - J - 1} < x^{2^{J+2} - 4},
$$
which for $J = 4$ reads $Q^{71} R^{164} N^{35} < (U_1 U_2)^{11} x^{60}$. Conversely, if the factors $Q_i$ are small enough to allow any distribution of the sizes among the groups, this condition together with the positivity of the individual right-hand sides is also sufficient. Proposition~\ref{prop:ZhangWX} applies to arbitrary integer factors $q_i$; neither primality of the factors nor any condition on the prime factors of the outer modulus is required, and the copies of one factor may be distributed over several groups (see the proof below).
\end{remark}

\begin{proof}[Proof of Proposition~\ref{prop:ZhangWeil}]
We follow the proof of [\cite{MaynardLargeModuliI}, Proposition 8.2] in [\cite{MaynardLargeModuliI}, Chapter 17], with two changes: the outer modulus is the product $q_{I_Q}$, and in the second Cauchy--Schwarz inequality the parts of the inner moduli corresponding to $J_1$ and $J_2$ are kept outside. Let $\eta := \varepsilon/100$.

\textbf{Reductions.}
We apply the reductions of Section~\ref{subsec:reductions} with inner index set $I_R$. The modulus becomes $q d r$ with the outer modulus $q = q_{I_Q}$, the smooth part $d \sim D \leqslant y_0$ and the inner modulus $r = q_{I_R}$, whose factors $q_i$ ($i \in I_R$) are square-free, pairwise coprime and have no prime factors $\leqslant z_0$. Splitting the ranges of $q$ and $r$ into $O(1)$ dyadic intervals, we may assume that $q \sim Q$ and $r \sim R$, where $Q$ and $R$ change by bounded factors. Put $\lambda_{q,d,r} := \sum c(q_1, \ldots, q_k)$, the sum running over the tuples with these values of $q$, $d$ and $r$. Then $|\lambda_{q,d,r}| \leqslant \tau_k(q d r)$ and $(q d, r) = 1$ on the support. We apply Lemma~\ref{lem:dispersion}, whose hypotheses hold by \eqref{eq:Zhang1}. The sum $\cE_1$ is the sum treated in [\cite{MaynardLargeModuliI}, Lemma 17.2] (with $Q$ replaced by $Q D$, and with coefficients normalized by $x^{o(1)}$; the argument uses only divisor bounds for the coefficients), which gives $\cE_1 \ll N^2/(Q D x^{\eta})$ under the conditions $N Q < x^{1 - 4 \eta}$, $N Q^{5/2} R^3 < x^{2 - 4 \eta}$ and $N^2 Q R < x^{2 - 4 \eta}$; these follow from \eqref{eq:Zhang2}. By Lemma~\ref{lem:dispersion}, it remains to show that
\begin{equation}\label{eq:ZhangE2}
\cE_2 \ll \frac{N^2}{Q D x^{\eta}}.
\end{equation}

\textbf{Separation of variables and Cauchy--Schwarz inequality.}
We fix $d$, which has $x^{o(1)}$ choices. We expand both coefficients $\lambda_{q,d,r_1}$ and $\ov{\lambda_{q,d,r_2}}$ in $\cE_2$ into sums over tuples, and we write
$$
r_1 = u_1 v_1, \qquad r_2 = u_2 v_2, \qquad u_j := \prod_{i \in J_j} q_i^{(j)}, \qquad v_j := \prod_{i \in I_R \backslash J_j} q_i^{(j)},
$$
where $q_i^{(1)}$ and $q_i^{(2)}$ denote the $i$-th factors of the first and the second copy. The number of factorizations of a given $r$ is at most $\tau_k(r) = x^{o(1)}$. By the change of variables $t = q \tau$ in the Fourier integral, we have
$$
\frac{1}{q} \psi_0\left(\frac{q}{Q}\right) \widehat{\psi}_0 \left(\frac{h M}{q d r_1 r_2}\right) = \int_{1/(5Q)}^{5/Q} \psi_0 \left(\frac{q}{Q}\right) \psi_0(q \tau) e\left(-\frac{\tau h M}{d r_1 r_2} \right) \dd \tau,
$$
so that, for fixed $\tau$ and $d$, the dependence on $h$ through $\widehat{\psi}_0$ is absorbed into a coefficient $\xi(h, u_1, v_1, u_2, v_2)$ with $|\xi| \leqslant x^{o(1)}$. We apply Lemma~\ref{lem:coprime} to the pairs $(v_1, v_2)$, which are coprime, square-free and have no prime factors $\leqslant z_0$, and restrict to one of the $x^{o(1)}$ classes. We then apply Cauchy--Schwarz inequality with
$$
(q,\ u_1,\ u_2,\ n_1,\ n_2) \ \text{outside} \qquad \text{and} \qquad (v_1,\ v_2,\ h) \ \text{inside}.
$$
Since $N \geqslant Q x^{\varepsilon}$, the number of outer tuples is $\ll Q U_1 U_2 \cdot N^2/Q = U_1 U_2 N^2$, and the weights in $\cE_2$, after the integration over $\tau$ in an interval of length $\ll 1/Q$, are $\ll x^{o(1)} (Q D R^2)^{-1}$. In the resulting sum of squares we insert the factor $\Psi(n_1/N) \Psi(n_2/N)$ and, by positivity, drop the conditions $(n_1, n_2) = 1$ and $|n_1 - n_2| \geqslant N/(\log x)^{C}$. Hence \eqref{eq:ZhangE2} follows from
\begin{equation}\label{eq:ZhangZ}
\cZ := \sum_{q, u_1, u_2} \sum_{\substack{(v_1, v_2, h) \\ (v_1', v_2', h')}} \xi(h, u_1, v_1, u_2, v_2) \ov{\xi(h', u_1, v_1', u_2, v_2')} \sum_{n_1 \equiv n_2 (\operatorname{mod} q d)} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) e(\Phi) \ll \frac{N^2 R^4}{U_1 U_2 x^{3 \eta}},
\end{equation}
where the conditions $(n_1, q d u_1 v_1 v_1') = (n_2, q d u_2 v_2 v_2') = 1$ are understood, and $e(\Phi)$ is the product of the phase in $\cE_2$ for $(h, u_1 v_1, u_2 v_2)$ and the complex conjugate of the phase in $\cE_2$ for $(h', u_1 v_1', u_2 v_2')$.

\textbf{The phase.}
Since $(r_1, r_2) = (r_1', r_2') = 1$, we have $(u_1, u_2 v_2 v_2') = (u_2, u_1 v_1 v_1') = 1$, and by the choice of the class we have $(v_1 v_1', v_2 v_2') = 1$. Put
$$
V_{11} := [v_1, v_1'], \qquad V_{22} := [v_2, v_2'], \qquad g_{11} := (v_1, v_1'), \qquad g_{22} := (v_2, v_2').
$$
Then $q d$, $u_1 V_{11}$ and $u_2 V_{22}$ are pairwise coprime, and the Chinese remainder theorem shows that
$$
\Phi \equiv \frac{c_1 \ov{n_1}}{q d u_1 V_{11}} + \frac{c_2 \ov{n_2}}{u_2 V_{22}} \pmod{1},
$$
where
$$
c_1 \equiv \frac{c_0}{g_{11}} \ov{u_2 v_2 v_2'} \pmod{q d u_1 V_{11}}, \qquad c_2 \equiv \frac{c_0}{g_{22}} \ov{q d u_1 v_1 v_1'} \pmod{u_2 V_{22}}, \qquad c_0 := a (h v_1' v_2' - h' v_1 v_2).
$$
For instance, since $g_{11}$ divides both $v_1$ and $v_1'$, we have
$$
\frac{h \ov{n_1 u_2 v_2}}{q d u_1 v_1} - \frac{h' \ov{n_1 u_2 v_2'}}{q d u_1 v_1'} \equiv \frac{h v_1' v_2' - h' v_1 v_2}{g_{11}} \cdot \frac{\ov{n_1 u_2 v_2 v_2'}}{q d u_1 V_{11}} \pmod{1}.
$$
Note that a prime dividing $c_1$ or $c_2$ also divides $c_0$. In particular the modulus of the exponential sum over $(n_1, n_2)$ is
$$
\cM := q d u_1 V_{11} u_2 V_{22}, \qquad Q R^2 x^{-o(1)} \ll \cM \leqslant x^{o(1)} G,
$$
where the lower bound holds because $V_{11} \geqslant v_1$ and $V_{22} \geqslant v_2$.

\textbf{The diagonal terms.}
Suppose that $c_0 = 0$, so that $h' v_1 v_2 = h v_1' v_2'$. Given $(h, v_1', v_2')$, the integer $h' v_1 v_2$ is determined, so there are at most $\tau_3(|h v_1' v_2'|) = x^{o(1)}$ choices of $(h', v_1, v_2)$. Hence there are $\ll x^{o(1)} H_2 V_1 V_2$ pairs of inner triples with $c_0 = 0$. Bounding the sum over $n_1, n_2$ trivially by $\ll N^2/Q$ and using $H_2 \ll x^{o(1)} N Q R^2/x$, we get
$$
\cZ_{=} \ll x^{o(1)} Q U_1 U_2 \cdot H_2 V_1 V_2 \cdot \frac{N^2}{Q} = x^{o(1)} N^2 R^2 H_2 \ll x^{o(1)} \frac{N^2 R^4}{U_1 U_2} \cdot \frac{N Q U_1 U_2}{x},
$$
which is admissible by \eqref{eq:Zhang2}.

\textbf{The off-diagonal terms: preparations.}
Let $C_0 \geqslant 1$ be a constant; for this proposition we take $C_0 = 1$, and in the proof of Proposition~\ref{prop:ZhangWX} it will be large. For the terms with $c_0 \neq 0$ we write $\cM = \cM_{\mathrm{good}} \delta$, where $\cM_{\mathrm{good}}$ is the product of the primes $p \mid \cM$ with $p > C_0$ and $p \nmid d \operatorname{sq}(q) c_0$, and $\delta := \cM/\cM_{\mathrm{good}}$. Then $\cM_{\mathrm{good}}$ is square-free, $(\cM_{\mathrm{good}}, \delta) = 1$, and
\begin{equation}\label{eq:Zhangdelta}
\delta \leqslant x^{o(1)} g_0, \qquad g_0 := \left(c_0,\ q' u_1 V_{11} u_2 V_{22}\right), \qquad q' := \frac{q}{\operatorname{sq}(q)}.
\end{equation}
Every prime dividing $g_{11} g_{22}$ divides $c_0$, and therefore divides $\delta$. We shall use the average
\begin{equation}\label{eq:Zhanggavg}
\sum_{q, u_1, u_2} \sum_{\substack{h, h', v_1, v_1', v_2, v_2' \\ c_0 \neq 0}} g_0^{\varpi} \ll x^{o(1)} G H_2^2 \qquad (0 \leqslant \varpi \leqslant 1),
\end{equation}
where the inner variables run over one class of Lemma~\ref{lem:coprime}. To prove \eqref{eq:Zhanggavg}, note that $q', u_1, V_{11}, u_2, V_{22}$ are pairwise coprime, so that
$$
g_0 \leqslant (c_0, q) (c_0, u_1) (c_0, u_2) (c_0, V_{11}) (c_0, V_{22}).
$$
Since $c_0 \neq 0$ does not depend on $q, u_1, u_2$, and $\sum_{y \sim Y}(c_0, y) \leqslant 2 Y \tau(c_0)$, the sum over $q, u_1, u_2$ contributes $x^{o(1)} Q U_1 U_2$. Next let $p \mid V_{11}$. If $p \mid v_1$ and $p \nmid v_1'$, then $c_0 \equiv a h v_1' v_2' \pmod{p}$ and $p \nmid v_1' v_2'$ (because $(v_1, v_2') = 1$ in our class), so $p \mid c_0$ if and only if $p \mid a h$. Symmetrically, if $p \mid v_1'$ and $p \nmid v_1$, then $p \mid c_0$ if and only if $p \mid a h'$, and every $p \mid g_{11}$ divides $c_0$. Hence
$$
(c_0, V_{11}) = g_{11} \left(a h, \frac{v_1}{g_{11}}\right) \left(a h', \frac{v_1'}{g_{11}}\right),
$$
and similarly $(c_0, V_{22}) = g_{22} (a h, v_2/g_{22}) (a h', v_2'/g_{22})$. Writing $v_1 = g_{11} w$ and $v_1' = g_{11} w'$, we get, uniformly in $h, h'$,
$$
\sum_{v_1, v_1' \sim V_1} (c_0, V_{11}) \leqslant \sum_{g \leqslant 2 V_1} g \sum_{w, w' \leqslant 2 V_1/g} (a h, w) (a h', w') \ll x^{o(1)} \sum_{g \leqslant 2 V_1} g \left(\frac{V_1}{g}\right)^2 \ll x^{o(1)} V_1^2,
$$
and the same bound holds for the sum over $v_2, v_2'$. Since $Q U_1 U_2 V_1^2 V_2^2 H_2^2 = G H_2^2$, this gives \eqref{eq:Zhanggavg} for $\varpi = 1$, and the case $\varpi < 1$ follows because $g_0 \geqslant 1$.

\textbf{The off-diagonal terms.}
We follow [\cite{MaynardLargeModuliI}, Lemma 17.1]. Fix outer and inner variables with $c_0 \neq 0$. The summand $f(n_1, n_2)$ of the sum over $(n_1, n_2)$ in \eqref{eq:ZhangZ}, including the coprimality conditions, is periodic with respect to the lattice $L := q d u_1 V_{11} \Z \times q d u_2 V_{22} \Z$, which has index $\cM$ in the lattice $\Lambda := \{(n_1, n_2) \in \Z^2: n_1 \equiv n_2 \pmod{q d}\}$. Poisson summation over $L$ gives
$$
\sum_{(n_1, n_2) \in \Lambda} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_2}{N}\right) f(n_1, n_2) = \frac{N^2}{(q d)^2 u_1 V_{11} u_2 V_{22}} \sum_{\xi \in L^{*}} \widehat{\Psi}(N \xi_1) \widehat{\Psi}(N \xi_2) T(\xi),
$$
where $L^{*}$ is the dual lattice of $L$, $\widehat{\Psi}(\xi) = \int \Psi(t) e(-\xi t) \dd t$, and
$$
T(\xi) := \sum_{\rho \in \Lambda/L} f(\rho) e(\xi \cdot \rho).
$$
Only $\xi$ with $|\xi_1|, |\xi_2| \leqslant x^{\eta}/N$ contribute more than $O(x^{-10})$, and there are $\ll (1 + x^{\eta} Q D U_1 V_{11}/N)(1 + x^{\eta} Q D U_2 V_{22}/N)$ of them. Since $u_j V_{jj} \geqslant R x^{-o(1)}$ and $N \leqslant x^{\varepsilon/10} Q R$, the sum over $(n_1, n_2)$ is $\ll x^{2 \eta + \varepsilon/5 + o(1)} \max_{\xi} |T(\xi)|$. By the Chinese remainder theorem, $T(\xi)$ is the product of a Kloosterman sum modulo $q d$ in the common residue class of $n_1$ and $n_2$ modulo $q d$, a Kloosterman sum modulo $u_1 V_{11}$ in $n_1$ and a Kloosterman sum modulo $u_2 V_{22}$ in $n_2$; the first argument of each of them is, up to a unit, $c_1$ or $c_2$. Hence Lemma~\ref{lem:weilcomplete} gives
$$
|T(\xi)| \leqslant x^{o(1)} \cM^{1/2} (c_0, \cM)^{1/2} \leqslant x^{o(1)} G^{1/2} g_0^{1/2},
$$
where we used $(c_0, q d) \leqslant (c_0, q') d \operatorname{sq}(q)$ and \eqref{eq:Zhangdelta}. Thus the sum over $(n_1, n_2)$ is $\ll x^{2 \eta + \varepsilon/5 + o(1)} G^{1/2} g_0^{1/2}$. The number of tuples $(q, u_1, u_2, v_1, v_2, h, v_1', v_2', h')$ is $\ll Q U_1 U_2 V_1^2 V_2^2 H_2^2 = G H_2^2$, so by \eqref{eq:Zhanggavg} with $\varpi = 1/2$ we have
$$
\cZ_{\neq} \ll x^{2 \eta + \varepsilon/5 + o(1)} G^{3/2} H_2^2.
$$
Since $N^2 R^4/(U_1 U_2) = N^2 G/Q$ and $H_2 \ll x^{o(1)} N Q R^2/x$, the ratio of this bound to the right-hand side of \eqref{eq:ZhangZ} is
$$
\ll x^{5 \eta + \varepsilon/5 + o(1)} \frac{Q G^{1/2} H_2^2}{N^2} \ll x^{5 \eta + \varepsilon/5 + o(1)} \left(\frac{Q^7 R^{12}}{U_1 U_2 x^4}\right)^{1/2} \leqslant x^{5 \eta - 3 \varepsilon/10 + o(1)},
$$
by \eqref{eq:Zhang3}. Since $\eta = \varepsilon/100$, this proves \eqref{eq:ZhangZ}, and the proof of Proposition~\ref{prop:ZhangWeil} is completed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:ZhangWX}]
We follow the proof of Proposition~\ref{prop:ZhangWeil}, and only change the treatment of the off-diagonal terms, where we now take $C_0 = C_0(J)$ as in Lemma~\ref{lem:WuXi}. Let $\eta := 2^{-J} \varepsilon/100$; the arguments in the proof of Proposition~\ref{prop:ZhangWeil} before the treatment of the off-diagonal terms remain valid with this smaller value of $\eta$.

\textbf{Copies and the factorization of $\cM_{\mathrm{good}}$.}
The integer $\cM$ divides the product of $d$, $\operatorname{sq}(q)$ and the following \textit{copies} of the factors $q_i$: one copy of $q_i$ for each $i \in I_Q$ (from $q$); for each $i \in I_R$, one copy $q_i^{(1)}$ if $i \in J_1$ (from $u_1$), and two copies $q_i^{(1)}$, $q_i^{(1)\prime}$ if $i \notin J_1$ (from $v_1 v_1'$, which is divisible by $V_{11}$); and for each $i \in I_R$, one copy $q_i^{(2)}$ if $i \in J_2$, and two copies $q_i^{(2)}$, $q_i^{(2)\prime}$ if $i \notin J_2$. Thus the index $i$ has exactly $c_i$ copies, each of size $\leqslant 2 Q_i$. For each $i$ we assign $m_{i j}$ of the copies of $q_i$ to the group $j$ (in any way), and we let $Y_j$ be the product of the copies assigned to the group $j$. Then $\cM_{\mathrm{good}} \mid Y_1 \cdots Y_J$, and Lemma~\ref{lem:alloc} gives a factorization
$$
\cM_{\mathrm{good}} = h_1 h_2 \cdots h_J, \qquad h_j \mid Y_j, \qquad h_j \ll G_j,
$$
into pairwise coprime factors. This is the only place where the factorization of the modulus is used, and no hypothesis on the arithmetic nature of the factors is needed.

\textbf{The off-diagonal terms.}
Fix outer and inner variables with $c_0 \neq 0$. Write $n_2 = n_1 + q d t$ with $|t| \leqslant 3N/(Q D)$. For fixed $t$, the sum over $n_1$ is
$$
I(t) := \sum_{n_1} \Psi\left(\frac{n_1}{N}\right) \Psi\left(\frac{n_1 + q d t}{N}\right) e\left(\frac{c_1 \ov{n_1}}{q d u_1 V_{11}} + \frac{c_2 \ov{n_1 + q d t}}{u_2 V_{22}}\right),
$$
where the summand vanishes unless $(n_1, q d u_1 V_{11}) = (n_1 + q d t, u_2 V_{22}) = 1$. By the Chinese remainder theorem, the summand without the smooth weights factors as $K(n_1) W(n_1)$, where $W$ is $\delta$-periodic with $|W| \leqslant 1$, and $K = \prod_{p \mid \cM_{\mathrm{good}}} K_p$ with $K_p$ of the form \eqref{eq:Kp}: for $p \mid q d u_1 V_{11}$ we have $b_p = 0$ and $c_p \equiv c_1 \ov{(q d u_1 V_{11}/p)} \not\equiv 0 \pmod{p}$, and for $p \mid u_2 V_{22}$ we have $b_p \equiv q d t$ and $c_p \equiv c_2 \ov{(u_2 V_{22}/p)} \not\equiv 0 \pmod{p}$, because $p \nmid c_0$. The function $W$ collects the local factors at the primes dividing $\delta$. Since the smooth weight is supported on an interval of length $\ll N$ and has bounded total variation, partial summation reduces $I(t)$ to sums of $K W$ over intervals of length $\leqslant 4N$. As $N \leqslant x^{\varepsilon/10} Q R$ and $Q \leqslant N x^{-\varepsilon}$, we have $R \geqslant x^{9 \varepsilon/10}$, hence $\cM \geqslant Q R^2 x^{-o(1)} > 4N$, and Lemma~\ref{lem:WuXi} applies with $c = \cM_{\mathrm{good}}$ and $c_{J + 1 - j} = h_j$. Since $c \delta = \cM$, we obtain
$$
I(t) \ll x^{\eta} \delta^{1/2} \cM^{1/2} \left( \left(\frac{N h_1}{\cM_{\mathrm{good}}}\right)^{1/2} + \sum_{j = 2}^{J - 1} \left(\frac{N h_j}{\cM}\right)^{2^{-j}} + \left(\frac{N^2 h_J}{\cM^2}\right)^{2^{-J}} \right).
$$
The first term equals $x^{\eta} \delta (N h_1)^{1/2} \leqslant x^{\eta + o(1)} g_0 (N G_1)^{1/2}$. In the other terms $\cM$ occurs to a non-negative power, so we may replace it by $x^{o(1)} G$, and we have $\delta^{1/2} \leqslant x^{o(1)} g_0^{1/2}$. Hence
$$
I(t) \ll x^{\eta + o(1)} \left(g_0 B_1 + g_0^{1/2} (B_2 + \cdots + B_J) \right),
$$
with
$$
B_1 := (N G_1)^{1/2}, \qquad B_j := G^{1/2 - 2^{-j}} (N G_j)^{2^{-j}} \quad (2 \leqslant j \leqslant J - 1), \qquad B_J := G^{1/2 - 2^{1-J}} (N^2 G_J)^{2^{-J}}.
$$
Summing over the $\ll N/(Q D)$ values of $t$ and over the $\ll G H_2^2$ tuples of outer and inner variables, and using \eqref{eq:Zhanggavg} with $\varpi \in \{1/2, 1\}$, we get
$$
\cZ_{\neq} \ll x^{\eta + o(1)} G H_2^2 \frac{N}{Q} \left(B_1 + \cdots + B_J \right).
$$
Its ratio to the right-hand side $x^{-3 \eta} N^2 G/Q$ of \eqref{eq:ZhangZ} is
$$
\ll x^{4 \eta + o(1)} \frac{H_2^2}{N} \sum_{j = 1}^{J} B_j \ll x^{4 \eta + o(1)} \sum_{j = 1}^{J} \frac{N Q^2 R^4 B_j}{x^2},
$$
and raising the inequality $N Q^2 R^4 B_j/x^2 \leqslant x^{-2^{-j} \varepsilon}$ to the power $2^j$ gives exactly \eqref{eq:ZhangWX}. Since $2^{-j} \varepsilon \geqslant 2^{-J} \varepsilon = 100 \eta$, this proves \eqref{eq:ZhangZ}, and the proof of Proposition~\ref{prop:ZhangWX} is completed.
\end{proof}

The last two results of this section are small factor Type-II estimates with an outer modulus. They generalize the small factor Type-II estimates of Maynard [\cite{MaynardLargeModuliI}, Proposition 12.2] and of Li (\textit{Part 1}) [\cite{LRBMultilinear1}, Proposition 8.2] to $k$-factored moduli. Let $\{1, \ldots, k\} = I_Q \sqcup I_R \sqcup I_S$ with $I_R \cup I_S \neq \emptyset$ (the set $I_Q$, and one of the sets $I_R$, $I_S$, may be empty), and put
$$
Q := Q_{I_Q}, \qquad R := Q_{I_R}, \qquad S := Q_{I_S}.
$$
The factor $q_{I_Q}$ will be the outer modulus in the dispersion method, and the inner modulus is $q_{I_R} q_{I_S}$.
\begin{proposition}[Small factor Type-II estimate with an outer modulus, Maynard type]\label{prop:smallMaynard} ([\cite{Myung2}, Proposition 3.2]).
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $Q, R, S$ be as above, and let $M, N \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} \leqslant N, \qquad N Q R S \leqslant x^{1 - \varepsilon}, \qquad N Q R^2 S^2 \leqslant x^{2 - \varepsilon}, \label{eq:small1} \\
& Q^2 R^2 S \leqslant x^{1 - \varepsilon} N, \qquad N^6 Q^4 R^7 S^8 \leqslant x^{4 - \varepsilon}. \label{eq:smallM}
\end{align}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $k = 2$, $I_Q = \emptyset$, $I_R = \{1\}$ and $I_S = \{2\}$, this reduces to [\cite{MaynardLargeModuliI}, Proposition 12.2] in the range $N \geqslant x^{\varepsilon}$, since then the last two conditions in \eqref{eq:small1} follow from the second condition in \eqref{eq:smallM}.
\end{proposition}

\begin{proposition}[Small factor Type-II estimate with an outer modulus, Li type]\label{prop:smallLi}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $Q, R, S$ be as above, and let $M, N \geqslant 1$ satisfy $M N \asymp x$, \eqref{eq:small1} and
\begin{equation}\label{eq:smallLi}
Q^2 R^2 S \leqslant x^{1 - \varepsilon}, \qquad N^5 Q^4 R^7 S^8 \leqslant x^{4 - \varepsilon}.
\end{equation}
Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Taking $k = 2$, $I_Q = \emptyset$, $I_R = \{1\}$ and $I_S = \{2\}$, this reduces to [\cite{LRBMultilinear1}, Proposition 8.2] in the range $N \geqslant x^{\varepsilon}$, since then the last two conditions in \eqref{eq:small1} follow from the second condition in \eqref{eq:smallLi}.
\end{proposition}
\begin{remark*}
The point of the outer modulus is that $Q$ occurs in the main conditions in \eqref{eq:smallM} and \eqref{eq:smallLi} only to the power $4$, while $R$ and $S$ occur to the powers $7$ and $8$; by \eqref{eq:small1}, the outer factor $q_{I_Q}$ is always smaller than $N$. Write $Q = x^{\theta'}$, $R = x^{\theta''}$, $S = x^{\theta'''}$, $\theta := \theta' + \theta'' + \theta'''$ and $N = x^{\nu}$. Then the main conditions in \eqref{eq:smallM} and \eqref{eq:smallLi} read
$$
\nu < \frac{4 - 7 \theta + 3 \theta' - \theta'''}{6}, \qquad 2 \theta - \theta''' < 1 + \nu
$$
and
$$
\nu < \frac{4 - 7 \theta + 3 \theta' - \theta'''}{5}, \qquad 2 \theta - \theta''' < 1,
$$
respectively. The range in Proposition~\ref{prop:smallLi} is longer, but it requires the condition $2 \theta - \theta''' < 1$, which does not depend on $\nu$.
\end{remark*}

\begin{proof}[Proof of Propositions~\ref{prop:smallMaynard} and \ref{prop:smallLi}]
We follow the proofs of [\cite{MaynardLargeModuliI}, Proposition 12.2] and [\cite{LRBMultilinear1}, Proposition 8.2], but we keep the factor $q_{I_Q}$ outside the first Cauchy--Schwarz inequality. Let $\eta := \varepsilon/100$.

\textbf{Reductions.}
We apply the reductions of Section~\ref{subsec:reductions} with inner index set $I_R \cup I_S$. The modulus becomes $q d r$ with the outer modulus $q = q_{I_Q}$, the smooth part $d \sim D \leqslant y_0$ and the inner modulus $r = u v$, where $u = q_{I_R} \asymp R$ and $v = q_{I_S} \asymp S$ are square-free, coprime and have no prime factors $\leqslant z_0$. Splitting the ranges of $q$ and $r$ into $O(1)$ dyadic intervals, we may assume that $q \sim Q$ and $r \sim W$ with $W \asymp R S$. Since $N \geqslant Q x^{\varepsilon}$, the hypotheses of Lemma~\ref{lem:dispersion} (with $W$ in place of $R$) hold, and it suffices to show that $\cE_1, \cE_2 \ll N^2/(Q D x^{\eta})$. In $\cE_1$ and $\cE_2$ the variables $q$ and $d$ occur only through the product $q d$, apart from the coefficients. We fix $d$, which has $x^{o(1)}$ choices, and to lighten notation we write $q$ for $q d$ and $Q$ for $Q D \leqslant Q x^{o(1)}$. Then it suffices to show that the corresponding sums satisfy
\begin{equation}\label{eq:smalltarget}
\cE_1, \cE_2 \ll \frac{N^2}{Q x^{2 \eta}}.
\end{equation}
Note that $H_1 \ll x^{o(1)} Q R S N/x$ and $H_2 \ll x^{o(1)} Q R^2 S^2 N/x$ in this notation.

\textbf{The first exponential sum.}
The sum $\cE_1$ has $\ll x^{o(1)} Q R^2 S^2 N^2 H_1$ terms, each of size $\ll x^{o(1)} (Q R S)^{-2}$. Hence
$$
\cE_1 \ll x^{o(1)} \frac{N^2 H_1}{Q} \ll x^{o(1)} \frac{N^2}{Q} \cdot \frac{N Q R S}{x},
$$
which satisfies \eqref{eq:smalltarget} by \eqref{eq:small1}.

\textbf{Rewriting the second exponential sum.}
By \eqref{eq:phase2}, the phase in $\cE_2$ is $e(a h f \ov{n_2 r_1}/(n_1 r_2)) e(a h/(q r_1 r_2 n_1))$ with $f = (n_1 - n_2)/q$. Since $N \geqslant Q x^{\varepsilon}$, for each $q$ there are $\ll N^2/Q$ pairs $(n_1, n_2)$ with $n_1 \equiv n_2 \pmod{q}$. Since $|a h/(q r_1 r_2 n_1)| \ll H_2/(Q R^2 S^2 N)$, replacing the second factor by $1$ changes $\cE_2$ by
$$
\ll x^{o(1)} \frac{N^2 H_2}{Q} \cdot \frac{H_2}{Q R^2 S^2 N} \ll x^{o(1)} \frac{N^3 R^2 S^2}{x^2} = x^{o(1)} \frac{N^2}{Q} \cdot \frac{N Q R^2 S^2}{x^2},
$$
which is admissible by \eqref{eq:small1}. We write $r_1 = w$, and we write $\ov{\lambda_{q,d,r_2}}$ as a sum over the factorizations $r_2 = u_2 v_2$, where $u_2 \asymp R$ and $v_2 \asymp S$ are the products of the factors with indices in $I_R$ and in $I_S$, respectively; the resulting coefficients are bounded by $x^{o(1)}$. We separate the variables in the weight $\widehat{\psi}_0$ by
$$
\frac{1}{q w} \widehat{\psi}_0 \left(\frac{h M}{q w r_2}\right) = \int \psi_0(q w \tau) e\left(-\frac{\tau h M}{r_2}\right) \dd \tau,
$$
where $\tau$ runs over an interval of length $\ll 1/(Q R S)$. Thus, up to an admissible error, we have
\begin{equation}\label{eq:smallE2}
\cE_2 = \int \sum_{q, w} \gamma_{q,w,\tau} \sum_{u_2, v_2} \sum_{n_1 \equiv n_2 (\operatorname{mod} q)} \sum_{1 \leqslant |h| \leqslant H_2} \beta \cdot e\left(a h f \frac{\ov{n_2 w}}{n_1 u_2 v_2}\right) \dd \tau,
\end{equation}
where $|\gamma_{q,w,\tau}| \leqslant x^{o(1)}$, and where $\beta = \beta(q, u_2, v_2, n_1, n_2, h; \tau)$ does not depend on $w$, satisfies $|\beta| \leqslant x^{o(1)} (R S)^{-1}$, and contains $\alpha_{n_1} \ov{\alpha_{n_2}}$, the coefficient of $(u_2, v_2)$, the factor $e(-\tau h M/(u_2 v_2))$ and the support conditions
$$
(n_1, q) = (n_2, q u_2 v_2) = (n_1, n_2) = 1, \qquad |n_1 - n_2| \geqslant \frac{N}{(\log x)^{C}}.
$$
The remaining conditions $(n_1, w) = (w, u_2 v_2) = 1$ are those which make the phase well defined, and we keep them in the inner sums below.

\textbf{Cauchy--Schwarz inequality for Proposition~\ref{prop:smallLi}.}
We apply Lemma~\ref{lem:coprime} to the pairs $(n_2, v_2)$, which are coprime and have no prime factors $< z_0$, and restrict to one class; then $(n_2, v_2') = (n_2', v_2) = 1$ for any two pairs in the class. As in [\cite{LRBMultilinear1}, Proposition 8.2], we apply Cauchy--Schwarz inequality in \eqref{eq:smallE2} with
$$
(q,\ w,\ u_2,\ n_1) \ \text{outside} \qquad \text{and} \qquad (v_2,\ n_2,\ h) \ \text{inside}.
$$
The number of outer tuples is $\ll Q R^2 S N$, so that
$$
|\cE_2|^2 \ll x^{o(1)} \frac{1}{(Q R S)^2} \cdot Q R^2 S N \cdot \frac{1}{(R S)^2} \cdot \mathscr{D}, \qquad \mathscr{D} := \sum_{q, u_2, n_1} \sum_{w} \psi\left(\frac{w}{W}\right) \left| \sum_{v_2, n_2, h} b \cdot e\left(a h f \frac{\ov{n_2 w}}{n_1 u_2 v_2}\right) \right|^2,
$$
where $|b| \leqslant 1$, $b$ does not depend on $w$, $\psi \geqslant 0$ is a fixed smooth function supported on $[1/2, 5/2]$ which is equal to $1$ on $[1, 2]$, and we have extended the sum over $w$ to all integers by positivity (the condition $(w, n_1 u_2 v_2) = 1$ is kept in the inner sum). Hence \eqref{eq:smalltarget} follows from
\begin{equation}\label{eq:smallDLi}
\mathscr{D} \ll \frac{N^3 R^2 S^3}{Q x^{5 \eta}}.
\end{equation}

\textbf{Expanding the square.}
For two inner triples $(v_2, n_2, h)$ and $(v_2', n_2', h')$ put
$$
L := n_1 u_2 v_2 v_2', \qquad c' := h f n_2' v_2' - h' f' n_2 v_2, \qquad f' := \frac{n_1 - n_2'}{q}.
$$
By the support conditions and the choice of the class, $w n_2 n_2'$ is invertible modulo $L$. If $Y$ denotes its inverse, then $Y n_2'$ and $Y n_2$ are inverses of $w n_2$ modulo $n_1 u_2 v_2$ and of $w n_2'$ modulo $n_1 u_2 v_2'$, respectively; hence the product of the two phases is $e(a c' Y/L)$. Thus
$$
\mathscr{D} \leqslant \sum_{q, u_2, n_1} \sum_{\substack{(v_2, n_2, h) \\ (v_2', n_2', h')}} \left| \sum_{(w, L) = 1} \psi\left(\frac{w}{W}\right) e\left(\frac{a c' \ov{n_2 n_2' w}}{L}\right) \right| = \mathscr{D}_{=} + \mathscr{D}_{\neq},
$$
according as $c' = 0$ or $c' \neq 0$.

\textbf{The diagonal terms.}
Fix $q, u_2, n_1, n_2, v_2, h$. If $c' = 0$, then $h (n_1 - n_2) n_2' v_2' = h' (n_1 - n_2') n_2 v_2$. Since $(v_2, n_2') = 1$, $v_2$ divides $h (n_1 - n_2) v_2'$, so $v_2/(v_2, h(n_1 - n_2))$ divides $v_2'$, and there are $\ll (v_2, h(n_1 - n_2))$ choices of $v_2'$. Since $(n_1 - n_2', n_2') = (n_1, n_2') = 1$, $n_1 - n_2'$ divides the non-zero integer $h (n_1 - n_2) v_2'$, which leaves $x^{o(1)}$ choices of $n_2'$, and then $h'$ is determined. Since $\sum_{v_2 \asymp S} (v_2, m) \ll S \tau(m)$ for $m \neq 0$, and bounding the sum over $w$ trivially, we get
$$
\mathscr{D}_{=} \ll x^{o(1)} Q R N \cdot \frac{N}{Q} \cdot H_2 S \cdot R S = x^{o(1)} R^2 S^2 N^2 H_2 \ll x^{o(1)} \frac{N^3 R^2 S^3}{Q} \cdot \frac{Q^2 R^2 S}{x}.
$$
This is admissible by the first condition in \eqref{eq:smallLi}.

\textbf{The off-diagonal terms.}
By Lemma~\ref{lem:weil}, the sum over $w$ is $\ll x^{o(1)} (L^{1/2} + R S (a c', L)/L)$. Here $L \ll N R S^2$ and $(a c', L) \leqslant |a| n_1 v_2 v_2' (c', u_2)$, so the second term is $\ll x^{o(1)} S (c', u_2)$. Since $c'$ does not depend on $u_2$, we have $\sum_{u_2 \asymp R} (c', u_2) \ll x^{o(1)} R$. There are $\ll Q N (N/Q)^2 R S^2 H_2^2$ tuples, so
\begin{align}
\nonumber \mathscr{D}_{\neq} \ll&\ x^{o(1)} \left(\frac{N^3 R S^2 H_2^2}{Q} (N R S^2)^{1/2} + \frac{N^3 R S^3 H_2^2}{Q} \right) \\
\nonumber \ll&\ x^{o(1)} \frac{N^3 R^2 S^3}{Q} \left(\frac{N^{5/2} Q^2 R^{7/2} S^4}{x^2} + \frac{N^2 Q^2 R^3 S^4}{x^2} \right).
\end{align}
The second ratio is at most the first one, and the first one is $\leqslant x^{-\varepsilon/2 + o(1)}$ by the second condition in \eqref{eq:smallLi}. This proves \eqref{eq:smallDLi} and Proposition~\ref{prop:smallLi}.

\textbf{Cauchy--Schwarz inequality for Proposition~\ref{prop:smallMaynard}.}
Now we keep $n_1$ inside, as in [\cite{MaynardLargeModuliI}, Lemma 16.2]. We apply Lemma~\ref{lem:coprime} to the pairs $(n_2, n_1 v_2)$ and restrict to one class, so that $(n_2, n_1' v_2') = (n_2', n_1 v_2) = 1$ for any two tuples in the class. Cauchy--Schwarz inequality with
$$
(q,\ w,\ u_2) \ \text{outside} \qquad \text{and} \qquad (n_1,\ n_2,\ v_2,\ h) \ \text{inside}
$$
gives $|\cE_2|^2 \ll x^{o(1)} (Q R S)^{-2} \cdot Q R^2 S \cdot (R S)^{-2} \cdot \mathscr{D}'$, where $\mathscr{D}'$ is defined like $\mathscr{D}$ with $n_1$ moved inside. Hence it suffices to show that
\begin{equation}\label{eq:smallDM}
\mathscr{D}' \ll \frac{N^4 R^2 S^3}{Q x^{5 \eta}}.
\end{equation}
For two inner tuples $(n_1, n_2, v_2, h)$ and $(n_1', n_2', v_2', h')$ put
$$
L' := n_1 n_1' u_2 v_2 v_2', \qquad c'' := h f n_1' n_2' v_2' - h' f' n_1 n_2 v_2, \qquad f := \frac{n_1 - n_2}{q}, \qquad f' := \frac{n_1' - n_2'}{q}.
$$
As before, $w n_2 n_2'$ is invertible modulo $L'$, and the product of the two phases is $e(a c'' \ov{w n_2 n_2'}/L')$. Let $\mathscr{D}'_{=}$ and $\mathscr{D}'_{\neq}$ be the contributions of the terms with $c'' = 0$ and $c'' \neq 0$.

\textbf{The diagonal terms.}
Suppose that $c'' = 0$, so that $h (n_1 - n_2) n_1' n_2' v_2' = h' (n_1' - n_2') n_1 n_2 v_2$. We choose $h, n_1, n_2', v_2'$ in $\ll H_2 N^2 S$ ways. Reducing modulo $n_2$ and using $(n_2, n_1 n_1') = 1$ gives $n_2 \mid h n_2' v_2'$, so there are $x^{o(1)}$ choices of $n_2$. Then $q$ divides the non-zero integer $n_1 - n_2$, which leaves $x^{o(1)}$ choices of $q$. Next, $(n_1' - n_2', n_1') = 1$ implies $n_1' - n_2' \mid h (n_1 - n_2) n_2' v_2'$, so there are $x^{o(1)}$ choices of $n_1'$, and then the product $h' v_2$, hence $(h', v_2)$, is determined up to $x^{o(1)}$ choices. Summing over $u_2$ and bounding the sum over $w$ trivially, we get
$$
\mathscr{D}'_{=} \ll x^{o(1)} H_2 N^2 S \cdot R \cdot R S = x^{o(1)} R^2 S^2 N^2 H_2 \ll x^{o(1)} \frac{N^4 R^2 S^3}{Q} \cdot \frac{Q^2 R^2 S}{x N},
$$
which is admissible by the first condition in \eqref{eq:smallM}.

\textbf{The off-diagonal terms.}
By Lemma~\ref{lem:weil}, the sum over $w$ is $\ll x^{o(1)} (L'^{1/2} + R S (a c'', L')/L')$, with $L' \ll N^2 R S^2$ and $(a c'', L') \leqslant |a| n_1 n_1' v_2 v_2' (c'', u_2)$. Since $c''$ does not depend on $u_2$, the same argument as before gives, with $\ll N^4 Q^{-1} R S^2 H_2^2$ tuples,
\begin{align}
\nonumber \mathscr{D}'_{\neq} \ll&\ x^{o(1)} \left(\frac{N^4 R S^2 H_2^2}{Q} N R^{1/2} S + \frac{N^4 R S^3 H_2^2}{Q} \right) \\
\nonumber \ll&\ x^{o(1)} \frac{N^4 R^2 S^3}{Q} \left(\frac{N^3 Q^2 R^{7/2} S^4}{x^2} + \frac{N^2 Q^2 R^3 S^4}{x^2} \right),
\end{align}
which is admissible by the second condition in \eqref{eq:smallM}. This proves \eqref{eq:smallDM}, and the proof of Propositions~\ref{prop:smallMaynard} and \ref{prop:smallLi} is completed.
\end{proof}

\section{Type-I\texorpdfstring{$_3$}{3} estimates}\label{sec:TypeI3}
In this section we collect the Type-I$_3$ estimates for $k$-factored moduli which will be used in the proof of Theorem~\ref{thm:main}. Let $M, N_1, N_2, N_3 \geqslant 1$ satisfy $M N_1 N_2 N_3 \asymp x$, let $\cN_j \subseteq [N_j, 2 N_j]$ ($j = 1, 2, 3$) be intervals, and let $\alpha_m$ be a complex sequence with $|\alpha_m| \leqslant \tau(m)^{B_0}$. Following [\cite{MaynardLargeModuliI}, Chapters 11 and 20], we put
\begin{equation}\label{eq:DeltaI3}
\Delta_K(q) := \sum_{m \sim M} \alpha_m \sum_{\substack{n_1 \in \cN_1, n_2 \in \cN_2, n_3 \in \cN_3 \\ P^{-}(n_1 n_2 n_3) \geqslant z_0}} \left(\mathbbm{1}_{m n_1 n_2 n_3 \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(m n_1 n_2 n_3, q) = 1}}{\varphi(q)} \right).
\end{equation}
The first estimate is the triple divisor estimate of Maynard.
\begin{lemma}[Maynard's Type-I$_3$ estimate]\label{lem:MaynardI3} ([\cite{MaynardLargeModuliI}, Lemma 20.7]).
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M \geqslant 1$ and $x^{2 \varepsilon} \leqslant N_1 \leqslant N_2 \leqslant N_3$ satisfy $M N_1 N_2 N_3 \asymp x$, and let $Q_1, Q_2 \geqslant 1$ satisfy $Q_1 Q_2 \leqslant x^{1 - \varepsilon}$ and
$$
\frac{M Q_1^{5/2} Q_2^3}{x^{1 - 15 \varepsilon}} \leqslant N_3 \leqslant \frac{x^{2 - 15 \varepsilon}}{Q_1^3 Q_2^2 M}.
$$
Then, with $\Delta_K(q)$ as in \eqref{eq:DeltaI3},
$$
\sum_{q_1 \sim Q_1} \sum_{\substack{q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \left| \Delta_K(q_1 q_2) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
In \cite{MaynardLargeModuliI} the lemma is stated for $1$-bounded sequences $\alpha_m$ and $M \geqslant x^{\varepsilon}$. The case $|\alpha_m| \leqslant \tau(m)^{B_0}$ follows from the truncation argument at the beginning of the proof of [\cite{MaynardLargeModuliI}, Proposition 11.1], and the proof uses $M \geqslant 1$ only, see [\cite{Myung1}, Lemma 3.3]. For moduli of size $x^{\theta}$ and $N_3 \approx (x/M)^{1/3}$, the lower bound for $N_3$ in Lemma~\ref{lem:MaynardI3} forces $\theta < 8/15$. The reason is that in the proof of [\cite{MaynardLargeModuliI}, Lemma 20.6] Cauchy--Schwarz inequality is applied with one of the three frequency variables inside. For a factored modulus $s r$ we may put all three frequency variables, together with $s$, outside. This gives the following estimate, which has no condition on $N_3$.
\begin{proposition}[Myung's Type-I$_3$ estimate]\label{prop:typeI3} ([\cite{Myung2}, Proposition 3.1]).
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M \geqslant 1$ and $x^{\varepsilon} \leqslant N_1 \leqslant N_2 \leqslant N_3$ satisfy $M N_1 N_2 N_3 \asymp x$, and let $S, R \geqslant 1$ satisfy $x^{\varepsilon} \leqslant S R \leqslant x^{1 - \varepsilon}$ and
\begin{equation}\label{eq:typeI3cond}
S^4 R^3 M \leqslant x^{2 - \varepsilon}, \qquad S^{7/2} R^3 M^2 \leqslant x^{2 - \varepsilon}, \qquad S^{3/2} R^2 M \leqslant x^{1 - \varepsilon}.
\end{equation}
Then, with $\Delta_K(q)$ as in \eqref{eq:DeltaI3},
$$
\sum_{s \sim S} \sum_{\substack{r \sim R \\ (s r, a) = 1}} \left| \Delta_K(s r) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, if $\{1, \ldots, k\} = I \sqcup J$, and the above conditions hold with $S = Q_I$ and $R = Q_J$, then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta_K(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{remark*}
Write $S R = x^{\theta}$, $S = x^{\theta'''}$ and $M = x^{\mu}$. Then the conditions \eqref{eq:typeI3cond} hold (for $\varepsilon$ small enough) as soon as
$$
4 \theta + 2 \mu - 2 < \theta''' < \min\left(2 - 3 \theta - \mu,\ 4 - 6 \theta - 4 \mu \right)
$$
with some margin. For $\mu \to 0$ this is a non-empty interval for every $\theta < 4/7$.
\end{remark*}
\begin{proof}[Proof of Proposition~\ref{prop:typeI3}]
Let $\eta := \varepsilon/100$. The second statement follows from the first one by grouping $s = q_I$, $r = q_J$, splitting the ranges of $s$ and $r$ into $O(1)$ dyadic intervals, and using the argument of Lemma~\ref{lem:mult} (ii) for pairs $(s, r)$, which applies verbatim to $\Delta_K$, since $\Delta_K(q)$ is a sum over $b \asymp x$ with divisor-bounded coefficients. For the first statement we follow the proof of [\cite{MaynardLargeModuliI}, Lemma 20.7] and change only its last step, namely [\cite{MaynardLargeModuliI}, Lemma 20.6].

\textbf{Reduction to exponential sums.}
The reductions in [\cite{MaynardLargeModuliI}, Chapter 20] (truncation of $\alpha_m$, removal of the square-full part of the modulus, the smooth reductions, and [\cite{MaynardLargeModuliI}, Lemmas 20.4 and 20.5], which complete the sums over $n_1, n_2, n_3$ and remove common factors of the frequencies and the modulus) use only $M \geqslant 1$, $x^{2 \eta} \leqslant N_1 \leqslant N_2 \leqslant N_3$ and $S R \geqslant x^{2 \eta}$; no upper or lower bound for $N_3$ is used, cf. [\cite{Myung1}, Lemma 3.3]. They reduce the proposition to bounds for exponential sums of the following shape, for all values of the auxiliary parameters arising there: integers $d_1 \leqslant x^{o(1)}$ and $e_1, e_2, e_3 \mid d_1$ with $E := e_1 e_2 e_3 \leqslant d_1^{3}$, sizes $S' \leqslant S$, $R' \leqslant R$, $M' \leqslant M x^{o(1)}$ and $H_i \leqslant x^{2 \eta} S' R' d_1/(N_i e_i)$ ($i = 1, 2, 3$), an integer $f$, coefficients $|c_{s,r}| \leqslant x^{o(1)}$ supported on square-free coprime $s \sim S'$, $r \sim R'$ with $(s r, f) = 1$, coefficients $|\alpha'_m| \leqslant x^{o(1)}$, and a function $\omega(h_1, h_2, h_3)$ with $|\omega| \leqslant 1$, supported on $1 \leqslant |h_i| \leqslant H_i$ and independent of $s, r, m$. With these data, let
$$
\mathcal{K} := \sum_{s, r} c_{s,r} \sum_{\substack{m \\ (m, s r) = 1}} \alpha'_m \sum_{\substack{h_1, h_2, h_3 \\ (h_1 h_2 h_3, s r) = 1}} \omega(h_1, h_2, h_3) \mathrm{Kl}_3(f h_1 h_2 h_3 m; s r).
$$
Then it suffices to show that
\begin{equation}\label{eq:typeI3K}
\mathcal{K} \ll \frac{S'^2 R'^2 M' d_1^3}{E x^{2 \eta}}.
\end{equation}
This is the bound proved in [\cite{MaynardLargeModuliI}, Lemma 20.6] under the additional conditions (20.3) and (20.4) of \cite{MaynardLargeModuliI}; there Cauchy--Schwarz inequality is applied with the modulus factor and two of the three frequencies outside. To simplify notation we write $S, R, M$ for $S', R', M'$; the conditions \eqref{eq:typeI3cond} continue to hold with $\varepsilon$ replaced by $99 \eta$.

\textbf{Cauchy--Schwarz inequality.}
Put $H_{\max} := H_1 H_2 H_3$, so that $H_{\max} \ll x^{6 \eta + o(1)} S^3 R^3 d_1^3 M/(x E)$ by $N_1 N_2 N_3 \asymp x/M$, and
$$
\beta(h) := \sum_{h_1 h_2 h_3 = h} \omega(h_1, h_2, h_3), \qquad |\beta(h)| \leqslant 4 \tau_3(|h|).
$$
Since $(h_1 h_2 h_3, s r) = 1$ if and only if $(h, s r) = 1$, and since $\beta$ does not depend on $s, r, m$, we have
$$
\mathcal{K} = \sum_{s} \sum_{\substack{1 \leqslant |h| \leqslant H_{\max} \\ (h, s) = 1}} \beta(h) \sum_{\substack{r \\ (r, h) = 1}} c_{s,r} \sum_{\substack{m \\ (m, s r) = 1}} \alpha'_m \mathrm{Kl}_3(f h m; s r).
$$
We apply Cauchy--Schwarz inequality with $(s, h)$ outside and $(r, m)$ inside, split the range of $h$ into dyadic intervals, use the symmetry $h \leftrightarrow -h$, and insert a smooth majorant $\psi(h/H)$, where $\psi \geqslant 0$ is a fixed smooth function supported on $[1/2, 5/2]$ which is equal to $1$ on $[1, 2]$. This gives
$$
|\mathcal{K}|^2 \ll x^{o(1)} S H_{\max} \sup_{H \leqslant H_{\max}} \mathcal{K}_3(H),
$$
where
$$
\mathcal{K}_3(H) := \sum_{r_1, r_2} \sum_{m_1, m_2} \sum_{s} \left| \sum_{\substack{h \\ (h, s r_1 r_2) = 1}} \psi\left(\frac{h}{H}\right) \mathrm{Kl}_3(f h m_1; s r_1) \ov{\mathrm{Kl}_3(f h m_2; s r_2)} \right|,
$$
and where $r_i \sim R$, $m_i \sim M$ and $s \sim S$ run over square-free integers with $(s, r_1 r_2 f) = (r_1 r_2, f) = (m_i, s r_i) = 1$. Thus \eqref{eq:typeI3K} follows from
\begin{equation}\label{eq:typeI3K3}
\mathcal{K}_3(H) \ll \frac{R M d_1^3 x^{1 - 11 \eta}}{E} \qquad (H \leqslant H_{\max}).
\end{equation}

\textbf{The diagonal terms.}
Consider the terms with $m_1 r_2^3 = m_2 r_1^3$, and bound the sum over $h$ trivially by $x^{o(1)} H_{\max}$. Writing $g = (r_1, r_2)$, $r_1 = g b_1$ and $r_2 = g b_2$, the equation $m_1 b_2^3 = m_2 b_1^3$ with $(b_1, b_2) = 1$ forces $m_1 = t b_1^3$ and $m_2 = t b_2^3$, and $b_1 \asymp b_2$ because $r_1 \asymp r_2$. Hence the number of diagonal quadruples $(r_1, r_2, m_1, m_2)$ is
$$
\ll \sum_{b_1 \leqslant (2M)^{1/3}} \sum_{b_2 \asymp b_1} \frac{R}{b_1} \cdot \frac{M}{b_1^3} \ll R M,
$$
and their contribution to $\mathcal{K}_3(H)$ is $\ll x^{o(1)} S R M H_{\max} \ll x^{7 \eta} S^4 R^4 M^2 d_1^3/(x E)$. The ratio of this bound to the right-hand side of \eqref{eq:typeI3K3} is $\ll x^{18 \eta} S^4 R^3 M/x^2$, which is $\ll x^{-\eta}$ by \eqref{eq:typeI3cond}.

\textbf{The off-diagonal terms.}
If $m_1 r_2^3 \neq m_2 r_1^3$, Lemma~\ref{lem:kl3corr} with $b_i = f m_i$ gives, since $(f, s r_1 r_2) = 1$,
$$
\left| \sum_{h} \cdots \right| \ll x^{\eta/2} \left(\frac{H_{\max}}{s [r_1, r_2]} + 1\right) s^{1/2} [r_1, r_2]^{1/2} (m_1 - m_2, r_1, r_2)^{1/2} (m_1 r_2^3 - m_2 r_1^3, s)^{1/2}.
$$
Since $m_1 r_2^3 - m_2 r_1^3 \neq 0$, the sum over $s \sim S$ of the last factor is $\ll x^{o(1)} S$. Next, we split the sum according to $g = (r_1, r_2)$, so that $[r_1, r_2] \asymp R^2/g$, and according to whether $m_1 = m_2$ (where $(0, r_1, r_2) = g$) or $m_1 \neq m_2$. This gives
\begin{align}
\nonumber \sum_{r_1, r_2, m_1, m_2} \frac{(m_1 - m_2, r_1, r_2)^{1/2}}{[r_1, r_2]^{1/2}} \ll&\ \sum_{g \leqslant 2R} \frac{R^2}{g^2} \cdot \frac{g^{1/2}}{R} \left(M g^{1/2} + M^2 \tau(g) \right) \ll R M^2 \log x, \\
\nonumber \sum_{r_1, r_2, m_1, m_2} [r_1, r_2]^{1/2} (m_1 - m_2, r_1, r_2)^{1/2} \ll&\ \sum_{g \leqslant 2R} \frac{R^2}{g^2} \cdot \frac{R}{g^{1/2}} \left(M g^{1/2} + M^2 \tau(g) \right) \ll R^3 M^2.
\end{align}
Hence the off-diagonal terms contribute
$$
\ll x^{\eta} \left(S^{1/2} H_{\max} R M^2 + S^{3/2} R^3 M^2 \right) \ll x^{8 \eta} \frac{S^{7/2} R^4 M^3 d_1^3}{x E} + x^{\eta} S^{3/2} R^3 M^2.
$$
The ratios to the right-hand side of \eqref{eq:typeI3K3} are $\ll x^{19 \eta} S^{7/2} R^3 M^2/x^2$ and $\ll x^{12 \eta} S^{3/2} R^2 M E/(d_1^3 x) \leqslant x^{12 \eta} S^{3/2} R^2 M/x$, and both are $\ll x^{-\eta}$ by \eqref{eq:typeI3cond}. This proves \eqref{eq:typeI3K3}, hence \eqref{eq:typeI3K}, and the proof of Proposition~\ref{prop:typeI3} is completed.
\end{proof}

Finally we record the form in which Lemma~\ref{lem:MaynardI3} will be used for $k$-factored moduli. Write $\theta_i := \log Q_i/\log x$, $\theta := \theta_1 + \cdots + \theta_k$, and $\theta_I := \sum_{i \in I} \theta_i$ for $I \subseteq \{1, \ldots, k\}$. In the applications the range of $N_3$ is $(x/M)^{1/3} \leqslant N_3 \leqslant x^{3/7 + \varepsilon/10}$. Writing $M = x^{\mu}$ and $N_3 = x^{\nu_3}$, Lemma~\ref{lem:MaynardI3} with $(Q_1, Q_2)$ replaced by $(Q_1 \cdots Q_k, 1)$ covers $\nu_3 \in [(1 - \mu)/3, 2 - 3 \theta - \mu]$ if $15 \theta + 8 \mu < 8$, and with $(Q_1, Q_2)$ replaced by $(Q_{\{1, \ldots, k\} \backslash I}, Q_I)$ it covers
$$
\nu_3 \in \left[\mu + \frac{5}{2} \theta + \frac{\theta_I}{2} - 1,\ 2 - 3 \theta + \theta_I - \mu \right]
$$
(up to $O(\varepsilon)$). Hence we have the following corollary.
\begin{corollary}\label{cor:MaynardI3}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $\mu \geqslant 0$, and suppose that for some $I \subseteq \{1, \ldots, k\}$ we have
\begin{equation}\label{eq:MaynardI3window}
15 \theta + 8 \mu < 8 - \varepsilon, \qquad 11 \theta + \theta_I + 4 \mu < 6 - \varepsilon, \qquad 3 \theta - \theta_I + \mu < \frac{11}{7} - \varepsilon.
\end{equation}
Then for all $1 \leqslant M \leqslant x^{\mu}$ and $x^{\varepsilon} \leqslant N_1 \leqslant N_2 \leqslant N_3 \leqslant x^{3/7 + \varepsilon/10}$ with $M N_1 N_2 N_3 \asymp x$, we have, with $\Delta_K(q)$ as in \eqref{eq:DeltaI3},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta_K(q_1 \cdots q_k) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:MaynardI3}]
We apply Lemma~\ref{lem:MaynardI3} with $\varepsilon/100$ in place of $\varepsilon$, after grouping the factors as indicated above, splitting the ranges of the products into $O(1)$ dyadic intervals and using the argument of Lemma~\ref{lem:mult} (ii). The first condition in \eqref{eq:MaynardI3window} implies that $Q_1 \cdots Q_k \leqslant x^{1 - \varepsilon}$, and that the first range of $\nu_3$ starts below $(1 - \mu)/3 \leqslant \nu_3$. The second condition implies that the second range starts below the end $2 - 3 \theta - \mu$ of the first one, and the third condition implies that the second range ends above $3/7 + \varepsilon/10$. Since the lower bounds increase and the upper bounds decrease with $\mu$, the same holds for all $M \leqslant x^{\mu}$.
\end{proof}
The first condition in \eqref{eq:MaynardI3window} is the $8/15$ barrier mentioned above. Proposition~\ref{prop:typeI3} removes it as soon as the modulus has a divisor $q_I$ of size $x^{\theta'''}$ in the range given in the remark after Proposition~\ref{prop:typeI3}.

\section{Proof of Theorem \ref{thm:main}}\label{sec:main}
In this section we deduce Theorem~\ref{thm:main} from the Type-II estimates in Section~\ref{sec:TypeII}, the Type-I$_3$ estimates in Section~\ref{sec:TypeI3} and other available arithmetic information. Following \cite{MaynardLargeModuliI}, we define
$$
S_n := \mathbbm{1}_{n \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(n, q) = 1}}{\varphi(q)}, \qquad S_d(z) := \sum_{\substack{n \sim x/d \\ P^{-}(n) \geqslant z}} S_{dn}.
$$
In this section, we have $q = q_1 \cdots q_k$ in the definition of $S_n$, the parameter $\varepsilon$ in Theorem~\ref{thm:main} is denoted by $\varepsilon_0$, and implied constants may depend on $k$. We mention that when applying the arithmetic information, we often need [\cite{MaynardLargeModuliI}, Lemma 8.11] to remove the dependencies (cross conditions) between variables, and that a modulus $q$ arises from at most $\tau_k(q)$ tuples $(q_1, \ldots, q_k)$, which is harmless by the argument of Lemma~\ref{lem:mult}. We shall omit the details of these processes in this section.

\subsection{Harman's sieve}
Let $0 < \varepsilon \leqslant c \leqslant 10^{-3}$. We say that a tuple $(Q_1, \ldots, Q_k)$ of real numbers $Q_1, \ldots, Q_k \geqslant 1$ is \textit{$(\varepsilon, c)$-good} if $Q := Q_1 \cdots Q_k$ satisfies
$$
x^{1/2 - \varepsilon} \leqslant Q \leqslant x^{15/28 - c - 10 \varepsilon},
$$
and if the following three conditions hold for every $A > 0$ and $B_0 > 0$.

\noindent \textit{(H1)} Let $M, N \geqslant 1$ satisfy $M N \asymp x$ and $x^{1 - 2 \varepsilon} Q^{-1} \leqslant N \leqslant x^{1/2 + \varepsilon}$. Let $\alpha_n, \beta_m$ be complex sequences with $|\alpha_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, A, B_0} \frac{x}{(\log x)^A}.
$$

\noindent \textit{(H2)} The estimate in (H1) holds for all $M, N \geqslant 1$ with $M N \asymp x$ and $x^{c/2} \leqslant N \leqslant x^{1/7 + 11 \varepsilon}$, and all sequences $\alpha_n, \beta_m$ as in (H1).

\noindent \textit{(H3)} Let $1 \leqslant M \leqslant x^{c}$ and $x^{1/5} \leqslant N_1 \leqslant N_2 \leqslant N_3 \leqslant x^{3/7 + 2 \varepsilon}$ satisfy $M N_1 N_2 N_3 \asymp x$. Let $\alpha_m$ be a complex sequence with $|\alpha_m| \leqslant \tau(m)^{B_0}$, and let $\cN_j \subseteq [N_j, 2 N_j]$ ($j = 1, 2, 3$) be intervals. Then, with $\Delta_K(q)$ as in \eqref{eq:DeltaI3},
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta_K(q_1 \cdots q_k) \right| \ll_{a, A, B_0} \frac{x}{(\log x)^A}.
$$

Thus (H1) is the Type-II information near $x^{1/2}$, (H2) is the small factor Type-II information and (H3) is the Type-I$_3$ information. By a Harman's sieve argument as in [\cite{MaynardLargeModuliI}, Chapter 7], in order to show that every $(\varepsilon, c)$-good tuple $(Q_1, \ldots, Q_k)$ satisfies
\begin{equation}\label{eq:mainbox}
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \sum_{p \sim x} S_p \right| \ll_{a, A} \frac{x}{(\log x)^A}
\end{equation}
for every $A > 0$, we only need to show the following four propositions.
\begin{proposition}[Type-II estimate]\label{prop:harman1}
Let $A > 0$ and let $(Q_1, \ldots, Q_k)$ be $(\varepsilon, c)$-good. Let $P_1, \ldots, P_J \geqslant x^{1/7 + 10 \varepsilon}$ be such that $P_1 \cdots P_J \ll x$ and
$$
x^{3/7 + \varepsilon} \leqslant \prod_{j \in \cJ} P_j \leqslant x^{4/7 - \varepsilon}
$$
for some subset $\cJ \subseteq \{1, \ldots, J\}$. Then we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J}(p_J) \right| \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Sieve asymptotics]\label{prop:harman2}
Let $A > 0$ and let $(Q_1, \ldots, Q_k)$ be $(\varepsilon, c)$-good. Let $x^{3/7 + \varepsilon} \geqslant P_1 \geqslant \cdots \geqslant P_r \geqslant x^{1/7 + 10 \varepsilon}$ be such that $P_1 \cdots P_r \leqslant x^{5/7}$ and such that either $r = 1$ or $P_r \leqslant x^{1/4 + \varepsilon}$. Then we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \sum^{*}_{\substack{p_1, \ldots, p_r \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_r}(x^{1/7 + 10 \varepsilon}) \right| \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_r^{\alpha_r} \leqslant B$ for some constants $\alpha_1, \ldots, \alpha_r$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$. Moreover, we also have the related estimate
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| S_{1}(x^{1/7 + 10 \varepsilon}) \right| \ll_{A} \frac{x}{(\log x)^A}.
$$
\end{proposition}

\begin{proposition}[Numbers with four or more prime factors]\label{prop:harman3}
Let $A > 0$ and let $(Q_1, \ldots, Q_k)$ be $(\varepsilon, c)$-good. Let $J \geqslant 4$ and $P_1 \geqslant \cdots \geqslant P_J \geqslant x^{1/7 + 10 \varepsilon}$ with $P_1 \cdots P_J \asymp x$. Then we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J} \right| \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Numbers with three prime factors]\label{prop:harman4}
Let $A > 0$ and let $(Q_1, \ldots, Q_k)$ be $(\varepsilon, c)$-good. Let $P_1, P_2, P_3 \in [x^{1/4}, x^{3/7 + \varepsilon}]$ with $P_1 P_2 P_3 \asymp x$. Then we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \sum^{*}_{\substack{p_1, p_2, p_3 \\ p_i \sim P_i \forall i}} S_{p_1 p_2 p_3} \right| \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} p_2^{\alpha_2} p_3^{\alpha_3} \leqslant B$ for some constants $\alpha_1, \alpha_2, \alpha_3$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:harman1}]
We can write $S_{p_1 \cdots p_J}(p_J)$ as a sum of $S_{p_1 \cdots p_{J'}}$ with $J \leqslant J' \leqslant 6$ by a splitting argument, hence we can assume that $P_1 \cdots P_J \asymp x$. Since $Q = Q_1 \cdots Q_k \leqslant x^{15/28} < x^{4/7 - \varepsilon}$, the argument of [\cite{MaynardLargeModuliI}, Lemma 8.13] refined using [\cite{LRBMultilinear1}, Proposition 8.7] (which uses [\cite{MaynardLargeModuliI}, Lemma 8.12] for a single modulus $q$), applied to the moduli $q = q_1 \cdots q_k$, gives the desired result for $Q x^{\varepsilon} < \prod_{j \in \cJ} P_j \leqslant x^{4/7 - \varepsilon}$. Now we can assume that $x^{1/2} \ll \prod_{j \in \cJ} P_j \leqslant Q x^{\varepsilon}$ by symmetry. In this case we apply (H1) with $m = \prod_{j \in \cJ} p_j$ and $n = \prod_{j \notin \cJ} p_j$. The sequence of the integers $n$ is supported on $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}, and we have
$$
\frac{x^{1 - 2 \varepsilon}}{Q} \leqslant N \leqslant x^{1/2 + \varepsilon}
$$
for large $x$. Hence Proposition~\ref{prop:harman1} follows from (H1).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:harman2}]
Note that Proposition~\ref{prop:harman2} is a combination of a Type-I/II estimate and a small factor Type-II estimate. With Proposition~\ref{prop:harman1} and (H2), Proposition~\ref{prop:harman2} can be proved in a same way of [\cite{MaynardLargeModuliI}, Proposition 7.2] with several modifications. The sums over $q_1 \sim Q_1$ and $q_2 \sim Q_2$ are replaced by sums over the tuples $(q_1, \ldots, q_k)$, the conditions on $(Q_1, Q_2)$ in \cite{MaynardLargeModuliI} are replaced by the assumption that $(Q_1, \ldots, Q_k)$ is $(\varepsilon, c)$-good, and we take $y_1 := x^{c}$ instead of $y_1 := x^{1 - \varepsilon}/(Q_1 Q_2)^{15/8}$. In [\cite{MaynardLargeModuliI}, Lemma 10.4] we replace the condition $N \leqslant x^{3/7 + \varepsilon} x/(Q_1 Q_2)^{15/8}$ by $N \leqslant x^{3/7 + c + \varepsilon}$, and we have
\begin{align}
\nonumber & K L \gg \frac{x}{N} \geqslant x^{4/7 - c - \varepsilon} \gg Q x^{\varepsilon}, \\
\nonumber & K^3 Q = \frac{K^4 Q N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1 + 4 \varepsilon + 15/28 - c - 10 \varepsilon + 3/7 + c + \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} = x^{- 1/28 - 3 \varepsilon} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon}, \\
\nonumber & K Q^2 = \frac{K^2 Q^2 N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1/2 + 2 \varepsilon + 15/14 - 2 c - 20 \varepsilon + 3/7 + c + \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} = x^{- c - 15 \varepsilon} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon},
\end{align}
so that [\cite{MaynardLargeModuliI}, Lemma 8.5] can be applied with the modulus $q_1 \cdots q_k$. In [\cite{MaynardLargeModuliI}, Proposition 10.1] we replace the condition $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ by $D E P > x^{c}$. In its proof, if none of $D, E, P$ lies in $[x^{c/2}, x^{1/7 + 11 \varepsilon}]$, then $D, E, P < x^{c/2}$, and $D E \in [x^{c/2}, x^{c}]$ since $D E P > x^{c}$. Thus there is always a sub-product of $D, E, P$ in $[x^{c/2}, x^{1/7 + 11 \varepsilon}]$, and (H2) can be applied instead of [\cite{MaynardLargeModuliI}, Lemma 12.3]. Finally, in the case $r = 1$ we have $d p_1 \leqslant x^{3/7 + c + \varepsilon} < x^{1 - 10 \varepsilon} Q^{-1}$, so that the sum over $m$ has length $\gg x^{\varepsilon} Q$ and the fundamental lemma of the sieve [\cite{MaynardLargeModuliI}, Lemma 10.3] applies as in \cite{MaynardLargeModuliI}. Proposition~\ref{prop:harman2} now follows from the arguments in [\cite{MaynardLargeModuliI}, Chapter 10].
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:harman3}]
Since $Q = Q_1 \cdots Q_k \leqslant x^{15/28} < x^{4/7 - 5 \varepsilon}$, Proposition~\ref{prop:harman3} follows easily from the arguments in [\cite{MaynardLargeModuliI}, Chapter 9] using Proposition~\ref{prop:harman1} and [\cite{MaynardLargeModuliI}, Proposition 8.3] (applied to the modulus $q_1 \cdots q_k$), with only two modifications needed: In \textit{Case 1} ($J = 4$) we have
$$
Q K L^4 < x^{15/28} P_1 P_4 (P_2 P_3)^{3/2} \ll x^{15/28 + 1 + 3/14 + 2\varepsilon} = x^{7/4 + 2\varepsilon} < x^{57/32 - 10 \varepsilon}.
$$
In \textit{Case 2} ($J = 5$) we have
$$
Q K L^4 < x^{15/28} \frac{(P_1 P_2 P_3 P_4 P_5)^{4/3}}{(P_4 P_5)^{1/3}} \ll x^{15/28 + 4/3 - 2/21} = x^{149/84} < x^{57/32 - 10 \varepsilon}.
$$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:harman4}]
Proposition~\ref{prop:harman4} follows from (H3), Proposition~\ref{prop:harman3}, the variant of [\cite{MaynardLargeModuliI}, Proposition 10.1] proved using (H2) in the proof of Proposition~\ref{prop:harman2} (with the sums over $q_1 \sim Q_1$ and $q_2 \sim Q_2$ replaced by sums over the tuples $(q_1, \ldots, q_k)$, and with $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ replaced by $D E P > x^{c}$) and the arguments in [\cite{MaynardLargeModuliI}, Chapter 11]. In [\cite{MaynardLargeModuliI}, Chapter 11] we take $y_1 := x^{c}$ instead of $y_1 := x^{1 - \varepsilon}/(Q_1 Q_2)^{15/8}$. Then the remaining sums $T^{(3)}$ in [\cite{MaynardLargeModuliI}, Chapter 11] are sums of $\Delta_K(q_1 \cdots q_k)$ with $M < x^{c}$ and $x^{1/4 - c} \ll N_1 \leqslant N_2 \leqslant N_3 \ll x^{3/7 + \varepsilon}$ (so that $x^{1/5} \leqslant N_1$ and $N_3 \leqslant x^{3/7 + 2 \varepsilon}$), and they are estimated by (H3) instead of [\cite{MaynardLargeModuliI}, Proposition 11.1].
\end{proof}

\subsection{Windows and configurations}
In order to verify (H1)--(H3), we translate Propositions~\ref{prop:Fouvry}, \ref{prop:ZhangWeil}, \ref{prop:ZhangWX}, \ref{prop:smallMaynard} and \ref{prop:smallLi}, Proposition~\ref{prop:typeI3} and Corollary~\ref{cor:MaynardI3} into conditions on exponents. Let $\theta_1, \ldots, \theta_k \geqslant 0$, and put $\theta := \theta_1 + \cdots + \theta_k$ and $\theta_I := \sum_{i \in I} \theta_i$ for $I \subseteq \{1, \ldots, k\}$.
\begin{definition}[Windows]\label{def:windows}
A \textit{window} is one of the following data (W1)--(W5), together with an interval $(a, b)$ and a list of \textit{validity conditions}. Here $a$ is the maximum and $b$ is the minimum of the displayed affine functions of $(\theta_1, \ldots, \theta_k)$.

\noindent \textit{(W1)} The \textit{Weil window} $\mathrm{W}(I_Q; J_1, J_2)$, where $I_Q \subsetneq \{1, \ldots, k\}$, $I_R := \{1, \ldots, k\} \backslash I_Q$ and $J_1, J_2 \subseteq I_R$:
$$
a = \theta_{I_Q}, \qquad b = \min\left(1 - \theta_{I_Q} - \theta_{J_1} - \theta_{J_2},\ 2 - \frac{5}{2} \theta_{I_Q} - 3 \theta_{I_R},\ 1 - \frac{\theta}{2} \right),
$$
with the validity condition $7 \theta_{I_Q} + 12 \theta_{I_R} - \theta_{J_1} - \theta_{J_2} \leqslant 4$.

\noindent \textit{(W2)} The \textit{Wu--Xi window} $\mathrm{WX}_J(I_Q; J_1, J_2; (m_{i j}))$, where $I_Q, I_R, J_1, J_2$ are as in (W1), $J \geqslant 2$ and $(m_{i j})$ is a $J$-grouping as in Section~\ref{sec:TypeII}. With
$$
\gamma := \theta_{I_Q} + 4 \theta_{I_R} - \theta_{J_1} - \theta_{J_2}, \qquad \gamma_j := \sum_{i = 1}^{k} m_{i j} \theta_i, \qquad \nu_j := \frac{2^{j+1} - 2^j (2 \theta_{I_Q} + 4 \theta_{I_R}) - (2^{j-1} - 1 - \mathbbm{1}_{j = J}) \gamma - \gamma_j}{2^j + 1 + \mathbbm{1}_{j = J}}
$$
for $1 \leqslant j \leqslant J$, we put
$$
a = \theta_{I_Q}, \qquad b = \min\left(1 - \theta_{I_Q} - \theta_{J_1} - \theta_{J_2},\ 2 - \frac{5}{2} \theta_{I_Q} - 3 \theta_{I_R},\ 1 - \frac{\theta}{2},\ \nu_1, \ldots, \nu_J \right),
$$
and there is no validity condition.

\noindent \textit{(W3)} The \textit{small factor window of Maynard type} $\mathrm{M}(I_Q; I_S)$, where $I_Q, I_S \subseteq \{1, \ldots, k\}$ are disjoint and $I_Q \neq \{1, \ldots, k\}$:
$$
a = \max\left(\theta_{I_Q},\ 2 \theta - 1 - \theta_{I_S} \right), \qquad b = \min\left(\frac{4 - 7 \theta + 3 \theta_{I_Q} - \theta_{I_S}}{6},\ 1 - \theta,\ 2 - 2 \theta + \theta_{I_Q} \right),
$$
and there is no validity condition.

\noindent \textit{(W4)} The \textit{small factor window of Li type} $\mathrm{L}(I_Q; I_S)$, where $I_Q, I_S$ are as in (W3):
$$
a = \theta_{I_Q}, \qquad b = \min\left(\frac{4 - 7 \theta + 3 \theta_{I_Q} - \theta_{I_S}}{5},\ 1 - \theta,\ 2 - 2 \theta + \theta_{I_Q} \right),
$$
with the validity condition $2 \theta - \theta_{I_S} \leqslant 1$.

\noindent \textit{(W5)} The \textit{spectral window} $\mathrm{Sp}(I)$, where $I \subseteq \{1, \ldots, k\}$:
$$
a = \max\left(2 \theta - 1,\ \theta_I \right),
$$
$$
b = \min\left(1 - \theta,\ 2 - 2 \theta + \theta_I,\ \frac{2 - 2 \theta - \theta_I}{6},\ \frac{3 - 4 \theta + \theta_I}{6},\ \frac{32 - 39 \theta - 9 \theta_I}{75},\ \frac{89 - 128 \theta + 32 \theta_I}{150} \right),
$$
with the validity condition $\theta \leqslant 2/3$. The window $\mathrm{Sp}'(I)$ is defined in the same way, with the last entry of the minimum replaced by $(48 - 71 \theta + 23 \theta_I)/75$.

The windows (W1) and (W2) are called \textit{Zhang windows}, and the windows (W3)--(W5) are called \textit{small $N$ windows}.
\end{definition}

\begin{lemma}\label{lem:windows}
Let $\delta > 0$, let $\theta_1, \ldots, \theta_k \geqslant 0$ and let $Q_i = x^{\theta_i}$ ($1 \leqslant i \leqslant k$). Let $\mathrm{V}$ be a window with interval $(a, b)$, whose validity conditions $\ell \leqslant \beta$ hold in the stronger form $\ell \leqslant \beta - \delta$. Let $\nu \in [a + \delta, b - \delta]$ and $N = x^{\nu}$, and if $\mathrm{V}$ is a Zhang window, assume moreover that $\nu \leqslant \theta + \delta/100$. Then for all $M \asymp x/N$ and all sequences $\alpha_n, \beta_m$ as in (H1), we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \Delta(q_1 \cdots q_k) \right| \ll_{a, \delta, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:windows}]
We apply the proposition corresponding to $\mathrm{V}$ with $\varepsilon := \delta/10$. For (W1), the conditions \eqref{eq:Zhang1}--\eqref{eq:Zhang3} with $Q = Q_{I_Q}$, $R = Q_{I_R}$, $U_1 = Q_{J_1}$ and $U_2 = Q_{J_2}$ read, in exponents,
\begin{align}
\nonumber & \theta_{I_Q} + \frac{\delta}{10} \leqslant \nu \leqslant \theta + \frac{\delta}{100}, \qquad \nu \leqslant 1 - \theta_{I_Q} - \theta_{J_1} - \theta_{J_2} - \frac{\delta}{10}, \qquad \nu \leqslant 2 - \frac{5}{2} \theta_{I_Q} - 3 \theta_{I_R} - \frac{\delta}{10}, \\
\nonumber & \nu \leqslant 1 - \frac{\theta}{2} - \frac{\delta}{20}, \qquad 7 \theta_{I_Q} + 12 \theta_{I_R} - \theta_{J_1} - \theta_{J_2} \leqslant 4 - \frac{\delta}{10},
\end{align}
and they follow from our assumptions, so that Proposition~\ref{prop:ZhangWeil} applies. For (W2), the conditions \eqref{eq:Zhang1} and \eqref{eq:Zhang2} are as for (W1), and the condition \eqref{eq:ZhangWX} reads $\nu \leqslant \nu_j - \delta/(10 (2^j + 1 + \mathbbm{1}_{j = J}))$ for $1 \leqslant j \leqslant J$, so that Proposition~\ref{prop:ZhangWX} applies. For (W3) and (W4) we apply Propositions~\ref{prop:smallMaynard} and \ref{prop:smallLi} with $Q = Q_{I_Q}$, $R = Q_{I_R}$ and $S = Q_{I_S}$, where $I_R := \{1, \ldots, k\} \backslash (I_Q \cup I_S)$. Since
$$
4 \theta_{I_Q} + 7 \theta_{I_R} + 8 \theta_{I_S} = 7 \theta - 3 \theta_{I_Q} + \theta_{I_S}, \qquad \theta_{I_Q} + 2 \theta_{I_R} + 2 \theta_{I_S} = 2 \theta - \theta_{I_Q}, \qquad 2 \theta_{I_Q} + 2 \theta_{I_R} + \theta_{I_S} = 2 \theta - \theta_{I_S},
$$
the conditions \eqref{eq:small1} read
$$
\theta_{I_Q} + \frac{\delta}{10} \leqslant \nu, \qquad \nu \leqslant 1 - \theta - \frac{\delta}{10}, \qquad \nu \leqslant 2 - 2 \theta + \theta_{I_Q} - \frac{\delta}{10},
$$
the conditions \eqref{eq:smallM} read
$$
2 \theta - 1 - \theta_{I_S} + \frac{\delta}{10} \leqslant \nu, \qquad 6 \nu \leqslant 4 - 7 \theta + 3 \theta_{I_Q} - \theta_{I_S} - \frac{\delta}{10},
$$
and the conditions \eqref{eq:smallLi} read
$$
2 \theta - \theta_{I_S} \leqslant 1 - \frac{\delta}{10}, \qquad 5 \nu \leqslant 4 - 7 \theta + 3 \theta_{I_Q} - \theta_{I_S} - \frac{\delta}{10}.
$$
They follow from our assumptions. For (W5) we apply Proposition~\ref{prop:Fouvry} with $Q = Q_I$ and $R = Q_{\{1, \ldots, k\} \backslash I}$. The conditions \eqref{eq:Fouvry1} and \eqref{eq:Fouvry2} read
\begin{align}
\nonumber & \theta_I + \frac{\delta}{10} < \nu, \qquad \nu < 1 - \theta - \frac{\delta}{10}, \qquad \theta < \frac{2}{3} - \frac{\delta}{10}, \qquad \nu < 2 - 2 \theta + \theta_I - \frac{\delta}{10}, \qquad 2 \theta - 1 + \frac{\delta}{5} < \nu, \\
\nonumber & 6 \nu < 2 - 2 \theta - \theta_I - \frac{\delta}{10}, \qquad 6 \nu < 3 - 4 \theta + \theta_I - \frac{\delta}{10}, \qquad 75 \nu < 32 - 39 \theta - 9 \theta_I - \frac{\delta}{10},
\end{align}
and the conditions in \eqref{eq:Fouvry3} read
$$
150 \nu < 89 - 128 \theta + 32 \theta_I - \frac{\delta}{5}, \qquad 75 \nu < 48 - 71 \theta + 23 \theta_I - \frac{\delta}{10},
$$
respectively. For $\mathrm{Sp}(I)$ the first of these two conditions follows from our assumptions, for $\mathrm{Sp}'(I)$ the second one does, and all other conditions follow from our assumptions in both cases.
\end{proof}

\begin{definition}[Configurations]\label{def:config}
Let $\theta_1, \ldots, \theta_k \geqslant 0$. A \textit{configuration} for $(\theta_1, \ldots, \theta_k)$ consists of the following data (C1)--(C3), and we require that $\theta \leqslant 15/28$.

\noindent \textit{(C1)} Zhang windows $\mathrm{Z}_1, \ldots, \mathrm{Z}_m$ whose validity conditions hold, with intervals $(a_i, b_i)$ such that
$$
a_1 \leqslant 1 - \theta, \qquad a_{i+1} \leqslant b_i \quad (1 \leqslant i < m), \qquad b_m \geqslant \frac{1}{2}.
$$

\noindent \textit{(C2)} Small $N$ windows $\mathrm{V}_1, \ldots, \mathrm{V}_n$ whose validity conditions hold, with intervals $(a_i', b_i')$ such that
$$
a_1' \leqslant 0, \qquad a_{i+1}' \leqslant b_i' \quad (1 \leqslant i < n), \qquad b_n' \geqslant \frac{1}{7}.
$$

\noindent \textit{(C3)} A set $I \subseteq \{1, \ldots, k\}$ such that either
$$
15 \theta \leqslant 8, \qquad 11 \theta + \theta_I \leqslant 6, \qquad 3 \theta - \theta_I \leqslant \frac{11}{7},
$$
in which case we call $I$ a \textit{triple divisor datum of Maynard type}, or
$$
4 \theta_I + 3 (\theta - \theta_I) \leqslant 2, \qquad \frac{7}{2} \theta_I + 3 (\theta - \theta_I) \leqslant 2, \qquad \frac{3}{2} \theta_I + 2 (\theta - \theta_I) \leqslant 1,
$$
in which case we call $I$ a \textit{triple divisor datum of factored type}.
\end{definition}
Since every end point of an interval is a maximum or a minimum of affine functions, each condition in Definition~\ref{def:config} is equivalent to a finite list of linear inequalities in $(\theta_1, \ldots, \theta_k)$. For example, $a_{i+1} \leqslant b_i$ means that each affine function in the maximum defining $a_{i+1}$ is at most each affine function in the minimum defining $b_i$.
\begin{lemma}\label{lem:mono}
Every affine function in the definition of a lower end point $a$ of a window has the form $\ell - \beta_0$, and every affine function in the definition of an upper end point $b$ of a window has the form $\beta_1 - \ell'$, where $\ell, \ell'$ are linear forms in $(\theta_1, \ldots, \theta_k)$ with non-negative coefficients, $\beta_0 \in \{0, 1\}$, and $\beta_1 \geqslant 1$ for Zhang windows and $\beta_1 \geqslant 1/3$ for small $N$ windows. Every validity condition, every condition in (C3) and the condition $\theta \leqslant 15/28$ have the form $\ell \leqslant \beta$ with a linear form $\ell$ with non-negative coefficients and $\beta > 0$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:mono}]
The functions in the lower end points are $\theta_{I_Q}$, $\theta_I$, $2 \theta - 1$ and $2 \theta - 1 - \theta_{I_S} = (2 \theta_{I_Q} + 2 \theta_{I_R} + \theta_{I_S}) - 1$. For the upper end points of Zhang windows, $\theta_{I_Q} + \theta_{J_1} + \theta_{J_2}$, $\frac{5}{2} \theta_{I_Q} + 3 \theta_{I_R}$ and $\theta/2$ have non-negative coefficients, and so has $2^j (2 \theta_{I_Q} + 4 \theta_{I_R}) + (2^{j-1} - 1 - \mathbbm{1}_{j = J}) \gamma + \gamma_j$, since $2^{j-1} - 1 - \mathbbm{1}_{j = J} \geqslant 0$ for $1 \leqslant j \leqslant J$ and $\gamma$, $\gamma_j$ have non-negative coefficients; moreover $2^{j+1}/(2^j + 1 + \mathbbm{1}_{j = J}) \geqslant 4/3$. For (W3) and (W4), with $I_R = \{1, \ldots, k\} \backslash (I_Q \cup I_S)$ we have
$$
4 - 7 \theta + 3 \theta_{I_Q} - \theta_{I_S} = 4 - 4 \theta_{I_Q} - 7 \theta_{I_R} - 8 \theta_{I_S}, \qquad 2 - 2 \theta + \theta_{I_Q} = 2 - \theta_{I_Q} - 2 \theta_{I_R} - 2 \theta_{I_S},
$$
and for (W5), with $\rho := \theta - \theta_I$, the functions in the upper end points of $\mathrm{Sp}(I)$ and $\mathrm{Sp}'(I)$ are $1 - \theta_I - \rho$, $2 - \theta_I - 2 \rho$, $(2 - 3 \theta_I - 2 \rho)/6$, $(3 - 3 \theta_I - 4 \rho)/6$, $(32 - 48 \theta_I - 39 \rho)/75$, $(89 - 96 \theta_I - 128 \rho)/150$ and $(48 - 48 \theta_I - 71 \rho)/75$. The validity conditions are $7 \theta_{I_Q} + 12 \theta_{I_R} - \theta_{J_1} - \theta_{J_2} \leqslant 4$ (where the coefficient of $\theta_i$ is at least $10$ for $i \in I_R$), $2 \theta_{I_Q} + 2 \theta_{I_R} + \theta_{I_S} \leqslant 1$ and $\theta \leqslant 2/3$, and the conditions in (C3) are of the stated form since $3 \theta - \theta_I = 3 (\theta - \theta_I) + 2 \theta_I$.
\end{proof}
By Lemma~\ref{lem:mono}, every condition $a_{i+1} \leqslant b_i$ or $a_{i+1}' \leqslant b_i'$ consists of inequalities $\ell + \ell' \leqslant \beta_0 + \beta_1$ with $\beta_0 + \beta_1 > 0$, the condition $a_1 \leqslant 1 - \theta$ reads $\theta_{I_Q} + \theta \leqslant 1$, and the conditions $b_m \geqslant 1/2$ and $b_n' \geqslant 1/7$ consist of inequalities $\ell' \leqslant \beta_1 - 1/2$ and $\ell' \leqslant \beta_1 - 1/7$ with positive right-hand sides. Thus all conditions in Definition~\ref{def:config}, except the condition $a_1' \leqslant 0$, consist of inequalities of the form $\ell \leqslant \beta$ with linear forms $\ell$ with non-negative coefficients and $\beta > 0$. The following proposition is the criterion that we use to prove Theorem~\ref{thm:main}.
\begin{proposition}\label{prop:criterion}
Let $\varepsilon_0 > 0$, and let $\theta_1, \ldots, \theta_k \geqslant 0$ admit a configuration. Then for all $Q_1, \ldots, Q_k \geqslant 1$ with $Q_i \leqslant x^{(1 - \varepsilon_0) \theta_i}$ ($1 \leqslant i \leqslant k$) and every $A > 0$ we have
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \leqslant Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \left| \pi(x; q_1 \cdots q_k, a) - \frac{\pi(x)}{\varphi(q_1 \cdots q_k)} \right| \ll \frac{x}{(\log x)^A},
$$
where the implied constant depends only on $a$, $\varepsilon_0$, $A$, $k$ and on the windows and the triple divisor datum of the configuration (but not on $\theta_1, \ldots, \theta_k$).
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:criterion}]
Since the assumption $Q_i \leqslant x^{(1 - \varepsilon_0) \theta_i}$ becomes weaker when $\varepsilon_0$ decreases, we may assume that $\varepsilon_0 \leqslant 1/1000$. Let $\beta_* > 0$ be the smallest constant $\beta$ in the inequalities $\ell \leqslant \beta$ described before Proposition~\ref{prop:criterion}, for the given configuration. Since the condition $\theta \leqslant 15/28$ is one of these inequalities, we have $\beta_* \leqslant 15/28$. Put
$$
c_0 := \frac{\varepsilon_0 \beta_*}{2}, \qquad c := \frac{c_0}{2}, \qquad \delta := \frac{c_0}{4}, \qquad \varepsilon := \frac{\delta}{1000},
$$
so that $c \leqslant 15 \varepsilon_0/112 < \varepsilon_0/7$ and $c \leqslant 10^{-3}$.

We split the ranges of $q_1, \ldots, q_k$ into $O((\log x)^{k})$ dyadic intervals $q_i \sim Q_i'$ with $Q_i' \leqslant Q_i$. If $B = B(A, k)$ is large enough, then the boxes with $Q_1' \cdots Q_k' \leqslant x^{1/2} (\log x)^{-B}$ contribute $O(x (\log x)^{-A})$ by the Bombieri--Vinogradov theorem \eqref{eq:BV} and Lemma~\ref{lem:mult} (i). Fix one of the remaining boxes. We split the primes $p \leqslant x$ into the primes $p \leqslant x (\log x)^{-B}$, which contribute $O(x (\log x)^{-A-k})$ by the trivial bound (as in the proof of Lemma~\ref{lem:mult}), and the primes in $O(\log \log x)$ dyadic intervals $p \sim y$ with $x (\log x)^{-B} \leqslant y \leqslant x$. Fix such a $y$, and put $\theta_i' := \log Q_i'/\log y$ and $\theta' := \theta_1' + \cdots + \theta_k'$. Since $\log x/\log y = 1 + o(1)$, we have $\theta_i' \leqslant (1 - \varepsilon_0/2) \theta_i$ and $\theta' \geqslant 1/2 - \varepsilon$ for large $x$. We now show that $(Q_1', \ldots, Q_k')$ is $(\varepsilon, c)$-good with $x$ replaced by $y$. Then \eqref{eq:mainbox} (with $x$ replaced by $y$ and $A$ replaced by $A + k + 1$) gives the required bound for the box and the primes $p \sim y$, and summing over all boxes and all $y$ proves Proposition~\ref{prop:criterion}.

By Lemma~\ref{lem:mono}, every inequality $\ell \leqslant \beta$ of the configuration satisfies $\ell(\theta_1', \ldots, \theta_k') \leqslant (1 - \varepsilon_0/2) \ell(\theta_1, \ldots, \theta_k) \leqslant \beta - \varepsilon_0 \beta/2 \leqslant \beta - c_0$. Consequently, the windows of the configuration, evaluated at $(\theta_1', \ldots, \theta_k')$, satisfy their validity conditions with $\beta - c_0$ in place of $\beta$, we have $\theta' \leqslant 15/28 - c_0 \leqslant 15/28 - c - 10 \varepsilon$, and the end points of the intervals satisfy
$$
a_1 \leqslant 1 - \theta' - c_0, \qquad a_{i+1} \leqslant b_i - c_0, \qquad b_m \geqslant \frac{1}{2} + c_0, \qquad a_{i+1}' \leqslant b_i' - c_0, \qquad b_n' \geqslant \frac{1}{7} + c_0.
$$
Moreover $a_1' \leqslant 0$ at $(\theta_1', \ldots, \theta_k')$, since every function $\ell - \beta_0$ in the definition of $a_1'$ satisfies $\ell(\theta_1', \ldots, \theta_k') \leqslant \ell(\theta_1, \ldots, \theta_k) \leqslant \beta_0$.

\textbf{Verification of (H1) and (H2).} Let $\nu \in [1 - \theta' - 2 \varepsilon, 1/2 + \varepsilon]$, and let $i$ be maximal with $a_i \leqslant \nu - \delta$; such an $i$ exists since $a_1 \leqslant 1 - \theta' - c_0 \leqslant \nu - \delta$. If $i < m$ then $b_i \geqslant a_{i+1} + c_0 > \nu + \delta$, and if $i = m$ then $b_m \geqslant 1/2 + c_0 \geqslant \nu + \delta$. Hence $\nu \in [a_i + \delta, b_i - \delta]$. Since $\nu \leqslant 1/2 + \varepsilon \leqslant \theta' + 2 \varepsilon \leqslant \theta' + \delta/100$, Lemma~\ref{lem:windows} (with $x$ replaced by $y$) shows that (H1) holds for $N = y^{\nu}$. In the same way, every $\nu \in [c/2, 1/7 + 11 \varepsilon] = [\delta, 1/7 + 11 \varepsilon]$ lies in $[a_i' + \delta, b_i' - \delta]$ for some $i$, since $a_1' \leqslant 0 \leqslant \nu - \delta$, $a_{i+1}' \leqslant b_i' - c_0$ and $b_n' \geqslant 1/7 + c_0$, and Lemma~\ref{lem:windows} shows that (H2) holds.

\textbf{Verification of (H3).} Let $1 \leqslant M \leqslant y^{c}$, and put $\theta_I' := \sum_{i \in I} \theta_i'$. Suppose first that the triple divisor datum $I$ is of Maynard type. Since $c < \varepsilon_0/7$, we have
$$
15 \theta' + 8 c \leqslant 8 - 4 \varepsilon_0 + \frac{8 \varepsilon_0}{7} < 8 - 2 \varepsilon_0, \qquad 11 \theta' + \theta_I' + 4 c < 6 - 2 \varepsilon_0, \qquad 3 \theta' - \theta_I' + c < \frac{11}{7} - \frac{\varepsilon_0}{2}.
$$
Hence Corollary~\ref{cor:MaynardI3} (with $x$, $\varepsilon$ and $\mu$ replaced by $y$, $20 \varepsilon$ and $c$) gives (H3). Suppose next that $I$ is of factored type. Then
$$
4 \theta_I' + 3 (\theta' - \theta_I') + c < 2 - \frac{\varepsilon_0}{2}, \qquad \frac{7}{2} \theta_I' + 3 (\theta' - \theta_I') + 2 c < 2 - \frac{\varepsilon_0}{2}, \qquad \frac{3}{2} \theta_I' + 2 (\theta' - \theta_I') + c < 1 - \frac{\varepsilon_0}{4},
$$
and Proposition~\ref{prop:typeI3} (with $x$ and $\varepsilon$ replaced by $y$ and $\varepsilon_0/4$, and with $S = \prod_{i \in I} Q_i'$, $R = \prod_{i \notin I} Q_i'$) gives (H3). Thus $(Q_1', \ldots, Q_k')$ is $(\varepsilon, c)$-good with $x$ replaced by $y$, and the proof of Proposition~\ref{prop:criterion} is completed.
\end{proof}

\subsection{Proof of part (I)}
Let $\varepsilon_0 > 0$, and let $Q_1 \geqslant Q_2 \geqslant Q_3 \geqslant 1$ satisfy one of the systems \eqref{eq:N1}--\eqref{eq:N5} with $\varepsilon = \varepsilon_0$, say the $j$-th one. Write $Q_i = x^{(1 - \varepsilon_0/10) \theta_i}$ ($i = 1, 2, 3$) and $\theta := \theta_1 + \theta_2 + \theta_3$. If $\theta < 1/2$, then $Q_1 Q_2 Q_3 \leqslant x^{1/2 - \varepsilon_0/20}$, and the result follows from the Bombieri--Vinogradov theorem \eqref{eq:BV} and Lemma~\ref{lem:mult} (i). Hence we may assume that $\theta \geqslant 1/2$. Every inequality in \eqref{eq:N1}--\eqref{eq:N5} has the form $Q_1^{c_1} Q_2^{c_2} Q_3^{c_3} \leqslant x^{\beta - \varepsilon}$ with $1 \leqslant \beta \leqslant 10$, and for such an inequality we have
$$
c_1 \theta_1 + c_2 \theta_2 + c_3 \theta_3 \leqslant \frac{\beta - \varepsilon_0}{1 - \varepsilon_0/10} \leqslant \beta.
$$
Thus $(\theta_1, \theta_2, \theta_3)$ lies in the polytope $\mathcal{P}_j$ defined by
$$
\theta_1 \geqslant \theta_2 \geqslant \theta_3 \geqslant 0, \qquad \theta_1 + \theta_2 + \theta_3 \geqslant \frac{1}{2}
$$
and the inequalities $c_1 \theta_1 + c_2 \theta_2 + c_3 \theta_3 \leqslant \beta$ corresponding to the inequalities of the $j$-th system. By Proposition~\ref{prop:criterion} (with $\varepsilon_0/10$ in place of $\varepsilon_0$), it suffices to show that every point of $\mathcal{P}_j$ admits a configuration whose windows and triple divisor datum depend only on $j$. We take the configuration $\mathrm{C}_j$ in Table~\ref{tab:configk3}, where the Zhang windows and the small $N$ windows are listed in the order of (C1) and (C2), and the triple divisor datum $I = \{2\}$ is of Maynard type.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llll}
\hline
& Zhang windows & Small $N$ windows & $I$ \\
\hline
$\mathrm{C}_1$, \eqref{eq:N1} & $\mathrm{W}(\{1, 3\}; \emptyset, \emptyset)$ & $\mathrm{L}(\emptyset; \{2\})$, $\mathrm{L}(\{3\}; \{2\})$, $\mathrm{Sp}(\{3\})$ & $\{2\}$ \\
$\mathrm{C}_2$, \eqref{eq:N2} & $\mathrm{W}(\{1\}; \{2\}, \emptyset)$ & $\mathrm{M}(\emptyset; \{2, 3\})$, $\mathrm{M}(\{3\}; \{2\})$, $\mathrm{Sp}(\{3\})$ & $\{2\}$ \\
$\mathrm{C}_3$, \eqref{eq:N3} & $\mathrm{W}(\{1\}; \{2\}, \emptyset)$, $\mathrm{W}(\{1, 3\}; \emptyset, \emptyset)$ & $\mathrm{L}(\emptyset; \{2, 3\})$, $\mathrm{M}(\{3\}; \{2\})$, & $\{2\}$ \\
& & $\mathrm{M}(\{2\}; \{3\})$, $\mathrm{Sp}'(\{2\})$ & \\
$\mathrm{C}_4$, \eqref{eq:N4} & $\mathrm{W}(\{1\}; \{3\}, \{3\})$, $\mathrm{W}(\{1, 3\}; \emptyset, \emptyset)$ & $\mathrm{L}(\emptyset; \{2, 3\})$, $\mathrm{M}(\{2\}; \{3\})$, $\mathrm{Sp}'(\{2\})$ & $\{2\}$ \\
$\mathrm{C}_5$, \eqref{eq:N5} & $\mathrm{W}(\{1, 3\}; \emptyset, \emptyset)$ & $\mathrm{L}(\emptyset; \{2\})$, $\mathrm{L}(\{3\}; \{2\})$, $\mathrm{M}(\emptyset; \{3\})$, $\mathrm{Sp}(\emptyset)$ & $\{2\}$ \\
\hline
\end{tabular}
\caption{\small{Configurations for the polytopes $\mathcal{P}_1, \ldots, \mathcal{P}_5$ in the proof of part (I)}}\label{tab:configk3}
\end{table}

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lp{14.2cm}}
\hline
& Vertices $(\theta_1, \theta_2, \theta_3)$ \\
\hline
$\mathcal{P}_1$ & \raggedright $\frac{1}{51}(23, 3, 1)$, $\frac{1}{85}(36, 5, 4)$, $\frac{1}{19}(9, 1, 0)$, $\frac{1}{19}(8, 1, 1)$, $\frac{1}{78}(36, 5, 0)$, $\frac{1}{10}(4, 1, 0)$, $\frac{1}{50}(16, 5, 4)$, $\frac{1}{12}(4, 1, 1)$, $\frac{1}{2}(1, 0, 0)$ \tabularnewline
$\mathcal{P}_2$ & \raggedright $\frac{1}{185}(86, 6, 6)$, $\frac{1}{34}(16, 1, 1)$, $\frac{1}{104}(48, 4, 3)$, $\frac{1}{2}(1, 0, 0)$, $\frac{1}{8}(3, 1, 0)$, $\frac{1}{18}(7, 1, 1)$ \tabularnewline
$\mathcal{P}_3$ & \raggedright $\frac{1}{171}(80, 8, 3)$, $\frac{1}{47}(22, 2, 1)$, $\frac{1}{185}(86, 6, 6)$, $\frac{1}{34}(16, 1, 1)$, $\frac{1}{21}(10, 1, 0)$, $\frac{1}{2}(1, 0, 0)$, $\frac{1}{14}(6, 1, 0)$, $\frac{1}{94}(36, 8, 3)$, $\frac{1}{18}(7, 1, 1)$ \tabularnewline
$\mathcal{P}_4$ & \raggedright $\frac{1}{47}(22, 2, 1)$, $\frac{1}{19}(9, 1, 0)$, $\frac{1}{23}(10, 1, 1)$, $\frac{1}{26}(10, 2, 1)$, $\frac{1}{12}(5, 1, 0)$, $\frac{1}{16}(6, 1, 1)$, $\frac{1}{2}(1, 0, 0)$ \tabularnewline
$\mathcal{P}_5$ & \raggedright $\frac{1}{19}(9, 1, 0)$, $\frac{1}{838}(387, 53, 1)$, $\frac{1}{78}(36, 5, 0)$, $\frac{1}{21}(9, 1, 1)$, $\frac{1}{149}(60, 10, 8)$, $\frac{1}{107}(44, 6, 6)$, $\frac{1}{10}(4, 1, 0)$, $\frac{1}{50}(16, 5, 4)$, $\frac{1}{12}(4, 1, 1)$, $\frac{1}{2}(1, 0, 0)$ \tabularnewline
\hline
\end{tabular}
\caption{\small{Vertices of the polytopes $\mathcal{P}_1, \ldots, \mathcal{P}_5$}}\label{tab:verticesk3}
\end{table}

Since all conditions in Definition~\ref{def:config} are linear inequalities in $(\theta_1, \theta_2, \theta_3)$ and $\mathcal{P}_j$ is a convex polytope, it suffices to verify these conditions at the vertices of $\mathcal{P}_j$, which are listed in Table~\ref{tab:verticesk3}. This is a finite computation with rational numbers, and we have carried it out in exact arithmetic. This proves part (I).

In fact, the systems \eqref{eq:N1}--\eqref{eq:N5} consist of conditions of the corresponding configurations: every inequality of the $j$-th system is a positive multiple of one of the linear inequalities in Definition~\ref{def:config} for $\mathrm{C}_j$, and the remaining inequalities in Definition~\ref{def:config} for $\mathrm{C}_j$ hold on $\mathcal{P}_j$. For example, the four inequalities in \eqref{eq:N3} are, in this order, the condition $a_1 \leqslant 1 - \theta$ for $\mathrm{W}(\{1\}; \{2\}, \emptyset)$, the validity condition $7 \theta_1 + 11 \theta_2 + 12 \theta_3 \leqslant 4$ of $\mathrm{W}(\{1\}; \{2\}, \emptyset)$, the condition $a_3' \leqslant b_2'$ in the form
$$
\theta_2 \leqslant \frac{4 - 7 \theta + 3 \theta_3 - \theta_2}{6},
$$
which compares the lower end point of $\mathrm{M}(\{2\}; \{3\})$ with the upper end point of $\mathrm{M}(\{3\}; \{2\})$, and the condition $a_4' \leqslant b_3'$ in the form
$$
2 \theta - 1 \leqslant \frac{4 - 7 \theta + 3 \theta_2 - \theta_3}{6},
$$
which compares $\mathrm{Sp}'(\{2\})$ with $\mathrm{M}(\{2\}; \{3\})$.

\subsection{Proof of part (II)}
Let $\varepsilon_0 > 0$, and let $Q_1 \geqslant Q_2 \geqslant Q_3 \geqslant Q_4 \geqslant 1$ satisfy one of the systems \eqref{eq:T1}--\eqref{eq:T7}, say the $i$-th one, and one of the systems \eqref{eq:S1}--\eqref{eq:S5}, say the $j$-th one, with $\varepsilon = \varepsilon_0$. Every inequality in these systems has the form $Q_1^{c_1} Q_2^{c_2} Q_3^{c_3} Q_4^{c_4} \leqslant x^{\beta - \varepsilon}$ with $1 \leqslant \beta \leqslant 261$. Write $Q_l = x^{(1 - \varepsilon_0/261) \theta_l}$ ($1 \leqslant l \leqslant 4$) and $\theta := \theta_1 + \cdots + \theta_4$. As in the proof of part (I), we may assume that $\theta \geqslant 1/2$, and then $(\theta_1, \ldots, \theta_4)$ lies in the polytope $\mathcal{P}_{i, j}$ defined by
$$
\theta_1 \geqslant \theta_2 \geqslant \theta_3 \geqslant \theta_4 \geqslant 0, \qquad \theta_1 + \theta_2 + \theta_3 + \theta_4 \geqslant \frac{1}{2}
$$
and the inequalities $c_1 \theta_1 + \cdots + c_4 \theta_4 \leqslant \beta$ corresponding to the inequalities of the $i$-th system in \eqref{eq:T1}--\eqref{eq:T7} and of the $j$-th system in \eqref{eq:S1}--\eqref{eq:S5}. By Proposition~\ref{prop:criterion} (with $\varepsilon_0/261$ in place of $\varepsilon_0$), it suffices to show that every point of $\mathcal{P}_{i, j}$ admits a configuration whose windows and triple divisor datum depend only on $(i, j)$. We take the Zhang windows in Table~\ref{tab:configk4} corresponding to the $i$-th system in \eqref{eq:T1}--\eqref{eq:T7}, the small $N$ windows in Table~\ref{tab:configk4} corresponding to the $j$-th system in \eqref{eq:S1}--\eqref{eq:S5}, and the triple divisor datum $I = \{2, 4\}$ of Maynard type.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{ll}
\hline
& Zhang windows \\
\hline
\eqref{eq:T1} & $\mathrm{W}(\{1, 3\}; \emptyset, \{2\})$, $\mathrm{W}(\{1, 2\}; \emptyset, \emptyset)$ \\
\eqref{eq:T2} & $\mathrm{W}(\{1, 2\}; \emptyset, \{3\})$, $\mathrm{W}(\{1, 2, 4\}; \emptyset, \emptyset)$ \\
\eqref{eq:T3} & $\mathrm{W}(\{1, 3\}; \emptyset, \{2\})$, $\mathrm{W}(\{1, 3, 4\}; \emptyset, \emptyset)$ \\
\eqref{eq:T4} & $\mathrm{W}(\{1, 4\}; \{3\}, \{3\})$, $\mathrm{W}(\{1, 3\}; \emptyset, \{4\})$ \\
\eqref{eq:T5} & $\mathrm{W}(\{1\}; \{2\}, \{3\})$, $\mathrm{W}(\{1, 4\}; \emptyset, \{2\})$, $\mathrm{W}(\{1, 3\}; \emptyset, \emptyset)$ \\
\eqref{eq:T6} & $\mathrm{W}(\{1, 2\}; \{4\}, \{4\})$, $\mathrm{W}(\{1, 3, 4\}; \emptyset, \emptyset)$ \\
\eqref{eq:T7} & $\mathrm{W}(\{1, 4\}; \emptyset, \{2\})$, $\mathrm{W}(\{1, 2\}; \emptyset, \emptyset)$ \\
\hline
& Small $N$ windows \\
\hline
\eqref{eq:S1} & $\mathrm{M}(\emptyset; \{2\})$, $\mathrm{L}(\{4\}; \{2\})$, $\mathrm{L}(\{3\}; \{2\})$, $\mathrm{Sp}'(\{3\})$ \\
\eqref{eq:S2} & $\mathrm{L}(\emptyset; \{2, 4\})$, $\mathrm{L}(\{3\}; \{2, 4\})$, $\mathrm{M}(\{2\}; \{4\})$, $\mathrm{Sp}'(\{2\})$ \\
\eqref{eq:S3} & $\mathrm{L}(\emptyset; \{2, 3, 4\})$, $\mathrm{M}(\{3\}; \{2\})$, $\mathrm{M}(\{3, 4\}; \{2\})$, $\mathrm{M}(\{2, 4\}; \{3\})$, $\mathrm{Sp}'(\{2\})$ \\
\eqref{eq:S4} & $\mathrm{L}(\emptyset; \{2, 3, 4\})$, $\mathrm{M}(\{3, 4\}; \{2\})$, $\mathrm{M}(\{2\}; \{3\})$, $\mathrm{M}(\{2, 3\}; \{4\})$, $\mathrm{Sp}'(\{2\})$ \\
\eqref{eq:S5} & $\mathrm{M}(\emptyset; \{2, 3, 4\})$, $\mathrm{M}(\{3, 4\}; \{2\})$, $\mathrm{M}(\{2\}; \{3, 4\})$, $\mathrm{M}(\{2, 3\}; \{4\})$, $\mathrm{Sp}(\emptyset)$, $\mathrm{Sp}(\{2\})$ \\
\hline
\end{tabular}
\caption{\small{Zhang windows and small $N$ windows in the proof of part (II)}}\label{tab:configk4}
\end{table}

As in the proof of part (I), it suffices to verify the conditions in Definition~\ref{def:config} at the vertices of the $35$ polytopes $\mathcal{P}_{i, j}$. Each of these polytopes has between $12$ and $27$ vertices, and there are $671$ vertices in total. We have verified all conditions in Definition~\ref{def:config} at all these vertices in exact rational arithmetic. This proves part (II). As in part (I), every inequality in \eqref{eq:T1}--\eqref{eq:T7} is a positive multiple of a condition in (C1) for the corresponding Zhang windows, and every inequality in \eqref{eq:S1}--\eqref{eq:S5} is a positive multiple of a condition in (C2) for the corresponding small $N$ windows. For the triple divisor datum, we note that on the union of the polytopes $\mathcal{P}_{i, j}$ we have
$$
15 \theta \leqslant 15 \cdot \frac{491}{921} < 8, \qquad 11 \theta + \theta_2 + \theta_4 \leqslant \frac{7879}{1315} < 6, \qquad 3 \theta - \theta_2 - \theta_4 \leqslant \frac{287}{184} < \frac{11}{7}.
$$

\subsection{Proof of parts (III) and (IV)}
Let $k = 5$, and let $Q_1, \ldots, Q_5 \geqslant 1$ satisfy \eqref{eq:point5} with $\varepsilon = \varepsilon_0$. Put
$$
(\theta_1, \ldots, \theta_5) := \frac{1}{10417} (2926, 1934, 486, 165, 46), \qquad \theta = \theta_1 + \cdots + \theta_5 = \frac{5557}{10417}.
$$
Since $\theta_i \leqslant \theta_1$, we have $Q_i \leqslant x^{\theta_i - \varepsilon_0} \leqslant x^{(1 - \varepsilon_0/\theta_1) \theta_i}$ for $1 \leqslant i \leqslant 5$. By Proposition~\ref{prop:criterion} (with $\varepsilon_0/\theta_1$ in place of $\varepsilon_0$), it suffices to show that $(\theta_1, \ldots, \theta_5)$ admits a configuration. The windows and their intervals are given in Table~\ref{tab:configk5}. Here the grouping of the Wu--Xi window has the group sizes
$$
G_1 = Q_2, \qquad G_2 = Q_3 Q_4^3, \qquad G_3 = Q_3^2 Q_5^4, \qquad G_4 = Q_1,
$$
so that, in the notation of (W2), $\gamma = 6997/10417$ and $(\gamma_1, \gamma_2, \gamma_3, \gamma_4) = (1934, 981, 1156, 2926)/10417$. The entries of the minimum defining $b$ for this window are
$$
\frac{446}{947}, \quad \frac{6593}{10417}, \quad \frac{15277}{20834}, \quad \nu_1 = \frac{446}{947}, \quad \nu_2 = \frac{25326}{52085}, \quad \nu_3 = \frac{44461}{93753}, \quad \nu_4 = \frac{446}{947}.
$$
The validity conditions of the two Weil windows read
$$
7 (\theta_1 + \theta_2 + \theta_5) + 11 \theta_3 + 12 \theta_4 = \frac{41668}{10417} = 4, \qquad 7 (\theta_1 + \theta_2 + \theta_4) + 12 \theta_3 + 11 \theta_5 = \frac{41513}{10417} < 4.
$$
Since $15 \theta > 8$, we use the triple divisor datum $I = \{2\}$ of factored type, for which
$$
4 \theta_I + 3 (\theta - \theta_I) = \frac{18605}{10417} < 2, \qquad \frac{7}{2} \theta_I + 3 (\theta - \theta_I) = \frac{17638}{10417} < 2, \qquad \frac{3}{2} \theta_I + 2 (\theta - \theta_I) = \frac{10147}{10417} < 1.
$$
From Table~\ref{tab:configk5} we see that $a_1 = 1 - \theta$, $a_{i+1} = b_i$, $b_3 = 486/947 > 1/2$, $a_1' = 0$, $a_{i+1}' \leqslant b_i'$ and $b_6' = 112247/781275 > 1/7$. Moreover $\theta < 2/3$ and $\theta < 15/28$, so this is a configuration for $(\theta_1, \ldots, \theta_5)$. This proves part (III).

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\hline
Window & $a$ & $b$ \\
\hline
$\mathrm{Z}_1 = \mathrm{WX}_4(\{1, 2\}; \emptyset, \{3, 4\}; (m_{i j}))$ & $4860/10417$ & $446/947$ \\
$\mathrm{Z}_2 = \mathrm{W}(\{1, 2, 5\}; \emptyset, \{3\})$ & $446/947$ & $5025/10417$ \\
$\mathrm{Z}_3 = \mathrm{W}(\{1, 2, 4\}; \emptyset, \{5\})$ & $5025/10417$ & $486/947$ \\
\hline
$\mathrm{V}_1 = \mathrm{M}(\emptyset; \{3, 4, 5\})$ & $0$ & $1036/31251$ \\
$\mathrm{V}_2 = \mathrm{M}(\{4, 5\}; \{3\})$ & $211/10417$ & $486/10417$ \\
$\mathrm{V}_3 = \mathrm{M}(\{3\}; \{4, 5\})$ & $486/10417$ & $2008/31251$ \\
$\mathrm{V}_4 = \mathrm{M}(\{3, 4\}; \{5\})$ & $651/10417$ & $2338/31251$ \\
$\mathrm{V}_5 = \mathrm{Sp}(\emptyset)$ & $697/10417$ & $71939/520850$ \\
$\mathrm{V}_6 = \mathrm{Sp}(\{3\})$ & $697/10417$ & $112247/781275$ \\
\hline
\end{tabular}
\caption{\small{A configuration for $(\theta_1, \ldots, \theta_5) = \frac{1}{10417} (2926, 1934, 486, 165, 46)$}}\label{tab:configk5}
\end{table}

Let $k = 6$, and let $Q_1, \ldots, Q_6 \geqslant 1$ satisfy \eqref{eq:point6} with $\varepsilon = \varepsilon_0$. Put
$$
(\theta_1, \ldots, \theta_6) := \frac{1}{7927} (1798, 1360, 537, 394, 105, 38), \qquad \theta = \theta_1 + \cdots + \theta_6 = \frac{4232}{7927}.
$$
As above, it suffices to show that $(\theta_1, \ldots, \theta_6)$ admits a configuration. The windows and their intervals are given in Table~\ref{tab:configk6}. The groupings of the two Wu--Xi windows have the group sizes
$$
G_1 = Q_2 Q_6, \qquad G_2 = Q_3 Q_4 Q_5^2 Q_6^3, \qquad G_3 = Q_4^2 Q_5, \qquad G_4 = Q_1
$$
for $\mathrm{Z}_1$, and
$$
G_1 = Q_2, \qquad G_2 = Q_4^2 Q_5^4, \qquad G_3 = Q_3 Q_4, \qquad G_4 = Q_1 Q_6
$$
for $\mathrm{Z}_2$. For $\mathrm{Z}_1$ we have $\gamma = 5344/7927$, $(\gamma_1, \ldots, \gamma_4) = (1398, 1255, 893, 1798)/7927$, and the entries of the minimum defining $b$ are
$$
\frac{3733}{7927}, \quad \frac{10011}{15854}, \quad \frac{5811}{7927}, \quad \nu_1 = \frac{11234}{23781}, \quad \nu_2 = \frac{3733}{7927}, \quad \nu_3 = \frac{11201}{23781}, \quad \nu_4 = \frac{3733}{7927}.
$$
For $\mathrm{Z}_2$ we have $\gamma = 5335/7927$, $(\gamma_1, \ldots, \gamma_4) = (1360, 1208, 931, 1836)/7927$, and the entries of the minimum defining $b$ are
$$
\frac{3800}{7927}, \quad \frac{10049}{15854}, \quad \frac{5811}{7927}, \quad \nu_1 = \frac{3808}{7927}, \quad \nu_2 = \frac{3805}{7927}, \quad \nu_3 = \frac{3800}{7927}, \quad \nu_4 = \frac{34213}{71343}.
$$
The validity condition of the Weil window $\mathrm{Z}_3$ reads
$$
7 (\theta_1 + \theta_2 + \theta_3 + \theta_5) + 12 \theta_4 + 10 \theta_6 = \frac{31708}{7927} = 4,
$$
and the validity conditions of the three windows of Li type read $2 \theta - \theta_3 = 7927/7927 = 1$. We use the triple divisor datum $I = \{1\}$ of factored type, for which
$$
4 \theta_I + 3 (\theta - \theta_I) = \frac{14494}{7927} < 2, \qquad \frac{7}{2} \theta_I + 3 (\theta - \theta_I) = \frac{13595}{7927} < 2, \qquad \frac{3}{2} \theta_I + 2 (\theta - \theta_I) = \frac{7565}{7927} < 1.
$$
From Table~\ref{tab:configk6} we see that $a_1 = 1 - \theta$, $a_{i+1} = b_i$, $b_3 = 4051/7927 > 1/2$, $a_1' = 0$, $a_{i+1}' \leqslant b_i'$ and $b_5' = 17014/118905 > 1/7$. Moreover $\theta < 2/3$ and $\theta < 15/28$, so this is a configuration for $(\theta_1, \ldots, \theta_6)$. This proves part (IV).

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\hline
Window & $a$ & $b$ \\
\hline
$\mathrm{Z}_1 = \mathrm{WX}_4(\{1, 2, 3\}; \emptyset, \{4, 5\}; (m_{i j}))$ & $3695/7927$ & $3733/7927$ \\
$\mathrm{Z}_2 = \mathrm{WX}_4(\{1, 2, 3, 6\}; \emptyset, \{4\}; (m_{i j}'))$ & $3733/7927$ & $3800/7927$ \\
$\mathrm{Z}_3 = \mathrm{W}(\{1, 2, 3, 5\}; \{6\}, \{6\})$ & $3800/7927$ & $4051/7927$ \\
\hline
$\mathrm{V}_1 = \mathrm{L}(\emptyset; \{3\})$ & $0$ & $1547/39635$ \\
$\mathrm{V}_2 = \mathrm{L}(\{5, 6\}; \{3\})$ & $143/7927$ & $1976/39635$ \\
$\mathrm{V}_3 = \mathrm{L}(\{4\}; \{3\})$ & $394/7927$ & $2729/39635$ \\
$\mathrm{V}_4 = \mathrm{Sp}(\emptyset)$ & $537/7927$ & $163807/1189050$ \\
$\mathrm{V}_5 = \mathrm{Sp}(\{4\})$ & $537/7927$ & $17014/118905$ \\
\hline
\end{tabular}
\caption{\small{A configuration for $(\theta_1, \ldots, \theta_6) = \frac{1}{7927} (1798, 1360, 537, 394, 105, 38)$}}\label{tab:configk6}
\end{table}

\subsection{Proof of part (V)}
Let $k \geqslant 3$, and let $Q_1, \ldots, Q_k \geqslant 1$ satisfy \eqref{eq:pointinfty} with $\varepsilon = \varepsilon_0$. If $\varepsilon_0 > 7/200$, then $Q_1 \cdots Q_k \leqslant x^{1/2 - (\varepsilon_0 - 7/200)}$ and the result follows from the Bombieri--Vinogradov theorem \eqref{eq:BV} and Lemma~\ref{lem:mult} (i). Hence we may assume that $\varepsilon_0 \leqslant 7/200$. Put
$$
\kappa := \frac{\varepsilon_0}{50}, \qquad \delta := \frac{\kappa}{10}, \qquad \eta := \frac{\kappa}{100} = \frac{\varepsilon_0}{5000}, \qquad c := 4 \eta, \qquad \varepsilon := \frac{\eta}{1000},
$$
so that $\kappa \leqslant 7/10^4$. As in the proof of Proposition~\ref{prop:criterion}, we split the ranges of $q_1, \ldots, q_k$ into dyadic intervals $q_i \sim Q_i'$, the boxes with $Q_1' \cdots Q_k' \leqslant x^{1/2} (\log x)^{-B}$ are handled by the Bombieri--Vinogradov theorem, and we split the primes into dyadic intervals $p \sim y$ with $x (\log x)^{-B} \leqslant y \leqslant x$. Fix a remaining box and $y$, and put $\theta_i' := \log Q_i'/\log y$ and $t := \theta_1' + \cdots + \theta_k'$. For large $x$ we have
$$
\theta_1' \leqslant \frac{1}{5} + \varepsilon, \qquad \theta_i' \leqslant \eta' := \eta + \varepsilon \quad (2 \leqslant i \leqslant k), \qquad \frac{1}{2} - \varepsilon \leqslant t \leqslant \frac{107}{200} - 50 \kappa + \varepsilon.
$$
In particular, $t \leqslant 15/28 - c - 10 \varepsilon$. It suffices to show that $(Q_1', \ldots, Q_k')$ is $(\varepsilon, c)$-good with $x$ replaced by $y$; then \eqref{eq:mainbox} gives the required bound as in the proof of Proposition~\ref{prop:criterion}. We call the indices $i \geqslant 2$ \textit{small}. Their total exponent is $t - \theta_1' \geqslant 0.29$. Since every small index has exponent at most $\eta'$, a greedy choice from a set of small indices with total exponent $T$ gives, for every $\tau \in [0, T]$, a subset with total exponent in $[\tau - \eta', \tau]$, and several disjoint such subsets can be chosen as long as their prescribed totals add up to at most $T$. Since $k$ is fixed, there are only finitely many windows, so the implied constants in the applications of Lemma~\ref{lem:windows} below are uniform. We now verify (H1)--(H3), always with $x$ replaced by $y$.

\textbf{Verification of (H1).} Let $\nu_0 \in [1 - t - 2 \varepsilon, 1/2 + \varepsilon]$. Put
$$
q^{*} := \min(\nu_0, 1 - \nu_0) - 2 \delta, \qquad u^{*} := \max(0, 1 - 2 \nu_0),
$$
so that $q^{*} + u^{*} = 1 - \nu_0 - 2 \delta$. Choose a set $I_Q \ni 1$ with $q := \theta_{I_Q}' \in [q^{*} - \eta', q^{*}]$ (this is possible since $\theta_1' < 1/3 \leqslant q^{*} \leqslant t$), let $I_R := \{1, \ldots, k\} \backslash I_Q$ and $r := t - q$, and choose disjoint sets $J_1, J_2 \subseteq I_R$ with $\theta_{J_1}', \theta_{J_2}' \in [u^{*}/2 - \eta', u^{*}/2]$; this is possible since all indices in $I_R$ are small and $r \geqslant t - \nu_0 + 2 \delta \geqslant u^{*} + \delta$. Write $u := \theta_{J_1}' + \theta_{J_2}'$. Then $q + u \leqslant 1 - \nu_0 - 2 \delta$, and
$$
|q - \nu_0| \leqslant 2 \delta + \eta' + 2 \varepsilon, \qquad |u - (1 - 2 \nu_0)| \leqslant 2 \eta' + 2 \varepsilon.
$$
We use a Wu--Xi window $\mathrm{WX}_4(I_Q; J_1, J_2; (m_{i j}))$ with a grouping $(m_{i j})$ chosen below. In the notation of (W2) we have $\gamma = q + 4 r - u = 4 t - 3 q - u$, and for $1 \leqslant j \leqslant 4$ we put
$$
b_j := 2^{j+1} - 2^j (2 q + 4 r) - (2^j + 1 + \mathbbm{1}_{j = 4}) \nu_0 - (2^{j-1} - 1 - \mathbbm{1}_{j = 4}) \gamma,
$$
so that $\nu_j - \nu_0 = (b_j - \gamma_j)/(2^j + 1 + \mathbbm{1}_{j = 4})$. For the ideal values $q = \nu_0$ and $u = 1 - 2 \nu_0$ one computes
$$
b_1 = 4 - 8 t + \nu_0, \qquad b_2 = 9 - 20 t + 4 \nu_0, \qquad b_3 = 19 - 44 t + 10 \nu_0, \qquad b_4 = 38 - 88 t + 20 \nu_0, \qquad \gamma = 4 t - 1 - \nu_0,
$$
hence, using $\nu_0 \geqslant 1 - t - 2 \varepsilon$ and $t \leqslant 107/200 - 50 \kappa + \varepsilon$,
\begin{align}
\nonumber & b_1 \geqslant 5 - 9 t - 2 \varepsilon > 0.18, \qquad b_2 \geqslant 13 - 24 t - 8 \varepsilon > 0.15, \\
\nonumber & b_3 \geqslant 29 - 54 t - 20 \varepsilon > 0.10, \qquad b_4 \geqslant 58 - 108 t - 40 \varepsilon > 0.219, \\
\nonumber & b_1 + b_2 + b_3 + b_4 - \gamma = 71 - 164 t + 36 \nu_0 \geqslant 107 - 200 t - 72 \varepsilon \geqslant 10^4 \kappa - 300 \varepsilon.
\end{align}
Since $b_j$ and $\gamma$ are affine functions of $(q, u)$ with coefficients at most $53$ in absolute value, the actual values differ from the ideal ones by at most $106 \delta + 67 \eta' + 120 \varepsilon \leqslant 12 \kappa$. Hence, with the capacities $C_j := b_j - 10 \kappa$ (computed with the actual values of $q$ and $u$), we have
$$
C_4 > 0.219 - 22 \kappa > 0.2 + \varepsilon \geqslant \theta_1', \qquad C_j > 0 \quad (1 \leqslant j \leqslant 3), \qquad C_1 + C_2 + C_3 + C_4 - \gamma \geqslant 10^4 \kappa - 101 \kappa > 4 \eta'.
$$
We now form the grouping: the unique copy of the index $1 \in I_Q$ goes into the fourth group, and the remaining copies (one copy of each $i \in I_Q \backslash \{1\}$ and $4 - \mathbbm{1}_{i \in J_1} - \mathbbm{1}_{i \in J_2}$ copies of each $i \in I_R$), each of exponent at most $\eta'$, are placed one by one into the first group whose remaining capacity can accommodate them. This never fails: otherwise all four groups would have remaining capacity less than $\eta'$, so the copies placed so far would have total exponent larger than $C_1 + C_2 + C_3 + C_4 - 4 \eta' > \gamma$, which is impossible. Thus $\gamma_j \leqslant b_j - 10 \kappa$ for all $j$, so that $\nu_j \geqslant \nu_0 + 10 \kappa/18 > \nu_0 + \kappa/5$. Moreover $a = q \leqslant \nu_0 - 2 \delta$, $1 - q - u \geqslant \nu_0 + 2 \delta$, $2 - \frac{5}{2} q - 3 r = 2 - 3 t + \frac{q}{2} > 0.59$ and $1 - t/2 > 0.7$. Therefore $\nu_0 \in [a + \kappa/5, b - \kappa/5]$ for this window, and $\nu_0 \leqslant 1/2 + \varepsilon \leqslant t + \kappa/500$. By Lemma~\ref{lem:windows} (with $\delta$ replaced by $\kappa/5$), (H1) holds for $N = y^{\nu_0}$.

\textbf{Verification of (H2).} Let $\nu_0 \in [c/2, 1/7 + 11 \varepsilon] = [2 \eta, 1/7 + 11 \varepsilon]$.

\textit{Case 1: $\nu_0 \leqslant 2 t - 1 + \delta$.} Choose disjoint sets $I_Q, I_S$ of small indices with
$$
t_2 := \theta_{I_S}' \in \left[2 t - 1 - \nu_0 + 2 \delta, 2 t - 1 - \nu_0 + 2 \delta + \eta' \right]
$$
and, if $\nu_0 \geqslant 2 \delta + \eta'$, $t_0 := \theta_{I_Q}' \in [\nu_0 - 2 \delta - \eta', \nu_0 - 2 \delta]$, and $I_Q = \emptyset$ otherwise. For the window $\mathrm{M}(I_Q; I_S)$ we have $a = \max(t_0, 2 t - 1 - t_2) \leqslant \max(\nu_0 - 2 \delta, 0) \leqslant \nu_0 - \eta$. If $I_Q \neq \emptyset$, then
$$
\frac{4 - 7 t + 3 t_0 - t_2}{6} \geqslant \frac{5 - 9 t + 4 \nu_0 - 8 \delta - 4 \eta'}{6} \geqslant \nu_0 + \eta,
$$
because $5 - 9 t - 2 \nu_0 \geqslant 7 - 13 t - 2 \delta > 0.04$. If $I_Q = \emptyset$, then $\nu_0 < 3 \delta$ and $(4 - 7 t - t_2)/6 \geqslant (5 - 9 t - 3 \delta - \eta')/6 \geqslant \nu_0 + \eta$. The other two entries of the minimum defining $b$ are larger than $0.4$. By Lemma~\ref{lem:windows} (with $\delta$ replaced by $\eta$), (H2) holds for $N = y^{\nu_0}$.

\textit{Case 2: $\nu_0 > 2 t - 1 + \delta$.} Let $s^{*} := \max(0, \nu_0 - 1/10)$, and choose a set $I$ of small indices with $s := \theta_I' \in [s^{*} - \eta', s^{*}]$ ($I = \emptyset$ if $s^{*} = 0$). For the window $\mathrm{Sp}(I)$ we have $a = \max(2 t - 1, s) \leqslant \nu_0 - \eta$, since $\nu_0 \geqslant 2 \eta$. For the upper end point, if $\nu_0 \leqslant 1/10$ then all entries of the minimum defining $b$ are at least $(89 - 128 t)/150 > 0.136$. If $\nu_0 > 1/10$ then $s \in [\nu_0 - 1/10 - \eta', \nu_0 - 1/10]$, and the entries are at least $\nu_0 + \eta$ provided
$$
7 \nu_0 \leqslant 2.1 - 2 t - 7 \eta, \qquad 5 \nu_0 \leqslant 2.9 - 4 t - 8 \eta, \qquad 84 \nu_0 \leqslant 32.9 - 39 t - 76 \eta, \qquad 118 \nu_0 \leqslant 85.8 - 128 t - 183 \eta.
$$
Since $t \leqslant 107/200 + \varepsilon$, these hold for $\nu_0 \leqslant 0.1432$; indeed the third condition is the most restrictive one, and
$$
\frac{32.9 - 39 \cdot 107/200}{84} = 0.14327\ldots > \frac{1}{7} + 11 \varepsilon.
$$
By Lemma~\ref{lem:windows} (with $\delta$ replaced by $\eta$), (H2) holds for $N = y^{\nu_0}$.

\textbf{Verification of (H3).} Choose a set $I$ of small indices with $\sigma := \theta_I' \in [1/4 - \eta', 1/4]$, and put $\rho := t - \sigma$. For $M = y^{\mu} \leqslant y^{c}$ we have
$$
4 \sigma + 3 \rho + \mu = \sigma + 3 t + \mu \leqslant 1.86, \qquad \frac{7}{2} \sigma + 3 \rho + 2 \mu = \frac{\sigma}{2} + 3 t + 2 \mu \leqslant 1.74, \qquad \frac{3}{2} \sigma + 2 \rho + \mu = 2 t - \frac{\sigma}{2} + \mu \leqslant 0.95,
$$
so that Proposition~\ref{prop:typeI3} (with $x$ and $\varepsilon$ replaced by $y$ and $1/25$, and with $S = \prod_{i \in I} Q_i'$, $R = \prod_{i \notin I} Q_i'$) gives (H3).

Thus $(Q_1', \ldots, Q_k')$ is $(\varepsilon, c)$-good with $x$ replaced by $y$, and the proof of part (V) is completed. Now the proof of Theorem~\ref{thm:main} is completed.

\subsection{Remarks on the largest levels}
We end this section with some remarks on the largest values of $\theta = \theta_1 + \cdots + \theta_k$ in Theorem~\ref{thm:main}.

The largest values of $\theta$ on the polytopes $\mathcal{P}_1, \ldots, \mathcal{P}_5$ are $9/17$, $98/185$, $91/171$, $25/47$ and $10/19$, respectively. Hence part (I) allows $Q_1 Q_2 Q_3$ to be as large as $x^{91/171 - \varepsilon}$, and the largest value $91/171$ is attained only at the point $(80, 8, 3)/171 \in \mathcal{P}_3$. Conversely, every $(\theta_1, \theta_2, \theta_3)$ admitting a configuration with the same windows and triple divisor datum as $\mathrm{C}_3$ satisfies $171 \theta \leqslant 91$: indeed, adding $10$ times the validity condition $7 \theta_1 + 11 \theta_2 + 12 \theta_3 \leqslant 4$ of $\mathrm{W}(\{1\}; \{2\}, \emptyset)$, $47$ times the condition $2 \theta_1 + \theta_2 + \theta_3 \leqslant 1$ (that is, $a_1 \leqslant 1 - \theta$), and the condition $7 \theta_1 + 14 \theta_2 + 4 \theta_3 \leqslant 4$ (that is, $a_3' \leqslant b_2'$), we obtain $171 \theta \leqslant 91$.

The largest values of $\theta$ on the polytopes $\mathcal{P}_{i, j}$ are given in Table~\ref{tab:maxk4}. Hence part (II) allows $Q_1 Q_2 Q_3 Q_4$ to be as large as $x^{491/921 - \varepsilon}$, and the largest value $491/921$ is attained only at the point $(430, 43, 15, 3)/921 \in \mathcal{P}_{5, 5}$. Every $(\theta_1, \ldots, \theta_4)$ admitting a configuration with the windows corresponding to \eqref{eq:T5} and \eqref{eq:S5} satisfies $921 \theta \leqslant 491$: we add $50$ times the validity condition $7 \theta_1 + 11 \theta_2 + 11 \theta_3 + 12 \theta_4 \leqslant 4$ of $\mathrm{W}(\{1\}; \{2\}, \{3\})$, $10$ times the validity condition $7 \theta_1 + 11 \theta_2 + 12 \theta_3 + 7 \theta_4 \leqslant 4$ of $\mathrm{W}(\{1, 4\}; \emptyset, \{2\})$, $247$ times the condition $2 \theta_1 + \theta_2 + \theta_3 + \theta_4 \leqslant 1$ and the condition $7 \theta_1 + 14 \theta_2 + 4 \theta_3 + 4 \theta_4 \leqslant 4$ (that is, $a_3' \leqslant b_2'$).

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{llllll}
\hline
& \eqref{eq:S1} & \eqref{eq:S2} & \eqref{eq:S3} & \eqref{eq:S4} & \eqref{eq:S5} \\
\hline
\eqref{eq:T1} & $77/145$ & $90/169$ & $91/171$ & $26/49$ & $28/53$ \\
\eqref{eq:T2} & $74/139$ & $25/47$ & $35/66$ & $21/40$ & $23/44$ \\
\eqref{eq:T3} & $9/17$ & $49/92$ & $91/171$ & $730/1371$ & $353/663$ \\
\eqref{eq:T4} & $19/36$ & $43/81$ & $73/137$ & $25/47$ & $25/47$ \\
\eqref{eq:T5} & $37/70$ & $9/17$ & $121/227$ & $443/831$ & $491/921$ \\
\eqref{eq:T6} & $9/17$ & $49/92$ & $71/134$ & $32/61$ & $35/67$ \\
\eqref{eq:T7} & $29/55$ & $25/47$ & $142/267$ & $93/175$ & $44/83$ \\
\hline
\end{tabular}
\caption{\small{The largest values of $\theta$ on the polytopes $\mathcal{P}_{i, j}$}}\label{tab:maxk4}
\end{table}

The points in parts (III) and (IV) are also optimal for their configurations. Every $(\theta_1, \ldots, \theta_5)$ admitting a configuration with the same windows and triple divisor datum as in Table~\ref{tab:configk5} satisfies $10417 \theta \leqslant 5557$: we add $270$ times the validity condition $7 \theta_1 + 7 \theta_2 + 11 \theta_3 + 12 \theta_4 + 7 \theta_5 \leqslant 4$ of $\mathrm{Z}_2$, $2569$ times the condition $2 \theta_1 + 2 \theta_2 + \theta_3 + \theta_4 + \theta_5 \leqslant 1$ (that is, $a_1 \leqslant 1 - \theta$), $50$ times each of the conditions
$$
7 \theta_1 + 8 \theta_2 + 8 \theta_3 + 8 \theta_4 + 11 \theta_5 \leqslant 4, \qquad 57 \theta_1 + 56 \theta_2 + 82 \theta_3 + 82 \theta_4 + 106 \theta_5 \leqslant 32
$$
(that is, $a_2 \leqslant \nu_1$ and $a_2 \leqslant \nu_4$ for $\mathrm{Z}_1$), and $27$ times the condition $7 \theta_1 + 7 \theta_2 + 14 \theta_3 + 4 \theta_4 + 4 \theta_5 \leqslant 4$ (that is, $a_3' \leqslant b_2'$). Similarly, every $(\theta_1, \ldots, \theta_6)$ admitting a configuration with the same windows and triple divisor datum as in Table~\ref{tab:configk6} satisfies $7927 \theta \leqslant 4232$: we add $111$ times the validity condition $7 \theta_1 + 7 \theta_2 + 7 \theta_3 + 12 \theta_4 + 7 \theta_5 + 10 \theta_6 \leqslant 4$ of $\mathrm{Z}_3$, $1909$ times the condition $2 \theta_1 + 2 \theta_2 + 2 \theta_3 + \theta_4 + \theta_5 + \theta_6 \leqslant 1$ (that is, $a_1 \leqslant 1 - \theta$), $137$ times the condition $14 \theta_1 + 14 \theta_2 + 15 \theta_3 + 20 \theta_4 + 21 \theta_5 + 28 \theta_6 \leqslant 8$ (that is, $a_2 \leqslant \nu_2$ for $\mathrm{Z}_1$), $38$ times the condition $28 \theta_1 + 28 \theta_2 + 29 \theta_3 + 42 \theta_4 + 53 \theta_5 + 19 \theta_6 \leqslant 16$ (that is, $a_3 \leqslant \nu_3$ for $\mathrm{Z}_2$), and $175$ times the validity condition $2 \theta - \theta_3 \leqslant 1$ of $\mathrm{V}_1$. In particular, the level $4232/7927 = 0.53387\ldots$ in part (IV) is larger than the level $2151/4031 = 0.53361\ldots$ in \eqref{eq:Myung}.

Finally, the number $107/200$ in part (V) is the limit of the method: if $(\theta_1, \ldots, \theta_k)$ admits a configuration, then $\theta \leqslant 107/200$. Indeed, we may assume that $\theta > 1/2$. Let $i$ be maximal with $a_i \leqslant 1 - \theta$. If $i < m$ then $b_i \geqslant a_{i+1} > 1 - \theta$, and if $i = m$ then $b_m \geqslant 1/2 > 1 - \theta$. Hence $\nu := 1 - \theta \in [a_i, b_i]$ for the Zhang window $\mathrm{Z}_i$. With $q := \theta_{I_Q}$, $r := \theta_{I_R}$ and $u := \theta_{J_1} + \theta_{J_2}$ we have $q + r = \theta$, $r \geqslant 2 \theta - 1$ (since $a_i = q \leqslant 1 - \theta$) and $u \leqslant r$ (since $\nu \leqslant 1 - q - u$). If $\mathrm{Z}_i$ is a Weil window, its validity condition gives $4 \geqslant 7 q + 12 r - u \geqslant 7 \theta + 4 r \geqslant 15 \theta - 4$, that is, $\theta \leqslant 8/15$. If $\mathrm{Z}_i$ is a Wu--Xi window with $J$ groups, then multiplying the inequality $\nu \leqslant \nu_j$ by $2^j + 1 + \mathbbm{1}_{j = J}$ and adding over $1 \leqslant j \leqslant J$, as in Remark~\ref{rem:balanced}, gives
$$
(2^{J+1} - 2) (2 q + 4 r) + (2^{J+1} + J - 1) \nu + (2^J - J - 1) \gamma \leqslant 2^{J+2} - 4.
$$
Since $2 q + 4 r = 2 \theta + 2 r$, $\gamma = \theta + 3 r - u \geqslant \theta + 2 r$ and $r \geqslant 2 \theta - 1$, we obtain
$$
(15 \cdot 2^J - 6 J - 16) \theta \leqslant 8 \cdot 2^J - 3 J - 9.
$$
Finally, $200 (8 \cdot 2^J - 3 J - 9) \leqslant 107 (15 \cdot 2^J - 6 J - 16)$ is equivalent to $5 \cdot 2^J - 42 J + 88 \geqslant 0$, which holds for all $J \geqslant 2$, with equality only for $J = 4$. Hence $\theta \leqslant 107/200$ in all cases. On the other hand, part (V) shows that every level below $107/200$ is attained for moduli with sufficiently many factors.

\section{Pouly's level-averaged large sieve inequalities}\label{sec:PoulyLargesieve}
In this section we develop a level-averaged large sieve inequality for the exceptional spectrum, and we use it to refine the bilinear Type-II estimate [\cite{LRBMultilinear1}, Theorem 1.3] and the trilinear Type-II estimate [\cite{LRBMultilinear1}, Theorem 11.1] proved in \textit{Part 1}. In the off-diagonal terms of the dispersion method one meets sums of Kloosterman sums whose levels are divisible by a product $u v$ of two varying coprime integers, and whose coefficients are supported on differences $h v - h' u$, where $h$ and $h'$ are small frequencies coming from Poisson summation. Pouly \cite{Pouly9} observed that the average over the levels can be exploited: after an application of the Kuznetsov formula one returns to the geometric side, and the sum over $u$ and $v$ can be performed before the estimation of the Kloosterman sums [\cite{Pouly9}, Theorem 3.1]. On the other hand, Pascadi \cite{Pascadi} observed that at an individual level much larger ranges hold for sequences whose Fourier transforms are concentrated, such as exponential phases and sums over intervals. Following Pouly, we combine the averaging over the levels with the Fourier concentration of the coefficients, and we prove a large sieve inequality of this type in all ranges of the lengths of the intervals relative to the sizes of $u$ and $v$ (Theorem~\ref{thm:PoulyLS}). We then transfer such inequalities to the sums of Kloosterman fractions of Deshouillers and Iwaniec [\cite{DI82Kl}, Theorem 12] (Theorem~\ref{thm:PoulyTransfer}). In the dispersion method of \textit{Part 1}, which incorporates the de-amplification device of Maynard [\cite{MaynardLargeModuliI}, Chapter 14], these sums carry a congruence condition modulo an auxiliary modulus. Following the treatment of the auxiliary moduli in Pouly's reduction [\cite{Pouly9}, Section 10], we impose this congruence on the variable of the Poisson summation, so that it becomes an additive twist of the dual frequency instead of a nebentypus. This allows us to refine [\cite{LRBMultilinear1}, Theorem 1.3] in its full range (Proposition~\ref{prop:PoulyBil}), and to refine [\cite{LRBMultilinear1}, Theorem 11.1] also for large auxiliary moduli (Proposition~\ref{prop:PoulyTri}). Finally, we include a proof of Pouly's level-averaged large sieve inequality for arbitrary coefficients [\cite{Pouly9}, Theorem 3.1] (Lemma~\ref{lem:PoulyArb}), and with Lemma~\ref{lem:PoulyArb} we prove Pouly's estimate for triple convolutions [\cite{Pouly9}, Theorem 1.2] in the form with the Siegel--Walfisz condition (Proposition~\ref{prop:PoulyTypeII3}), which is needed in Section~\ref{sec:improvedpart1}.

Throughout this section all parameters are bounded by fixed powers of $x$, so that factors such as $(q Z)^{\epsilon}$, $\tau(n)$ or $\log x$ are $\ll x^{o(1)}$. We write $\|t\|$ for the distance from $t \in \R$ to the nearest integer, and $\|\mathfrak{a}\| := (\sum_n |\mathfrak{a}_n|^2)^{1/2}$ for a complex sequence $(\mathfrak{a}_n)$.

\subsection{Maass forms and Kloosterman sums}\label{subsec:PoulySpectral}
For $q \geqslant 1$ let $\{\phi\}$ be an orthonormal basis of the space of Maass cusp forms for $\Gamma_0(q)$ consisting of eigenfunctions of the hyperbolic Laplacian, and write $\mathit{\lambda_\phi} = s_\phi (1 - s_\phi)$ with $\Re s_\phi \geqslant 1/2$ for the eigenvalue of $\phi$. If $\varsigma \in SL_2(\R)$ is a scaling matrix of a cusp of $\Gamma_0(q)$, then $\phi$ has the Fourier expansion
$$
\phi(\varsigma z) = \sum_{n \neq 0} \varrho_{\phi, \varsigma}(n) (\Im z)^{1/2} K_{s_\phi - 1/2}(2 \pi |n| \Im z) e(n \Re z).
$$
For the cusp $\infty$ we take the identity matrix as scaling matrix, and we write $\varrho_\phi(n)$ for the corresponding Fourier coefficients. The form $\phi$ is called \textit{exceptional} if $\mathit{\lambda_\phi} < 1/4$. We write $\cB_{\mathrm{exc}}(q)$ for the set of exceptional forms in the basis, and for $\phi \in \cB_{\mathrm{exc}}(q)$ we put
$$
\vartheta_\phi := \sqrt{1 - 4 \mathit{\lambda_\phi}} \in (0, 1),
$$
so that $\vartheta_\phi \leqslant \vartheta_q \leqslant \vartheta$ for every admissible $\vartheta$. In applications of the Kuznetsov formula the exceptional forms contribute with weights $X^{\vartheta_\phi}$, where $X$ is the ratio of the size of the moduli of the Kloosterman sums to the geometric mean of the frequencies. For each eigenvalue, the sum of the squared moduli of a linear functional over an orthonormal basis of the eigenspace does not depend on the choice of the basis. Hence all spectral sums below are independent of the bases, and we may use bases of even and odd forms, for which $\varrho_\phi(-n) = \pm \varrho_\phi(n)$.

For $q = r s$ with $(r, s) = 1$, let $\ov{r}, \ov{s}$ be integers with $r \ov{r} + s \ov{s} = 1$. Following Pascadi [\cite{Pascadi}, (3.9)], for the cusp $1/s$ we use the scaling matrix
$$
\varsigma_{1/s} := \pmat{\sqrt{r} & - \ov{s}/\sqrt{r} \\ s \sqrt{r} & \ov{r} \sqrt{r}},
$$
and we write $\varrho_{\phi, 1/s}(n)$ for the corresponding Fourier coefficients. The generalized Kloosterman sums attached to the cusps $\infty$ and $1/s$ are then classical Kloosterman sums $S(m, n; c)$ as in Lemma~\ref{lem:weilcomplete}.
\begin{lemma}\label{lem:PoulyKloost} ([\cite{Pascadi}, Lemma B]).
Let $q = r s$ with $(r, s) = 1$. The moduli of the generalized Kloosterman sums of $\Gamma_0(q)$ attached to the cusps $\infty$ and $1/s$, with the above scaling matrices, are the numbers $s \sqrt{r} c$ with $c \geqslant 1$ and $(c, r) = 1$, and for all integers $m, n$ we have
$$
S_{\infty, 1/s}(m, n; s \sqrt{r} c) = S(m \ov{r}, n; s c).
$$
\end{lemma}

The coefficients at the cusp $1/s$ are the coefficients at $\infty$ of another orthonormal basis.
\begin{lemma}\label{lem:PoulyAL}
Let $q = r s$ with $(r, s) = 1$. Then $\varsigma_{1/s}$ normalizes $\Gamma_0(q)$. If $\{\phi\}$ is an orthonormal basis of Maass cusp forms for $\Gamma_0(q)$, then so is $\{\phi \circ \varsigma_{1/s}\}$, with the same eigenvalues, and $\varrho_{\phi, 1/s}(n) = \varrho_{\phi \circ \varsigma_{1/s}}(n)$ for all $n \neq 0$. In particular, for all complex numbers $\mathfrak{a}_n$, all $X \geqslant 1$ and both signs, we have
$$
\sum_{\phi \in \cB_{\mathrm{exc}}(q)} X^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_n \varrho_{\phi, 1/s}(\pm n) \right|^2 = \sum_{\phi \in \cB_{\mathrm{exc}}(q)} X^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_n \varrho_{\phi}(n) \right|^2.
$$
\end{lemma}
\begin{proof}
The matrix
$$
\sqrt{r} \varsigma_{1/s} = \pmat{r & - \ov{s} \\ r s & r \ov{r}}
$$
has integral entries and determinant $r$, its diagonal entries are divisible by $r$, and its lower left entry is divisible by $q$. Since $(r, s) = 1$, it is an Atkin--Lehner matrix, and hence it normalizes $\Gamma_0(q)$ \cite{AtkinLehner}. Since $\varsigma_{1/s} \in SL_2(\R)$, the map $\phi \mapsto \phi \circ \varsigma_{1/s}$ commutes with the Laplacian and preserves the Petersson inner product, and since $\varsigma_{1/s}$ normalizes $\Gamma_0(q)$ and permutes the cusps, it maps Maass cusp forms for $\Gamma_0(q)$ to Maass cusp forms for $\Gamma_0(q)$. As $\varsigma_{1/s} \infty = 1/s$, the Fourier expansion of $\phi \circ \varsigma_{1/s}$ at $\infty$ is the expansion of $\phi$ at $1/s$. The last assertion follows from the independence of the spectral sums of the bases, using a basis of even and odd forms for the sign $-$.
\end{proof}

The following large sieve inequalities are due to Deshouillers and Iwaniec \cite{DI82Kl}. The second one is the large sieve averaged over levels for exponential phases, in the form given by Pascadi.
\begin{lemma}\label{lem:PoulyDI}
Let $Z \geqslant 1$ and let $(\mathfrak{a}_n)$ be complex numbers supported on $Z < n \leqslant 2Z$.

(i). ([\cite{DI82Kl}, Theorem 2]; see [\cite{Pascadi}, Lemma H]). For every $q \geqslant 1$ we have
$$
\sum_{\phi \in \cB_{\mathrm{exc}}(q)} \left| \sum_n \mathfrak{a}_n \varrho_\phi(n) \right|^2 \ll x^{o(1)} \left(1 + \frac{Z}{q}\right) \|\mathfrak{a}\|^2.
$$

(ii). ([\cite{Pascadi}, Theorem J]). Let $T \geqslant 1$ and $\omega \in \R$. Then, uniformly in $\omega$,
$$
\sum_{q \sim T} \sum_{\phi \in \cB_{\mathrm{exc}}(q)} X^{\vartheta_\phi} \left| \sum_{Z < n \leqslant 2Z} e(n \omega) \varrho_\phi(n) \right|^2 \ll x^{o(1)} (T + Z) Z \qquad \text{for} \qquad 1 \leqslant X \leqslant \max\left(Z, \frac{T^2}{Z}\right).
$$
\end{lemma}

The next lemma reduces the exceptional spectrum to a sum of Kloosterman sums with a test function at a small scale. Its second part, in which the absolute value is taken after the summation over the levels, is used by Pouly [\cite{Pouly9}, Section 3].
\begin{lemma}\label{lem:PoulyExc} ([\cite{Pascadi}, Corollary I]).
Let $\Phi_0 \geqslant 0$ be a fixed smooth function supported on $[1, 2]$ with $\int \Phi_0 > 0$. Let $q, Y \geqslant 1$, $Z \geqslant 1/2$, and let $(\mathfrak{a}_n)$ be complex numbers supported on $Z < n \leqslant 2Z$. Then
$$
\sum_{\phi \in \cB_{\mathrm{exc}}(q)} Y^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_n \varrho_\phi(n) \right|^2 \ll \left| \sum_{c \equiv 0 (\operatorname{mod} q)} \frac{1}{c} \sum_{m, n} \mathfrak{a}_m \ov{\mathfrak{a}_n} S(m, n; c) \Phi_0\left(\frac{Y \sqrt{m n}}{c}\right) \right| + x^{o(1)} \left(1 + \frac{Z}{q}\right) \|\mathfrak{a}\|^2.
$$
Moreover, if $\mathcal{J}$ is a finite set and, for every $\iota \in \mathcal{J}$, $q_\iota \geqslant 1$ is an integer and $(\mathfrak{a}_{\iota, n})$ are complex numbers supported on $Z < n \leqslant 2Z$, then
\begin{align}
\nonumber \sum_{\iota \in \mathcal{J}} \sum_{\phi \in \cB_{\mathrm{exc}}(q_\iota)} Y^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_{\iota, n} \varrho_\phi(n) \right|^2 \ll&\ \left| \sum_{\iota \in \mathcal{J}} \sum_{c \equiv 0 (\operatorname{mod} q_\iota)} \frac{1}{c} \sum_{m, n} \mathfrak{a}_{\iota, m} \ov{\mathfrak{a}_{\iota, n}} S(m, n; c) \Phi_0\left(\frac{Y \sqrt{m n}}{c}\right) \right| \\
\nonumber & + x^{o(1)} \sum_{\iota \in \mathcal{J}} \left(1 + \frac{Z}{q_\iota}\right) \|\mathfrak{a}_\iota\|^2.
\end{align}
\end{lemma}
\begin{proof}
The first inequality is [\cite{Pascadi}, Corollary I]. In its proof, [\cite{Pascadi}, (3.33)] expresses the sum of Kloosterman sums at the level $q_\iota$ as a sum over $\phi \in \cB_{\mathrm{exc}}(q_\iota)$ of $w_\phi |\sum_n \mathfrak{a}_{\iota, n} \varrho_\phi(n)|^2$, plus a term which is $\ll x^{o(1)} (1 + Z/q_\iota) \|\mathfrak{a}_\iota\|^2$ in absolute value, where the weights $w_\phi$ depend only on $\Phi_0$, $Y$ and the eigenvalue of $\phi$, and satisfy $w_\phi \gg Y^{\vartheta_\phi}$; in particular they are positive. Summing these identities over $\iota \in \mathcal{J}$ before taking absolute values gives the second inequality.
\end{proof}

The following reduction for the cusps $\infty$ and $1/s$ is a standard consequence of the Kuznetsov formula; Pouly [\cite{Pouly9}, Lemma 6.1] carries it out with the same scaling matrices.
\begin{lemma}\label{lem:PoulyKuz}
Let $q = r s$ with $r \geqslant 2$ and $(r, s) = 1$. Let $C_1 \geqslant 1$ and $Z_1, Z_2 \geqslant 1/2$ with
$$
X := \frac{C_1 s \sqrt{r}}{\sqrt{Z_1 Z_2}} \geqslant 1,
$$
let $(\mathfrak{a}_m)$ and $(\mathfrak{b}_n)$ be complex numbers supported on $Z_1 < m \leqslant 2 Z_1$ and on $Z_2 < n \leqslant 2 Z_2$, respectively, and let $\Phi: \R^3 \to \C$ be a smooth function supported on $[1/2, 4]^3$. Let $A_0 \geqslant 2$, and suppose that all partial derivatives of $\Phi$ of order at most $A_1$ are bounded by $B_1 \geqslant 1$, where $A_1 = A_1(A_0)$ is sufficiently large. Then for each sign $\pm$ we have
$$
\sum_{m, n} \mathfrak{a}_m \mathfrak{b}_n \sum_{(c, r) = 1} S(m \ov{r}, \pm n; s c) \Phi\left(\frac{m}{Z_1}, \frac{n}{Z_2}, \frac{c}{C_1}\right) \ll_{A_0} x^{o(1)} B_1 C_1 s \sqrt{r} \iint_{\R^2} \frac{\mathcal{V} + \mathcal{X}(\zeta_1, \zeta_2)}{(1 + |\zeta_1|)^{A_0} (1 + |\zeta_2|)^{A_0}} \dd \zeta_1 \dd \zeta_2,
$$
where
$$
\mathcal{V} := \left(1 + \frac{Z_1}{q}\right)^{1/2} \left(1 + \frac{Z_2}{q}\right)^{1/2} \|\mathfrak{a}\| \|\mathfrak{b}\|
$$
and
$$
\mathcal{X}(\zeta_1, \zeta_2) := \sum_{\phi \in \cB_{\mathrm{exc}}(q)} X^{\vartheta_\phi} \left| \sum_m \mathfrak{a}_m e\left(\frac{m \zeta_1}{Z_1}\right) \varrho_\phi(m) \right| \left| \sum_n \mathfrak{b}_n e\left(\frac{n \zeta_2}{Z_2}\right) \varrho_{\phi, 1/s}(\pm n) \right|.
$$
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:PoulyKloost}, the left-hand side is a sum of the generalized Kloosterman sums $S_{\infty, 1/s}(m, \pm n; s \sqrt{r} c)$. For $y_1 := m/Z_1$, $y_2 := n/Z_2$ and $y := X \sqrt{m n}/(s \sqrt{r} c) = C_1 \sqrt{y_1 y_2}/c$ we have
$$
\Phi\left(\frac{m}{Z_1}, \frac{n}{Z_2}, \frac{c}{C_1}\right) = \frac{C_1 s \sqrt{r}}{s \sqrt{r} c} \Phi_1(y_1, y_2; y), \qquad \Phi_1(y_1, y_2; y) := \frac{\sqrt{y_1 y_2}}{y} \Phi\left(y_1, y_2, \frac{\sqrt{y_1 y_2}}{y}\right).
$$
The function $\Phi_1$ is supported on $y_1, y_2 \in [1/2, 4]$ and on $y$ in a fixed compact subinterval of $(0, \infty)$. We write $\Phi_1$ as a Fourier integral in $(y_1, y_2)$, with frequencies $(\zeta_1, \zeta_2)$; after integration by parts, the Fourier transform is $\ll B_1 (1 + |\zeta_1|)^{-A_0} (1 + |\zeta_2|)^{-A_0}$ together with its derivatives in $y$. This separates the variables $m$ and $n$, and introduces the phases $e(m \zeta_1/Z_1)$ and $e(n \zeta_2/Z_2)$. For fixed $(\zeta_1, \zeta_2)$ we apply the Kuznetsov formula [\cite{Pascadi}, Proposition E] at level $q$ for the cusps $\infty$ and $1/s$, which are not equivalent since $r \geqslant 2$, so that there is no diagonal term. As a function of $4 \pi \sqrt{m n}/(s \sqrt{r} c)$, the test function is supported at scale $1/X$, and its $j$-th derivative is $\ll_j X^{j}$. By the bounds for the Bessel transforms [\cite{Pascadi}, Lemma D], the contribution of the Maass forms with $\mathit{\lambda_\phi} \geqslant 1/4$, of the holomorphic forms and of the Eisenstein series is bounded, by Cauchy--Schwarz inequality on dyadic ranges of the spectral parameter and by [\cite{Pascadi}, Lemma H] (both cusps have width $q^{-1}$), by the term $\mathcal{V}$; here we used $X \geqslant 1$. At an exceptional eigenvalue the transforms are $\ll (1 + \log X) X^{\vartheta_\phi}$ for both signs, which gives the term $\mathcal{X}(\zeta_1, \zeta_2)$. This is the argument of [\cite{DI82Kl}, Sections 8 and 9]; see also [\cite{Pouly9}, Lemma 6.1].
\end{proof}

Finally we need some elementary facts.
\begin{lemma}\label{lem:PoulyElem}
For $L \geqslant 1$ and $t \in \R$ put $\mathcal{G}_L(t) := \min(L, \|t\|^{-1})$, and let $\mathcal{D}(L)$ be the set of the numbers $2^j/L$ with integers $j \geqslant 0$ such that $2^{j - 1} < L$.

(i). If $\mathcal{H} \subseteq \R$ is an interval containing at most $L$ integers, then $|\sum_{h \in \mathcal{H}} e(h t)| \leqslant \mathcal{G}_L(t)$.

(ii). If $\Lambda_0 \geqslant 1$ and $|\gamma| \leqslant \Lambda_0/L$, then $\mathcal{G}_L(t + \gamma) \leqslant 2 \Lambda_0 \mathcal{G}_L(t)$.

(iii). We have $\min \mathcal{D}(L) = 1/L$, $|\mathcal{D}(L)| \leqslant 2 + \log_2 L$ and
$$
\mathcal{G}_L(t) \leqslant \sum_{\xi \in \mathcal{D}(L)} \frac{2}{\xi} \mathbbm{1}_{\|t\| \leqslant \xi}.
$$

(iv). For $F \geqslant 1$ we have $\sum_{\ell, \ell' \sim F} (\ell, \ell') \ll F^2 \log(2F)$ and $\sum_{\ell, \ell' \sim F} (\ell, \ell')/(\ell \ell') \ll \log(2F)$.
\end{lemma}
\begin{proof}
(i) follows from the geometric series and $|\sin(\pi t)| \geqslant 2 \|t\|$. For (ii), if $\|t\| \leqslant 2 \Lambda_0/L$, then $\mathcal{G}_L(t) \geqslant L/(2 \Lambda_0) \geqslant \mathcal{G}_L(t + \gamma)/(2 \Lambda_0)$; otherwise $\|t + \gamma\| \geqslant \|t\| - |\gamma| \geqslant \|t\|/2$, so that $\mathcal{G}_L(t + \gamma) \leqslant 2 \mathcal{G}_L(t)$. For (iii), the statements on $\mathcal{D}(L)$ are clear, and the largest element $2^j/L$ of $\mathcal{D}(L)$ satisfies $2^j \geqslant L$. If $\|t\| \leqslant 1/L$, the term $\xi = 1/L$ gives $2L \geqslant \mathcal{G}_L(t)$. Otherwise we have $2^j/L < \|t\| \leqslant 2^{j+1}/L$ for some $j \geqslant 0$; then $2^j < L \|t\| \leqslant L/2$, so that $2^{j+1}/L \in \mathcal{D}(L)$, and this term gives $L/2^j > \|t\|^{-1}$. For (iv), we use $(\ell, \ell') = \sum_{e \mid (\ell, \ell')} \varphi(e)$, which gives
$$
\sum_{\ell, \ell' \sim F} (\ell, \ell') \leqslant \sum_{e \leqslant 2F} \varphi(e) \left(\frac{F}{e} + 1\right)^2 \leqslant 9 F^2 \sum_{e \leqslant 2F} \frac{1}{e} \ll F^2 \log(2F),
$$
and the second claim follows from the first one.
\end{proof}

\subsection{A level-averaged large sieve inequality}\label{subsec:PoulyLS}
Throughout this subsection and the next one we fix the following data. Let $a_0 \neq 0$ be an integer, let $w_1, w_2$ be coprime square-free positive integers, and let $g \geqslant 1$ be an integer. Let $T_1 \geqslant w_1$, $T_2 \geqslant w_2$ and $L_1, L_2, F, Z, \Lambda_0 \geqslant 1$. Let $\mathcal{T}$ be a finite set, together with maps $\iota \mapsto (u_\iota, v_\iota) \in \N^2$ and $\iota \mapsto g_\iota \in \N$, such that
$$
u_\iota \sim T_1, \qquad v_\iota \sim T_2, \qquad (u_\iota, v_\iota) = 1, \qquad w_1 \mid u_\iota, \qquad w_2 \mid v_\iota, \qquad g \mid g_\iota
$$
for every $\iota \in \mathcal{T}$, and such that every pair $(u, v)$ is the image of at most $\mathfrak{m}_{\mathcal{T}}$ elements of $\mathcal{T}$. The level attached to $\iota$ is
$$
q_\iota := g_\iota u_\iota v_\iota.
$$
For every $\iota \in \mathcal{T}$ let $\upsilon_\iota \in \C$ with $|\upsilon_\iota| \leqslant 1$, let $n_\iota \in \Z$, let $\gamma_\iota, \gamma_\iota' \in \R$ with $|\gamma_\iota| \leqslant \Lambda_0/L_1$ and $|\gamma_\iota'| \leqslant \Lambda_0/L_2$, let $\mathcal{H}_\iota, \mathcal{H}_\iota' \subseteq \R$ be intervals containing at most $L_1$ and $L_2$ integers, respectively, and let $\chi_\iota(\ell)$ ($\ell \sim F$) be complex numbers with $|\chi_\iota(\ell)| \leqslant 1$. Finally, let $\psi: \R \to [0, 1]$ be a smooth function supported on $[1, 2]$, whose derivatives are bounded in terms of their order, and let $\zeta_0 \in \R$ with $|\zeta_0| \leqslant \Lambda_0$. We consider the coefficients
\begin{equation}\label{eq:PoulyCoef}
\mathfrak{c}_\iota(n) := \psi\left(\frac{n}{Z}\right) e\left(\frac{\zeta_0 n}{Z}\right) \upsilon_\iota \sum_{\ell \sim F} \chi_\iota(\ell) \sum_{\substack{h \in \mathcal{H}_\iota, \ h' \in \mathcal{H}_\iota' \\ n_\iota + a_0 \ell (h v_\iota - h' u_\iota) = n}} e(\gamma_\iota h + \gamma_\iota' h'),
\end{equation}
which are supported on $Z < n < 2Z$, and we put
$$
\mathfrak{g}_1 := \max_{\ell, \ell' \sim F} (a_0^2 \ell \ell', w_1), \qquad \mathfrak{g}_2 := \max_{\ell, \ell' \sim F} (a_0^2 \ell \ell', w_2).
$$
Writing $u_\iota = w_1 u'$ and $v_\iota = w_2 v'$, the difference in \eqref{eq:PoulyCoef} is $w_2 h v' - w_1 h' u'$ and the level is $g_\iota w_1 w_2 u' v'$; this is the form in which auxiliary factors $w_1, w_2$ of the level occur in [\cite{Pouly9}, Theorem 3.1].

\begin{theorem}[Level-averaged large sieve for differences of products]\label{thm:PoulyLS}
With the above notation, for every $Y \geqslant 1$ we have
\begin{align}
\nonumber \sum_{\iota \in \mathcal{T}} \sum_{\phi \in \cB_{\mathrm{exc}}(q_\iota)} Y^{\vartheta_\phi} \left| \sum_n \mathfrak{c}_\iota(n) \varrho_\phi(n) \right|^2 \ll&\ x^{o(1)} \Lambda_0^{O(1)} \left( \sum_{\iota \in \mathcal{T}} \left(1 + \frac{Z}{q_\iota}\right) \|\mathfrak{c}_\iota\|^2 + \mathfrak{m}_{\mathcal{T}} \left( \frac{|a_0| F^2 Y Z}{g} \Omega + \frac{Z^2}{|a_0| g} \Omega' \right) \right) \\
& + x^{-10}, \label{eq:PoulyLS}
\end{align}
where
$$
\Omega := \min\left\{ \left(1 + \frac{L_1}{T_1}\right) \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right) \frac{1}{w_2},\ \left(1 + \frac{L_2}{T_2}\right) \left(\frac{L_2}{T_2} + \frac{\mathfrak{g}_2}{w_2}\right) \frac{1}{w_1} \right\}
$$
and
$$
\Omega' := \left(1 + \frac{L_1}{T_1}\right) \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right) \frac{1}{w_2 T_1} + \left(1 + \frac{L_2}{T_2}\right) \left(\frac{L_2}{T_2} + \frac{\mathfrak{g}_2}{w_2}\right) \frac{1}{w_1 T_2} + \frac{1}{w_1 w_2} \min\left(\frac{L_1}{T_1}, \frac{L_2}{T_2}\right)^2.
$$
Moreover, the terms with $\mathfrak{m}_{\mathcal{T}}$ may be omitted if $2 Y Z \leqslant g T_1 T_2$.
\end{theorem}
The first term on the right-hand side of \eqref{eq:PoulyLS} is the large sieve inequality of Deshouillers and Iwaniec at each level (Lemma~\ref{lem:PoulyDI} (i)). The term with $Y Z$ comes from the exceptional spectrum, through the non-degenerate solutions of a counting problem, and the term with $Z^2$, which does not depend on $Y$, comes from the degenerate solutions. Both of them are divided by the fixed factor $g$ of the levels; in the proof of Proposition~\ref{prop:PoulyTri} below this compensates exactly for the number of the variables which are kept outside the second application of Cauchy--Schwarz inequality.

\begin{remark}\label{rem:PoulyLS}
Consider the case $w_1 = w_2 = g = F = 1$, $|a_0| \ll 1$, $T_1 = T_2 = T$, $L_1 = L_2 = L$, $\mathcal{H}_\iota = \mathcal{H}_\iota' = (L, 2L]$, $\gamma_\iota = \gamma_\iota' = 0$ and $Z \asymp L T$, so that a positive proportion of the box of small frequencies contributes. Then $\|\mathfrak{c}_\iota\|^2 \asymp L^2 (1 + L/T)$, $Z/q_\iota \asymp L/T$, $\Omega \asymp (1 + L/T)^2$ and $\Omega' \ll (1 + L/T)^2/T + (L/T)^2$, and the number of levels is $\asymp T^2$. Hence the first term on the right-hand side of \eqref{eq:PoulyLS} is $\asymp T^2 L^2 (1 + L/T)^2$, the degenerate term is not larger, and \eqref{eq:PoulyLS} is as good as its first term as long as $Y \leqslant x^{-\varepsilon} T L$. Thus the admissible range of $Y$ grows with the length $L$ of the intervals. For comparison, Lemma~\ref{lem:PoulyArb} below, which is [\cite{Pouly9}, Theorem 3.1], allows arbitrary coefficients of the small frequencies, but for $w_1 = w_2 = 1$ and $|a_0| \asymp 1$ its bound \eqref{eq:PoulyArb}, with $H = L$, contains the term $a_0^2 H^2 T (w_1 w_2)^{-1/2}$, which is dominated by the term $T^2$ only for $L \ll T^{1/2}$; in this range it allows $Y \leqslant x^{-\varepsilon} T^3/L^3$. At an individual level one has the ranges of Pascadi [\cite{Pascadi}, Theorems 2 and 3] for exponential phases and for dispersion coefficients.
\end{remark}

\begin{remark}\label{rem:PoulyLS2}
The auxiliary factors $w_1, w_2$ and the shifts $n_\iota$ are not needed for Propositions~\ref{prop:PoulyBil} and \ref{prop:PoulyTri} below, where $w_1 = w_2 = 1$ and $n_\iota = 0$. They occur in Pouly's estimate for triple convolutions [\cite{Pouly9}, Theorem 1.2], which is reduced to [\cite{Pouly9}, Theorem 3.1] in [\cite{Pouly9}, Sections 7--11]. In this reduction the auxiliary moduli $e, e'$ of the dispersion method stay inside the second application of Cauchy--Schwarz inequality. The congruence conditions modulo $r e$ and $r e'$ are imposed on the variable $k$ of the Poisson summation, and they produce the additive twist $e(j \mu_0/(W D^{*}))$ of the dual variable $j$ [\cite{Pouly9}, (10.2)]; the coprime parts $A = e/(e, e')$ and $B = e'/(e, e')$ of the auxiliary moduli become factors of the levels, and the coefficients are supported on $a(A h v - B h' u)$. We shall use the notation in [\cite{Pouly9}, Sections 7--11] in the rest of this remark. In [\cite{Pouly9}, (3.2)] the factors $1 + U/(g A B T^2)$ and $1 + H/(T \max(A, B))$ multiply only the term $T^2$, and the factor $|a|^2 H^2$ multiplies the two other terms; this is Lemma~\ref{lem:PoulyArb} below. The factor $1 + H/(T \max(A, B))$ comes from the multiplicities of the map $(h, h') \mapsto A h v - B h' u$, which enter only through the norms of the coefficients, that is, through the regular spectrum and through the error terms of the Kuznetsov formula; in [\cite{Pouly9}, Sections 4--5] the coefficients are opened, and no such factor occurs there, see [\cite{Pouly9}, (3.4)]. In the proof of [\cite{Pouly9}, (11.5)], where [\cite{Pouly9}, (3.2)] is applied, this factor is at most $x^{o(1)} (1 + g H/L)$. We follow Pouly's argument in Section~\ref{subsec:PoulyTypeII3}, for the form of Pouly's estimate which is needed in Section~\ref{sec:improvedpart1} (Proposition~\ref{prop:PoulyTypeII3}). Theorem~\ref{thm:PoulyLS} also applies to the coefficients in [\cite{Pouly9}, (11.5)], with $w_1 = B$, $w_2 = A$, $g_\iota = s D^{*2} g$ and the shifts $n_\iota$ coming from the residue classes of $h$ and $h'$ modulo $D^{*}$; but for small $g$ the range of $Y_1$ which it allows without loss is smaller than that of Lemma~\ref{lem:PoulyArb}, and we do not use it for triple convolutions. Instead, in Section~\ref{subsec:PoulyTransfer} we use the device of [\cite{Pouly9}, (10.2)] for the auxiliary modulus in the dispersion method of \textit{Part 1}.
\end{remark}

\subsection{Proof of Theorem \ref{thm:PoulyLS}}\label{subsec:PoulyLSproof}
Let $\varepsilon_0 > 0$ be small; since $\varepsilon_0$ may be taken arbitrarily small, losses of the form $x^{O(\varepsilon_0)}$ are admissible in \eqref{eq:PoulyLS}. Put $\Lambda := \Lambda_0 + 2 x^{\varepsilon_0}$, so that $4 \leqslant \Lambda \leqslant 3 \Lambda_0 x^{\varepsilon_0}$, and $Z_\ell := Z/(|a_0| \ell)$ for $\ell \sim F$. When $\iota$ is fixed we write $u := u_\iota$ and $v := v_\iota$.

\textbf{Reduction to Fourier transforms.}
We apply Lemma~\ref{lem:PoulyExc} at the level $q_\iota$ to the coefficients $\mathfrak{c}_\iota(n)$, which are supported on $Z < n < 2Z$, and sum over $\iota$. This bounds the left-hand side of \eqref{eq:PoulyLS} by
$$
\ll \sum_{\iota \in \mathcal{T}} |\mathfrak{K}_\iota| + x^{o(1)} \sum_{\iota \in \mathcal{T}} \left(1 + \frac{Z}{q_\iota}\right) \|\mathfrak{c}_\iota\|^2, \qquad \mathfrak{K}_\iota := \sum_{c \equiv 0 (\operatorname{mod} q_\iota)} \frac{1}{c} \sum_{m, n} \mathfrak{c}_\iota(m) \ov{\mathfrak{c}_\iota(n)} S(m, n; c) \Phi_0\left(\frac{Y \sqrt{m n}}{c}\right).
$$
Since $\Phi_0$ is supported on $[1, 2]$, only the moduli $c \in (Y Z/2, 2 Y Z)$ occur in $\mathfrak{K}_\iota$. We write $c = C u v$. Then $c \equiv 0 \pmod{q_\iota}$ if and only if $g_\iota \mid C$, and since $T_1 T_2 < u v \leqslant 4 T_1 T_2$, we have
\begin{equation}\label{eq:PoulyCrange}
\frac{Y_0}{8} < C < 2 Y_0, \qquad g_\iota \mid C, \qquad Y_0 := \frac{Y Z}{T_1 T_2}.
\end{equation}
In particular, since $g \mid g_\iota$, we have $\mathfrak{K}_\iota = 0$ if $2 Y Z \leqslant g T_1 T_2$. This proves the last assertion of Theorem~\ref{thm:PoulyLS}.

Fix $\iota$ and $C$. Let $\psi_2$ be a fixed smooth function supported on $[1/2, 4]$ which is equal to $1$ on $[1, 2]$. For $m, n \in (Z, 2Z)$ we have $\Phi_0(Y \sqrt{m n}/c) = \Phi_\lambda(m/Z, n/Z)$, where
$$
\lambda := \frac{Y Z}{c} \in \left(\frac{1}{2}, 2\right), \qquad \Phi_\lambda(y_1, y_2) := \Phi_0\left(\lambda \sqrt{y_1 y_2}\right) \psi_2(y_1) \psi_2(y_2).
$$
The derivatives of $\Phi_\lambda$ are bounded uniformly in $\lambda$, so that its Fourier transform satisfies $\widehat{\Phi}_\lambda(\zeta_1, \zeta_2) \ll_{A'} (1 + |\zeta_1|)^{-A'} (1 + |\zeta_2|)^{-A'}$ for every $A' > 0$. Opening the Kloosterman sum and using Fourier inversion, we get
$$
\sum_{m, n} \mathfrak{c}_\iota(m) \ov{\mathfrak{c}_\iota(n)} S(m, n; c) \Phi_\lambda\left(\frac{m}{Z}, \frac{n}{Z}\right) = \iint_{\R^2} \widehat{\Phi}_\lambda(\zeta_1, \zeta_2) \sum_{\substack{y (\operatorname{mod} c) \\ (y, c) = 1}} \mathcal{F}_{\zeta_1}(y) \ov{\mathcal{F}_{- \zeta_2}(- \ov{y})} \dd \zeta_1 \dd \zeta_2,
$$
where
$$
\mathcal{F}_{\zeta}(y) := \sum_m \mathfrak{c}_\iota(m) e\left(\frac{\zeta m}{Z}\right) e\left(\frac{m y}{c}\right).
$$
Trivially $|\mathcal{F}_{\zeta}(y)| \leqslant F L_1 L_2$. Since all parameters are bounded by fixed powers of $x$, the part of the integral with $\max(|\zeta_1|, |\zeta_2|) > x^{\varepsilon_0}$ contributes $O(x^{-11})$ to $\sum_\iota |\mathfrak{K}_\iota|$ if $A'$ is large enough. Hence
\begin{equation}\label{eq:PoulyKred}
\sum_{\iota \in \mathcal{T}} |\mathfrak{K}_\iota| \ll x^{-11} + \sum_{\iota \in \mathcal{T}} \sum_{C} \frac{1}{c} \sup_{|\zeta_1|, |\zeta_2| \leqslant x^{\varepsilon_0}} \sum_{\substack{y (\operatorname{mod} c) \\ (y, c) = 1}} |\mathcal{F}_{\zeta_1}(y)| |\mathcal{F}_{- \zeta_2}(- \ov{y})|,
\end{equation}
where $C$ runs over the integers in \eqref{eq:PoulyCrange}, and $c = C u_\iota v_\iota$.

\textbf{Concentration of the Fourier transform.}
Fix $\iota$ and $C$, and put $c_1 := C u$ and $c_2 := C v$. Since $(u, v) = 1$, we have $(c_1, c_2) = C$ and $[c_1, c_2] = c$. Recall the notation $\mathcal{G}_L$ and $\mathcal{D}(L)$ from Lemma~\ref{lem:PoulyElem}.
\begin{lemma}\label{lem:PoulyStrip}
Let $\ell \sim F$, let $y$ be a unit modulo $c$, and let $z_1, z_2$ be integers with $z_1 \equiv a_0 \ell y \pmod{c_1}$ and $z_2 \equiv a_0 \ell y \pmod{c_2}$. Put $\mathcal{L}_\ell := \Lambda c/Z_\ell$ and
$$
\mathcal{W}_\ell(y) := \frac{Z_\ell}{c} \int_{- \mathcal{L}_\ell}^{\mathcal{L}_\ell} \mathcal{G}_{L_1}\left(\frac{z_1 + \omega}{c_1}\right) \mathcal{G}_{L_2}\left(\frac{z_2 + \omega}{c_2}\right) \dd \omega,
$$
which does not depend on the choice of $z_1, z_2$. Then for $|\zeta| \leqslant x^{\varepsilon_0}$ we have
$$
|\mathcal{F}_\zeta(y)| \leqslant 4 (1 + \Lambda_0)^2 \sum_{\ell \sim F} \mathcal{W}_\ell(y) + O(x^{-100}).
$$
\end{lemma}
\begin{proof}
By Fourier inversion we have $\psi(t') e((\zeta + \zeta_0) t') = \int \widehat{\psi}(t - \zeta - \zeta_0) e(t t') \dd t$, where $|\widehat{\psi}| \leqslant 1$ and $\widehat{\psi}(t) \ll_{A'} (1 + |t|)^{-A'}$. For $n = n_\iota + a_0 \ell (h v - h' u)$ we have, since $c/c_1 = v$ and $c/c_2 = u$,
$$
\frac{n y}{c} = \frac{n_\iota y}{c} + h \frac{a_0 \ell y}{c_1} - h' \frac{a_0 \ell y}{c_2}, \qquad \frac{t n}{Z} = \frac{t n_\iota}{Z} + h \frac{t a_0 \ell v}{Z} - h' \frac{t a_0 \ell u}{Z}.
$$
Hence
$$
\mathcal{F}_\zeta(y) = \upsilon_\iota \sum_{\ell \sim F} \chi_\iota(\ell) \int \widehat{\psi}(t - \zeta - \zeta_0) e\left(\frac{t n_\iota}{Z} + \frac{n_\iota y}{c}\right) \sum_{h \in \mathcal{H}_\iota} e\left(h (\gamma_\iota + \gamma_1)\right) \sum_{h' \in \mathcal{H}_\iota'} e\left(h' (\gamma_\iota' - \gamma_2)\right) \dd t,
$$
with $\gamma_1 := a_0 \ell y/c_1 + t a_0 \ell v/Z$ and $\gamma_2 := a_0 \ell y/c_2 + t a_0 \ell u/Z$. By Lemma~\ref{lem:PoulyElem} (i) and (ii), the two inner sums are at most $2 (1 + \Lambda_0) \mathcal{G}_{L_1}(\gamma_1)$ and $2 (1 + \Lambda_0) \mathcal{G}_{L_2}(\gamma_2)$ in absolute value, since $\mathcal{G}_{L}$ is even. The range $|t - \zeta - \zeta_0| > x^{\varepsilon_0}$ contributes $O(x^{-100})$. In the remaining range we have $|t| \leqslant \Lambda$, and we substitute $\omega = t a_0 \ell c/Z$. Then $t a_0 \ell v/Z = \omega/c_1$, $t a_0 \ell u/Z = \omega/c_2$, $|\dd t| = (Z_\ell/c) |\dd \omega|$ and $|\omega| \leqslant \mathcal{L}_\ell$. Since $\mathcal{G}_{L}$ is $1$-periodic, we have $\mathcal{G}_{L_1}(\gamma_1) = \mathcal{G}_{L_1}((z_1 + \omega)/c_1)$ and $\mathcal{G}_{L_2}(\gamma_2) = \mathcal{G}_{L_2}((z_2 + \omega)/c_2)$, and the lemma follows.
\end{proof}
Thus the Fourier transform of the coefficients is concentrated near the segment $\{(\omega/c_1, \omega/c_2) : |\omega| \leqslant \mathcal{L}_\ell\}$, and the factor $Z_\ell/c$ compensates for the length of the segment. A shift $n_\iota$ only produces a unimodular factor.

\begin{lemma}\label{lem:PoulyMajor}
For $\xi_1 \in \mathcal{D}(L_1)$ and $\xi_2 \in \mathcal{D}(L_2)$ let $\mathcal{R}_\ell(y; \xi_1, \xi_2)$ be the set of pairs of integers $(z_1, z_2)$ with $z_1 \equiv a_0 \ell y \pmod{c_1}$, $z_2 \equiv a_0 \ell y \pmod{c_2}$ and
$$
|z_1| \leqslant c_1 \xi_1 + \mathcal{L}_\ell, \qquad |z_2| \leqslant c_2 \xi_2 + \mathcal{L}_\ell, \qquad |z_1 - z_2| \leqslant c_1 \xi_1 + c_2 \xi_2.
$$
Then
$$
\mathcal{W}_\ell(y) \leqslant \sum_{\xi_1, \xi_2} \frac{8}{\xi_1 \xi_2} \cdot \frac{Z_\ell}{c} \cdot m_\ell(\xi_1, \xi_2) \cdot \# \mathcal{R}_\ell(y; \xi_1, \xi_2), \qquad m_\ell(\xi_1, \xi_2) := \min\left(\mathcal{L}_\ell, c_1 \xi_1, c_2 \xi_2\right).
$$
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:PoulyElem} (iii) and $\mathbbm{1}_{\|z/c_i\| \leqslant \xi} \leqslant \sum_{z' \equiv z (\operatorname{mod} c_i)} \mathbbm{1}_{|z'| \leqslant c_i \xi}$, the integrand in the definition of $\mathcal{W}_\ell(y)$ is at most
$$
\sum_{\xi_1, \xi_2} \frac{4}{\xi_1 \xi_2} \sum_{z_1', z_2'} \mathbbm{1}_{|z_1' + \omega| \leqslant c_1 \xi_1} \mathbbm{1}_{|z_2' + \omega| \leqslant c_2 \xi_2},
$$
where $z_i'$ runs over the integers congruent to $z_i$ modulo $c_i$. For fixed $(z_1', z_2')$, the set of $\omega \in [- \mathcal{L}_\ell, \mathcal{L}_\ell]$ satisfying both inequalities is an interval of length at most $2 m_\ell(\xi_1, \xi_2)$, which is empty unless $(z_1', z_2') \in \mathcal{R}_\ell(y; \xi_1, \xi_2)$.
\end{proof}

\textbf{Fibres and congruences.}
Fix $C$ and $\ell, \ell' \sim F$, and put $\varkappa := - a_0^2 \ell \ell' \neq 0$. We apply Lemmas~\ref{lem:PoulyStrip} and \ref{lem:PoulyMajor} to $\ell$ at $y$ and to $\ell'$ at $- \ov{y}$. With $\boldsymbol{\xi} = (\xi_1, \xi_2, \xi_3, \xi_4) \in \mathcal{D}(L_1) \times \mathcal{D}(L_2) \times \mathcal{D}(L_1) \times \mathcal{D}(L_2)$ we obtain
\begin{equation}\label{eq:PoulyWW}
\sum_{\substack{y (\operatorname{mod} c) \\ (y, c) = 1}} \mathcal{W}_\ell(y) \mathcal{W}_{\ell'}(- \ov{y}) \leqslant \sum_{\boldsymbol{\xi}} \frac{64}{\xi_1 \xi_2 \xi_3 \xi_4} \cdot \frac{Z_\ell Z_{\ell'}}{c^2} m_\ell(\xi_1, \xi_2) m_{\ell'}(\xi_3, \xi_4) \sum_{\mathbf{z} \in \Z^4} \mathfrak{n}_\iota(\mathbf{z}),
\end{equation}
where $\mathfrak{n}_\iota(\mathbf{z})$ denotes the number of units $y$ modulo $c$ such that $(z_1, z_2) \in \mathcal{R}_\ell(y; \xi_1, \xi_2)$ and $(z_3, z_4) \in \mathcal{R}_{\ell'}(- \ov{y}; \xi_3, \xi_4)$.
\begin{lemma}\label{lem:PoulyFibre}
(i). We have $\mathfrak{n}_\iota(\mathbf{z}) \leqslant |a_0| (\ell, \ell')$.

(ii). If $\mathfrak{n}_\iota(\mathbf{z}) \neq 0$, then $z_1 \equiv z_2 \pmod{C}$, $z_3 \equiv z_4 \pmod{C}$, $z_1 z_3 \equiv \varkappa \pmod{c_1}$ and $z_2 z_4 \equiv \varkappa \pmod{c_2}$. In particular $z_1 z_3 \equiv \varkappa \pmod{C w_1}$ and $z_2 z_4 \equiv \varkappa \pmod{C w_2}$.

(iii). If $z_1 z_3 \equiv \varkappa \pmod{C w_1}$, then $(z_1, w_1) \mid (\varkappa, w_1)$. If $z_2 z_4 \equiv \varkappa \pmod{C w_2}$, then $(z_2, w_2) \mid (\varkappa, w_2)$.
\end{lemma}
\begin{proof}
(i). The pair $(z_1, z_2)$ determines $a_0 \ell y$ modulo $[c_1, c_2] = c$, and $(z_3, z_4)$ determines $- a_0 \ell' \ov{y}$ modulo $c$. If $y_1, y_2$ are units with the same images, then $c/(a_0 \ell, c)$ divides $y_1 - y_2$, and $c/(a_0 \ell', c)$ divides $\ov{y_1} - \ov{y_2}$, hence also $y_1 - y_2$. Thus $y_2$ is determined by $y_1$ modulo $c/(a_0 \ell, a_0 \ell', c)$, and $(a_0 \ell, a_0 \ell', c) \leqslant |a_0| (\ell, \ell')$.

(ii). Both $z_1$ and $z_2$ are congruent to $a_0 \ell y$ modulo $C$, and $z_1 z_3 \equiv a_0 \ell y \cdot (- a_0 \ell' \ov{y}) = \varkappa \pmod{c_1}$; the other congruences are proved in the same way. Since $w_1 \mid u$ and $w_2 \mid v$, we have $C w_1 \mid c_1$ and $C w_2 \mid c_2$.

(iii). If a prime $p$ divides $z_1$ and $w_1$, then $p \mid C w_1$ and $p \mid z_1 z_3$, hence $p \mid \varkappa$. Since $w_1$ is square-free, we get $(z_1, w_1) \mid (\varkappa, w_1)$. The second statement is proved in the same way.
\end{proof}
Since $c \leqslant 4 C T_1 T_2$, we have $\mathcal{L}_\ell \leqslant \mathcal{L}_\ell^{+} := 4 \Lambda C T_1 T_2/Z_\ell$, $c_1 \leqslant 2 C T_1$ and $c_2 \leqslant 2 C T_2$. Hence, if $\mathfrak{n}_\iota(\mathbf{z}) \neq 0$, then
\begin{align}
\nonumber & |z_1| \leqslant X_1 := 2 C T_1 \xi_1 + \mathcal{L}_\ell^{+}, \qquad |z_2| \leqslant X_2 := 2 C T_2 \xi_2 + \mathcal{L}_\ell^{+}, \\
\nonumber & |z_3| \leqslant X_3 := 2 C T_1 \xi_3 + \mathcal{L}_{\ell'}^{+}, \qquad |z_4| \leqslant X_4 := 2 C T_2 \xi_4 + \mathcal{L}_{\ell'}^{+},
\end{align}
and $|z_1 - z_2| \leqslant X_{12} := 2C (T_1 \xi_1 + T_2 \xi_2)$, $|z_3 - z_4| \leqslant X_{34} := 2C (T_1 \xi_3 + T_2 \xi_4)$. We put
$$
\Pi_1 := \frac{2 \min(X_{12}, X_1)}{C}, \qquad \Pi_3 := \frac{2 \min(X_{34}, X_3)}{C}.
$$
Since $4 C T_1 T_2 \geqslant c > Y Z/2 \geqslant Z/2$ and $\Lambda \geqslant 4$, we have $4 \Lambda C T_1 T_2/Z \geqslant 2$. Hence $\mathcal{L}_\ell^{+} = (4 \Lambda C T_1 T_2/Z) |a_0| \ell \geqslant 2$, and similarly for $\ell'$, and
$$
X_2 X_4 \geqslant \mathcal{L}_\ell^{+} \mathcal{L}_{\ell'}^{+} = \left(\frac{4 \Lambda C T_1 T_2}{Z}\right)^2 a_0^2 \ell \ell' \geqslant |\varkappa|, \qquad X_1 X_3 \geqslant |\varkappa|.
$$

\textbf{Non-degenerate configurations.}
We call $\mathbf{z}$ \textit{degenerate} if $z_1 z_3 = \varkappa$ or $z_2 z_4 = \varkappa$.
\begin{lemma}\label{lem:PoulyCount}
Fix $C$, $\ell, \ell'$ and $\boldsymbol{\xi}$. The number of pairs $(\iota, \mathbf{z})$ with $\iota \in \mathcal{T}$, $\mathbf{z}$ non-degenerate and $\mathfrak{n}_\iota(\mathbf{z}) \neq 0$ is
$$
\leqslant x^{o(1)} \mathfrak{m}_{\mathcal{T}} \frac{X_2 X_4}{C w_2} (1 + \Pi_1) \left(1 + \frac{\mathfrak{g}_1 \Pi_3}{w_1}\right).
$$
\end{lemma}
\begin{proof}
Given $\mathbf{z}$, Lemma~\ref{lem:PoulyFibre} (ii) shows that $u_\iota$ divides $(z_1 z_3 - \varkappa)/C$ and that $v_\iota$ divides $(z_2 z_4 - \varkappa)/C$. These are non-zero integers of size $x^{O(1)}$, so that there are at most $x^{o(1)}$ pairs $(u_\iota, v_\iota)$, and at most $x^{o(1)} \mathfrak{m}_{\mathcal{T}}$ elements $\iota$. Thus the levels are replaced by divisors, and it remains to count the vectors $\mathbf{z}$.

Given $z_2$, the integer $z_1$ satisfies $z_1 \equiv z_2 \pmod{C}$ and lies in an interval of length $2 \min(X_{12}, X_1)$, so that there are at most $1 + \Pi_1$ choices of $z_1$. Given $z_1$ and $z_4$, we write $z_3 = z_4 + C j$, where $j$ lies in an interval of length $\Pi_3$. Since $z_1 \equiv z_2 \pmod{C}$ and $z_2 z_4 \equiv \varkappa \pmod{C}$, the number $(z_1 z_4 - \varkappa)/C$ is an integer, and $z_1 z_3 \equiv \varkappa \pmod{C w_1}$ is equivalent to $z_1 j \equiv - (z_1 z_4 - \varkappa)/C \pmod{w_1}$. If this congruence is solvable, then $(z_1, w_1) \mid (\varkappa, w_1)$ by Lemma~\ref{lem:PoulyFibre} (iii), and $j$ is determined modulo $w_1/(z_1, w_1) \geqslant w_1/\mathfrak{g}_1$. Hence there are at most $1 + \mathfrak{g}_1 \Pi_3/w_1$ choices of $z_3$. It remains to count the pairs $(z_2, z_4)$.

If $z_2 z_4 \neq 0$, then by Lemma~\ref{lem:PoulyFibre} (ii) we have $z_2 z_4 = \varkappa + C w_2 j'$ with an integer $j' \neq 0$ such that $\varkappa + C w_2 j' \neq 0$ and $|j'| \leqslant (X_2 X_4 + |\varkappa|)/(C w_2) \leqslant 2 X_2 X_4/(C w_2)$. Each such $j'$ gives at most $2 \tau(|\varkappa + C w_2 j'|) \leqslant x^{o(1)}$ pairs $(z_2, z_4)$, so that there are at most $x^{o(1)} X_2 X_4/(C w_2)$ such pairs.

Suppose that $z_2 = 0$. Then $c_2 = C v$ divides $a_0 \ell y$, hence $a_0 \ell$, so that $C \leqslant |a_0| \ell/v < |a_0| \ell/T_2$. On the other hand $C \geqslant c/(4 T_1 T_2) > Y Z/(8 T_1 T_2)$, so that $Y Z < 8 |a_0| \ell T_1$, and therefore
$$
X_2 \geqslant \mathcal{L}_\ell^{+} = \frac{4 \Lambda C T_1 T_2 |a_0| \ell}{Z} > \frac{\Lambda C T_2 Y}{2} \geqslant 2 C T_2 \geqslant 2 C w_2.
$$
Hence there are at most $2 X_4 + 1 \leqslant 3 X_4 \leqslant 2 X_2 X_4/(C w_2)$ choices of $z_4$. The case $z_4 = 0$ is treated in the same way, with $\ell'$ in place of $\ell$ and with the roles of $z_2$ and $z_4$ interchanged. Altogether there are at most $x^{o(1)} X_2 X_4/(C w_2)$ admissible pairs $(z_2, z_4)$, and the lemma follows. (Note that in all cases $z_2 z_4 - \varkappa \neq 0$, since $\mathbf{z}$ is non-degenerate.)
\end{proof}

\begin{lemma}\label{lem:PoulyWeights}
For $\xi_1 \in \mathcal{D}(L_1)$, $\xi_2 \in \mathcal{D}(L_2)$ and $\ell \sim F$ we have
$$
\frac{8}{\xi_1 \xi_2} \cdot \frac{Z_\ell}{C T_1 T_2} \cdot \min\left(\mathcal{L}_\ell^{+}, 2 C T_1 \xi_1, 2 C T_2 \xi_2\right) \cdot X_2 \cdot (1 + \Pi_1) \leqslant 32 \Lambda C T_1 T_2 \left(48 + \frac{6 L_1}{T_1}\right),
$$
and for $\xi_3 \in \mathcal{D}(L_1)$, $\xi_4 \in \mathcal{D}(L_2)$ and $\ell' \sim F$ we have
$$
\frac{8}{\xi_3 \xi_4} \cdot \frac{Z_{\ell'}}{C T_1 T_2} \cdot \min\left(\mathcal{L}_{\ell'}^{+}, 2 C T_1 \xi_3, 2 C T_2 \xi_4\right) \cdot \frac{X_4}{C} \cdot \left(1 + \frac{\mathfrak{g}_1 \Pi_3}{w_1}\right) \leqslant 32 \Lambda T_1 T_2 \left(\frac{6 L_1}{T_1} + \frac{48 \mathfrak{g}_1}{w_1}\right).
$$
\end{lemma}
\begin{proof}
Put $P_\ell := \mathcal{L}_\ell^{+}/C = 4 \Lambda T_1 T_2/Z_\ell$, $t_1 := T_1 \xi_1$ and $t_2 := T_2 \xi_2$. Then $Z_\ell/(T_1 T_2) = 4 \Lambda/P_\ell$, $1/(\xi_1 \xi_2) = T_1 T_2/(t_1 t_2)$, $X_2 = C (2 t_2 + P_\ell)$ and $\Pi_1 \leqslant 4 t_1 + 2 \min(2 t_2, P_\ell)$. Hence the first left-hand side is $32 \Lambda C T_1 T_2 (\Upsilon' + \Upsilon'')$, where
$$
\Upsilon' := \frac{\min(P_\ell, 2 t_1, 2 t_2) (2 t_2 + P_\ell)}{P_\ell t_1 t_2}, \qquad \Upsilon'' := \Upsilon' \Pi_1.
$$
If $t_2 \leqslant P_\ell$, then $2 t_2 + P_\ell \leqslant 3 P_\ell$ and $\Pi_1 \leqslant 4 (t_1 + t_2)$, so that
$$
\Upsilon'' \leqslant \frac{12 \min(2 t_1, 2 t_2) (t_1 + t_2)}{t_1 t_2} = \frac{24 (t_1 + t_2)}{\max(t_1, t_2)} \leqslant 48, \qquad \Upsilon' \leqslant \frac{3 \min(2 t_1, 2 t_2)}{t_1 t_2} \leqslant \frac{6}{t_1}.
$$
If $t_2 > P_\ell$, then $2 t_2 + P_\ell \leqslant 3 t_2$, $\min(P_\ell, 2 t_1, 2 t_2) \leqslant \min(P_\ell, 2 t_1)$ and $\Pi_1 \leqslant 4 t_1 + 2 P_\ell$, so that
$$
\Upsilon'' \leqslant \frac{3 \min(P_\ell, 2 t_1) (4 t_1 + 2 P_\ell)}{P_\ell t_1} \leqslant 24, \qquad \Upsilon' \leqslant \frac{3 \min(P_\ell, 2 t_1)}{P_\ell t_1} \leqslant \frac{3}{t_1}.
$$
Since $\xi_1 \geqslant 1/L_1$ by Lemma~\ref{lem:PoulyElem} (iii), we have $1/t_1 \leqslant L_1/T_1$, and the first inequality follows. The second one is proved in the same way, with $X_4/C = 2 T_2 \xi_4 + \mathcal{L}_{\ell'}^{+}/C$ in place of $X_2$, and with the factor $\mathfrak{g}_1/w_1 \leqslant 1$ attached to $\Pi_3$.
\end{proof}
We now insert Lemmas~\ref{lem:PoulyFibre} (i), \ref{lem:PoulyCount} and \ref{lem:PoulyWeights} into \eqref{eq:PoulyWW}, after summing over $\iota$. We use $1/c \leqslant 1/(C T_1 T_2)$ and $m_\ell(\xi_1, \xi_2) \leqslant \min(\mathcal{L}_\ell^{+}, 2 C T_1 \xi_1, 2 C T_2 \xi_2)$. The bound of Lemma~\ref{lem:PoulyCount} is a product of factors depending on $(\xi_1, \xi_2)$ and on $(\xi_3, \xi_4)$, so the sum over $\boldsymbol{\xi}$ factorizes, and by Lemma~\ref{lem:PoulyElem} (iii) it has $\ll x^{o(1)}$ terms. Hence the contribution of the non-degenerate vectors $\mathbf{z}$ to
$$
\sum_{\iota \in \mathcal{T}} \frac{1}{c} \sum_{\substack{y (\operatorname{mod} c) \\ (y, c) = 1}} \mathcal{W}_\ell(y) \mathcal{W}_{\ell'}(- \ov{y})
$$
is at most
\begin{equation}\label{eq:PoulyNondeg}
x^{o(1)} \frac{|a_0| (\ell, \ell') \mathfrak{m}_{\mathcal{T}}}{w_2 C T_1 T_2} \cdot \Lambda C T_1 T_2 \left(1 + \frac{L_1}{T_1}\right) \cdot \Lambda T_1 T_2 \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right) = x^{o(1)} \Lambda^2 |a_0| (\ell, \ell') \mathfrak{m}_{\mathcal{T}} \frac{T_1 T_2}{w_2} \left(1 + \frac{L_1}{T_1}\right) \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right).
\end{equation}

\textbf{Degenerate configurations.}
\begin{lemma}\label{lem:PoulyDeg}
Fix $C$, $\ell, \ell'$ and $\boldsymbol{\xi}$, and put $\Pi_{12} := 4 (T_1 \xi_1 + T_2 \xi_2)$ and $\Pi_{34} := 4 (T_1 \xi_3 + T_2 \xi_4)$. The number of pairs $(\iota, \mathbf{z})$ with $\mathfrak{n}_\iota(\mathbf{z}) \neq 0$ is at most

(i). $x^{o(1)} \mathfrak{m}_{\mathcal{T}} (2 T_2/w_2) (1 + \Pi_{12}) (1 + \mathfrak{g}_1 \Pi_{34}/w_1)$ if $z_2 z_4 = \varkappa \neq z_1 z_3$;

(ii). $x^{o(1)} \mathfrak{m}_{\mathcal{T}} (2 T_1/w_1) (1 + \Pi_{12}) (1 + \mathfrak{g}_2 \Pi_{34}/w_2)$ if $z_1 z_3 = \varkappa \neq z_2 z_4$;

(iii). $4 x^{o(1)} \mathfrak{m}_{\mathcal{T}} T_1 T_2/(w_1 w_2)$ if $z_1 z_3 = z_2 z_4 = \varkappa$.
\end{lemma}
\begin{proof}
(i). There are at most $2 \tau(|\varkappa|) \leqslant x^{o(1)}$ pairs $(z_2, z_4)$ with $z_2 z_4 = \varkappa$. As in the proof of Lemma~\ref{lem:PoulyCount}, there are at most $1 + 2 X_{12}/C = 1 + \Pi_{12}$ choices of $z_1$ given $z_2$, and at most $1 + \mathfrak{g}_1 \Pi_{34}/w_1$ choices of $z_3$ given $z_1$ and $z_4$. Then $u_\iota$ is one of the $x^{o(1)}$ divisors of the non-zero integer $(z_1 z_3 - \varkappa)/C$, while $v_\iota$ is one of the at most $T_2/w_2 + 1 \leqslant 2 T_2/w_2$ multiples of $w_2$ in $(T_2, 2 T_2]$. (ii) is proved in the same way: one first chooses $(z_1, z_3)$ with $z_1 z_3 = \varkappa$, then $z_2$ given $z_1$, and then $z_4$ given $z_2$ and $z_3$, using $z_2 z_4 \equiv \varkappa \pmod{C w_2}$ and Lemma~\ref{lem:PoulyFibre} (iii). (iii). There are $x^{o(1)}$ choices of $\mathbf{z}$, and at most $\mathfrak{m}_{\mathcal{T}} (T_1/w_1 + 1) (T_2/w_2 + 1) \leqslant 4 \mathfrak{m}_{\mathcal{T}} T_1 T_2/(w_1 w_2)$ elements $\iota$.
\end{proof}
For the weights we use $m_\ell(\xi_1, \xi_2) \leqslant \min(c_1 \xi_1, c_2 \xi_2) \leqslant 2 C \min(t_1, t_2)$ with $t_1 = T_1 \xi_1$ and $t_2 = T_2 \xi_2$. Then
$$
\frac{8}{\xi_1 \xi_2} m_\ell(\xi_1, \xi_2) (1 + \Pi_{12}) \leqslant 16 C T_1 T_2 \frac{\min(t_1, t_2) (1 + 4 t_1 + 4 t_2)}{t_1 t_2} \leqslant 16 C T_1 T_2 \left(\frac{1}{\max(t_1, t_2)} + 8\right),
$$
and $1/\max(t_1, t_2) \leqslant \min(L_1/T_1, L_2/T_2)$. In the same way, the factor depending on $(\xi_3, \xi_4)$ is at most
$$
16 C T_1 T_2 \left(\min\left(\frac{L_1}{T_1}, \frac{L_2}{T_2}\right) + \frac{8 \mathfrak{g}_1}{w_1}\right)
$$
in case (i), and the same with $\mathfrak{g}_2/w_2$ in place of $\mathfrak{g}_1/w_1$ in case (ii). Hence, by \eqref{eq:PoulyWW} and Lemma~\ref{lem:PoulyFibre} (i), the contribution of case (i) to $\sum_{\iota} c^{-1} \sum_y \mathcal{W}_\ell(y) \mathcal{W}_{\ell'}(- \ov{y})$ is
\begin{align}
\nonumber \leqslant&\ x^{o(1)} \frac{Z_\ell Z_{\ell'}}{(C T_1 T_2)^3} |a_0| (\ell, \ell') \mathfrak{m}_{\mathcal{T}} \frac{2 T_2}{w_2} (16 C T_1 T_2)^2 \left(\frac{L_1}{T_1} + 8\right) \left(\frac{L_1}{T_1} + \frac{8 \mathfrak{g}_1}{w_1}\right) \\
\nonumber \ll&\ x^{o(1)} \frac{|a_0| (\ell, \ell') Z_\ell Z_{\ell'} \mathfrak{m}_{\mathcal{T}}}{w_2 C T_1} \left(1 + \frac{L_1}{T_1}\right) \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right).
\end{align}
Case (ii) gives the same bound with $(T_1, L_1, \mathfrak{g}_1/w_1, w_2)$ replaced by $(T_2, L_2, \mathfrak{g}_2/w_2, w_1)$. For case (iii) we use
$$
\sum_{\xi_1, \xi_2} \frac{8}{\xi_1 \xi_2} \min(2 C T_1 \xi_1, 2 C T_2 \xi_2) = 16 C \sum_{\xi_1, \xi_2} \min\left(\frac{T_1}{\xi_2}, \frac{T_2}{\xi_1}\right) \leqslant x^{o(1)} C \min(T_1 L_2, T_2 L_1),
$$
so that its contribution is
$$
\ll x^{o(1)} \frac{Z_\ell Z_{\ell'}}{(C T_1 T_2)^3} |a_0| (\ell, \ell') \frac{\mathfrak{m}_{\mathcal{T}} T_1 T_2}{w_1 w_2} \left(C \min(T_1 L_2, T_2 L_1)\right)^2 = x^{o(1)} \frac{|a_0| (\ell, \ell') Z_\ell Z_{\ell'} \mathfrak{m}_{\mathcal{T}}}{w_1 w_2 C} \min\left(\frac{L_1}{T_1}, \frac{L_2}{T_2}\right)^2.
$$

\textbf{Conclusion.}
By \eqref{eq:PoulyKred} and Lemma~\ref{lem:PoulyStrip}, $\sum_\iota |\mathfrak{K}_\iota|$ is at most $O(x^{-11})$ plus $16 (1 + \Lambda_0)^4$ times the sum over $C$ and over $\ell, \ell' \sim F$ of the non-degenerate and degenerate contributions above. By \eqref{eq:PoulyCrange}, there are at most $4 Y_0/g$ values of $C$, all of them multiples of $g$ and larger than $Y_0/8$, so that $\sum_C 1/C \leqslant 32/g$. By Lemma~\ref{lem:PoulyElem} (iv), we have $\sum_{\ell, \ell' \sim F} (\ell, \ell') \ll x^{o(1)} F^2$ and $\sum_{\ell, \ell' \sim F} (\ell, \ell') Z_\ell Z_{\ell'} \ll x^{o(1)} Z^2/a_0^2$. Since $T_1 T_2 Y_0 = Y Z$ and $\Lambda \leqslant 3 \Lambda_0 x^{\varepsilon_0}$, we obtain
\begin{align}
\nonumber \sum_{\iota \in \mathcal{T}} |\mathfrak{K}_\iota| \ll&\ x^{o(1) + O(\varepsilon_0)} \Lambda_0^{O(1)} \mathfrak{m}_{\mathcal{T}} \left( \frac{|a_0| F^2 Y Z}{g} \left(1 + \frac{L_1}{T_1}\right) \left(\frac{L_1}{T_1} + \frac{\mathfrak{g}_1}{w_1}\right) \frac{1}{w_2} + \frac{Z^2}{|a_0| g} \Omega' \right) + x^{-10}.
\end{align}
Enumerating $(z_1, z_3)$ first in the proof of Lemma~\ref{lem:PoulyCount}, and using $z_2 z_4 \equiv \varkappa \pmod{C w_2}$ for the choice of $z_4$, gives the same bound with $(T_1, L_1, \mathfrak{g}_1/w_1, 1/w_2)$ replaced by $(T_2, L_2, \mathfrak{g}_2/w_2, 1/w_1)$ in the first term; in the cases $z_1 = 0$ and $z_3 = 0$ one uses that $c_1 = C u$ divides $a_0 \ell$ or $a_0 \ell'$ and that $T_1 \geqslant w_1$. Together with the reduction at the beginning of this subsection, this proves Theorem~\ref{thm:PoulyLS}. \qed

\subsection{Sums of Kloosterman fractions}\label{subsec:PoulyTransfer}
In this subsection we transfer level-averaged large sieve inequalities to the sums of Kloosterman fractions considered in Theorem~3.6 of \textit{Part 1} [\cite{LRBMultilinear1}, Theorem 3.6], that is, in [\cite{Lichtman3}, Theorem 1.8] and [\cite{DI82Kl}, Theorem 12]. In the dispersion method of \textit{Part 1}, these sums occur with a congruence condition $n_1 \equiv n_2 \pmod e$ for the two smooth variables $n_1, n_2$, where $e$ is the auxiliary modulus, and with frequencies divisible by $e$ (see [\cite{LRBMultilinear1}, (31) and (33)]). In \textit{Part 1} the congruence is split into the residue classes $n_1 \equiv n_2 \equiv u \pmod e$, and [\cite{LRBMultilinear1}, Theorem 3.6] is applied to each class with $\sq = e$; since the moduli of the Kloosterman sums then lie in residue classes modulo $e$, this leads to forms with nebentypus. Instead, we keep the congruence $n_1 \equiv n_2 \pmod e$ and impose it on the variable of the Poisson summation, as Pouly does with the auxiliary moduli in [\cite{Pouly9}, (10.2)]. After the Poisson summation, the auxiliary modulus disappears from the Kloosterman sums, and only an additive twist of the dual frequency remains, which is harmless for the large sieve averaged over the levels.

Let $\sC, \sD, \sN, \sR, \sS \geqslant 1$, let $w$ be a positive integer, and let $b_{n,r,s}$ be complex numbers supported on $1 \leqslant n \leqslant \sN$, $r \sim \sR$, $s \sim \sS$, $(r, s) = 1$ and $(r s, w) = 1$. Let $W$ be a smooth function supported on $(\sC, 2 \sC] \times (\sD, 2 \sD]$ with
$$
\frac{\partial^{i + j} W}{\partial c^{i} \partial d^{j}}(c, d) \ll_{i, j} \sC^{-i} \sD^{-j}
$$
for all $i, j \geqslant 0$. We consider
\begin{equation}\label{eq:PoulyDIsum}
\mathscr{B} := \sum_{r, s} \sum_n b_{n,r,s} \sum_{\substack{c, d \\ (r d, s c) = 1, \ (c d, w) = 1 \\ c \equiv d (\operatorname{mod} w)}} W(c, d) e\left(w n \frac{\ov{r d}}{s c}\right).
\end{equation}
For $w = 1$ this is the sum in [\cite{LRBMultilinear1}, Theorem 3.6] with $\sq = 1$. Fix a smooth function $\psi_1: \R \to [0, 1]$ supported on $[1, 2]$ such that $\sum_{j \in \Z} \psi_1(2^{-j/2} y) = 1$ for all $y > 0$; such a function is obtained from a smooth function supported on $[0, 1]$ which is positive on $(0, 1)$, by the change of variables $y \mapsto \log_2 y$ and a normalization. Let $\mathfrak{N}$ be the set of the numbers $2^{j/2}$ ($j \in \Z$) in $[1/2, \sN]$.

\noindent \textbf{Hypothesis (H).} There are a constant $C_0 \geqslant 0$ and numbers $\mathcal{A}(N') \geqslant 0$ and $\mathcal{Y}(N') \geqslant 1$ ($N' \in \mathfrak{N}$) such that for all $N' \in \mathfrak{N}$, all $X \geqslant 1$ and all $\zeta \in \R$ we have
\begin{equation}\label{eq:PoulyH}
\sum_{w_1 \mid w} \sum_{r, s} \sum_{\phi \in \cB_{\mathrm{exc}}(r s w_1)} X^{\vartheta_\phi} \left| \sum_n b_{n,r,s} \psi_1\left(\frac{n}{N'}\right) e\left(\frac{n \zeta}{N'}\right) \varrho_{\phi}(n) \right|^2 \ll x^{o(1)} (1 + |\zeta|)^{C_0} \mathcal{A}(N') \left(1 + \frac{X}{\mathcal{Y}(N')}\right).
\end{equation}

\begin{theorem}\label{thm:PoulyTransfer}
Let $\vartheta$ be admissible and let $\delta > 0$ be fixed. Suppose that $w \leqslant \sC$, that $w \sN \leqslant x^{-\delta} \sC \sD \sR \sS$ and that the coefficients $b_{n,r,s}$ satisfy Hypothesis (H). Then
\begin{align}
\nonumber \mathscr{B} \ll&\ x^{o(1)} \|b\|_2 \left( \left(\sD^2 \sN \sR\right)^{1/2} + \left(\sC \sS (\sN + \sR \sS) (\sC + \sD \sR)\right)^{1/2} \right) \\
& + x^{o(1)} \left(w \sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \max_{N' \in \mathfrak{N}} \mathcal{A}(N')^{1/2} \left(1 + \frac{\sC^2}{\sR N' \mathcal{Y}(N')}\right)^{\vartheta/2}, \label{eq:PoulyTransfer}
\end{align}
where $\|b\|_2 := (\sum_{n,r,s} |b_{n,r,s}|^2)^{1/2}$. The implied constants depend on $\delta$, $C_0$, $\psi_1$ and on the implied constants in the bounds for the derivatives of $W$.
\end{theorem}
\begin{remark}\label{rem:PoulyTransfer}
By [\cite{Pascadi}, Theorem A] (that is, by [\cite{DI82Kl}, Theorems 2 and 5]), arbitrary coefficients satisfy Hypothesis (H) with $C_0 = 0$, $\mathcal{A}(N') = \tau(w) (1 + N'/(\sR \sS)) \|b\|_2^2$ and $\mathcal{Y}(N') = \max(1, \sR \sS/N')$, since all levels $r s w_1$ are larger than $\sR \sS$. Then the last term in \eqref{eq:PoulyTransfer} is
$$
\ll x^{o(1)} w^{1/2} \|b\|_2 \left(\sC \sS (\sN + \sR \sS) (\sC + \sD \sR)\right)^{1/2} \left(1 + \frac{\sC^2}{\sR (\sN + \sR \sS)}\right)^{\vartheta/2},
$$
and if $w = 1$ and $\sC \leqslant \sD \sR$, this agrees, up to the term $x^{o(1)} \|b\|_2 (\sC \sS (\sN + \sR \sS) (\sC + \sD \sR))^{1/2}$ which already occurs in \eqref{eq:PoulyTransfer}, with the contribution of the exceptional part of $\sK^2$ in [\cite{LRBMultilinear1}, (17)] to the bound of [\cite{LRBMultilinear1}, Theorem 3.6] with $\sq = 1$. For general $w$, the sum \eqref{eq:PoulyDIsum} can also be bounded by applying [\cite{LRBMultilinear1}, Theorem 3.6] with $\sq = w$ to each of the $\varphi(w)$ classes $c \equiv d \equiv u \pmod w$, as in [\cite{LRBMultilinear1}, Section 6.4]; if $w \sN \leqslant \sR \sS$, the resulting bound contains the factor $\varphi(w) w^{2}$ in its regular part and the factor $\varphi(w) w^{3/2}$ in its exceptional part. In Theorem~\ref{thm:PoulyTransfer} these factors are replaced by $1$ and $w^{1/2}$. Moreover, Hypothesis (H) is only required on average over the levels, so that Theorem~\ref{thm:PoulyLS} can be used.
\end{remark}
\begin{proof}[Proof of Theorem~\ref{thm:PoulyTransfer}]
All implied constants may depend on $\delta$, $C_0$, $\psi_1$ and $W$. Let $\varepsilon_0 \in (0, \delta/4]$; since $\varepsilon_0$ may be taken arbitrarily small, losses of the form $x^{O(\varepsilon_0)}$ are admissible.

\textbf{Completion.}
Fix $r, s, n$ and $c$ with $(r, s c) = 1$ and $(c, w) = 1$. Since $(s, w) = 1$, the integers $d$ with $(d, s c) = 1$, $(d, w) = 1$ and $d \equiv c \pmod w$ lie in the residue classes $y$ modulo $s c w$ with $y \equiv c \pmod w$ and $(y, s c) = 1$, and by the Chinese remainder theorem these classes correspond to the units $y_1$ modulo $s c$, via $y \equiv y_1 \pmod{s c}$. If $\ov{w}$ is an inverse of $w$ modulo $s c$, and $\ov{s c}$ and $\ov{s}$ are inverses of $s c$ and $s$ modulo $w$, then $1/(s c w) \equiv \ov{w}/(s c) + \ov{s c}/w \pmod 1$, and hence
$$
\frac{m y}{s c w} \equiv \frac{m \ov{w} y_1}{s c} + \frac{m c \ov{s c}}{w} \equiv \frac{m \ov{w} y_1}{s c} + \frac{m \ov{s}}{w} \pmod 1
$$
for all integers $m$. Splitting $d$ into residue classes modulo $s c w$ and applying Poisson summation, we therefore obtain
$$
\sum_{\substack{d \\ (d, s c w) = 1 \\ d \equiv c (\operatorname{mod} w)}} W(c, d) e\left(w n \frac{\ov{r d}}{s c}\right) = \frac{1}{s c w} \sum_{m \in \Z} \widehat{W}\left(c, \frac{m}{s c w}\right) e\left(\frac{m \ov{s}}{w}\right) S(m \ov{r}, n; s c), \qquad \widehat{W}(c, t) := \int W(c, t') e(- t t') \dd t',
$$
since $\sum_{y_1} e((m \ov{w} y_1 + w n \ov{r} \ov{y_1})/(s c)) = S(m \ov{w}, w n \ov{r}; s c) = S(m, n \ov{r}; s c) = S(m \ov{r}, n; s c)$, the sum being over the units $y_1$ modulo $s c$. The condition $(r d, s c) = 1$ becomes $(r, c) = 1$ for the remaining variable $c$, since $(r, s) = 1$. Thus the auxiliary modulus $w$ remains only in the additive twist $e(m \ov{s}/w)$ of the dual frequency $m$.

The term $m = 0$ equals $(s c w)^{-1} \widehat{W}(c, 0) c_{s c}(n)$, where $c_{s c}(n)$ is a Ramanujan sum. Since $|c_{s c}(n)| \leqslant (n, s c) \leqslant (n, s) (n, c)$, $|\widehat{W}(c, 0)| \ll \sD$ and $\sum_{c \leqslant 2 \sC} (n, c) \leqslant 2 \sC \tau(n)$, the contribution of $m = 0$ to $\mathscr{B}$ is
$$
\ll x^{o(1)} \frac{\sD}{\sS w} \sum_{n, r, s} |b_{n,r,s}| (n, s) \leqslant x^{o(1)} \frac{\sD}{\sS} \|b\|_2 \left(\sum_{n \leqslant \sN} \sum_{r \sim \sR} \sum_{s \sim \sS} (n, s)^2 \right)^{1/2} \ll x^{o(1)} \|b\|_2 \left(\sD^2 \sN \sR\right)^{1/2},
$$
because $\sum_{n \leqslant \sN} (n, s)^2 \leqslant \sN \sum_{e \mid s} e \leqslant x^{o(1)} \sN \sS$.

For $m \neq 0$, integration by parts gives $\widehat{W}(c, t) \ll_{A'} \sD (1 + |t| \sD)^{-A'}$ for every $A' > 0$, so that the terms with $|m| > m_0 := 4 x^{\varepsilon_0} w \sS \sC/\sD$ contribute $O(x^{-10})$. We split the range $1 \leqslant |m| \leqslant m_0$ into $O(\log x)$ ranges $U < |m| \leqslant 2U$ with $U \leqslant m_0$, we separate the sign of $m$, and we insert $1 = \sum_{N' \in \mathfrak{N}} \psi_1(n/N')$ for $1 \leqslant n \leqslant \sN$. For each of these $O((\log x)^3)$ choices, the contribution to $\mathscr{B}$ is
$$
\frac{\sD}{w \sS \sC} \sum_{r, s} \sum_{U < \pm m \leqslant 2U} e\left(\frac{m \ov{s}}{w}\right) \sum_n b_{n,r,s} \psi_1\left(\frac{n}{N'}\right) \sum_{(c, r w) = 1} S(m \ov{r}, n; s c) \Phi_{r,s}\left(\frac{|m|}{U}, \frac{n}{N'}, \frac{c}{\sC}\right),
$$
where
$$
\Phi_{r,s}(y_1, y_2, y_3) := \frac{\sS}{s y_3} \sD^{-1} \widehat{W}\left(\sC y_3, \pm \frac{U y_1}{s w \sC y_3}\right) \psi_2(y_1) \psi_2(y_2),
$$
and $\psi_2$ is as in the proof of Theorem~\ref{thm:PoulyLS}. Since $U \leqslant m_0$, the derivatives of $\Phi_{r,s}$ are $\ll x^{O(\varepsilon_0)}$, uniformly in $r$ and $s$. Finally we remove the condition $(c, w) = 1$ by M\"obius inversion: we write $c = w_1 c'$ with $w_1 \mid w$, so that $S(m \ov{r}, n; s c) = S(m \ov{r}, n; s w_1 c')$ and $(c', r) = 1$, and we note that $(r, s w_1) = 1$, since $(r, s w) = 1$.

\textbf{Kuznetsov formula.}
For each triple $(w_1, r, s)$ we apply Lemma~\ref{lem:PoulyKuz} at the level $r s w_1$, with $s w_1$ in place of $s$, with $C_1 = \sC/w_1 \geqslant 1$, $Z_1 = U$, $Z_2 = N'$, $\mathfrak{a}_m = e(\pm m \ov{s}/w)$ for $U < m \leqslant 2U$, $\mathfrak{b}_n = b_{n,r,s} \psi_1(n/N')$, and with the function $(y_1, y_2, y_3) \mapsto \Phi_{r,s}(y_1, y_2, y_3)$ in place of $\Phi$, noting that $c/\sC = c'/C_1$; here $r \geqslant 2$, since $r > \sR \geqslant 1$. For $m < 0$ we use $S(m \ov{r}, n; s c) = S(|m| \ov{r}, - n; s c)$ and the sign $-$. The parameter $X_{r,s} := C_1 s w_1 \sqrt{r}/\sqrt{U N'} = \sC s \sqrt{r}/\sqrt{U N'}$ does not depend on $w_1$, it satisfies $X_0 \leqslant X_{r,s} \leqslant 3 X_0$, where $X_0 := \sC \sS \sqrt{\sR}/\sqrt{U N'}$, and
$$
X_0^2 \geqslant \frac{\sC^2 \sS^2 \sR \sD}{4 x^{\varepsilon_0} w \sS \sC \sN} = \frac{\sC \sD \sR \sS}{4 x^{\varepsilon_0} w \sN} \geqslant \frac{x^{\delta - \varepsilon_0}}{4},
$$
so that $X_{r,s} \geqslant 1$. We take $A_0$ large. By Lemma~\ref{lem:PoulyDI} (i), the exceptional terms are trivially $\ll x^{O(1)}$, so that the parts of the integral in Lemma~\ref{lem:PoulyKuz} with $|\zeta_1| > x^{\varepsilon_0}$ or $|\zeta_2| > x^{\varepsilon_0}$ are negligible. It remains to bound, for fixed $\zeta_1, \zeta_2$ with $|\zeta_1|, |\zeta_2| \leqslant x^{\varepsilon_0}$, the sums over $(w_1, r, s)$ of
$$
\mathcal{V}_{r,s,w_1} := \left(1 + \frac{U}{r s w_1}\right)^{1/2} \left(1 + \frac{N'}{r s w_1}\right)^{1/2} U^{1/2} \|b_{\cdot, r, s}\|, \qquad \mathcal{X}_{r,s,w_1} := \sum_{\phi \in \cB_{\mathrm{exc}}(r s w_1)} X_{r,s}^{\vartheta_\phi} \left|\mathcal{U}_{\phi}\left(\pm \frac{\ov{s}}{w}\right)\right| |\mathcal{U}_{\phi, r, s, w_1}'|,
$$
where $\|b_{\cdot, r, s}\|^2 := \sum_n |b_{n,r,s}|^2$, and, for $\beta \in \R$,
$$
\mathcal{U}_{\phi}(\beta) := \sum_{U < m \leqslant 2U} e\left(m \beta + \frac{m \zeta_1}{U}\right) \varrho_\phi(m), \qquad \mathcal{U}_{\phi, r, s, w_1}' := \sum_n b_{n,r,s} \psi_1\left(\frac{n}{N'}\right) e\left(\frac{n \zeta_2}{N'}\right) \varrho_{\phi, 1/(s w_1)}(\pm n).
$$
Note that $\mathcal{U}_{\phi}(\beta)$ depends on $(w_1, r, s)$ only through the level $r s w_1$, and on $\beta$ only modulo $1$.

\textbf{The regular spectrum.}
By Cauchy--Schwarz inequality, $\sum_{r, s} \|b_{\cdot, r, s}\| \leqslant (4 \sR \sS)^{1/2} \|b\|_2$, and hence
$$
\sum_{w_1 \mid w} \sum_{r, s} \mathcal{V}_{r,s,w_1} \ll x^{o(1)} \left(1 + \frac{\sN}{\sR \sS}\right)^{1/2} \left((\sR \sS + U) U\right)^{1/2} \|b\|_2.
$$

\textbf{The exceptional spectrum.}
Put $X_1 := \max(U, (\sR \sS)^2/U)$ and $X_2 := \mathcal{Y}(N')$. Since $\vartheta_\phi \leqslant \vartheta$, we have
$$
X_{r,s}^{\vartheta_\phi} \leqslant (X_1 X_2)^{\vartheta_\phi/2} \max\left(1, \frac{9 X_0^2}{X_1 X_2}\right)^{\vartheta/2},
$$
and Cauchy--Schwarz inequality over $(w_1, r, s, \phi)$ gives
\begin{align}
\nonumber \sum_{w_1, r, s} \mathcal{X}_{r,s,w_1} \leqslant&\ \max\left(1, \frac{9 X_0^2}{X_1 X_2}\right)^{\vartheta/2} \left(\sum_{w_1, r, s} \sum_{\phi \in \cB_{\mathrm{exc}}(r s w_1)} X_1^{\vartheta_\phi} \left|\mathcal{U}_{\phi}\left(\pm \frac{\ov{s}}{w}\right)\right|^2 \right)^{1/2} \\
\nonumber & \times \left(\sum_{w_1, r, s} \sum_{\phi \in \cB_{\mathrm{exc}}(r s w_1)} X_2^{\vartheta_\phi} |\mathcal{U}_{\phi, r, s, w_1}'|^2 \right)^{1/2}.
\end{align}
The twist $\pm \ov{s}/w$ depends on $s$, but it is congruent modulo $1$ to $b/w$ for some integer $b$, and so $|\mathcal{U}_{\phi}(\pm \ov{s}/w)|^2$ is one of the terms of the sum $\sum_{b (\operatorname{mod} w)} |\mathcal{U}_{\phi}(b/w)|^2$. Hence the first sum is at most
$$
\sum_{w_1 \mid w} \sum_{b (\operatorname{mod} w)} \sum_{r, s} \sum_{\phi \in \cB_{\mathrm{exc}}(r s w_1)} X_1^{\vartheta_\phi} \left|\mathcal{U}_{\phi}\left(\frac{b}{w}\right)\right|^2.
$$
For fixed $w_1$ and $b$, each level $q \in (\sR \sS w_1, 4 \sR \sS w_1]$ arises from at most $\tau(q)$ pairs $(r, s)$, and $X_1 \leqslant \max(U, (\sR \sS w_1)^2/U)$. Hence Lemma~\ref{lem:PoulyDI} (ii), applied with $\omega = b/w + \zeta_1/U$ to the two dyadic ranges $q \sim \sR \sS w_1$ and $q \sim 2 \sR \sS w_1$, bounds the first sum by
$$
\ll x^{o(1)} \sum_{w_1 \mid w} w (\sR \sS w_1 + U) U \ll x^{o(1)} w (\sR \sS w + U) U.
$$
By Lemma~\ref{lem:PoulyAL} and Hypothesis (H) with $X = X_2$, the second sum is $\ll x^{o(1) + C_0 \varepsilon_0} \mathcal{A}(N')$. If $U \leqslant \sR \sS$, then $X_0^2/X_1 = \sC^2/(\sR N')$, and if $U > \sR \sS$, then $X_0^2/X_1 = \sC^2 \sS^2 \sR/(U^2 N') < \sC^2/(\sR N')$. Hence
$$
\sum_{w_1, r, s} \mathcal{X}_{r,s,w_1} \ll x^{o(1) + O(\varepsilon_0)} \left(w (\sR \sS w + U) U \mathcal{A}(N')\right)^{1/2} \left(1 + \frac{\sC^2}{\sR N' \mathcal{Y}(N')}\right)^{\vartheta/2}.
$$

\textbf{Conclusion.}
By Lemma~\ref{lem:PoulyKuz}, the contribution of one choice of $(U, N', \pm)$ to $\mathscr{B}$ is
$$
\ll x^{o(1) + O(\varepsilon_0)} \frac{\sD}{w \sS \sC} \cdot \sC \sS \sqrt{\sR} \left(\sum_{w_1, r, s} \mathcal{V}_{r,s,w_1} + \sum_{w_1, r, s} \mathcal{X}_{r,s,w_1} \right).
$$
Since $U \leqslant m_0$, we have
$$
\sD^2 \sR (\sR \sS w + U) U \leqslant \sD^2 \sR (\sR \sS w m_0 + m_0^2) \leqslant 16 x^{2 \varepsilon_0} w^2 \left(\sC \sD \sR^2 \sS^2 + \sC^2 \sS^2 \sR\right) = 16 x^{2 \varepsilon_0} w^2 \sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR),
$$
and the same bound holds for $\sD^2 \sR (\sR \sS + U) U$. Hence the regular spectrum contributes
$$
\ll x^{o(1) + O(\varepsilon_0)} \frac{1}{w} \left(1 + \frac{\sN}{\sR \sS}\right)^{1/2} w \left(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \|b\|_2 = x^{o(1) + O(\varepsilon_0)} \left(\sC \sS (\sN + \sR \sS) (\sC + \sD \sR)\right)^{1/2} \|b\|_2,
$$
and the exceptional spectrum contributes
$$
\ll x^{o(1) + O(\varepsilon_0)} \frac{1}{w} \cdot w^{1/2} \cdot w \left(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \mathcal{A}(N')^{1/2} \left(1 + \frac{\sC^2}{\sR N' \mathcal{Y}(N')}\right)^{\vartheta/2}.
$$
Summing over the $O((\log x)^3)$ choices of $(U, N', \pm)$ and adding the contribution of the term $m = 0$, we obtain \eqref{eq:PoulyTransfer}.
\end{proof}

\subsection{A refined bilinear Type-II estimate near \texorpdfstring{$x^{1/2}$}{the square root of x}}\label{subsec:PoulyBil}
We now apply Theorems~\ref{thm:PoulyLS} and \ref{thm:PoulyTransfer} to the bilinear Type-II estimate proved in \textit{Part 1} [\cite{LRBMultilinear1}, Theorem 1.3]. Recall that [\cite{LRBMultilinear1}, Theorem 1.3] holds under the conditions
$$
Q x^{\varepsilon} \leqslant N \leqslant x^{1/2 + \varepsilon/100}, \qquad N^{1/2} Q^{1/2} R^{4} \leqslant x^{1 - \varepsilon}, \qquad N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} \leqslant x^{1 - \varepsilon},
$$
where the third condition comes from the exceptional spectrum.
\begin{proposition}[Refined bilinear Type-II estimate near $x^{1/2}$]\label{prop:PoulyBil}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $M, N, Q, R \geqslant 1$ satisfy $M N \asymp x$ and
\begin{align}
& Q x^{\varepsilon} \leqslant N \leqslant x^{1/2 + \varepsilon/100}, \label{eq:PoulyBil1} \\
& \max\left(N^{1/2} Q^{1/2} R^{4},\ N R^{3}\right) \max\left(1,\ \frac{N^3 M^2}{Q^3 R^{10}}\right)^{\vartheta/2} \leqslant x^{1 - \varepsilon}, \label{eq:PoulyBil2} \\
& N^{1/2 + \vartheta} Q R^{4 - 3 \vartheta} M^{-1/2} \leqslant x^{1 - \varepsilon}. \label{eq:PoulyBil3}
\end{align}
Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ (q r,a) = 1}} \lambda_q \nu_r \Delta(q r) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, if $\{1, \ldots, k\} = I \sqcup J$, the above conditions hold with $Q = Q_I$ and $R = Q_J$, and $\lambda_1, \ldots, \lambda_k$ are complex sequences with $|\lambda_i(n)| \leqslant \tau(n)^{B_0}$, then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \Delta(q_1 \cdots q_k) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{remark*}
The range \eqref{eq:PoulyBil1} is the range [\cite{LRBMultilinear1}, (13)] of [\cite{LRBMultilinear1}, Theorem 1.3]. In particular it contains the balanced case $N \asymp M$, which is needed in the applications of Harman's sieve in [\cite{LRBMultilinear1}, Sections 10 and 11], where the Type-II ranges have to cover $1/2 + \delta$. As in \textit{Part 1}, the diagonal terms in this range are controlled by the auxiliary modulus $e \sim E = x^{\varepsilon/10}$, and the congruence modulo $e$ in the off-diagonal terms is treated by Theorem~\ref{thm:PoulyTransfer} with $w = e$. If $Q^3 R^{10} \geqslant N^3 M^2$ and $Q R^2 \geqslant N$, then \eqref{eq:PoulyBil2} is the condition [\cite{LRBMultilinear1}, (14)], which is what the method of \textit{Part 1} gives under Selberg's eigenvalue conjecture. The condition \eqref{eq:PoulyBil3} comes from the pairs of moduli with a large common divisor; it is weaker than the condition [\cite{LRBMultilinear1}, (15)] by the factor $(Q/M)^{1/2}$. For example, for $\vartheta = 7/32$, $N = x^{0.45}$ and $Q = x^{0.4}$, the conditions of [\cite{LRBMultilinear1}, Theorem 1.3] allow $R \leqslant x^{0.14252}$, while Proposition~\ref{prop:PoulyBil} allows $R \leqslant x^{0.14375}$; for $N = x^{1/2}$ and $Q = x^{0.45}$, they allow $R \leqslant x^{0.12429}$ and $R \leqslant x^{0.13125}$, respectively. On the other hand, the condition [\cite{LRBMultilinear1}, (15)] is $N^{1/2} Q^{1/2} R^4 (N/R^3)^{\vartheta} \leqslant x^{1 - \varepsilon}$, and if $N M^2 > Q^3 R^4$, then the second factor in \eqref{eq:PoulyBil2} is larger than $(N/R^3)^{\vartheta}$. For example, for $N = x^{1/2}$ and $Q = x^{0.3}$, the conditions of [\cite{LRBMultilinear1}, Theorem 1.3] allow $R \leqslant x^{0.14672}$, while Proposition~\ref{prop:PoulyBil} allows only $R \leqslant x^{0.14623}$. Thus Proposition~\ref{prop:PoulyBil} complements [\cite{LRBMultilinear1}, Theorem 1.3].
\end{remark*}

\begin{proof}[Proof of Proposition~\ref{prop:PoulyBil}]
We follow the proof of [\cite{LRBMultilinear1}, Theorem 1.3] in [\cite{LRBMultilinear1}, Sections 4--7], with $E = x^{\varepsilon/10}$ as there, and we replace the treatment of the off-diagonal terms in [\cite{LRBMultilinear1}, Section 6.4] by Theorems~\ref{thm:PoulyLS} and \ref{thm:PoulyTransfer}. Since the coefficients $\lambda_q \nu_r$ are not supported on $(q, r) = 1$, we use [\cite{LRBMultilinear1}, Proposition 4.1] instead of Lemma~\ref{lem:dispersion}. We use the notation of [\cite{LRBMultilinear1}, Sections 4--7]; in particular $e \sim E$ is the square-free auxiliary modulus, $f$ is the variable of [\cite{LRBMultilinear1}, Section 6.1] with $1 \leqslant |f| \leqslant F = 2N/(Q D E)$, $H_2 = Q D R^2 (\log x)^5/M$, $D \leqslant y_0$, $\Psi = \Psi_1 + \Psi_2 + \Psi_3$ is the smooth partition of [\cite{LRBMultilinear1}, Section 6.4], and $\eta := \varepsilon/100$. The variable $f$ will play the role of the multiplier $\ell$ in Theorem~\ref{thm:PoulyLS}.

\textbf{Reductions.}
By \eqref{eq:PoulyBil1} and \eqref{eq:PoulyBil2}, the conditions [\cite{LRBMultilinear1}, (13)--(14)] of [\cite{LRBMultilinear1}, Theorem 1.3] hold. Hence the arguments of [\cite{LRBMultilinear1}, Section 7] apply without change: the case $R \leqslant x^{\varepsilon/2}$ follows from the Bombieri--Vinogradov theorem; the hypotheses of [\cite{LRBMultilinear1}, Proposition 4.1] hold; the condition [\cite{LRBMultilinear1}, (19)] of [\cite{LRBMultilinear1}, Lemma 5.1] holds; and the conditions [\cite{LRBMultilinear1}, (20)--(21)] of [\cite{LRBMultilinear1}, Proposition 6.1] hold. The conditions [\cite{LRBMultilinear1}, (22)--(23)] are used in \textit{Part 1} only at the end of [\cite{LRBMultilinear1}, Section 6.4], which we replace. As in [\cite{LRBMultilinear1}, Section 7], the proposition is applied with some $R' \leqslant R$ in place of $R$. The left-hand sides of \eqref{eq:PoulyBil2} and \eqref{eq:PoulyBil3} are non-decreasing in $R$, since the exponents $4$, $3$, $4 - 5 \vartheta$, $3 - 5 \vartheta$ and $4 - 3 \vartheta$ are positive; hence these conditions also hold with $R'$, and we write $R$ for $R'$ below. We may assume that $H_2 \geqslant 1$, since otherwise the sum over $h$ in $\cE_2$ is empty. The arguments of [\cite{LRBMultilinear1}, Sections 6.1--6.3] apply without change, and the diagonal terms satisfy [\cite{LRBMultilinear1}, (32)]. Since [\cite{LRBMultilinear1}, (30)] requires $\cZ \ll R^4 N^2/(D E x^{5 \eta/2 - o(1)})$, it suffices to show that the off-diagonal part $\cZ_{\neq}$ of [\cite{LRBMultilinear1}, (31)] satisfies
\begin{equation}\label{eq:PoulyBilZ}
\cZ_{\neq} \ll \frac{R^4 N^2}{D E x^{3 \eta - o(1)}},
\end{equation}
uniformly in the parameters $\tau, d, e, j$ of [\cite{LRBMultilinear1}, (29)]. We prove \eqref{eq:PoulyBilZ} for each of the $O(\log x)$ pairs $(R^{*}, S^{*})$, each sign $\Theta$ and each pair $(i, i')$ of [\cite{LRBMultilinear1}, Section 6.4]; recall that $R^2 \leqslant R^{*} \leqslant 2 R^2$, $R \leqslant S^{*} < 4 R^2$ and
$$
N^{*} = 32 |a| E F H_2 S^{*} = 64 |a| (\log x)^5 \frac{N}{M} R^2 S^{*}.
$$
By \eqref{eq:PoulyBil1} and $M N \asymp x$, we have $N/M \ll x^{\varepsilon/50}$ and $Q \leqslant N x^{-\varepsilon} \leqslant M$, so that
\begin{equation}\label{eq:PoulyBilNM}
\frac{N}{M E} \ll x^{-2 \varepsilon/25}, \qquad Q \leqslant M.
\end{equation}

\textbf{The off-diagonal terms as sums \eqref{eq:PoulyDIsum}.}
Fix $(R^{*}, S^{*})$, $\Theta$ and $(i, i')$. On the support of $b_{n,\rho,\sigma}$ we have $(\rho \sigma, e) = (\rho, \sigma) = 1$, and $n = |a e f k|$ is divisible by $e$. For $(n_1, e) = 1$, the condition $(e \rho n_2, \sigma n_1) = 1$ in [\cite{LRBMultilinear1}, (33)] is equivalent to $(\rho n_2, \sigma n_1) = 1$. Summing over the reduced residue classes $u$ modulo $e$ first, we see that the part of $\cZ_{\neq}$ under consideration equals
$$
\sum_{n, \rho, \sigma} b_{n,\rho,\sigma} \sum_{\substack{n_1, n_2 \\ (\rho n_2, \sigma n_1) = 1, \ (n_1 n_2, e) = 1 \\ n_1 \equiv n_2 (\operatorname{mod} e)}} \Psi_i\left(\frac{n_1}{N}\right) \Psi_{i'}\left(\frac{n_2}{N}\right) e\left(\Theta n \frac{\ov{\rho n_2}}{\sigma n_1}\right).
$$
If $\Theta = -1$ we pass to the complex conjugate. Writing $n = e n'$, we obtain a sum \eqref{eq:PoulyDIsum} with $w = e$, $(r, s) = (\rho, \sigma)$, $W(c, d) = \Psi_i(c/N) \Psi_{i'}(d/N)$, and with the coefficients $b'_{n',\rho,\sigma} := b_{e n',\rho,\sigma}$ if $\Theta = 1$ and $b'_{n',\rho,\sigma} := \ov{b_{e n',\rho,\sigma}}$ if $\Theta = -1$, and we take
$$
\sC = 0.99 c_i N, \qquad \sD = 0.99 c_{i'} N, \qquad \sN = \frac{N^{*}}{E} = 32 |a| F H_2 S^{*}, \qquad \sR = R^{*}, \qquad \sS = S^{*}.
$$
Since $e \leqslant 2E$, $R^{*} \geqslant R^2$ and $M N \asymp x$, we have $e \leqslant \sC$ and $e \sN \leqslant x^{-1/2} \sC \sD \sR \sS$, and by \eqref{eq:PoulyBilNM} we have $\sN \leqslant R^2 S^{*} \leqslant \sR \sS$. Thus $b'_{n',\rho,\sigma}$ is a sum over $f$ with $1 \leqslant |f| \leqslant F$ and over the pairs of triples $(h, r_1, r_2)$ and $(h', r_1', r_2')$ in [\cite{LRBMultilinear1}, (31)] with $r_1 r_1' = \rho$, $[r_2, r_2'] = \sigma$ and $a f k = \Theta n'$, of $\xi(h, r_1, r_2) \ov{\xi(h', r_1', r_2')}$ or of its complex conjugate.

\textbf{Common divisors.}
For two triples $(h, r_1, r_2)$ and $(h', r_1', r_2')$ occurring in [\cite{LRBMultilinear1}, (31)] we put
$$
\delta_1 := (r_1, r_1'), \qquad \delta_2 := (r_2, r_2'), \qquad u := \frac{r_1 r_2}{\delta_1 \delta_2}, \qquad v := \frac{r_1' r_2'}{\delta_1 \delta_2}.
$$
Since $(r_1, r_2)$ and $(r_1', r_2')$ belong to the same class of the partition of Lemma~\ref{lem:coprime}, we have $(r_1 r_1', r_2 r_2') = 1$ and $(r_1, r_2) = (r_1', r_2') = 1$. Hence $(u, v) = 1$,
$$
\rho \sigma = r_1 r_1' [r_2, r_2'] = \delta_1^2 \delta_2 u v \qquad \text{and} \qquad k = \frac{h r_1' r_2' - h' r_1 r_2}{(r_2, r_2')} = \delta_1 (h v - h' u),
$$
with $\rho, \sigma, k$ as in [\cite{LRBMultilinear1}, (31)]. Thus $b'_{n',\rho,\sigma}$ is a sum over such pairs of triples and over $f$, subject to $a f \delta_1 (h v - h' u) = \Theta n'$. By the definition of $\xi$ in [\cite{LRBMultilinear1}, Section 6.2], we have $\xi(h, r_1, r_2) = c_{r_1, r_2} e(- \gamma_{r_1, r_2} h)$ with $|c_{r_1, r_2}| \leqslant 1$ and
$$
0 < \gamma_{r_1, r_2} := \frac{\tau M}{d r_1 r_2} \leqslant \frac{5 M}{Q D R^2} = \frac{5 (\log x)^5}{H_2}.
$$
We put
$$
\Xi := \frac{M}{Q D (\log x)^6},
$$
so that $H_2/R^2 = 1/(\Xi \log x)$, and we split $b' = b^{\flat} + b^{\sharp}$, where $b^{\flat}$ is the contribution of the pairs of triples with $\delta_1 \delta_2 \leqslant \Xi$. Accordingly we write $\cZ_{\neq} = \cZ_{\neq}^{\flat} + \cZ_{\neq}^{\sharp}$, where $\cZ_{\neq}^{\flat}$ and $\cZ_{\neq}^{\sharp}$ are the sums \eqref{eq:PoulyDIsum} with the coefficients $b^{\flat}$ and $b^{\sharp}$.

\textbf{Large common divisors.}
In the computation of $\|b\|_2$ leading to [\cite{LRBMultilinear1}, (35)], the factor $1 + H_2 (r_1, r_1') (r_2, r_2')/R^2 = 1 + H_2 \delta_1 \delta_2/R^2$ is summed over the quadruples $(r_1, r_1', r_2, r_2')$. There are at most $16 R^4/(\delta_1 \delta_2)^2$ quadruples with given $\delta_1$ and $\delta_2$, and $\delta_1 \delta_2 \leqslant 4 R^2$, so that the restriction to $\delta_1 \delta_2 > \Xi$ gives
$$
\sum_{\delta_1 \delta_2 > \Xi} \frac{16 R^4}{(\delta_1 \delta_2)^2} \left(1 + \frac{H_2 \delta_1 \delta_2}{R^2}\right) \ll R^4 \left(\frac{\log x}{\Xi} + \frac{H_2 (\log x)^2}{R^2}\right) \ll \frac{R^4 \log x}{\Xi}.
$$
Hence $\|b^{\sharp}\|_2^2 \leqslant x^{o(1)} F H_2^2 R^4/\Xi$, which is the square of the bound in [\cite{LRBMultilinear1}, (35)] divided by $\Xi$. By Remark~\ref{rem:PoulyTransfer}, the coefficients $b^{\sharp}$ satisfy Hypothesis (H) with $w = e$, $C_0 = 0$, $\mathcal{A}(N') = \tau(e) (1 + N'/(\sR \sS)) \|b^{\sharp}\|_2^2$ and $\mathcal{Y}(N') = \max(1, \sR \sS/N')$, and since $\sN \leqslant \sR \sS$, we have $\mathcal{A}(N') \leqslant 2 \tau(e) \|b^{\sharp}\|_2^2$ and $N' \mathcal{Y}(N') = \sR \sS$ for $N' \in \mathfrak{N}$. Using $R^{*} \leqslant 2 R^2$, $S^{*} < 4 R^2$ and $\sN \leqslant \sR \sS$, we find
$$
\sD^2 \sN \sR + \sC \sS (\sN + \sR \sS) (\sC + \sD \sR) \ll N^2 R^8
$$
and
$$
\left(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \left(1 + \frac{\sC^2}{\sR^2 \sS}\right)^{\vartheta/2} \ll N R^2 S^{*} + N^{1 + \vartheta} R^{2 - 2 \vartheta} S^{* 1 - \vartheta/2} \ll N R^4 + N^{1 + \vartheta} R^{4 - 3 \vartheta}.
$$
Hence Theorem~\ref{thm:PoulyTransfer} (with $\delta = 1/2$) and $e \leqslant 2E$ give
$$
\cZ_{\neq}^{\sharp} \ll x^{o(1)} E^{1/2} \left(N R^4 + N^{1 + \vartheta} R^{4 - 3 \vartheta}\right) \|b^{\sharp}\|_2 \ll x^{o(1)} \frac{R^4 N^2}{D E} \cdot \frac{D^{3/2}}{M N} \cdot E \left(N^{1/2} Q^{1/2} R^4 + N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta}\right) \Xi^{-1/2},
$$
where we used $(F H_2^2 R^4)^{1/2} = (2 N Q D)^{1/2} R^4 (\log x)^5/(M E^{1/2})$. Since $\Xi^{-1/2} = (Q D)^{1/2} (\log x)^3 M^{-1/2}$, $Q \leqslant M$, $D \leqslant y_0$, $E = x^{\varepsilon/10}$ and $M N \asymp x$, the conditions \eqref{eq:PoulyBil2} and \eqref{eq:PoulyBil3} show that $\cZ_{\neq}^{\sharp} \ll R^4 N^2/(D E x^{3 \eta})$.

\textbf{Small common divisors: verification of Hypothesis (H).}
On the support of $b^{\flat}$ we have $\sigma = r_2 r_2'/\delta_2 \in (R^2/\delta_2, 4 R^2/\delta_2]$ and $\sigma \sim S^{*}$, so that $R^2/(2 S^{*}) < \delta_2 < 4 R^2/S^{*}$; in particular $S^{*} > R^2/(2 \Xi)$.
\begin{lemma}\label{lem:PoulyBilH}
The coefficients $b^{\flat}$ satisfy Hypothesis (H), with $w = e$, with an absolute constant $C_0$, and with
$$
\mathcal{A}(N') = R^2 S^{*} H_2 F + \frac{R^2 H_2 N'}{|a|} + \frac{N'^2}{|a| S^{*}}, \qquad \mathcal{Y}(N') = \max\left(1, \frac{\mathcal{A}(N')}{|a| F^2 N'}\right).
$$
\end{lemma}
\begin{proof}
We consider the case $\Theta = 1$; for $\Theta = -1$ one passes to the complex conjugates. In \eqref{eq:PoulyH} the levels are $\rho \sigma e_1$, where $e_1$ runs over the divisors of $e$; since there are at most $\tau(e) \leqslant x^{o(1)}$ of them, it suffices to consider one $e_1$. We split the sum over $f$ into $O(\log x)$ ranges $|f| \sim F_1$ with $F_1 \leqslant F$ and according to the sign of $f$, and the sum over $(h, h')$ according to the signs of $h$ and $h'$. Each pair $(\rho, \sigma)$ arises from at most $x^{o(1)}$ quadruples $(r_1, r_1', r_2, r_2')$, since $r_1 r_1' = \rho$ and $r_2, r_2'$ divide $\sigma$. By Cauchy--Schwarz inequality, the term of $e_1$ in the left-hand side of \eqref{eq:PoulyH} is therefore at most $x^{o(1)}$ times the sum of the left-hand sides of \eqref{eq:PoulyLS} with $Y = X$, over $\delta_1, \delta_2$ with $\delta_1 \delta_2 \leqslant \Xi$, over dyadic ranges $T_1, T_2$, over the ranges $F_1$ and over the signs of $f$, $h$ and $h'$. For each of these terms we choose the data of Theorem~\ref{thm:PoulyLS} as follows:
$w_1 = w_2 = 1$, and $\mathcal{T}$ is the set of the quadruples $(r_1, r_1', r_2, r_2')$ in [\cite{LRBMultilinear1}, (31)] with the given $\delta_1, \delta_2$ and with $u \sim T_1$, $v \sim T_2$, and $(u_\iota, v_\iota) = (u, v)$; then $\mathfrak{m}_{\mathcal{T}} \leqslant \tau(u) \tau(v) \leqslant x^{o(1)}$, since $r_1/\delta_1$ and $r_1'/\delta_1$ are divisors of $u$ and $v$ which determine the quadruple. Further, $g_\iota = g := e_1 \delta_1^2 \delta_2$ for all $\iota$, so that $q_\iota = e_1 \rho \sigma$; the integer $a_0 := \operatorname{sgn}(f) a \delta_1$; the multiplier $\ell = |f| \sim F_1$, with $\chi_\iota(\ell) := \mathbbm{1}_{\ell \leqslant F}$; the intervals $\mathcal{H}_\iota$ and $\mathcal{H}_\iota'$ are $[1, H_2]$ or $[-H_2, -1]$, so that $L_1 = L_2 = H_2$; $\upsilon_\iota := c_{r_1, r_2} \ov{c_{r_1', r_2'}}$, $\gamma_\iota := - \gamma_{r_1, r_2}$, $\gamma_\iota' := \gamma_{r_1', r_2'}$, $n_\iota := 0$ and $\Lambda_0 := \max(5 (\log x)^5, 1 + |\zeta|)$; finally $Z := N'$, $\psi := \psi_1$ and $\zeta_0 := \zeta$.

We have $T_i \geqslant R^2/(2 \delta_1 \delta_2) \geqslant R^2/(2 \Xi) = H_2 (\log x)/2 \geqslant H_2$. Hence $\mathfrak{g}_1 = \mathfrak{g}_2 = 1$, $\Omega \leqslant 4$ and
$$
\Omega' \leqslant \frac{4}{T_1} + \frac{4}{T_2} + \left(\frac{H_2}{T_1}\right)^2 \leqslant \frac{16 \delta_1 \delta_2}{R^2} + 4 \left(\frac{H_2 \delta_1 \delta_2}{R^2}\right)^2.
$$
We evaluate the terms of \eqref{eq:PoulyLS}. Since $q_\iota = e_1 \rho \sigma > R^{*} S^{*} \geqslant R^2 S^{*}$, we have $N' \leqslant \sN \leqslant q_\iota$, so that $1 + N'/q_\iota \leqslant 2$. Given $n$, there are at most $\tau(n)$ choices of $\ell \mid n$. For each of them the solutions $(h, h')$ of $a_0 \ell (h v - h' u) = n$ form a coset of the lattice generated by $(u, v)$, and since $u > T_1 \geqslant H_2$, at most one of them lies in the box $\mathcal{H}_\iota \times \mathcal{H}_\iota'$. Hence $\|\mathfrak{c}_\iota\|^2$ is at most $x^{o(1)}$ times the number of triples $(\ell, h, h')$ with $|a_0 \ell (h v - h' u)| \in (N', 2N')$. For fixed $\ell$ and $h'$ the variable $h$ lies in an interval of length at most $2 N'/(|a| \delta_1 \ell v)$, so that
$$
\|\mathfrak{c}_\iota\|^2 \leqslant x^{o(1)} H_2 \left(F + \frac{N'}{|a| \delta_1 T_2}\right) \leqslant x^{o(1)} H_2 \left(F + \frac{N' \delta_2}{|a| R^2}\right).
$$
There are at most $16 R^4/(\delta_1 \delta_2)^2$ quadruples with given $\delta_1$ and $\delta_2$. Summing over them, over $\delta_1$ and over $\delta_2 \asymp R^2/S^{*}$, we obtain
$$
\sum \sum_{\iota \in \mathcal{T}} \left(1 + \frac{N'}{q_\iota}\right) \|\mathfrak{c}_\iota\|^2 \leqslant x^{o(1)} \left(R^2 S^{*} H_2 F + \frac{R^2 H_2 N'}{|a|}\right).
$$
The exceptional terms of \eqref{eq:PoulyLS} contribute
$$
\sum_{\delta_1} \sum_{\delta_2 \asymp R^2/S^{*}} x^{o(1)} \frac{|a| \delta_1 F^2 X N'}{e_1 \delta_1^2 \delta_2} \cdot 4 \leqslant x^{o(1)} |a| F^2 X N',
$$
and the degenerate terms contribute
$$
\sum_{\delta_1} \sum_{\delta_2 \asymp R^2/S^{*}} x^{o(1)} \frac{N'^2}{|a| \delta_1 \cdot e_1 \delta_1^2 \delta_2} \left(\frac{16 \delta_1 \delta_2}{R^2} + \frac{4 H_2^2 \delta_1^2 \delta_2^2}{R^4}\right) \leqslant x^{o(1)} \left(\frac{N'^2}{|a| S^{*}} + \frac{N'^2 H_2^2}{|a| S^{*2}}\right).
$$
The last term equals $R^2 H_2 N'/|a|$ times $N' H_2/(R^2 S^{*2})$. Since $N' \leqslant \sN$ and $H_2/S^{*} < 2 \Xi H_2/R^2 = 2/\log x$, we have
$$
\frac{N' H_2}{R^2 S^{*2}} \leqslant \frac{64 |a| (\log x)^5 N H_2}{M E S^{*}} \ll |a| (\log x)^4 \frac{N}{M E} \leqslant 1
$$
by \eqref{eq:PoulyBilNM}. Altogether, the term of $e_1$ in the left-hand side of \eqref{eq:PoulyH} is $\ll x^{o(1)} \Lambda_0^{O(1)} (\mathcal{A}(N') + |a| F^2 X N')$, which is $\ll x^{o(1)} \Lambda_0^{O(1)} \mathcal{A}(N') (1 + X/\mathcal{Y}(N'))$ if $\mathcal{A}(N') \geqslant |a| F^2 N'$. Otherwise $\mathcal{Y}(N') = 1$, and we use $X^{\vartheta_\phi} \leqslant X$ and Lemma~\ref{lem:PoulyDI} (i), in place of Theorem~\ref{thm:PoulyLS}, for each of the above terms; this bounds the term of $e_1$ by $x^{o(1)} X$ times the first term computed above, and hence by $x^{o(1)} \mathcal{A}(N') (1 + X/\mathcal{Y}(N'))$. Since $\Lambda_0^{O(1)} \ll x^{o(1)} (1 + |\zeta|)^{O(1)}$, this proves the lemma.
\end{proof}

\textbf{Conclusion.}
By Lemma~\ref{lem:PoulyBilH}, Theorem~\ref{thm:PoulyTransfer} (with $\delta = 1/2$) applies to $\cZ_{\neq}^{\flat}$. We bound the two terms in \eqref{eq:PoulyTransfer}. For the first one, we use $\sD^2 \sN \sR + \sC \sS (\sN + \sR \sS) (\sC + \sD \sR) \ll N^2 R^8$, and $\|b^{\flat}\|_2 \leqslant x^{o(1)} (F H_2^2 R^4)^{1/2}$, which follows from the computation leading to [\cite{LRBMultilinear1}, (35)], since $|b^{\flat}_{n',\rho,\sigma}|$ is at most the number of the tuples counted there. Hence the contribution of this term to $\cZ_{\neq}^{\flat}$ is
$$
\ll x^{o(1)} N R^4 \left(F H_2^2 R^4\right)^{1/2} \ll x^{o(1)} \frac{R^4 N^2}{D E} \cdot \frac{D^{3/2}}{M N} \cdot E^{1/2} N^{1/2} Q^{1/2} R^4 \ll \frac{R^4 N^2}{D E x^{3 \eta}},
$$
because $N^{1/2} Q^{1/2} R^4 \leqslant x^{1 - \varepsilon}$ by \eqref{eq:PoulyBil2} and $E^{1/2} = x^{\varepsilon/20}$.

For the second term in \eqref{eq:PoulyTransfer}, note that $\mathcal{A}(N')$ is non-decreasing in $N'$, that
$$
\frac{\sC^2}{\sR N' \mathcal{Y}(N')} \leqslant \frac{\sC^2 |a| F^2}{\sR \mathcal{A}(N')},
$$
and that $\mathcal{A}^{1/2} (1 + c'/\mathcal{A})^{\vartheta/2} = \mathcal{A}^{(1 - \vartheta)/2} (\mathcal{A} + c')^{\vartheta/2}$ is non-decreasing in $\mathcal{A}$ for fixed $c' > 0$. Hence the maximum in \eqref{eq:PoulyTransfer} is attained, up to a factor $x^{o(1)}$, at $N' \asymp \sN$. Using $\sN = 32 |a| F H_2 S^{*}$ and $F = 2N/(Q D E)$, one checks that
$$
R^2 S^{*} H_2 F = \frac{1}{32 H_2} \cdot \frac{R^2 H_2 \sN}{|a|}, \qquad \frac{\sN^2}{|a| S^{*}} = 64 \lambda \cdot \frac{R^2 H_2 \sN}{|a|}, \qquad \lambda := \frac{|a| N}{Q D E R^2},
$$
so that $\mathcal{A}(2 \sN) \ll (R^2 H_2 \sN/|a|) (1 + \lambda)$. Moreover
$$
\frac{R^2 H_2 \sN}{|a|} = 32 \frac{S^{*}}{R^2} F H_2^2 R^4, \qquad \frac{\sC^2 |a| F^2}{\sR \cdot R^2 H_2 \sN/|a|} \ll \frac{a^2 N^2 F^2}{R^4 H_2 \sN} \ll \frac{|a| N^3 M^2}{Q^3 D^3 E R^8 S^{*}},
$$
and $(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR))^{1/2} \ll N R^2 S^{*}$. Hence, with $\Upsilon := |a| N^3 M^2/(Q^3 D^3 E R^{10})$ and $e \leqslant 2E$, the second term in \eqref{eq:PoulyTransfer} is
$$
\ll x^{o(1)} E^{1/2} N R^4 \left(\frac{S^{*}}{R^2}\right)^{3/2} \left(F H_2^2 R^4\right)^{1/2} (1 + \lambda)^{1/2} \left(1 + \Upsilon \frac{R^2}{S^{*}}\right)^{\vartheta/2} \ll x^{o(1)} E^{1/2} N R^4 \left(F H_2^2 R^4\right)^{1/2} (1 + \lambda)^{1/2} (1 + \Upsilon)^{\vartheta/2},
$$
where we used $S^{*} < 4 R^2$, $1 + \Upsilon R^2/S^{*} \leqslant (1 + \Upsilon) \max(1, R^2/S^{*})$ and $3/2 - \vartheta/2 > 0$. Its contribution to $\cZ_{\neq}^{\flat}$ is therefore
$$
\ll x^{o(1)} \frac{R^4 N^2}{D E} \cdot \frac{D^{3/2}}{M N} \cdot E N^{1/2} Q^{1/2} R^4 \left(1 + \frac{|a| N}{Q D E R^2}\right)^{1/2} \left(1 + \frac{|a| N^3 M^2}{Q^3 D^3 E R^{10}}\right)^{\vartheta/2}.
$$
Since $D, E \geqslant 1$ and
$$
N^{1/2} Q^{1/2} R^4 \left(1 + \frac{N}{Q R^2}\right)^{1/2} \leqslant 2 \max\left(N^{1/2} Q^{1/2} R^4,\ N R^3\right),
$$
this is $\ll R^4 N^2/(D E x^{3 \eta})$ by \eqref{eq:PoulyBil2} and $E = x^{\varepsilon/10}$. Together with the bound for $\cZ_{\neq}^{\sharp}$ this proves \eqref{eq:PoulyBilZ}, and the first statement of Proposition~\ref{prop:PoulyBil} follows.

For the second statement we put $\lambda(q) := \sum \prod_{i \in I} \lambda_i(q_i)$ and $\nu(r) := \sum \prod_{i \in J} \lambda_i(q_i)$, the sums being over the factorizations $q = \prod_{i \in I} q_i$ and $r = \prod_{i \in J} q_i$ with $q_i \sim Q_i$. These coefficients are bounded by $\tau(\cdot)^{k (B_0 + 1)}$. We split the ranges of $q$ and $r$ into $O(1)$ dyadic intervals $q \sim Q'$ and $r \sim R'$ with $Q_I \leqslant Q' \leqslant 2^k Q_I$ and $Q_J \leqslant R' \leqslant 2^k Q_J$. For each of them the conditions \eqref{eq:PoulyBil1}--\eqref{eq:PoulyBil3} hold with $(Q', R')$ in place of $(Q, R)$ up to constant factors, which are harmless in the proof of the first statement, and the second statement follows.
\end{proof}

\subsection{A refined trilinear Type-II estimate near \texorpdfstring{$x^{1/2}$}{the square root of x}}\label{subsec:PoulyTri}
Finally we refine the trilinear Type-II estimate proved in \textit{Part 1} [\cite{LRBMultilinear1}, Theorem 11.1], for the moduli $q r s$ with weights $\lambda_q c_{r,s}$. In its proof the factor $s$ is kept outside the second application of Cauchy--Schwarz inequality, either in the second copy only ($\kappa = 1$) or in both copies ($\kappa = 2$). Recall that the hypotheses of [\cite{LRBMultilinear1}, Theorem 11.1] are $M N \asymp x$, $N \ll M$, $E \ll x$ and
$$
Q E x^{\varepsilon} \leqslant N \leqslant x^{1/2 - \varepsilon/25} S^{-\kappa/2} E^{1/2},
$$
$$
E^{7/2} \left(1 + \frac{Q S^{\kappa} N}{x} \right)^{1/2} N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2} \leqslant x^{1 - \varepsilon}, \qquad E^{3} \left(1 + \frac{Q S^{\kappa} N}{x} \right)^{1/2} N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} S^{\omega_\kappa} \leqslant x^{1 - \varepsilon},
$$
where $\omega_1 = \frac{7}{2} - \frac{5}{2} \vartheta$ and $\omega_2 = 3 - \frac{3}{2} \vartheta$. Here $E \geqslant 1$ is the size of the auxiliary modulus; values $E > 1$ extend the range of $N$ beyond $x^{1/2} S^{-\kappa/2}$, and they are used in the proof of [\cite{LRBMultilinear1}, Theorem 11.3].
\begin{proposition}[Refined trilinear Type-II estimate near $x^{1/2}$]\label{prop:PoulyTri}
Let $\vartheta$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$ and $\kappa \in \{1, 2\}$. Let $M, N, Q, R, S, E \geqslant 1$ satisfy $M N \asymp x$, $N \ll M$ and
\begin{equation}\label{eq:PoulyTri1}
Q E x^{\varepsilon} \leqslant N \leqslant x^{1/2 - \varepsilon/25} S^{-\kappa/2} E^{1/2},
\end{equation}
and suppose that either
\begin{align}
& E \max\left(N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2},\ E^{-1/2} N R^3 S^{3 - \kappa/2}\right) \max\left(1,\ \frac{N^3 M^2}{E Q^3 R^{10} S^{11 - 2 \kappa}}\right)^{\vartheta/2} \leqslant x^{1 - \varepsilon}, \label{eq:PoulyTri2} \\
& E N^{1/2 + \vartheta} Q R^{4 - 3 \vartheta} S^{\omega_\kappa + \kappa/2} M^{-1/2} \leqslant x^{1 - \varepsilon}, \label{eq:PoulyTri3}
\end{align}
or
\begin{equation}\label{eq:PoulyTri4}
E N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2} \leqslant x^{1 - \varepsilon}, \qquad E N^{1/2 + \vartheta} Q^{1/2} R^{4 - 3 \vartheta} S^{\omega_\kappa} \leqslant x^{1 - \varepsilon},
\end{equation}
with $\omega_\kappa$ as above. Let $\alpha_n, \beta_m, \lambda_q, c_{r,s}$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n| \leqslant \tau(n)^{B_0}$ and $|c_{r,s}| \leqslant \tau(r s)^{B_0}$, and assume that $\alpha_n$ is supported on integers $n$ with $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta},
$$
\sum_{q \sim Q} \sum_{\substack{r \sim R \\ s \sim S \\ (q r s,a) = 1}} \lambda_q c_{r,s} \Delta(q r s) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
Moreover, if $\{1, \ldots, k\} = I_Q \sqcup I_R \sqcup I_S$, the above conditions hold with $Q = Q_{I_Q}$, $R = Q_{I_R}$ and $S = Q_{I_S}$, and $\lambda_1, \ldots, \lambda_k$ are complex sequences with $|\lambda_i(n)| \leqslant \tau(n)^{B_0}$, then
$$
\sum_{\substack{q_1, \ldots, q_k \\ q_i \sim Q_i \forall i \\ (q_1 \cdots q_k,a) = 1}} \lambda_1(q_1) \cdots \lambda_k(q_k) \Delta(q_1 \cdots q_k) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}
\begin{remark*}
The conditions \eqref{eq:PoulyTri1} and \eqref{eq:PoulyTri4} are the hypotheses of [\cite{LRBMultilinear1}, Theorem 11.1], except that the factors $E^{7/2}$ and $E^3$ in [\cite{LRBMultilinear1}, (71)--(72)] are replaced by $E$, and that the factors $(1 + Q S^{\kappa} N/x)^{1/2}$, which are $\ll 1$ under \eqref{eq:PoulyTri1} (see [\cite{LRBMultilinear1}, Section 11]), are omitted. This improvement comes from Theorem~\ref{thm:PoulyTransfer} and Remark~\ref{rem:PoulyTransfer}, that is, from the treatment of the congruence modulo the auxiliary modulus on the variable of the Poisson summation. For example, in the proof of [\cite{LRBMultilinear1}, Theorem 11.3], [\cite{LRBMultilinear1}, Theorem 11.1] is applied with $\kappa = 1$, $Q = Q_1 Q_3$, $R = 1$, $S = Q_2$ and $E = \max(1, N^2 Q_2 x^{2 \varepsilon' - 1})$; at the point $Q_1 = x^{2186/8845}$, $Q_2 = x^{2999/17690}$, $Q_3 = x^{2287/17690}$ given there, the upper end of the resulting range of $N$ is, in the limit $\varepsilon' \to 0$, equal to $x^{7371/17690} = x^{0.41667\ldots}$, while Proposition~\ref{prop:PoulyTri} gives $x^{3711/8845} = x^{0.41955\ldots}$.

The conditions \eqref{eq:PoulyTri2} and \eqref{eq:PoulyTri3} come from Theorem~\ref{thm:PoulyLS}. As before, \eqref{eq:PoulyTri3} comes from the pairs of moduli with a large common divisor; it is weaker than the second condition in \eqref{eq:PoulyTri4} by the factor $(Q S^{\kappa}/M)^{1/2}$, and \eqref{eq:PoulyTri2} coincides with the first condition in \eqref{eq:PoulyTri4} if $E Q^3 R^{10} S^{11 - 2\kappa} \geqslant N^3 M^2$ and $E Q R^2 S^2 \geqslant N$. For example, for $\vartheta = 7/32$, $\kappa = 2$, $E = 1$, $Q = x^{22/53}$, $R = x^{6/53}$ and $S = x^{2/53}$, the conditions of [\cite{LRBMultilinear1}, Theorem 11.1] hold only for $N < x^{531/1219} = x^{0.43560\ldots}$, while \eqref{eq:PoulyTri1}--\eqref{eq:PoulyTri3} hold for $x^{22/53 + \varepsilon} \leqslant N \leqslant x^{24/53 - 2 \varepsilon}$, where $24/53 = 0.45283\ldots$; at this point the condition coming from the regular spectrum is the binding one. The new feature of the proof, compared with Proposition~\ref{prop:PoulyBil}, concerns the parts $b_1, b_2$ of $s$ which are kept outside the second application of Cauchy--Schwarz inequality. In the off-diagonal terms they become fixed factors of the levels: the level is $e_1 b_1 b_2 \delta_1^2 \delta_2 \cdot u v$, where $e_1$ is a divisor of the auxiliary modulus, $\delta_1 \delta_2$ is a common divisor of the two copies of the moduli, and $u, v$ are the varying coprime parts. In Theorem~\ref{thm:PoulyLS} the exceptional and the degenerate terms are divided by the fixed factor of the levels, and this compensates exactly for the number of pairs $(b_1, b_2)$. Thus the variables which are kept outside cost nothing in the exceptional spectrum, while they enter the regular terms as in \textit{Part 1}.
\end{remark*}

\begin{proof}[Proof of Proposition~\ref{prop:PoulyTri}]
We follow the proof of [\cite{LRBMultilinear1}, Theorem 11.1], with the given $E$, and we replace the treatment of the off-diagonal terms in the proof of [\cite{LRBMultilinear1}, Proposition 11.2] by Theorem~\ref{thm:PoulyTransfer}, combined either with Remark~\ref{rem:PoulyTransfer} or with Theorem~\ref{thm:PoulyLS}. We use the notation of [\cite{LRBMultilinear1}, Section 11]. In particular $e \sim E$ is the square-free auxiliary modulus, $T \asymp R S$ is the size of $t = r s$, $(a_i, b_i)$ and $(A_i, B_i)$ are as in the proof of [\cite{LRBMultilinear1}, Proposition 11.2], so that $A_i B_i \asymp T$, $P = B_1 B_2 = S^{\kappa}$ and $A_1 A_2 \asymp T^2/P$, $F = 2N/(Q D E)$, $H_2' = Q D T^2 (\log x)^5/M$, and $\xi'$, the classes $\fB_j$, $\cZ'$, $\rho', \sigma', k'$, the pairs $(R^{**}, S^{**})$, the sign $\Theta'$, $N^{**}$ and $b'_{n,\rho',\sigma'}$ are as there. Recall that $R^{**} \asymp A_1^2 B_1$, $A_2 B_2/2 \leqslant S^{**} \leqslant 8 A_2^2 B_2$ and
$$
N^{**} = c_a \frac{E F H_2' A_1 S^{**}}{A_2 B_2} \asymp (\log x)^5 \frac{N}{M} R^{**} S^{**}.
$$
As before, $D \leqslant y_0$ and $\eta := \varepsilon/100$, and we may assume that $H_2' \geqslant 1$.

\textbf{Reductions.}
We first check what is used of the hypotheses of [\cite{LRBMultilinear1}, Theorem 11.1] elsewhere in its proof. Both \eqref{eq:PoulyTri2} and \eqref{eq:PoulyTri4} contain the condition
\begin{equation}\label{eq:PoulyTri5}
E N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2} \leqslant x^{1 - \varepsilon}.
\end{equation}
By \eqref{eq:PoulyTri1}, $N \ll M$ and $M N \asymp x$, we have $N \ll x^{1/2}$, $M \gg x^{1/2}$,
\begin{equation}\label{eq:PoulyTriNM}
\frac{N}{M} \ll \frac{N^2}{x} \leqslant x^{-2\varepsilon/25} S^{-\kappa} E, \qquad Q \leqslant \frac{N}{E x^{\varepsilon}} \leqslant M, \qquad \frac{Q P}{M} \ll \frac{Q S^{\kappa} N}{x} \leqslant \frac{N}{E x^{\varepsilon}} \cdot \frac{x^{-2\varepsilon/25} E}{N} \leqslant x^{-\varepsilon}.
\end{equation}
By \eqref{eq:PoulyTri5} we have $R \leqslant x^{1/4}$, and since $Q, R \geqslant 1$, $\kappa \leqslant 2$ and $E \geqslant 1$, also $N^{1/2} (R S)^3 \leqslant x^{1 - \varepsilon}$, that is $R S \leqslant x^{(1 - \varepsilon)/3} N^{-1/6}$; hence $R S N^{3/2} \leqslant x^{(1 - \varepsilon)/3} N^{4/3} \ll x^{1 - \varepsilon/3}$. Moreover, since $Q E \leqslant N$, \eqref{eq:PoulyTri5} gives $Q R S \leqslant Q R^4 S^{4 - \kappa/2} \leqslant x^{1 - \varepsilon} E^{-3/2} \leqslant x^{1 - \varepsilon}$. Hence, as in the proof of [\cite{LRBMultilinear1}, Theorem 11.1]: if $R S \leqslant x^{\varepsilon/2}$, all moduli are at most $8 Q R S \leqslant 8 N x^{-\varepsilon/2} \leqslant x^{1/2 - \varepsilon/3}$, and the claim follows from the Bombieri--Vinogradov theorem; the hypotheses of [\cite{LRBMultilinear1}, Proposition 4.1] hold since $N \geqslant Q E x^{\varepsilon} > Q D E (\log x)^{C}$ and $M \gg x^{1/2}$; the bound for $\mathscr{E}_1$ holds since $D T N^{3/2} \ll R S N^{3/2} \ll x^{1 - \varepsilon/3}$ and $Q D T \ll Q R S \leqslant x^{1 - \varepsilon}$; and the conditions [\cite{LRBMultilinear1}, (73)--(74)], namely $Q \leqslant M$, $D \leqslant y_0$, $Q D E \leqslant N$ and $N D S^{\kappa} \leqslant x^{-3\eta} M E$, follow from \eqref{eq:PoulyTri1}, \eqref{eq:PoulyTriNM} and $D \leqslant y_0$. The conditions [\cite{LRBMultilinear1}, (75)--(76)] are used only at the end of the treatment of the off-diagonal terms, which we replace.

As in the proof of [\cite{LRBMultilinear1}, Theorem 11.1], [\cite{LRBMultilinear1}, Proposition 11.2] is applied with some $R' \ll R$ and $S' \ll S$ in place of $R$ and $S$. The right-hand side of \eqref{eq:PoulyTri1} is non-increasing in $S$, and the left-hand sides of \eqref{eq:PoulyTri2}--\eqref{eq:PoulyTri4} are non-decreasing in $R$ and $S$. For \eqref{eq:PoulyTri2} this holds because it is the maximum of four monomials, in which the exponents of $R$ are $4$, $3$, $4 - 5 \vartheta$, $3 - 5 \vartheta$, and those of $S$ are $4 - \frac{\kappa}{2}$, $3 - \frac{\kappa}{2}$, $4 - \frac{\kappa}{2} - \frac{(11 - 2\kappa) \vartheta}{2}$, $3 - \frac{\kappa}{2} - \frac{(11 - 2\kappa) \vartheta}{2}$; since $0 \leqslant \vartheta \leqslant 1/2$, all of them are at least $1/4$. For \eqref{eq:PoulyTri3} and \eqref{eq:PoulyTri4} the exponents $4$, $4 - 3 \vartheta$, $4 - \frac{\kappa}{2}$, $\omega_\kappa$ and $\omega_\kappa + \frac{\kappa}{2}$ are positive. Hence \eqref{eq:PoulyTri1}--\eqref{eq:PoulyTri4} hold with $(R', S')$ in place of $(R, S)$, up to constant factors which are harmless, and we write $(R, S)$ for $(R', S')$ below. The diagonal terms satisfy [\cite{LRBMultilinear1}, (84)], since its proof uses only [\cite{LRBMultilinear1}, (74)]. Since [\cite{LRBMultilinear1}, (82)] requires $\cZ' \ll T^4 N^2/(D E P x^{5 \eta/2 - o(1)})$, it suffices to show that the off-diagonal part $\cZ'_{\neq}$ of [\cite{LRBMultilinear1}, (83)] satisfies
\begin{equation}\label{eq:PoulyTriZ}
\cZ'_{\neq} \ll \frac{T^4 N^2}{D E P x^{3 \eta - o(1)}}.
\end{equation}
We prove \eqref{eq:PoulyTriZ} for each of the $O(\log x)$ pairs $(R^{**}, S^{**})$, each sign $\Theta'$ and each pair $(i, i')$ of [\cite{LRBMultilinear1}, Section 11].

\textbf{The off-diagonal terms as sums \eqref{eq:PoulyDIsum}.}
Fix $(R^{**}, S^{**})$, $\Theta'$ and $(i, i')$. On the support of $b'_{n,\rho',\sigma'}$ we have $(\rho' \sigma', e) = (\rho', \sigma') = 1$, since $(a_1 a_2 a_1' a_2', a e) = 1$ and $(b_1 b_2, a e) = 1$, and $n = |a e f k'|$ is divisible by $e$. Exactly as in the proof of Proposition~\ref{prop:PoulyBil}, summing over the reduced residue classes $u$ modulo $e$ in [\cite{LRBMultilinear1}, (85)] first, and passing to the complex conjugate if $\Theta' = -1$, we see that the part of $\cZ'_{\neq}$ under consideration is a sum \eqref{eq:PoulyDIsum} with $w = e$, $(r, s) = (\rho', \sigma')$ and $W(c, d) = \Psi_i(c/N) \Psi_{i'}(d/N)$, with the coefficients $b''_{n',\rho',\sigma'} := b'_{e n',\rho',\sigma'}$ if $\Theta' = 1$ and $b''_{n',\rho',\sigma'} := \ov{b'_{e n',\rho',\sigma'}}$ if $\Theta' = -1$, and with
$$
\sC = 0.99 c_i N, \qquad \sD = 0.99 c_{i'} N, \qquad \sN = \frac{N^{**}}{E} = c_a \frac{F H_2' A_1 S^{**}}{A_2 B_2}, \qquad \sR = R^{**}, \qquad \sS = S^{**}.
$$
Since $e \leqslant 2E \leqslant 2 N x^{-\varepsilon}$, $N^{**} \asymp (\log x)^5 R^{**} S^{**} N/M$ and $M N \asymp x$, we have $e \leqslant \sC$ and $e \sN \leqslant x^{-1/2} \sC \sD \sR \sS$, and by \eqref{eq:PoulyTriNM} we have $\sN \ll (\log x)^5 x^{-2\varepsilon/25} R^{**} S^{**} \leqslant \sR \sS$.

\textbf{The case of \eqref{eq:PoulyTri4}.}
Suppose that \eqref{eq:PoulyTri4} holds. By Remark~\ref{rem:PoulyTransfer}, the coefficients $b''$ satisfy Hypothesis (H) with $w = e$, $C_0 = 0$, $\mathcal{A}(N') = \tau(e) (1 + N'/(\sR \sS)) \|b''\|_2^2$ and $\mathcal{Y}(N') = \max(1, \sR \sS/N')$, and since $\sN \leqslant \sR \sS$, Theorem~\ref{thm:PoulyTransfer} (with $\delta = 1/2$) and $e \leqslant 2E$ give
$$
\cZ'_{\neq} \ll x^{o(1)} \|b''\|_2 \left(\left(\sD^2 \sN \sR + \sC \sS \cdot \sR \sS (\sC + \sD \sR)\right)^{1/2} + E^{1/2} \left(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \left(1 + \frac{\sC^2}{\sR^2 \sS}\right)^{\vartheta/2}\right).
$$
Using $R^{**} \ll A_1^2 B_1 \asymp T^2/B_1$ and $S^{**} \ll A_2^2 B_2 \asymp T^2/B_2$, we find $\sD^2 \sN \sR + \sC \sS \cdot \sR \sS (\sC + \sD \sR) \ll N^2 T^8/P^2$ and
$$
\left(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR)\right)^{1/2} \left(1 + \frac{\sC^2}{\sR^2 \sS}\right)^{\vartheta/2} \ll N R^{**} S^{**} + N^{1 + \vartheta} R^{** 1 - \vartheta} S^{** 1 - \vartheta/2} \ll N T^4 P^{-1} + N^{1 + \vartheta} T^{4 - 3 \vartheta} B_1^{\vartheta - 1} B_2^{\vartheta/2 - 1},
$$
which are the terms of [\cite{LRBMultilinear1}, (86)] without the factor $E^{1/2}$. Since $\|b''\|_2 \leqslant \|b'\|_2$, [\cite{LRBMultilinear1}, (87)] gives
\begin{align}
\nonumber \cZ'_{\neq} \ll&\ x^{o(1)} E^{1/2} \left(N T^4 P^{-1} + N^{1 + \vartheta} T^{4 - 3 \vartheta} B_1^{\vartheta - 1} B_2^{\vartheta/2 - 1}\right) \frac{(N Q D)^{1/2} T^4}{P^{1/2} M E^{1/2}} \left(1 + \frac{Q P}{M}\right)^{1/2} \\
\nonumber =&\ x^{o(1)} \frac{T^4 N^2}{D E P} \cdot \frac{D^{3/2} (1 + Q P/M)^{1/2}}{M N} \cdot E \left(N^{1/2} Q^{1/2} T^4 P^{-1/2} + N^{1/2 + \vartheta} Q^{1/2} T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2}\right).
\end{align}
As in \textit{Part 1}, $T^4 P^{-1/2} \asymp R^4 S^{4 - \kappa/2}$ and $T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2} \asymp R^{4 - 3 \vartheta} S^{\omega_\kappa}$. Hence \eqref{eq:PoulyTriZ} follows from \eqref{eq:PoulyTri4}, \eqref{eq:PoulyTriNM}, $D \leqslant y_0$ and $M N \asymp x$.

\textbf{The case of \eqref{eq:PoulyTri2}--\eqref{eq:PoulyTri3}: common divisors.}
Suppose now that \eqref{eq:PoulyTri2} and \eqref{eq:PoulyTri3} hold. For two triples $(h, a_1, a_2)$ and $(h', a_1', a_2')$ occurring in [\cite{LRBMultilinear1}, (83)] we put
$$
\delta_1 := (a_1, a_1'), \qquad \delta_2 := (a_2, a_2'), \qquad u := \frac{a_1 a_2}{\delta_1 \delta_2}, \qquad v := \frac{a_1' a_2'}{\delta_1 \delta_2}.
$$
Since $(a_1, a_2)$ and $(a_1', a_2')$ belong to the same class $\fB_j$, we have $(a_1 a_1', a_2 a_2') = 1$ and $(a_1, a_2) = (a_1', a_2') = 1$. Hence $(u, v) = 1$,
$$
\rho' \sigma' = b_1 a_1 a_1' \cdot b_2 [a_2, a_2'] = b_1 b_2 \delta_1^2 \delta_2 u v \qquad \text{and} \qquad k' = \frac{h a_1' a_2' - h' a_1 a_2}{(a_2, a_2')} = \delta_1 (h v - h' u).
$$
Thus $b''_{n',\rho',\sigma'}$ is a sum over such pairs of triples and over $f$ of $\xi'(h, a_1, a_2) \ov{\xi'(h', a_1', a_2')}$ (or of its complex conjugate), subject to $a f \delta_1 (h v - h' u) = \Theta' n'$. By its definition, $\xi'(h, a_1, a_2) = c_{a_1, a_2} e(- \gamma_{a_1, a_2} h)$ with $|c_{a_1, a_2}| \leqslant x^{o(1)}$ and
$$
0 < \gamma_{a_1, a_2} := \frac{\tau M}{d a_1 b_1 a_2 b_2} \leqslant \frac{5 M}{Q D T^2} = \frac{5 (\log x)^5}{H_2'};
$$
both also depend on $\tau, d, b_1, b_2$, which are fixed. We put
$$
\Xi' := \frac{A_1 A_2}{H_2' \log x} \asymp \frac{M}{Q D P (\log x)^6},
$$
and we split $b'' = b^{\flat} + b^{\sharp}$, where $b^{\flat}$ is the contribution of the pairs of triples with $\delta_1 \delta_2 \leqslant \Xi'$. Accordingly we write $\cZ'_{\neq} = \cZ'^{\flat}_{\neq} + \cZ'^{\sharp}_{\neq}$.

\textbf{Large common divisors.}
In the computation of $\|b'\|_2$ leading to [\cite{LRBMultilinear1}, (87)], the quadruples $(a_1, a_1', a_2, a_2')$ are counted with the factor $1 + H_2' (a_1, a_1') (a_2, a_2')/(A_1 A_2)$, which equals $1 + H_2' \delta_1 \delta_2/(A_1 A_2)$. There are $\ll (A_1 A_2)^2/(\delta_1 \delta_2)^2$ quadruples with given $\delta_1$ and $\delta_2$, and $\delta_1 \delta_2 \ll A_1 A_2$, so that the restriction to $\delta_1 \delta_2 > \Xi'$ gives
$$
\sum_{\delta_1 \delta_2 > \Xi'} \frac{(A_1 A_2)^2}{(\delta_1 \delta_2)^2} \left(1 + \frac{H_2' \delta_1 \delta_2}{A_1 A_2}\right) \ll (A_1 A_2)^2 \left(\frac{\log x}{\Xi'} + \frac{H_2' (\log x)^2}{A_1 A_2}\right) \ll \frac{(A_1 A_2)^2 \log x}{\Xi'},
$$
because $H_2'/(A_1 A_2) = 1/(\Xi' \log x)$. Hence $\|b^{\sharp}\|_2^2 \leqslant x^{o(1)} F P H_2'^2 A_1^2 A_2^2/\Xi'$. As in the case of \eqref{eq:PoulyTri4}, Remark~\ref{rem:PoulyTransfer} and Theorem~\ref{thm:PoulyTransfer} give
\begin{align}
\nonumber \cZ'^{\sharp}_{\neq} \ll&\ x^{o(1)} E^{1/2} \left(N T^4 P^{-1} + N^{1 + \vartheta} T^{4 - 3 \vartheta} B_1^{\vartheta - 1} B_2^{\vartheta/2 - 1}\right) \|b^{\sharp}\|_2 \\
\nonumber \ll&\ x^{o(1)} \frac{T^4 N^2}{D E P} \cdot \frac{D^{3/2}}{M N} \cdot E \left(N^{1/2} Q^{1/2} T^4 P^{-1/2} + N^{1/2 + \vartheta} Q^{1/2} T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2}\right) \Xi'^{-1/2},
\end{align}
where we used $(F P H_2'^2 A_1^2 A_2^2)^{1/2} \ll x^{o(1)} (N Q D)^{1/2} T^4/(P^{1/2} M E^{1/2})$. We have $\Xi'^{-1/2} \ll (Q D P)^{1/2} (\log x)^3 M^{-1/2}$, and $P^{1/2} T^{4 - 3 \vartheta} B_1^{\vartheta - 1/2} B_2^{(\vartheta - 1)/2} \asymp R^{4 - 3 \vartheta} S^{\omega_\kappa + \kappa/2}$. Hence the last factor is
$$
\ll D^{1/2} (\log x)^3 E \left(N^{1/2} Q R^4 S^4 M^{-1/2} + N^{1/2 + \vartheta} Q R^{4 - 3 \vartheta} S^{\omega_\kappa + \kappa/2} M^{-1/2}\right).
$$
The first term equals $E N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2} (Q S^{\kappa}/M)^{1/2}$, which is at most $x^{1 - \varepsilon}$ by \eqref{eq:PoulyTri5} and \eqref{eq:PoulyTriNM}, and the second term is at most $x^{1 - \varepsilon}$ by \eqref{eq:PoulyTri3}. Since $D \leqslant y_0$ and $M N \asymp x$, we obtain $\cZ'^{\sharp}_{\neq} \ll T^4 N^2/(D E P x^{3 \eta})$.

\textbf{Small common divisors.}
On the support of $b^{\flat}$ we have $\sigma' = b_2 a_2 a_2'/\delta_2 \asymp A_2^2 B_2/\delta_2$ and $\sigma' \sim S^{**}$, so that $\delta_2 \asymp A_2^2 B_2/S^{**}$; in particular $A_2^2 B_2/S^{**} \ll \Xi'$.
\begin{lemma}\label{lem:PoulyTriH}
The coefficients $b^{\flat}$ satisfy Hypothesis (H), with $w = e$, with an absolute constant $C_0$, and with
$$
\mathcal{A}(N') = B_1 A_1^2 S^{**} H_2' F + \frac{P A_1 A_2 H_2' N'}{|a|} + \frac{A_2 B_2 N'^2}{|a| A_1 S^{**}}, \qquad \mathcal{Y}(N') = \max\left(1, \frac{\mathcal{A}(N')}{|a| F^2 N'}\right).
$$
\end{lemma}
\begin{proof}
We consider the case $\Theta' = 1$; for $\Theta' = -1$ one passes to the complex conjugates. As in the proof of Lemma~\ref{lem:PoulyBilH}, it suffices to consider one divisor $e_1$ of $e$, so that the levels are $e_1 \rho' \sigma'$. We split the sum over $f$ into $O(\log x)$ ranges $|f| \sim F_1$ and according to the sign of $f$, and the sum over $(h, h')$ according to the signs of $h$ and $h'$. Each pair $(\rho', \sigma')$ arises from at most $x^{o(1)}$ tuples $(b_1, b_2, a_1, a_1', a_2, a_2')$, since $b_1 a_1 a_1' = \rho'$ and $b_2, a_2, a_2'$ divide $\sigma'$. By Cauchy--Schwarz inequality, the term of $e_1$ in the left-hand side of \eqref{eq:PoulyH} is therefore at most $x^{o(1)}$ times the sum of the left-hand sides of \eqref{eq:PoulyLS} with $Y = X$, over $b_1$ and $b_2$, over $\delta_1, \delta_2$ with $\delta_1 \delta_2 \leqslant \Xi'$, over dyadic ranges $T_1, T_2$, over the ranges $F_1$ and over the signs of $f$, $h$ and $h'$. For each of these terms we choose the data of Theorem~\ref{thm:PoulyLS} as in the proof of Lemma~\ref{lem:PoulyBilH}, with the following changes: $\mathcal{T}$ is the set of the quadruples $(a_1, a_1', a_2, a_2')$ in [\cite{LRBMultilinear1}, (83)] with the given $b_1, b_2, \delta_1, \delta_2$ and with $u \sim T_1$, $v \sim T_2$, so that $\mathfrak{m}_{\mathcal{T}} \leqslant \tau(u) \tau(v) \leqslant x^{o(1)}$; $g_\iota = g := e_1 b_1 b_2 \delta_1^2 \delta_2$ for all $\iota$, so that $q_\iota = e_1 \rho' \sigma'$; the integer $a_0 := \operatorname{sgn}(f) a \delta_1$; the intervals $\mathcal{H}_\iota$ and $\mathcal{H}_\iota'$ are $[1, H_2']$ or $[-H_2', -1]$, so that $L_1 = L_2 = H_2'$; and $\upsilon_\iota := x^{-o(1)} c_{a_1, a_2} \ov{c_{a_1', a_2'}}$, $\gamma_\iota := - \gamma_{a_1, a_2}$ and $\gamma_\iota' := \gamma_{a_1', a_2'}$.

Since $u = a_1 a_2/(\delta_1 \delta_2) \gg A_1 A_2/\Xi' = H_2' \log x$, and similarly for $v$, we have $T_1, T_2 \geqslant H_2'$ if $x$ is large. Hence $\mathfrak{g}_1 = \mathfrak{g}_2 = 1$, $\Omega \leqslant 4$ and
$$
\Omega' \leqslant \frac{4}{T_1} + \frac{4}{T_2} + \left(\frac{H_2'}{T_1}\right)^2 \ll \frac{\delta_1 \delta_2}{A_1 A_2} + \left(\frac{H_2' \delta_1 \delta_2}{A_1 A_2}\right)^2.
$$
We evaluate the terms of \eqref{eq:PoulyLS}. Since $q_\iota = e_1 \rho' \sigma' > R^{**} S^{**}$ and $\sN \leqslant \sR \sS$, we have $N' \leqslant \sN \leqslant q_\iota$, so that $1 + N'/q_\iota \leqslant 2$. As in the proof of Lemma~\ref{lem:PoulyBilH}, we have
$$
\|\mathfrak{c}_\iota\|^2 \leqslant x^{o(1)} H_2' \left(F + \frac{N'}{|a| \delta_1 T_2}\right) \leqslant x^{o(1)} H_2' \left(F + \frac{N' \delta_2}{|a| A_1 A_2}\right).
$$
There are $\ll (A_1 A_2)^2/(\delta_1 \delta_2)^2$ quadruples with given $b_1, b_2, \delta_1, \delta_2$. Summing over them, over $\delta_1$, over $\delta_2 \asymp A_2^2 B_2/S^{**}$ and over the at most $P$ pairs $(b_1, b_2)$, we obtain
$$
\sum \sum_{\iota \in \mathcal{T}} \left(1 + \frac{N'}{q_\iota}\right) \|\mathfrak{c}_\iota\|^2 \leqslant x^{o(1)} \left(\frac{P (A_1 A_2)^2 H_2' F S^{**}}{A_2^2 B_2} + \frac{P A_1 A_2 H_2' N'}{|a|}\right) = x^{o(1)} \left(B_1 A_1^2 S^{**} H_2' F + \frac{P A_1 A_2 H_2' N'}{|a|}\right).
$$
The exceptional terms of \eqref{eq:PoulyLS} contribute
$$
\sum_{b_1, b_2} \sum_{\delta_1} \sum_{\delta_2} x^{o(1)} \frac{|a| \delta_1 F^2 X N'}{e_1 b_1 b_2 \delta_1^2 \delta_2} \cdot 4 \leqslant x^{o(1)} |a| F^2 X N',
$$
since $\sum_{b \sim B} 1/b \leqslant 1$; this is where the factor $1/g$ in Theorem~\ref{thm:PoulyLS} absorbs the number of the pairs $(b_1, b_2)$. Similarly, the degenerate terms contribute
$$
\sum_{b_1, b_2} \sum_{\delta_1} \sum_{\delta_2 \asymp A_2^2 B_2/S^{**}} x^{o(1)} \frac{N'^2}{|a| \delta_1 \cdot e_1 b_1 b_2 \delta_1^2 \delta_2} \left(\frac{\delta_1 \delta_2}{A_1 A_2} + \frac{H_2'^2 \delta_1^2 \delta_2^2}{(A_1 A_2)^2}\right) \leqslant x^{o(1)} \left(\frac{A_2 B_2 N'^2}{|a| A_1 S^{**}} + \frac{N'^2 H_2'^2 A_2^2 B_2^2}{|a| A_1^2 S^{**2}}\right).
$$
The last term equals $P A_1 A_2 H_2' N'/|a|$ times $N' H_2' A_2 B_2^2/(P A_1^3 S^{**2})$. Since $R^{**} S^{**} \asymp A_1^2 B_1 S^{**}$, we have $N' \leqslant \sN \ll |a| (\log x)^5 A_1^2 B_1 S^{**} N/(M E)$, and since $A_2^2 B_2/S^{**} \ll \Xi'$, we have $H_2' A_2^2 B_2/(A_1 A_2 S^{**}) \ll H_2' \Xi'/(A_1 A_2) = 1/\log x$. Hence, using $P = B_1 B_2$,
$$
\frac{N' H_2' A_2 B_2^2}{P A_1^3 S^{**2}} \ll |a| (\log x)^5 \frac{N}{M E} \cdot \frac{H_2' A_2^2 B_2}{A_1 A_2 S^{**}} \ll |a| (\log x)^4 \frac{N}{M E} \leqslant 1
$$
by \eqref{eq:PoulyTriNM}. Altogether, the term of $e_1$ in the left-hand side of \eqref{eq:PoulyH} is $\ll x^{o(1)} \Lambda_0^{O(1)} (\mathcal{A}(N') + |a| F^2 X N')$, and the lemma follows as in the proof of Lemma~\ref{lem:PoulyBilH}.
\end{proof}

\textbf{Conclusion.}
By Lemma~\ref{lem:PoulyTriH}, Theorem~\ref{thm:PoulyTransfer} (with $\delta = 1/2$) applies to $\cZ'^{\flat}_{\neq}$. For the first term in \eqref{eq:PoulyTransfer}, we have seen that $\sD^2 \sN \sR + \sC \sS (\sN + \sR \sS) (\sC + \sD \sR) \ll N^2 T^8/P^2$, and the computation leading to [\cite{LRBMultilinear1}, (87)] gives $\|b^{\flat}\|_2 \ll x^{o(1)} (N Q D)^{1/2} T^4 (1 + Q P/M)^{1/2}/(P^{1/2} M E^{1/2})$. As in the case of \eqref{eq:PoulyTri4}, the contribution of this term to $\cZ'^{\flat}_{\neq}$ is
$$
\ll x^{o(1)} \frac{T^4 N^2}{D E P} \cdot \frac{D^{3/2} (1 + Q P/M)^{1/2}}{M N} \cdot E^{1/2} N^{1/2} Q^{1/2} T^4 P^{-1/2} \ll \frac{T^4 N^2}{D E P x^{3 \eta}},
$$
because $N^{1/2} Q^{1/2} T^4 P^{-1/2} \asymp N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2}$ and \eqref{eq:PoulyTri5} holds.

For the second term, exactly as in the proof of Proposition~\ref{prop:PoulyBil}, the maximum in \eqref{eq:PoulyTransfer} is attained, up to a factor $x^{o(1)}$, at $N' \asymp \sN$. Put
$$
\Pi_0 := \frac{P A_1 A_2 H_2' \sN}{|a|}, \qquad \lambda := \frac{|a| N}{Q D E T^2}.
$$
Using $A_1 A_2 P \asymp T^2$, $A_1 B_1 \asymp T$, $\sN = c_a F H_2' A_1 S^{**}/(A_2 B_2)$ and $F = 2N/(Q D E)$, one checks that
$$
\Pi_0 \asymp F H_2'^2 A_1^2 B_1 S^{**}, \qquad B_1 A_1^2 S^{**} H_2' F \asymp \frac{\Pi_0}{H_2'}, \qquad \frac{A_2 B_2 \sN^2}{|a| A_1 S^{**}} \asymp \lambda \Pi_0,
$$
so that $\mathcal{A}(2 \sN) \ll \Pi_0 (1 + \lambda)$. Moreover
$$
\Pi_0 \asymp \frac{S^{**}}{A_2^2 B_2} F P H_2'^2 A_1^2 A_2^2, \qquad \frac{\sC^2 |a| F^2}{\sR \Pi_0} \ll \frac{|a| N^2 F}{A_1^4 B_1^2 H_2'^2 S^{**}} \ll \frac{|a| N^3 M^2}{Q^3 D^3 E T^6 A_1^2 S^{**}},
$$
and $(\sC \sS \cdot \sR \sS \cdot (\sC + \sD \sR))^{1/2} \ll N R^{**} S^{**} \asymp N T^4 P^{-1} \cdot S^{**}/(A_2^2 B_2)$. Hence, with
$$
\Upsilon' := \frac{|a| N^3 M^2}{Q^3 D^3 E T^6 A_1^2 A_2^2 B_2}
$$
and $e \leqslant 2E$, the argument in the proof of Proposition~\ref{prop:PoulyBil} shows that the second term in \eqref{eq:PoulyTransfer} is
\begin{align}
\nonumber & \ll x^{o(1)} E^{1/2} N T^4 P^{-1} \left(\frac{S^{**}}{A_2^2 B_2}\right)^{3/2} \left(F P H_2'^2 A_1^2 A_2^2\right)^{1/2} (1 + \lambda)^{1/2} \left(1 + \Upsilon' \frac{A_2^2 B_2}{S^{**}}\right)^{\vartheta/2} \\
\nonumber & \ll x^{o(1)} E^{1/2} N T^4 P^{-1} \left(F P H_2'^2 A_1^2 A_2^2\right)^{1/2} (1 + \lambda)^{1/2} (1 + \Upsilon')^{\vartheta/2},
\end{align}
where we used $S^{**} \leqslant 8 A_2^2 B_2$, $1 + \Upsilon' A_2^2 B_2/S^{**} \leqslant (1 + \Upsilon') \max(1, A_2^2 B_2/S^{**})$ and $3/2 - \vartheta/2 > 0$. If $\kappa = 2$, then $A_1 = A_2 \asymp R$ and $B_2 \asymp S$, so that $T^6 A_1^2 A_2^2 B_2 \asymp R^{10} S^7$; if $\kappa = 1$, then $A_1 \asymp T$, $A_2 \asymp R$ and $B_2 \asymp S$, so that $T^6 A_1^2 A_2^2 B_2 \asymp R^{10} S^9$. In both cases
$$
\Upsilon' \asymp \frac{|a| N^3 M^2}{Q^3 D^3 E R^{10} S^{11 - 2 \kappa}}.
$$
Since $(F P H_2'^2 A_1^2 A_2^2)^{1/2} \ll x^{o(1)} (N Q D)^{1/2} T^4/(P^{1/2} M E^{1/2})$, the contribution of the second term to $\cZ'^{\flat}_{\neq}$ is
$$
\ll x^{o(1)} \frac{T^4 N^2}{D E P} \cdot \frac{D^{3/2}}{M N} \cdot E N^{1/2} Q^{1/2} \frac{T^4}{P^{1/2}} \left(1 + \frac{|a| N}{Q D E T^2}\right)^{1/2} \left(1 + \frac{|a| N^3 M^2}{Q^3 D^3 E R^{10} S^{11 - 2 \kappa}}\right)^{\vartheta/2}.
$$
Since $D \geqslant 1$, $T \asymp R S$ and
\begin{align}
\nonumber N^{1/2} Q^{1/2} T^4 P^{-1/2} \left(1 + \frac{N}{Q E T^2}\right)^{1/2} \leqslant&\ 2 \max\left(N^{1/2} Q^{1/2} T^4 P^{-1/2},\ E^{-1/2} N T^3 P^{-1/2}\right) \\
\nonumber \asymp&\ \max\left(N^{1/2} Q^{1/2} R^4 S^{4 - \kappa/2},\ E^{-1/2} N R^3 S^{3 - \kappa/2}\right),
\end{align}
this is $\ll T^4 N^2/(D E P x^{3 \eta})$ by \eqref{eq:PoulyTri2}. Together with the bound for $\cZ'^{\sharp}_{\neq}$ this proves \eqref{eq:PoulyTriZ}, and the first statement of Proposition~\ref{prop:PoulyTri} follows. The second statement follows from the first one as in the proof of Proposition~\ref{prop:PoulyBil}, with $\lambda(q) := \sum \prod_{i \in I_Q} \lambda_i(q_i)$ and $c_{r,s} := \sum \prod_{i \in I_R \cup I_S} \lambda_i(q_i)$, the sums being over the factorizations $q = q_{I_Q}$, $r = q_{I_R}$ and $s = q_{I_S}$ with $q_i \sim Q_i$.
\end{proof}

\subsection{A level-averaged large sieve inequality for arbitrary coefficients}\label{subsec:PoulyArb}
For the triple convolutions in Section~\ref{subsec:PoulyTypeII3} we need two large sieve inequalities of Pascadi at an individual level, and Pouly's level-averaged large sieve inequality for arbitrary coefficients of the small frequencies [\cite{Pouly9}, Theorem 3.1].
\begin{lemma}\label{lem:PoulySingle}
Let $q, Y \geqslant 1$ and $Z \geqslant 1/2$.

(i). ([\cite{Pascadi}, Theorem A]). Let $(\mathfrak{a}_n)$ be complex numbers supported on $Z < n \leqslant 2Z$. If $Y \leqslant \max(1, q/Z)$, then
$$
\sum_{\phi \in \cB_{\mathrm{exc}}(q)} Y^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_n \varrho_\phi(n) \right|^2 \ll x^{o(1)} \left(1 + \frac{Z}{q}\right) \|\mathfrak{a}\|^2.
$$

(ii). ([\cite{Pascadi}, Theorem 2]). Let $\psi: \R \to [0, 1]$ be a smooth function supported on $[1, 2]$, whose derivatives are bounded in terms of their order, let $\alpha \in \R$ and let $W_1 \geqslant 1$ be an integer. If $Y \leqslant \max(1, q/(W_1 + Z \|W_1 \alpha\|))$, then
$$
\sum_{\phi \in \cB_{\mathrm{exc}}(q)} Y^{\vartheta_\phi} \left| \sum_n \psi\left(\frac{n}{Z}\right) e(n \alpha) \varrho_\phi(n) \right|^2 \ll x^{o(1)} \left(1 + \frac{Z}{q}\right) Z.
$$
\end{lemma}
\begin{proof}
These are [\cite{Pascadi}, Theorem A and Theorem 2] at the cusp $\infty$, with $X = Y$ and with the scalar $1$; in (ii) we choose $t = W_1$ in the minimum in [\cite{Pascadi}, (1.7)]. The ranges of $X$ in [\cite{Pascadi}, (1.5) and (1.7)] hold up to constant factors, which are harmless since $\vartheta_\phi < 1$.
\end{proof}

The following lemma is [\cite{Pouly9}, Theorem 3.1]. Here the auxiliary factors are denoted by $w_1, w_2$ as in Theorem~\ref{thm:PoulyLS}, and a smooth weight replaces the sharp cutoff of the coefficients. For completeness we include a proof, which follows [\cite{Pouly9}, Sections 3--5].
\begin{lemma}\label{lem:PoulyArb} ([\cite{Pouly9}, Theorem 3.1]).
Let $a_0 \neq 0$ be an integer, let $w_1, w_2$ be coprime square-free positive integers with $w_2 \leqslant 2 w_1 \leqslant 4 w_2$, let $g \geqslant 1$ be an integer, and let $H, T, Z \geqslant 1/2$ and $Y \geqslant 1$. Let $\psi: \R \to [0, 1]$ be a smooth function supported on $[1, 2]$, whose derivatives are bounded in terms of their order, and let $\zeta_0 \in \R$. Let $\mathcal{T}'$ be a set of triples $(u, v, s)$ of positive integers with
$$
u, v \sim T, \qquad u \neq v, \qquad (u, v) = (w_2, u) = (w_1, v) = 1, \qquad s \mid u - v,
$$
and put $q_{u,v,s} := s g w_1 w_2 u v$. For integers $h, j$ with $0 < |h|, |j| \leqslant 2H$ let $c_{h,j} \in \C$, and let $p_{h,j}(u), p'_{h,j}(v) \in \C$ ($u, v \sim T$) with $|p_{h,j}(u)|, |p'_{h,j}(v)| \leqslant 1$. For $u, v \sim T$ put
$$
\mathfrak{a}_{u,v}(n) := \psi\left(\frac{n}{Z}\right) e\left(\frac{\zeta_0 n}{Z}\right) \sum_{\substack{h, j \\ a_0 (w_2 h v - w_1 j u) = n}} c_{h,j} p_{h,j}(u) p'_{h,j}(v).
$$
Then
\begin{align}
\nonumber \sum_{(u, v, s) \in \mathcal{T}'} \sum_{\phi \in \cB_{\mathrm{exc}}(q_{u,v,s})} Y^{\vartheta_\phi} \left| \sum_n \mathfrak{a}_{u,v}(n) \varrho_\phi(n) \right|^2 \ll&\ x^{o(1)} \left(1 + \frac{Z}{g w_1 w_2 T^2}\right) \left(1 + \frac{H}{T \max(w_1, w_2)}\right) T^2 \sum_{h, j} |c_{h,j}|^2 \\
& + x^{o(1)} a_0^2 H^2 \left(\frac{T}{\sqrt{w_1 w_2}} + \frac{Y Z}{T^2 w_1 w_2}\right) \sum_{h, j} |c_{h,j}|^2. \label{eq:PoulyArb}
\end{align}
\end{lemma}
With $(A, B, a, U)$ in place of $(w_2, w_1, a_0, Z)$, the bound \eqref{eq:PoulyArb} is [\cite{Pouly9}, (3.2)]. The factor $1 + H/(T \max(w_1, w_2))$ comes from the multiplicities of the map $(h, j) \mapsto w_2 h v - w_1 j u$; it occurs in the norms of the coefficients, but not in the treatment of the Kloosterman sums, where the coefficients are opened. For the latter we need the following local estimates [\cite{Pouly9}, Lemmas 4.1 and 5.1]. For $n \geqslant 1$ we write $\on{rad}(n)$ for the product of the distinct prime factors of $n$, and
$$
d_{*}(n) := \prod_{p^{\nu} \| n} p^{\lfloor \nu/2 \rfloor}.
$$
\begin{lemma}\label{lem:PoulyLocal}
(i). Let $u, c_1 \geqslant 1$ be integers such that every prime factor of $c_1$ divides $u$, let $A_1, B_1, h, i, j, k$ be integers with $(A_1, u) = 1$ and $h i \neq 0$, and for every unit $b$ modulo $c_1$ let $\tilde{b}$ be a representative of $b$ which is coprime to $u$. Then
$$
G_u(b) := \left(A_1 h \tilde{b} - B_1 j u,\ A_1 i \tilde{b} - B_1 k u,\ u c_1\right)
$$
depends only on $b$, and
$$
\sum_{\substack{b (\operatorname{mod} c_1) \\ (b, c_1) = 1}} G_u(b) \leqslant \tau(u c_1) c_1 (h, i).
$$

(ii). Let $q' \geqslant 1$ and let $a_0, h, i$ be integers with $a_0 h i \neq 0$. Then for every integer $t$, the number of units $y$ modulo $q'$ with $a_0 (h y + i \ov{y}) \equiv t \pmod{q'}$ is at most $8^{\omega(q')} |a_0| (h, i) d_{*}(q')$. Moreover, for every square-free integer $b \geqslant 1$ and every $t \geqslant 1$ we have
$$
\sum_{n \leqslant t} d_{*}(b n) \leqslant \tau(b) t (1 + \log(b t)).
$$
\end{lemma}
\begin{proof}
(i). Let $p^{\alpha} \| u c_1$ with $\alpha \geqslant 1$; then $p \mid u$, so $\tilde{b}$ is invertible modulo $p^{\alpha}$, and the $p$-part of $G_u(b)$ is the $p$-part of $(A_1 h - B_1 j u \ov{\tilde{b}}, A_1 i - B_1 k u \ov{\tilde{b}}, p^{\alpha})$, the inverse being taken modulo $p^{\alpha}$. Since $u \ov{\tilde{b}}$ modulo $p^{\alpha}$ depends only on $\tilde{b}$ modulo $p^{\alpha - v_p(u)} = p^{v_p(c_1)}$, $G_u(b)$ depends only on $b$. Since $(A_1, u) = 1$ and every prime factor of $c_1$ divides $u$, we have $(A_1, u c_1) = 1$. For $d_1 \mid u c_1$ let $\mathcal{S}(d_1)$ be the set of units $b$ modulo $c_1$ with $d_1 \mid G_u(b)$. If $b, b' \in \mathcal{S}(d_1)$, then $d_1$ divides $A_1 h (\tilde{b} - \tilde{b}')$ and $A_1 i (\tilde{b} - \tilde{b}')$, hence $d_1/d_0 \mid \tilde{b} - \tilde{b}'$ with $d_0 := (d_1, h, i)$. If $\mathcal{S}(d_1) \neq \emptyset$, then $(d_1, u)$ divides $A_1 h \tilde{b}$ and $A_1 i \tilde{b}$, hence $(d_1, u) \mid d_0$, since $(A_1 \tilde{b}, u) = 1$; consequently $v_p(d_1/d_0) \leqslant \max(0, v_p(d_1) - v_p(u)) \leqslant v_p(c_1)$ for every prime $p$, that is, $d_1/d_0 \mid c_1$. Hence $|\mathcal{S}(d_1)| \leqslant c_1 d_0/d_1$, and
$$
\sum_{b} G_u(b) = \sum_{b} \sum_{d_1 \mid G_u(b)} \varphi(d_1) \leqslant \sum_{d_1 \mid u c_1} \varphi(d_1) \frac{c_1 (d_1, h, i)}{d_1} \leqslant \tau(u c_1) c_1 (h, i).
$$

(ii). By the Chinese remainder theorem it suffices to show that for $p^{\nu} \| q'$ the number $\mathcal{N}_p$ of units $y$ modulo $p^{\nu}$ with $a_0 h y^2 - t y + a_0 i \equiv 0 \pmod{p^{\nu}}$ is at most $8 p^{\gamma} p^{\lfloor \nu/2 \rfloor}$, where $p^{\gamma} := (a_0 h, t, a_0 i, p^{\nu})$; indeed, the product of the numbers $p^{\gamma}$ divides $(a_0 h, a_0 i)$, which is at most $|a_0| (h, i)$. If $\gamma = \nu$, this is clear. Otherwise, dividing by $p^{\gamma}$, we see that $\mathcal{N}_p$ is $p^{\gamma}$ times the number of units $y$ modulo $p^{\mu}$, $\mu := \nu - \gamma \geqslant 1$, with $f(y) \equiv 0 \pmod{p^{\mu}}$, where $f(y) = \alpha_2 y^2 + \alpha_1 y + \alpha_0$ has coefficients which are not all divisible by $p$. If $p \mid \alpha_2$ and $p \mid \alpha_0$, then $p \nmid \alpha_1$, and there is no unit root. If $p \mid \alpha_2$ and $p \nmid \alpha_0$, we replace $y$ by $\ov{y}$ and $f(y)$ by $y^2 f(\ov{y})$. Thus we may assume that $p \nmid \alpha_2$. Then $4 \alpha_2 f(y) = w^2 - \Delta$ with $w := 2 \alpha_2 y + \alpha_1$ and $\Delta := \alpha_1^2 - 4 \alpha_2 \alpha_0$. If $p$ is odd, then $y \mapsto w$ is a bijection modulo $p^{\mu}$, and $f(y) \equiv 0 \pmod{p^{\mu}}$ is equivalent to $w^2 \equiv \Delta \pmod{p^{\mu}}$. If $p^{\mu} \mid \Delta$, the solutions $w$ are the multiples of $p^{\lceil \mu/2 \rceil}$; otherwise $\delta := v_p(\Delta)$ must be even, $w = p^{\delta/2} w'$ with $w'^2 \equiv \Delta p^{-\delta} \pmod{p^{\mu - \delta}}$, and there are at most $2$ such $w'$ modulo $p^{\mu - \delta}$. In both cases there are at most $2 p^{\lfloor \mu/2 \rfloor}$ solutions. If $p = 2$, then $f(y) \equiv 0 \pmod{2^{\mu}}$ is equivalent to $w^2 \equiv \Delta \pmod{2^{\mu + 2}}$; the residue $w^2$ modulo $2^{\mu + 2}$ depends only on $w$ modulo $2^{\mu + 1}$, and $y$ modulo $2^{\mu}$ is determined by $w$ modulo $2^{\mu + 1}$. The same argument, with at most $4$ square roots of an odd residue modulo a power of $2$, gives at most $4 \cdot 2^{\lfloor (\mu + 2)/2 \rfloor} = 8 \cdot 2^{\lfloor \mu/2 \rfloor}$ solutions. This proves the first claim. For the second one, we use $d_{*}(n) \leqslant \sum_{d^2 \mid n} d$, and $(d^2, b) = (d, b)$ for square-free $b$. Since $d^2 \mid b n$ if and only if $d^2/(d, b) \mid n$, we get
$$
\sum_{n \leqslant t} d_{*}(b n) \leqslant \sum_{d \leqslant \sqrt{b t}} d \cdot \frac{t (d, b)}{d^2} \leqslant t \sum_{e \mid b} \sum_{d' \leqslant \sqrt{b t}} \frac{1}{d'} \leqslant \tau(b) t (1 + \log(b t)).
$$
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:PoulyArb}]
Since the left-hand side of \eqref{eq:PoulyArb} is a sum of non-negative terms, we may assume that $\mathcal{T}'$ consists of all triples with the stated properties. We put $Y_0 := Y Z/T^2$, and we write $K(m, n; c) := c^{-1/2} S(m, n; c)$ for the normalized Kloosterman sums.

\textbf{The norms of the coefficients.}
If $w_2 h v - w_1 j u = w_2 h' v - w_1 j' u$, then $w_2 v (h - h') = w_1 u (j - j')$, and since $(w_2 v, w_1 u) = 1$, we have $w_1 u \mid h - h'$ and $w_2 v \mid j - j'$. Hence every $n$ has at most $1 + 4H/(T \max(w_1, w_2))$ representations $n = a_0 (w_2 h v - w_1 j u)$, and by Cauchy--Schwarz inequality
$$
\|\mathfrak{a}_{u,v}\|^2 \leqslant \left(1 + \frac{4 H}{T \max(w_1, w_2)}\right) \sum_{h, j} |c_{h,j}|^2.
$$
Every pair $(u, v)$ occurs in at most $\tau(|u - v|) \ll x^{o(1)}$ triples, and $q_{u,v,s} > g w_1 w_2 T^2$. By the second part of Lemma~\ref{lem:PoulyExc}, the left-hand side of \eqref{eq:PoulyArb} is therefore at most $O(|\mathfrak{K}|)$ plus the first term on the right-hand side of \eqref{eq:PoulyArb}, where
$$
\mathfrak{K} := \sum_{(u, v, s) \in \mathcal{T}'} \sum_{c \equiv 0 (\operatorname{mod} q_{u,v,s})} \frac{1}{c} \sum_{m, n} \mathfrak{a}_{u,v}(m) \ov{\mathfrak{a}_{u,v}(n)} S(m, n; c) \Phi_0\left(\frac{Y \sqrt{m n}}{c}\right).
$$
As in \eqref{eq:PoulyCrange}, writing $c = C u v$, the condition $c \equiv 0 \pmod{q_{u,v,s}}$ is equivalent to $s g w_1 w_2 \mid C$, and only the integers $C \in (Y_0/8, 2 Y_0)$ occur. Opening the coefficients, we have $\mathfrak{K} = \sum_{h, j, i, k} c_{h,j} \ov{c_{i,k}} \mathfrak{K}_{h,j,i,k}$, where, with
$$
m := a_0 (w_2 h v - w_1 j u), \qquad n := a_0 (w_2 i v - w_1 k u),
$$
we put
\begin{align}
\nonumber \mathfrak{K}_{h,j,i,k} := \sum_{Y_0/8 < C < 2 Y_0} \sum_{\substack{s \geqslant 1 \\ s g w_1 w_2 \mid C}} & \sum_{\substack{u, v \sim T, \ u \neq v \\ (u, v) = (w_2, u) = (w_1, v) = 1 \\ s \mid u - v}} p_{h,j}(u) \ov{p_{i,k}(u)} p'_{h,j}(v) \ov{p'_{i,k}(v)} e\left(\frac{\zeta_0 (m - n)}{Z}\right) \\
\nonumber & \times \psi\left(\frac{m}{Z}\right) \psi\left(\frac{n}{Z}\right) \Phi_0\left(\frac{Y \sqrt{m n}}{C u v}\right) \frac{S(m, n; C u v)}{C u v}.
\end{align}
We shall show that for all $h, j, i, k$
\begin{equation}\label{eq:PoulyArbK}
\mathfrak{K}_{h,j,i,k} \ll x^{o(1)} a_0^2 (h, i) (j, k) \left(\frac{T}{\sqrt{w_1 w_2}} + \frac{Y_0}{w_1 w_2}\right).
\end{equation}
This gives the second term on the right-hand side of \eqref{eq:PoulyArb}: indeed, by $2 |c_{h,j} c_{i,k}| \leqslant |c_{h,j}|^2 + |c_{i,k}|^2$ and the symmetry of the weight $(h, i)(j, k)$, and since $\sum_{0 < |i| \leqslant 2H} (h, i) \leqslant \sum_{d \mid h} d \cdot 4H/d \ll x^{o(1)} H$ for $h \neq 0$, we have
$$
\sum_{h, j, i, k} |c_{h,j} c_{i,k}| (h, i) (j, k) \ll x^{o(1)} H^2 \sum_{h, j} |c_{h,j}|^2.
$$

\textbf{Separation of the variables.}
Fix $h, j, i, k$, $C$ and $s$. Let $\chi_1$ be a fixed smooth function supported on $[1/2, 4]$ which is equal to $1$ on $[1, 2]$, put $\lambda := Y_0/C \in (1/2, 8)$ and
$$
G(y_1, y_2, y_3, y_4) := \psi(y_1) \psi(y_2) \chi_1(y_3) \chi_1(y_4) (y_3 y_4)^{-1/2} \Phi_0\left(\frac{\lambda \sqrt{y_1 y_2}}{y_3 y_4}\right).
$$
For $u, v \sim T$ we have
$$
\psi\left(\frac{m}{Z}\right) \psi\left(\frac{n}{Z}\right) \Phi_0\left(\frac{Y \sqrt{m n}}{C u v}\right) \frac{S(m, n; C u v)}{C u v} = \frac{1}{T \sqrt{C}} G\left(\frac{m}{Z}, \frac{n}{Z}, \frac{u}{T}, \frac{v}{T}\right) K(m, n; C u v).
$$
The function $G$ is smooth and supported in a fixed compact set, and its derivatives are bounded uniformly in $\lambda \in (1/2, 8)$; hence $G(\mathbf{y}) = \int_{\R^4} \widehat{G}(\boldsymbol{\xi}) e(\boldsymbol{\xi} \cdot \mathbf{y}) \dd \boldsymbol{\xi}$ with $\int |\widehat{G}| \ll 1$. Since $m$ and $n$ are linear forms in $u, v$, for fixed $\boldsymbol{\xi}$ the factors $e(\xi_1 m/Z + \xi_2 n/Z + \xi_3 u/T + \xi_4 v/T)$ and $e(\zeta_0 (m - n)/Z)$ are products of a function of $u$ and a function of $v$, of modulus $1$. We detect the condition $s \mid u - v$ by $s^{-1} \sum_{b (\operatorname{mod} s)} e(b (u - v)/s)$. We drop the condition $u \neq v$ and subtract the terms with $u = v$, which we detect by $P_1^{-1} \sum_{t (\operatorname{mod} P_1)} e(t (u - v)/P_1)$ with $P_1 := \lfloor 2T \rfloor + 1$, since $|u - v| < T < P_1$ for $u, v \sim T$. Since there are at most $\tau(C) \ll x^{o(1)}$ values of $s$, and since we may drop the condition $s g \mid C$ by positivity, \eqref{eq:PoulyArbK} follows from the following assertion: if, for every $C$, $\omega_u = \omega_u(C)$ and $\omega'_v = \omega'_v(C)$ ($u, v \sim T$) are complex numbers of modulus at most $1$, then
\begin{equation}\label{eq:PoulyArbS}
\sum_{\substack{Y_0/8 < C < 2 Y_0 \\ w_1 w_2 \mid C}} \frac{1}{T \sqrt{C}} \left| \sum_{\substack{u, v \sim T \\ (u, v) = (w_2, u) = (w_1, v) = 1}} \omega_u \omega'_v K(m, n; C u v) \right| \ll x^{o(1)} a_0^2 (h, i) (j, k) \left(\frac{T}{\sqrt{w_1 w_2}} + \frac{Y_0}{w_1 w_2}\right).
\end{equation}

\textbf{Factorization of the Kloosterman sums.}
Fix $C$. For coprime $u, v$ let $C_1$ (resp. $C_2$) be the largest divisor of $C$ all of whose prime factors divide $u$ (resp. $v$), and put $C_0 := C/(C_1 C_2)$. Then $C_0$, $u C_1$ and $v C_2$ are pairwise coprime, and $(C_0, u v) = 1$. Conversely, given a factorization $C = C_0 C_1 C_2$ into pairwise coprime factors, the coprime pairs $(u, v)$ which induce it are those with
\begin{equation}\label{eq:PoulyArbFact}
\gamma_1 \mid u, \qquad (u, C_0 C_2) = 1, \qquad \gamma_2 \mid v, \qquad (v, C_0 C_1) = 1, \qquad \text{where} \qquad \gamma_1 := \on{rad}(C_1), \quad \gamma_2 := \on{rad}(C_2).
\end{equation}
There are at most $\tau(C)^2 \ll x^{o(1)}$ such factorizations, and we fix one of them. Since $w_1 w_2 \mid C$, $(w_2, u) = (w_1, v) = 1$ and $w_1, w_2$ are square-free, we have $w_1 = w_1' w_1''$ and $w_2 = w_2' w_2''$ with $w_1' := (w_1, C_0)$, $w_1'' \mid C_1$, $w_2' := (w_2, C_0)$ and $w_2'' \mid C_2$. By the Chinese remainder theorem, for coprime $u, v$ satisfying \eqref{eq:PoulyArbFact} we have $K(m, n; C u v) = \kappa_1 \kappa_2 \kappa_3$, where
\begin{align}
\nonumber \kappa_1 :=&\ K\left(a_0 \xi_0 (w_2 h \ov{u} - w_1 j \ov{v}),\ a_0 \xi_0 (w_2 i \ov{u} - w_1 k \ov{v});\ C_0\right), \qquad \xi_0 := \ov{C_1 C_2}, \\
\nonumber \kappa_2 :=&\ K\left(a_0 \ov{C_0 C_2} (w_2 h - w_1 j u \ov{v}),\ a_0 \ov{C_0 C_2} (w_2 i - w_1 k u \ov{v});\ u C_1\right), \\
\nonumber \kappa_3 :=&\ K\left(a_0 \ov{C_0 C_1} (w_2 h v \ov{u} - w_1 j),\ a_0 \ov{C_0 C_1} (w_2 i v \ov{u} - w_1 k);\ v C_2\right),
\end{align}
the inverses being taken modulo $C_0$, $u C_1$ and $v C_2$, respectively. The residue $u \ov{v}$ modulo $u C_1$ depends only on $\ov{v}$ modulo $C_1$; hence $\kappa_2$ depends on $v$ only through the class $b_1$ of $v$ modulo $C_1$, and we write $\kappa_2 = \kappa_2(u; b_1)$, where for every unit class $b_1$ modulo $C_1$ we use a representative of $b_1$ which is coprime to $u$. Similarly $\kappa_3 = \kappa_3(v; b_2)$ depends on $u$ only through the class $b_2$ of $u$ modulo $C_2$. Let $\Pi(u, v) := \kappa_1 \kappa_2(u; b_1) \kappa_3(v; b_2)$, where $b_1$ is the class of $v$ modulo $C_1$ and $b_2$ is the class of $u$ modulo $C_2$. Then $\Pi(u, v)$ is defined for all $u, v$ satisfying \eqref{eq:PoulyArbFact}, and $\Pi(u, v) = K(m, n; C u v)$ if $(u, v) = 1$. We remove the condition $(u, v) = 1$ by M\"obius inversion. Since $(u, C_0 C_2) = (v, C_0 C_1) = 1$, only divisors $d$ of $(u, v)$ with $(d, C) = 1$ occur, and $d \leqslant 2T$. Hence it suffices to bound, for fixed $d \leqslant 2T$ with $(d, C) = 1$,
$$
\Sigma_d := \sum_{\substack{u, v \sim T \\ d \mid u, \ d \mid v}} \omega_u \omega'_v \Pi(u, v),
$$
where from now on $\omega_u$ and $\omega'_v$ also contain the conditions \eqref{eq:PoulyArbFact}, $(w_2, u) = 1$ and $(w_1, v) = 1$.

\textbf{Local factors.}
For $u \sim T$ satisfying \eqref{eq:PoulyArbFact} we have $(w_2, u C_1) = 1$, and $\ov{C_0 C_2}$ and the representative of $b_1$ are units modulo $u C_1$. Hence, by Lemma~\ref{lem:weilcomplete} and Lemma~\ref{lem:PoulyLocal} (i) with $(c_1, A_1, B_1) = (C_1, w_2, w_1)$,
$$
\sum_{\substack{b_1 (\operatorname{mod} C_1) \\ (b_1, C_1) = 1}} |\kappa_2(u; b_1)|^2 \ll x^{o(1)} |a_0| \sum_{b_1} G_u(b_1) \ll x^{o(1)} |a_0| C_1 (h, i),
$$
and in the same way, with the roles of $(u, C_1, w_2, h, i)$ and $(v, C_2, w_1, j, k)$ interchanged, the sum of $|\kappa_3(v; b_2)|^2$ over the units $b_2$ modulo $C_2$ is $\ll x^{o(1)} |a_0| C_2 (j, k)$. Since there are at most $2T/(d \gamma_1)$ integers $u \sim T$ with $d \gamma_1 \mid u$, we get
\begin{align}
\nonumber & \sum_{b_1, b_2} \sum_{\substack{u \sim T, \ d \mid u \\ u \equiv b_2 (\operatorname{mod} C_2)}} |\omega_u \kappa_2(u; b_1)|^2 \ll x^{o(1)} |a_0| \frac{T C_1 (h, i)}{d \gamma_1}, \\
& \sum_{b_1, b_2} \sum_{\substack{v \sim T, \ d \mid v \\ v \equiv b_1 (\operatorname{mod} C_1)}} |\omega'_v \kappa_3(v; b_2)|^2 \ll x^{o(1)} |a_0| \frac{T C_2 (j, k)}{d \gamma_2}, \label{eq:PoulyArbNorms}
\end{align}
where $b_1$ and $b_2$ run over the units modulo $C_1$ and $C_2$, respectively.

\textbf{Parseval's identity.}
Fix $b_1, b_2$. Opening $\kappa_1$, we have
$$
\sum_{\substack{u \sim T, \ d \mid u \\ u \equiv b_2 (\operatorname{mod} C_2)}} \sum_{\substack{v \sim T, \ d \mid v \\ v \equiv b_1 (\operatorname{mod} C_1)}} \omega_u \kappa_2(u; b_1) \omega'_v \kappa_3(v; b_2) \kappa_1 = \frac{1}{\sqrt{C_0}} \sum_{\substack{y (\operatorname{mod} C_0) \\ (y, C_0) = 1}} \mathcal{U}(y) \mathcal{U}'(y),
$$
where
\begin{align}
\nonumber \mathcal{U}(y) :=&\ \sum_{\substack{u \sim T, \ d \mid u \\ u \equiv b_2 (\operatorname{mod} C_2)}} \omega_u \kappa_2(u; b_1) e\left(\frac{a_0 \xi_0 w_2 \ov{u} (h y + i \ov{y})}{C_0}\right), \\
\nonumber \mathcal{U}'(y) :=&\ \sum_{\substack{v \sim T, \ d \mid v \\ v \equiv b_1 (\operatorname{mod} C_1)}} \omega'_v \kappa_3(v; b_2) e\left(- \frac{a_0 \xi_0 w_1 \ov{v} (j y + k \ov{y})}{C_0}\right).
\end{align}
Put $q_1 := C_0/w_2'$. The phase in $\mathcal{U}(y)$ is $e(w_2'' \xi_0 \ov{u} t/q_1)$ with $t := a_0 (h y + i \ov{y})$, and $w_2'' \xi_0$ is a unit modulo $q_1$. The reduction modulo $q_1$ maps the units modulo $C_0$ onto the units modulo $q_1$, with fibres of size $\varphi(C_0)/\varphi(q_1) \leqslant w_2'$, and by Lemma~\ref{lem:PoulyLocal} (ii) the map $y \mapsto a_0 (h y + i \ov{y})$ on the units modulo $q_1$ has fibres of size $\ll x^{o(1)} |a_0| (h, i) d_{*}(q_1)$. By Parseval's identity modulo $q_1$ we get
$$
\sum_{y} |\mathcal{U}(y)|^2 \ll x^{o(1)} |a_0| (h, i) d_{*}(q_1) w_2' q_1 \sum_{z (\operatorname{mod} q_1)} \left| \sum_{\substack{u \sim T, \ d \mid u \\ u \equiv b_2 (\operatorname{mod} C_2), \ \ov{u} \equiv z (\operatorname{mod} q_1)}} \omega_u \kappa_2(u; b_1) \right|^2.
$$
For fixed $z$, the integers $u$ in the inner sum lie in one residue class modulo $q_1 C_2 d \gamma_1$, since $q_1$, $C_2$ and $d \gamma_1$ are pairwise coprime; so there are at most $1 + T/(q_1 C_2 d \gamma_1)$ of them. Since $w_2' q_1 = C_0$, Cauchy--Schwarz inequality gives
$$
\sum_{y} |\mathcal{U}(y)|^2 \ll x^{o(1)} |a_0| (h, i) d_{*}(q_1) \left(C_0 + \frac{w_2' T}{C_2 \gamma_1}\right) \sum_{\substack{u \sim T, \ d \mid u \\ u \equiv b_2 (\operatorname{mod} C_2)}} |\omega_u \kappa_2(u; b_1)|^2,
$$
and in the same way, with $q_2 := C_0/w_1'$,
$$
\sum_{y} |\mathcal{U}'(y)|^2 \ll x^{o(1)} |a_0| (j, k) d_{*}(q_2) \left(C_0 + \frac{w_1' T}{C_1 \gamma_2}\right) \sum_{\substack{v \sim T, \ d \mid v \\ v \equiv b_1 (\operatorname{mod} C_1)}} |\omega'_v \kappa_3(v; b_2)|^2.
$$
We apply Cauchy--Schwarz inequality to the sum over $y$, and then to the sum over $(b_1, b_2)$, and we use \eqref{eq:PoulyArbNorms}. Since $C = C_0 C_1 C_2$ and $\sum_{d \leqslant 2T} 1/d \ll \log x$, we obtain that the contribution of the fixed factorization to the left-hand side of \eqref{eq:PoulyArbS} at $C$ is
$$
\ll x^{o(1)} a_0^2 (h, i) (j, k) \mathfrak{N}(C_0, C_1, C_2), \qquad \mathfrak{N}(C_0, C_1, C_2) := \frac{\sqrt{d_{*}(q_1) d_{*}(q_2)}}{C_0 \sqrt{\gamma_1 \gamma_2}} \sqrt{\left(C_0 + \frac{w_2' T}{C_2 \gamma_1}\right) \left(C_0 + \frac{w_1' T}{C_1 \gamma_2}\right)}.
$$

\textbf{Summation over $C$.}
It remains to sum $\mathfrak{N}(C_0, C_1, C_2)$ over the pairwise coprime triples with $C_0 C_1 C_2 \in (Y_0/8, 2 Y_0)$, $w_1' w_2' \mid C_0$, $w_1'' \mid C_1$ and $w_2'' \mid C_2$, for each of the $\ll x^{o(1)}$ factorizations $w_1 = w_1' w_1''$, $w_2 = w_2' w_2''$. Fix $C_1, C_2$ and put $X_0 := Y_0/(C_1 C_2)$, so that $C_0 \in (X_0/8, 2 X_0)$. Writing $C_0 = w_1' w_2' n$, so that $q_1 = w_1' n$ and $q_2 = w_2' n$, we get from Lemma~\ref{lem:PoulyLocal} (ii) and Cauchy--Schwarz inequality
$$
\sum_{\substack{X_0/8 < C_0 < 2 X_0 \\ w_1' w_2' \mid C_0}} \frac{\sqrt{d_{*}(q_1) d_{*}(q_2)}}{C_0} \leqslant \frac{1}{w_1' w_2'} \left(\sum_{n \asymp X_0/(w_1' w_2')} \frac{d_{*}(w_1' n)}{n}\right)^{1/2} \left(\sum_{n \asymp X_0/(w_1' w_2')} \frac{d_{*}(w_2' n)}{n}\right)^{1/2} \ll \frac{x^{o(1)}}{w_1' w_2'}.
$$
Hence, using $\sqrt{(X_0 + \beta_1)(X_0 + \beta_2)} \leqslant X_0 + \sqrt{X_0 \beta_1} + \sqrt{X_0 \beta_2} + \sqrt{\beta_1 \beta_2}$, we obtain
\begin{align}
\nonumber \sum_{C_0} \mathfrak{N}(C_0, C_1, C_2) \ll&\ x^{o(1)} \frac{Y_0 f_1(C_1) f_1(C_2) + \sqrt{Y_0 T w_2'} f_2(C_1) f_1(C_2)}{w_1' w_2'} \\
\nonumber & + x^{o(1)} \frac{\sqrt{Y_0 T w_1'} f_1(C_1) f_2(C_2) + T \sqrt{w_1' w_2'} f_2(C_1) f_2(C_2)}{w_1' w_2'},
\end{align}
where $f_1(n) := n^{-1} \on{rad}(n)^{-1/2}$ and $f_2(n) := n^{-1/2} \on{rad}(n)^{-1}$. For $f \in \{f_1, f_2\}$ we have $\sum_{k \geqslant 1} f(p^k) \leqslant 4 p^{-3/2}$ for every prime $p$, so that for square-free $b$
$$
\sum_{n \equiv 0 (\operatorname{mod} b)} f(n) \leqslant \prod_{p \mid b} \left(4 p^{-3/2}\right) \prod_{p} \left(1 + 4 p^{-3/2}\right) \ll x^{o(1)} b^{-3/2}.
$$
Applying this with $b = w_1''$ for $C_1$ and with $b = w_2''$ for $C_2$, we get
$$
\sum_{C_0, C_1, C_2} \mathfrak{N}(C_0, C_1, C_2) \ll x^{o(1)} \frac{Y_0 + \sqrt{Y_0 T} (\sqrt{w_1'} + \sqrt{w_2'}) + T \sqrt{w_1' w_2'}}{w_1' w_2' (w_1'' w_2'')^{3/2}}.
$$
Finally, $w_1' w_2' (w_1'' w_2'')^{3/2} \geqslant w_1 w_2$ and $\sqrt{w_1' w_2'} (w_1'' w_2'')^{3/2} \geqslant \sqrt{w_1 w_2}$, and since $w_2 \leqslant 2 w_1 \leqslant 4 w_2$,
$$
\frac{\left(w_2' \sqrt{w_1'} (w_1'' w_2'')^{3/2}\right)^4}{(w_1 w_2)^3} = \frac{w_2' (w_1'' w_2'')^3}{w_1'} \geqslant \frac{w_2}{w_1} \geqslant \frac{1}{2},
$$
and similarly with $w_1$ and $w_2$ interchanged. As $\sqrt{Y_0 T}/(w_1 w_2)^{3/4} \leqslant (Y_0/(w_1 w_2) + T/\sqrt{w_1 w_2})/2$, this proves \eqref{eq:PoulyArbS}, and Lemma~\ref{lem:PoulyArb} follows.
\end{proof}

\subsection{Pouly's estimate for triple convolutions}\label{subsec:PoulyTypeII3}
In this subsection we give a proof of Pouly's estimate for triple convolutions [\cite{Pouly9}, Theorem 1.2] in the form in which it will be used in Section~\ref{sec:improvedpart1}, namely with the Siegel--Walfisz condition [\cite{Pouly9}, Corollary 1.3] and with sequences supported on integers without small prime factors, as in the Type-II$_3$ estimates of \textit{Part 1} [\cite{LRBMultilinear1}, Propositions 8.6 and 8.7]. We follow [\cite{Pouly9}, Sections 9--11], with the dispersion method of \textit{Part 1} [\cite{LRBMultilinear1}, Proposition 4.1] in place of [\cite{Pouly9}, Sections 7--8]; since the coprimality of the two indices of the dispersion method is available there, the auxiliary integers $t, b, D^{*}$ of [\cite{Pouly9}, Sections 8--9] do not occur. In the off-diagonal terms we use Lemma~\ref{lem:PoulyArb}, that is, [\cite{Pouly9}, Theorem 3.1].

\begin{proposition}[Pouly's Type-II$_3$ estimate]\label{prop:PoulyTypeII3}
Let $\vartheta < 1/4$ be admissible. Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $K, L, M > x^{\varepsilon}$,
$$
Q K \leqslant x^{1 - \varepsilon} \qquad \text{and} \qquad Q \leqslant K L (\log x)^{-C},
$$
where $C = C(A, B_0)$ is sufficiently large. Put
$$
\mathfrak{d} := \max\left(1, \frac{K}{M}\right), \qquad \mathfrak{v} := 1 + \frac{Q^2}{M^2 L \mathfrak{d}}, \qquad \mathfrak{w} := 1 + \frac{Q^2 K^2}{M^2 L^3 \mathfrak{d}^2 \mathfrak{v}},
$$
and suppose that
\begin{equation}\label{eq:PoulyTypeII3cond}
\frac{Q K L^4 \mathfrak{d}^3}{x^2} \mathfrak{v} \mathfrak{w}^{\vartheta} \leqslant x^{-\varepsilon}.
\end{equation}
Let $\eta_k, \lambda_l, \beta_m$ be complex sequences with $|\eta_n|, |\lambda_n|, |\beta_n| \leqslant \tau(n)^{B_0}$, supported on integers $n$ with $P^{-}(n) \geqslant z_0$, and assume that $\eta_k$ or $\lambda_l$ satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then
$$
\sum_{\substack{q \sim Q \\ (q, a) = 1}} \left| \sum_{k \sim K} \sum_{l \sim L} \sum_{m \sim M} \eta_k \lambda_l \beta_m \left(\mathbbm{1}_{k l m \equiv a (\operatorname{mod} q)} - \frac{\mathbbm{1}_{(k l m, q) = 1}}{\varphi(q)} \right) \right| \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{proposition}

The condition \eqref{eq:PoulyTypeII3cond} is [\cite{Pouly9}, (1.7)] with $\vartheta$ in place of $\gamma = 7/32$, up to constant factors: for $N = K L$ we have $N K/x \asymp K/M$ and $Q N/x \asymp Q/M$, so that $\mathfrak{d}, \mathfrak{v}, \mathfrak{w}$ correspond to $D, V, W_1$ in [\cite{Pouly9}, (1.6)], and $Q K L^4 = Q N L^3$. The following simpler sufficient condition is [\cite{Pouly9}, Theorem 1.1].
\begin{corollary}\label{cor:PoulyTypeII3}
Let $a$ be a fixed non-zero integer and let $\varepsilon > 0$, $A > 0$, $B_0 > 0$. Let $K, L, M, Q \geqslant 1$ satisfy $K L M \asymp x$, $K, L, M > x^{\varepsilon}$, $L \leqslant K$, $Q \leqslant K L (\log x)^{-C}$ with $C = C(A, B_0)$ sufficiently large, and
$$
Q K \leqslant x^{1 - \varepsilon}, \qquad Q (K L)^{5/2} \leqslant x^{2 - \varepsilon}.
$$
Let $\eta_k, \lambda_l, \beta_m$ be as in Proposition~\ref{prop:PoulyTypeII3}. Then the conclusion of Proposition~\ref{prop:PoulyTypeII3} holds.
\end{corollary}

\begin{remark}\label{rem:PoulyTypeII3}
For $K = L = x^{0.299}$, $M = x^{0.402}$ and $Q = x^{0.503}$ we have $\mathfrak{d} = 1$, $\mathfrak{v}, \mathfrak{w} \asymp 1$ and $Q K L^4/x^2 = x^{-0.002}$, while $Q (K L)^{5/2} = x^{1.998}$; this is the example [\cite{Pouly9}, (1.1)]. For $Q = x^{0.501}$, $K = x^{0.368}$ and $L = x^{0.268}$ we have $\mathfrak{d} = x^{0.004}$, $\mathfrak{v} \asymp x^{0.002}$, $\mathfrak{w} \asymp x^{0.196}$, and the exponent of $x$ on the left-hand side of \eqref{eq:PoulyTypeII3cond} is $-0.045 + 0.196 \vartheta$, which is $-0.002125$ for $\vartheta = 7/32$ [\cite{Pouly9}, Section 1]; here the auxiliary modulus in the proof is larger than $1$. More generally, for $K = L = x^{u}$ and $Q = x^{1/2 + \delta}$ the conditions of Corollary~\ref{cor:PoulyTypeII3} hold, up to the margins, for
$$
\frac{1}{4} + \frac{\delta}{2} < u < \frac{3}{10} - \frac{\delta}{5},
$$
while [\cite{LRBMultilinear1}, Proposition 8.6] requires $7 u < 2$. We also note that $Q K \leqslant x^{1 - \varepsilon/2}$ follows from $Q \leqslant K L$ and $Q (K L)^{5/2} \leqslant x^{2 - \varepsilon}$ if $K \leqslant (K L)^{3/4}$, since then $(Q K)^2 \leqslant Q^2 (K L)^{3/2} \leqslant Q (K L)^{5/2}$.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:PoulyTypeII3}]
We take $\vartheta = 7/32$, which is admissible. If $Q \leqslant x^{1/2} (\log x)^{-B}$ with $B = B(A, B_0)$ sufficiently large, the result follows from the generalized Bombieri--Vinogradov theorem [\cite{MaynardLargeModuliI}, Lemma 8.9], since $\eta_k \lambda_l$ satisfies the Siegel--Walfisz condition, as in the proof of Proposition~\ref{prop:PoulyTypeII3} below. So we may assume $Q > x^{1/2} (\log x)^{-B}$, and we show that \eqref{eq:PoulyTypeII3cond} holds with $\varepsilon/2$ in place of $\varepsilon$ for large $x$. Put $N := K L$ and $F_1 := Q N/x$, so that $Q/M \asymp F_1$ and $Q K L^4 = Q N L^3$.

If $\mathfrak{d} = 1$, then, since $\mathfrak{v} \geqslant 1$ and $K = N/L$, the left-hand side of \eqref{eq:PoulyTypeII3cond} is
$$
\ll \frac{Q N}{x^2} f(L), \qquad f(L) := \left(L^3 + F_1^2 L^2\right) \left(1 + \frac{F_1^2 N^2}{L^5}\right)^{\vartheta}.
$$
Since the logarithmic derivative of $f$ is at least $2 - 5 \vartheta > 0$, $f$ is increasing, and $L \leqslant K$ gives $L \leqslant N^{1/2}$. At $L = N^{1/2}$ we have $F_1^2/L = F_1^2 N^2/L^5 = Q^2 N^{3/2}/x^2 \leqslant Q N^{5/2}/x^2 \leqslant x^{-\varepsilon}$, so that
$$
\frac{Q N}{x^2} f(L) \leqslant \frac{Q N^{5/2}}{x^2} \left(1 + x^{-\varepsilon}\right)^{1 + \vartheta} \leqslant 4 x^{-\varepsilon}.
$$
If $\mathfrak{d} > 1$, then $\mathfrak{d} = K/M \asymp N^2/(x L)$, so that $M^2 L \mathfrak{d} \asymp x^2 N^{-2} \cdot N^2/x = x$ and $\mathfrak{v} \asymp 1 + Q^2/x \ll (\log x)^{2B} Q^2/x$; moreover $M^2 L^3 \mathfrak{d}^2 \asymp K^2 L^3$, so that $\mathfrak{w} \ll 1 + Q^2/(L^3 \mathfrak{v}) \ll 1 + x/L^3 \ll x$, since $\mathfrak{v} \gg Q^2/x$. Hence the left-hand side of \eqref{eq:PoulyTypeII3cond} is
$$
\ll (\log x)^{2B} \frac{Q K L^4}{x^2} \left(\frac{N^2}{x L}\right)^3 \frac{Q^2}{x} x^{\vartheta} = (\log x)^{2B} \frac{Q^3 N^7}{x^{6 - \vartheta}} \leqslant (\log x)^{2B} N^{-1/2} x^{\vartheta - 3 \varepsilon} \ll x^{\vartheta - 1/4 - 3\varepsilon} (\log x)^{5B/2},
$$
by $Q^3 N^{15/2} \leqslant x^{6 - 3 \varepsilon}$ and $N \geqslant Q > x^{1/2} (\log x)^{-B}$. Since $\vartheta < 1/4$, \eqref{eq:PoulyTypeII3cond} holds with $\varepsilon/2$ in place of $\varepsilon$ in both cases, and Proposition~\ref{prop:PoulyTypeII3} applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:PoulyTypeII3}]
Put $N := K L$, so that $M N \asymp x$, and $\nu_0 := \varepsilon/20$. We may assume that $\varepsilon$ is sufficiently small, and we write $C'$ for the constant $C(A, B_0)$ of [\cite{LRBMultilinear1}, Proposition 4.1]; we assume that $C \geqslant C' + 1$.

\textbf{Reductions.}
As in the proof of [\cite{MaynardLargeModuliI}, Proposition 8.3], by [\cite{MaynardLargeModuliI}, Lemmas 8.7, 8.10 and 13.7] we may assume that the sequences $\eta_k, \lambda_l, \beta_m$ are $1$-bounded. The sequence
$$
\alpha_n := \sum_{\substack{k l = n \\ k \sim K, \ l \sim L}} \eta_k \lambda_l
$$
is supported on integers $n \in (N, 4N]$ with $P^{-}(n) \geqslant z_0$, satisfies $|\alpha_n| \leqslant \tau(n)$, and satisfies the Siegel--Walfisz condition, since $\eta_k$ or $\lambda_l$ does and the other variable runs over its full range. By the generalized Bombieri--Vinogradov theorem [\cite{MaynardLargeModuliI}, Lemma 8.9] we may assume that $Q > x^{1/2} (\log x)^{-B}$, where $B = B(A, B_0)$. Since $\mathfrak{d} \geqslant K/M \gg K^2 L/x$ and $\mathfrak{v}, \mathfrak{w} \geqslant 1$, the left-hand side of \eqref{eq:PoulyTypeII3cond} is $\gg Q K L^4 (K^2 L/x)^3/x^2 = Q N^7/x^5$. Hence
\begin{equation}\label{eq:PoulyN}
N \leqslant x^{9/14 + o(1)}, \qquad M \geqslant x^{5/14 - o(1)}, \qquad \frac{K}{Q} \leqslant \frac{x^{1 - \varepsilon}}{Q^2} \leqslant x^{-\varepsilon} (\log x)^{2B}, \qquad \frac{Q}{M L} \asymp \frac{Q K}{x} \leqslant x^{-\varepsilon}.
\end{equation}
We put $E := 1$ if $K \leqslant x^{-\nu_0} M$, and $E := x^{2 \nu_0} \mathfrak{d}$ otherwise. In the second case $\mathfrak{d} \leqslant x^{\nu_0} K/M$, so that $Q E/N \leqslant x^{3 \nu_0} Q K/(M N) \ll x^{3 \nu_0 - \varepsilon}$. Hence in both cases
\begin{equation}\label{eq:PoulyE}
\mathfrak{d} \leqslant E \leqslant x^{2 \nu_0} \mathfrak{d}, \qquad \frac{K}{M E} \leqslant x^{-\nu_0}, \qquad N > Q E (\log x)^{C'},
\end{equation}
where the middle inequality follows from $\mathfrak{d} \geqslant K/M$. We remove the absolute values by coefficients of modulus at most $1$, and we apply [\cite{LRBMultilinear1}, Proposition 4.1] with this $E$ and with $D = R = 1$, that is, without the variables $d$ and $r$ (and with $e = 1$ if $E = 1$), as [\cite{MaynardLargeModuliI}, Proposition 14.4] is applied in the proof of [\cite{MaynardLargeModuliI}, Proposition 8.3]; the support of $\alpha_n$ in $(N, 4N]$ instead of $(N, 2N]$ does not affect its proof, and $M > (\log x)^{C'}$ by \eqref{eq:PoulyN}. Thus it suffices to show that
\begin{equation}\label{eq:PoulyE12}
\cE_1, \cE_2 \ll \frac{N^2}{Q x^{\eta}}
\end{equation}
for some fixed $\eta > 0$, where $\cE_1, \cE_2$ are the sums of [\cite{LRBMultilinear1}, Proposition 4.1] with $d = r_1 = r_2 = 1$ and $\lambda_{d,r} = 1$, so that $H_1 = H_2 = Q (\log x)^5/M$. The proof of [\cite{LRBMultilinear1}, Lemma 5.1] uses only $|\alpha_n| \leqslant x^{o(1)}$; since $N^{3/2} \leqslant x^{27/28 + o(1)}$ and $Q \leqslant N$ by \eqref{eq:PoulyN}, it gives \eqref{eq:PoulyE12} for $\cE_1$ with $\eta = 1/100$. It remains to treat
\begin{align}
\nonumber \cE_2 = \sum_{e \sim E} \mu^2(e) \sum_{\substack{q \\ (q, a) = 1}} \psi_0\left(\frac{q}{Q}\right) \frac{1}{q} & \sum_{\substack{n_1, n_2 \\ n_1 \equiv n_2 (\operatorname{mod} q e) \\ (n_1, n_2) = 1, \ |n_1 - n_2| \geqslant N/(\log x)^{C'}}} \alpha_{n_1} \ov{\alpha_{n_2}} \\
\nonumber & \times \sum_{1 \leqslant |h| \leqslant H_2} \widehat{\psi}_0\left(\frac{h M}{q}\right) e\left(a h \frac{n_1 - n_2}{q} \cdot \frac{\ov{n_2}}{n_1}\right) e\left(\frac{a h}{q n_1}\right).
\end{align}

\textbf{New variables.}
We remove the condition $(q, a) = 1$ by M\"obius inversion, and we fix the square-free divisor $d_0$ of $a$ with $d_0 \mid q$. For $n_1, n_2$ as in $\cE_2$ we put $f := (n_1 - n_2)/(q e) \in \Z \setminus \{0\}$, $\sigma := \operatorname{sgn}(f)$ and $r := d_0 |f|$. Given $d_0, \sigma, e, n_1, n_2$, the integers $q$ with $d_0 \mid q$ and $q e \mid n_1 - n_2$ correspond bijectively to the positive multiples $r$ of $d_0$ with $e r \mid n_1 - n_2$, via $q = d_0 (n_1 - n_2)/(\sigma e r)$; moreover $(n_1 - n_2)/q = \sigma e r/d_0$, so that with $a' := \sigma a/d_0 \in \Z \setminus \{0\}$ the first phase in $\cE_2$ is $e(a' h e r \ov{n_2}/n_1)$. Since $q \in [Q/2, 5Q/2]$ on the support of $\psi_0(q/Q)$, we have
$$
\frac{N}{5 Q E (\log x)^{C'}} \leqslant r \leqslant \frac{6 |a| N}{Q E}.
$$
We split $n_1 = c$ into the two ranges $c \sim N_1$ with $N_1 \in \{N, 2N\}$, the values of $r$ into $O(\log x)$ dyadic intervals $r \sim R_0$, and the values of $|h|$ into $O(\log x)$ dyadic intervals $|h| \sim H$ with $1/2 \leqslant H \leqslant H_2$, and we fix $d_0$, $\sigma$, the sign of $h$, $N_1$, $R_0$ and $H$. We write $n_2 = k l$ with $k \sim K$ and $l \sim L$. Then $(c, k l) = 1$, and the congruence $k l \equiv c \pmod{e r}$ implies $(c, e r) = (k l, e r) = 1$.

\textbf{Separation of the variables.}
Let $\chi_2$ be a fixed smooth function with $\chi_2(y) = 0$ for $y \leqslant 1/2$ and $\chi_2(y) = 1$ for $y \geqslant 1$. For fixed $c$ and $r$ and for $(t_1, t_2, t_3) \in [N, 4N] \times [E, 2E] \times [H, 2H]$ we put $\tilde{q} := d_0 (c - t_1)/(\sigma t_2 r)$ and
$$
G_{c,r}(t_1, t_2, t_3) := \frac{Q}{\tilde{q}} \psi_0\left(\frac{\tilde{q}}{Q}\right) \widehat{\psi}_0\left(\pm \frac{t_3 M}{\tilde{q}}\right) e\left(\pm \frac{a t_3}{\tilde{q} c}\right) \chi_2\left(\frac{\sigma (c - t_1) (\log x)^{C'}}{N}\right),
$$
where $\pm$ is the sign of $h$. Then the summand in $\cE_2$ is $Q^{-1} \alpha_c \ov{\alpha_{k l}} G_{c,r}(k l, e, |h|) e(a' h e r \ov{k l}/c)$, restricted by the sharp condition $\sigma (c - k l) \geqslant N/(\log x)^{C'}$. On the support of $G_{c,r}$ we have $\tilde{q} \asymp Q$ and $|c - t_1| \geqslant N/(2 (\log x)^{C'})$, and since $y \widehat{\psi}_0'(y) \ll 1$, we get
$$
\frac{\partial^{j_1 + j_2 + j_3}}{\partial t_1^{j_1} \partial t_2^{j_2} \partial t_3^{j_3}} G_{c,r}(t_1, t_2, t_3) \ll (\log x)^{O(1)} \left(\frac{(\log x)^{C'}}{N}\right)^{j_1} E^{-j_2} H^{-j_3} \qquad (j_1, j_2, j_3 \in \{0, 1\}).
$$
By the fundamental theorem of calculus in each variable, starting from the corner $(4N, 2E, 2H)$, $G_{c,r}(t_1, t_2, t_3)$ is a linear combination, with coefficients $\pm 1$, of the integrals
$$
\int \frac{\partial^{|\mathcal{S}|} G_{c,r}}{\prod_{i \in \mathcal{S}} \partial t_i}(\mathbf{s}) \prod_{i \in \mathcal{S}} \mathbbm{1}_{t_i \leqslant s_i} \dd s_{\mathcal{S}} \qquad (\mathcal{S} \subseteq \{1, 2, 3\}),
$$
where $\mathbf{s}$ has the coordinates $s_i$ for $i \in \mathcal{S}$ and the coordinates of the corner for $i \notin \mathcal{S}$, and $s_i$ runs over the interval of $t_i$; by the derivative bounds, the total mass of each of these integrals is $\ll (\log x)^{O(1)}$, uniformly in $c$ and $r$. For fixed $c$, $k$ and $s_1$, the conditions $l \sim L$, $N < k l \leqslant 4N$, $\sigma (c - k l) \geqslant N/(\log x)^{C'}$ and, if $1 \in \mathcal{S}$, $k l \leqslant s_1$ define an interval $\mathcal{I}$ of integers $l$. With $P_L := 2 \lfloor L \rfloor + 1$ we expand
$$
\mathbbm{1}_{l \in \mathcal{I}} = \sum_{|j_0| \leqslant L} \hat{c}_{j_0} e\left(\frac{j_0 l}{P_L}\right) \qquad (l \sim L), \qquad \hat{c}_{j_0} \ll \frac{1}{1 + |j_0|},
$$
where the coefficients $\hat{c}_{j_0}$ depend on $c, k, s_1$. The remaining conditions on $e$ and $h$ are intervals which do not depend on $c, k, r$. Hence $|\cE_2|$ is at most $(\log x)^{O(1)}$ times the maximum, over $\mathcal{S}$, the $s_i$ and $j_0$, of
$$
\frac{1}{Q} \sum_{r \sim R_0} \sum_{c \sim N_1} \sum_{\substack{k \sim K \\ (k, c) = 1}} \tau(c) \left| \sum_{e} \sum_{\substack{l \sim L \\ (l, c) = 1}} \sum_{h} b_{e,l,h} \mathbbm{1}_{k l \equiv c (\operatorname{mod} e r)} e\left(\frac{a' h e r \ov{k l}}{c}\right) \right|,
$$
where $b_{e,l,h} := \omega_e \ov{\lambda_l} e(j_0 l/P_L) \mathbbm{1}_{\mathcal{H}}(h)$, with $\omega_e := \mu^2(e) \mathbbm{1}_{e \in \mathcal{I}_E}$ for some interval $\mathcal{I}_E \subseteq (E, 2E]$ (if $E = 1$, then $\omega_e = \mathbbm{1}_{e = 1}$), and where $\mathbbm{1}_{\mathcal{H}}$ is the indicator function of some interval $\mathcal{H}$ of integers $h$ with $|h| \sim H$ and the fixed sign. These weights are $1$-bounded and do not depend on $c, k, r$.

\textbf{Cauchy--Schwarz inequality.}
We apply Cauchy--Schwarz inequality to the sum over $r, c, k$, with the weights $1/r$ and $r$. Since $\sum_{r \sim R_0} r^{-1} \sum_{c \sim N_1} \tau(c)^2 \sum_{k \sim K} 1 \ll (\log x)^{O(1)} N K$, we get
$$
|\cE_2| \ll x^{o(1)} \frac{(N K)^{1/2}}{Q} \max \mathscr{B}^{1/2},
$$
where, after the insertion of the smooth majorants $\psi_0(c/N_1)$ and $\psi_0(k/K)$ by positivity,
$$
\mathscr{B} := \sum_{r \sim R_0} r \sum_{\substack{c \\ (c, r) = 1}} \psi_0\left(\frac{c}{N_1}\right) \sum_{\substack{k \\ (k, c) = 1}} \psi_0\left(\frac{k}{K}\right) \left| \sum_{e} \sum_{\substack{l \sim L \\ (l, c) = 1}} \sum_{h} b_{e,l,h} \mathbbm{1}_{k l \equiv c (\operatorname{mod} e r)} e\left(\frac{a' h e r \ov{k l}}{c}\right) \right|^2.
$$
Since $(N K)^{1/2} (K^2 L^3)^{1/2} = N^2$, \eqref{eq:PoulyE12} for $\cE_2$ follows if we show that
\begin{equation}\label{eq:PoulyBtarget}
\mathscr{B} \ll K^2 L^3 x^{-3 \eta}
\end{equation}
for some fixed $\eta > 0$. We note that $\mathscr{B} \ll x^{o(1)} K^2 L^3 H^2$ trivially.

\textbf{Opening the square.}
We open the square, with two copies $(e, l, h)$ and $(e', l', h')$ of the inner variables. As noted above, the terms with $k l \equiv c \pmod{e r}$ and $(c, k l) = 1$ satisfy $(c, e) = (l, e r) = 1$. We put
$$
z := (e, e'), \qquad e = z e_1, \qquad e' = z e_2, \qquad g := (l, l'), \qquad l = g u, \qquad l' = g v,
$$
so that $(e_1, e_2) = (u, v) = 1$, and
$$
W_0 := r z e_1 e_2, \qquad P_0 := g u v e_1 e_2, \qquad \mu := e_1 h v - e_2 h' u.
$$
Since $(c l l', r z) = 1$, the congruences $k \equiv c \ov{l} \pmod{e r}$ and $k \equiv c \ov{l'} \pmod{e' r}$ are compatible if and only if $l \equiv l' \pmod{r z}$, that is, $r z \mid u - v$, since $(g, r z) = 1$. In this case they are equivalent to $k \equiv c b_0 \pmod{W_0}$, where $b_0$ is the unit modulo $W_0 = [e r, e' r]$ with $b_0 \equiv \ov{l} \pmod{e r}$ and $b_0 \equiv \ov{l'} \pmod{e' r}$; it does not depend on $c$. Moreover
$$
\frac{h e r}{l} - \frac{h' e' r}{l'} = \frac{r z (e_1 h v - e_2 h' u)}{g u v} = \frac{W_0 \mu}{P_0},
$$
and since $(c, P_0) = 1$, the product of the two phases is $e(a' \mu W_0 \ov{P_0 k}/c)$. Hence
$$
\mathscr{B} = \sum_{r \sim R_0} r \sum_{\substack{(e, l, h), (e', l', h') \\ (l, e r) = (l', e' r) = 1, \ r z \mid u - v}} b_{e,l,h} \ov{b_{e',l',h'}} \sum_{\substack{c \\ (c, r P_0 z) = 1}} \psi_0\left(\frac{c}{N_1}\right) \sum_{\substack{k \equiv c b_0 (\operatorname{mod} W_0) \\ (k, c) = 1}} \psi_0\left(\frac{k}{K}\right) e\left(\frac{a' \mu W_0 \ov{P_0 k}}{c}\right).
$$

\textbf{The terms with $\mu = 0$.}
If $\mu = 0$, then $h e l' = h' e' l$. The number of $6$-tuples $(e, l, h, e', l', h')$ with $h e l' = h' e' l$ is $\ll x^{o(1)} H E L$, since the number of factorizations of an integer into three factors is $\ll x^{o(1)}$. For fixed $r$, $k$ and such a $6$-tuple, the condition $c \equiv k l \pmod{e r}$ leaves $\ll N/(R_0 E)$ values of $c$, since $N/(R_0 E) \gg Q$. Hence these terms contribute
$$
\ll x^{o(1)} R_0^2 \cdot K \cdot \frac{N}{R_0 E} \cdot H E L = x^{o(1)} K^2 L^3 \frac{R_0 H}{L} \ll x^{o(1)} K^2 L^3 \frac{K}{M E} \leqslant x^{o(1) - \nu_0} K^2 L^3,
$$
since $R_0 H \ll x^{o(1)} (N/(Q E)) (Q/M) = x^{o(1)} K L/(M E)$, and by \eqref{eq:PoulyE}.

\textbf{Poisson summation.}
Let $\mu \neq 0$. The classes $k$ modulo $c W_0$ with $k \equiv c b_0 \pmod{W_0}$ and $(k, c) = 1$ are $k = c b_0 + W_0 y$, where $y$ runs over the units modulo $c$; for them $\ov{P_0 k} \equiv \ov{P_0 W_0 y} \pmod{c}$. By Poisson summation [\cite{MaynardLargeModuliI}, Lemma 13.4], the sum over $k$ is
$$
\frac{K}{c W_0} \sum_{|j| \leqslant J_0} \widehat{\psi}_0\left(\frac{j K}{c W_0}\right) e\left(\frac{j b_0}{W_0}\right) S(a' \mu \ov{P_0}, j; c) + O(x^{-100}), \qquad J_0 := \frac{c W_0}{K} (\log x)^5.
$$
For $j = 0$ we have $|S(a' \mu \ov{P_0}, 0; c)| \leqslant (a' \mu, c)$, and $\sum_{c \leqslant 3 N_1} (a' \mu, c)/c \ll x^{o(1)}$. Since $r/W_0 = 1/(z e_1 e_2) \ll z/E^2$, the terms with $j = 0$ contribute $\ll x^{o(1)} K z/E^2$ to $\mathscr{B}$ for each $r$ and each $6$-tuple. If $l \neq l'$, then for given $l, l'$ there are $\ll x^{o(1)}$ pairs $(r, z)$ with $r z \mid l - l'$, and $\ll (E/z)^2$ pairs $(e_1, e_2)$; if $l = l'$, there are $\ll R_0$ values of $r$, and $\sum_{z \leqslant 2E} z^{-1} \ll \log x$. Hence the terms with $j = 0$ contribute
$$
\ll x^{o(1)} K H^2 (L^2 + R_0 L) \ll x^{o(1)} K^2 L^3 \frac{H^2}{N} \ll x^{o(1)} K^2 L^3 \frac{Q^2 N}{x^2} \leqslant x^{o(1) - 1/14} K^2 L^3,
$$
since $R_0 \ll x^{o(1)} N/(Q E) \leqslant x^{o(1)} L$ by \eqref{eq:PoulyN}, $H \leqslant H_2$ and $Q \leqslant N \leqslant x^{9/14 + o(1)}$.

\textbf{Kloosterman sums.}
Let $\psi: \R \to [0, 1]$ be a smooth function supported on $[1, 2]$ with $\sum_{Z \in \mathcal{Z}} \psi(t/Z) = 1$ for all $t > 0$, where $\mathcal{Z} := \{2^{i/2} : i \in \Z\}$. (If $\psi_1 \geqslant 0$ is smooth, supported on $[1, 2]$ and positive on $(1, 2)$, then $\Psi_1(t) := \sum_{Z \in \mathcal{Z}} \psi_1(t/Z)$ is smooth and positive on $(0, \infty)$, since every interval $(t/2, t)$ contains an element of $\mathcal{Z}$, and $\Psi_1(t/Z) = \Psi_1(t)$ for $Z \in \mathcal{Z}$; we may take $\psi := \psi_1/\Psi_1$.) Using $S(-m, n; c) = S(m, -n; c)$, we decompose the terms with $\mu \neq 0$ and $j \neq 0$ according to the signs $\epsilon_1, \epsilon_2 \in \{\pm 1\}$ of $a' \mu$ and $j$, and according to the weights $\psi(|a' \mu|/Z_1)$ and $\psi(|j|/Z_2)$ with $Z_1, Z_2 \in \mathcal{Z}$. Only $O((\log x)^2)$ pairs $(Z_1, Z_2)$ occur, since
$$
Z_1 \leqslant |a' \mu| \leqslant Z_1^{+} := \frac{16 |a| H E L}{g z}, \qquad Z_2 \leqslant J_0 \leqslant x^{o(1)} L W_0^{+}, \qquad W_0^{+} := \frac{8 R_0 E^2}{z} \geqslant W_0.
$$
We remove the condition $(c, r z) = 1$ by M\"obius inversion; since $(c, P_0) = 1$ is kept, only the divisors $s$ of $(c, r z)$ with $(s, P_0) = 1$ occur. We call a tuple $(r, z, e_1, e_2, g, u, v, s)$ with these properties a \textit{level}, and we put $q_0 := s P_0$. For a fixed level we write $c = s c'$ and apply Lemma~\ref{lem:PoulyKuz} with $(q, r, s)$ replaced by $(q_0, P_0, s)$, which is allowed since $P_0 \geqslant l > L \geqslant 2$ and $(P_0, s) = 1$, with $C_1 := N_1/s$,
$$
\mathfrak{a}_m := \psi\left(\frac{m}{Z_1}\right) \sum_{\substack{h, h' \\ a' \mu = \epsilon_1 m}} b_{z e_1, g u, h} \ov{b_{z e_2, g v, h'}}, \qquad \mathfrak{b}_n := \psi\left(\frac{n}{Z_2}\right) e\left(\frac{\epsilon_2 n b_0}{W_0}\right),
$$
and with
$$
\Phi(y_1, y_2, y_3) := \chi_1(y_1) \chi_1(y_2) \frac{\psi_0(y_3)}{y_3} \widehat{\psi}_0\left(\frac{\epsilon_2 Z_2 K y_2}{N_1 W_0 y_3}\right),
$$
where $\chi_1$ is as in the proof of Lemma~\ref{lem:PoulyArb}; here $m$ and $n$ denote new variables. Since $Z_2 K/(N_1 W_0) \ll (\log x)^5$, the derivatives of $\Phi$ are bounded by $(\log x)^{O(1)}$. The factor $K/(c W_0) = (K/(N_1 W_0)) \cdot N_1/c$, the weight $r$ in $\mathscr{B}$ and the factor $C_1 s \sqrt{P_0} = N_1 \sqrt{P_0}$ in Lemma~\ref{lem:PoulyKuz} combine to $r K \sqrt{P_0}/W_0 = K \sqrt{P_0}/(z e_1 e_2)$. Collecting the above estimates, we obtain
\begin{equation}\label{eq:PoulyBK}
\mathscr{B} \ll x^{o(1)} K^2 L^3 \left(x^{-\nu_0} + x^{-1/14}\right) + x^{o(1)} \max_{Z_1, Z_2, \epsilon_1, \epsilon_2} \sum_{z, e_1, e_2, g} \frac{K}{z e_1 e_2} \iint_{\R^2} \frac{\sum_{(r, u, v, s)} \sqrt{P_0} \left(\mathcal{V} + \mathcal{X}(\zeta_1, \zeta_2)\right)}{(1 + |\zeta_1|)^{A_0} (1 + |\zeta_2|)^{A_0}} \dd \zeta_1 \dd \zeta_2,
\end{equation}
where $A_0$ is any fixed number, the inner sum is over the levels with the given $z, e_1, e_2, g$, and $\mathcal{V}$, $\mathcal{X}(\zeta_1, \zeta_2)$ are as in Lemma~\ref{lem:PoulyKuz} for the level, with
$$
X := \frac{N_1 \sqrt{P_0}}{\sqrt{Z_1 Z_2}}, \qquad \mathcal{X}(\zeta_1, \zeta_2) = \sum_{\phi \in \cB_{\mathrm{exc}}(q_0)} X^{\vartheta_\phi} |\mathcal{A}_\phi(\zeta_1)| |\mathcal{B}_\phi(\zeta_2)|,
$$
$$
\mathcal{A}_\phi(\zeta_1) := \sum_m \mathfrak{a}_m e\left(\frac{m \zeta_1}{Z_1}\right) \varrho_\phi(m), \qquad \mathcal{B}_\phi(\zeta_2) := \sum_n \mathfrak{b}_n e\left(\frac{n \zeta_2}{Z_2}\right) \varrho_{\phi, 1/s}(\pm n).
$$
We record the sizes of the parameters. For every level we have $L^2 E^2/(g z^2) \leqslant P_0 \leqslant q_0$ and $P_0 \leqslant 16 L^2 E^2/(g z^2)$, $X \geqslant 1$ (indeed $Z_1^{+} L W_0^{+}/(N^2 P_0) \ll x^{o(1)} H R_0 E/N^2 \ll x^{o(1)}/(M N)$), and
\begin{equation}\label{eq:PoulySizes}
\frac{Z_1}{q_0} \ll \frac{H}{L}, \qquad \frac{Z_2}{q_0} \ll x^{o(1)} \frac{R_0 g z}{L} \ll x^{o(1) - \varepsilon} g, \qquad \|\mathfrak{a}\|^2 \ll H^2 \left(1 + \frac{g z H}{L E}\right), \qquad \|\mathfrak{b}\|^2 \leqslant 2 Z_2,
\end{equation}
where we used $R_0 z \leqslant 2 R_0 E \ll x^{o(1)} N/Q \leqslant x^{o(1) - \varepsilon} L$ by \eqref{eq:PoulyN}, and, for the norm of $\mathfrak{a}$, that the pairs $(h, h')$ with a given value of $e_1 h v - e_2 h' u$ differ by multiples of $(e_2 u, e_1 v)$, where $e_2 u > E L/(g z)$. Finally, by Lemma~\ref{lem:PoulyAL} and Lemma~\ref{lem:PoulySingle} (ii) with $\alpha := \epsilon_2 b_0/W_0 + \zeta_2/Z_2$ and $W_1 := W_0$, for which $W_1 + Z_2 \|W_1 \alpha\| \leqslant W_0 (1 + |\zeta_2|)$, we have for every level
\begin{equation}\label{eq:PoulyBside}
\sum_{\phi \in \cB_{\mathrm{exc}}(q_0)} Y_2^{\vartheta_\phi} |\mathcal{B}_\phi(\zeta_2)|^2 \ll x^{o(1)} \left(1 + \frac{Z_2}{q_0}\right) Z_2, \qquad Y_2 := \max\left(1, \frac{q_0}{W_0 (1 + |\zeta_2|)}\right).
\end{equation}
For $Y_1, Y_2 \geqslant 1$ we have $X^{\vartheta_\phi} \leqslant (Y_1 Y_2)^{\vartheta_\phi/2} (1 + X^2/(Y_1 Y_2))^{\vartheta/2}$, and $X^2/Y_2 \leqslant N_1^2 W_0 (1 + |\zeta_2|)/(Z_1 Z_2)$, since $P_0 \leqslant q_0$. Moreover, for $\beta \geqslant 0$ and $Z_2 \leqslant x^{o(1)} L W_0^{+}$ we have
\begin{equation}\label{eq:PoulyMono}
Z_2^{1/2} \left(1 + \frac{\beta L W_0^{+}}{Z_2}\right)^{\vartheta/2} \leqslant (1 + \beta)^{\vartheta/2} Z_2^{1/2} \left(1 + \frac{L W_0^{+}}{Z_2}\right)^{\vartheta/2} \ll x^{o(1)} (1 + \beta)^{\vartheta/2} (L W_0^{+})^{1/2},
\end{equation}
since $Z_2^{(1 - \vartheta)/2} (L W_0^{+})^{\vartheta/2}$ is increasing in $Z_2$.

\textbf{Equal indices.}
Consider the levels with $l = l'$, so that $g = l \sim L$ and $u = v = 1$. We use Lemma~\ref{lem:PoulySingle} (i) with $Y_1 := \max(1, q_0/Z_1)$, so that $Y_1 Z_1 \geqslant q_0 \geqslant P_0$, and \eqref{eq:PoulyBside}. Then
$$
\frac{X^2}{Y_1 Y_2} \leqslant \frac{N_1^2 W_0 (1 + |\zeta_2|)}{P_0 Z_2} \leqslant \frac{4 N^2 r z (1 + |\zeta_2|)}{l Z_2} \leqslant (1 + |\zeta_2|) \frac{K^2 z^2}{E^2} \cdot \frac{L W_0^{+}}{Z_2}.
$$
By Cauchy--Schwarz inequality over $\phi$, \eqref{eq:PoulySizes} and \eqref{eq:PoulyMono}, and since $\|\mathfrak{a}\|^2 \ll H^3$, $1 + Z_2/q_0 \ll x^{o(1)} (1 + R_0 z)$ for these levels and $z \leqslant 2E$,
$$
\mathcal{X}(\zeta_1, \zeta_2) \ll x^{o(1)} (1 + |\zeta_2|)^{\vartheta/2} \left(1 + \frac{K z}{E}\right)^{\vartheta} (L W_0^{+})^{1/2} H^{3/2} (1 + R_0 z)^{1/2} \ll x^{o(1)} (1 + |\zeta_2|)^{\vartheta/2} K^{\vartheta} E R_0 H^{3/2} L^{1/2},
$$
and the same bound holds for $\mathcal{V}$. Since $K \sqrt{P_0}/(z e_1 e_2) \ll K L^{1/2}/E$, and since there are $\ll x^{o(1)} R_0 L (E/z)^2$ such levels for a given $z$, the contribution of these levels to \eqref{eq:PoulyBK} is
$$
\ll x^{o(1)} \sum_{z \leqslant 2E} \frac{R_0 L E^2}{z^2} \cdot \frac{K L^{1/2}}{E} \cdot K^{\vartheta} E R_0 H^{3/2} L^{1/2} \ll x^{o(1)} K^{1 + \vartheta} L^2 (R_0 E)^2 H^{3/2}.
$$
By $R_0 E \ll x^{o(1)} N/Q$, $H \ll x^{o(1)} Q/M \asymp x^{o(1)} Q N/x$, $K \leqslant x^{1 - \varepsilon}/Q$, $Q > x^{1/2} (\log x)^{-B}$ and \eqref{eq:PoulyN}, this is
$$
\ll x^{o(1)} K^2 L^3 \cdot K^{\vartheta} \frac{N^{5/2}}{Q^{1/2} x^{3/2}} \leqslant x^{o(1)} K^2 L^3 \cdot x^{\vartheta/2 - 1/4 + 45/28 - 3/2} = x^{\vartheta/2 - 1/7 + o(1)} K^2 L^3.
$$

\textbf{Distinct indices.}
Now we fix $z, e_1, e_2, g$ and consider the levels with $l \neq l'$, so that $u \neq v$. We put $T := L/g$, so that $u, v \sim T$, and
$$
V_H := 1 + \frac{H^2}{L E}, \qquad W_H := 1 + \frac{H^2 K^2}{V_H L^3 E^2}, \qquad Y_1 := \max\left(1, \frac{K^2 L}{Z_1 g^3 z^2 W_H}\right).
$$
We claim that
\begin{equation}\label{eq:PoulyAside}
\sum_{(r, u, v, s)} \sum_{\phi \in \cB_{\mathrm{exc}}(q_0)} Y_1^{\vartheta_\phi} |\mathcal{A}_\phi(\zeta_1)|^2 \ll x^{o(1)} T^2 H^2 g z V_H,
\end{equation}
the sum being over the levels with the fixed $z, e_1, e_2, g$ and $u \neq v$. Every triple $(u, v, s)$ occurs for $\ll x^{o(1)}$ values of $r$, since $r \mid (u - v)/z$, and the coefficients $\mathfrak{a}_m$ depend only on $u, v$. If $Y_1 = 1$, \eqref{eq:PoulyAside} follows from Lemma~\ref{lem:PoulySingle} (i) with $Y = 1$ and \eqref{eq:PoulySizes}, since $g z H/(L E) \leqslant 2 g z H^2/(L E)$. If $Y_1 > 1$, we apply Lemma~\ref{lem:PoulyArb} with $(w_1, w_2) := (e_2, e_1)$, $a_0 := \epsilon_1 a'$, $Z := Z_1$, $\zeta_0 := \zeta_1$, $c_{h,h'} := \mathbbm{1}_{\mathcal{H}}(h) \mathbbm{1}_{\mathcal{H}}(h')$, $p_{h,h'}(u) := \omega_{z e_1} \ov{\lambda_{g u}} e(j_0 g u/P_L)$ and $p'_{h,h'}(v) := \ov{\omega_{z e_2} \ov{\lambda_{g v}} e(j_0 g v/P_L)}$, where the condition $a' \mu = \epsilon_1 m$ reads $a_0 (w_2 h v - w_1 h' u) = m$. The hypotheses of Lemma~\ref{lem:PoulyArb} hold: $e_1, e_2 \in (E/z, 2E/z]$ (or $e_1 = e_2 = 1$), $(l, e r) = (l', e' r) = 1$ gives $(e_1, u) = (e_2, v) = 1$, and $s \mid r z \mid u - v$. We have $\sum |c_{h,h'}|^2 \ll H^2$, $g e_1 e_2 T^2 \geqslant L^2 E^2/(g z^2)$, $Z_1/(g e_1 e_2 T^2) \ll H/L$, $H/(T \max(e_1, e_2)) \leqslant g z H/(L E) \leqslant 2 g z H^2/(L E)$, $T/\sqrt{e_1 e_2} \leqslant T^2 g z/(L E)$ and
$$
\frac{Y_1 Z_1}{T^2 e_1 e_2} \leqslant T^2 \cdot \frac{g^4 z^2}{L^4 E^2} \cdot \frac{K^2 L}{g^3 z^2 W_H} = T^2 \cdot \frac{g H^2 K^2}{H^2 L^3 E^2 W_H} \leqslant T^2 \cdot \frac{g V_H}{H^2},
$$
by the definition of $W_H$. Hence Lemma~\ref{lem:PoulyArb} gives \eqref{eq:PoulyAside}. Moreover, by \eqref{eq:PoulyBside} and \eqref{eq:PoulySizes}, and since there are $\ll x^{o(1)} T^2$ levels with the fixed $z, e_1, e_2, g$ and $u \neq v$,
\begin{equation}\label{eq:PoulyBside2}
\sum_{(r, u, v, s)} \sum_{\phi \in \cB_{\mathrm{exc}}(q_0)} Y_2^{\vartheta_\phi} |\mathcal{B}_\phi(\zeta_2)|^2 \ll x^{o(1)} T^2 g Z_2.
\end{equation}
Since $Y_1 Z_1 \geqslant K^2 L/(g^3 z^2 W_H)$ and $W_0 \leqslant W_0^{+}$, we have
$$
\frac{X^2}{Y_1 Y_2} \leqslant \frac{N_1^2 W_0^{+} (1 + |\zeta_2|)}{Z_1 Z_2 Y_1} \leqslant 4 (1 + |\zeta_2|) g^3 z^2 W_H \frac{L W_0^{+}}{Z_2}.
$$
By $X^{\vartheta_\phi} \leqslant (Y_1 Y_2)^{\vartheta_\phi/2} (1 + X^2/(Y_1 Y_2))^{\vartheta/2}$, Cauchy--Schwarz inequality over the levels and $\phi$, \eqref{eq:PoulyAside}, \eqref{eq:PoulyBside2} and \eqref{eq:PoulyMono}, and since $g^3 z^2 W_H \geqslant 1$, we get
$$
\sum_{(r, u, v, s)} \mathcal{X}(\zeta_1, \zeta_2) \ll x^{o(1)} (1 + |\zeta_2|)^{\vartheta/2} (g^3 z^2 W_H)^{\vartheta/2} T^2 g H (z V_H)^{1/2} (L W_0^{+})^{1/2},
$$
and, by Cauchy--Schwarz inequality and \eqref{eq:PoulySizes}, the sum of $\mathcal{V}$ over these levels is bounded by the same quantity. Since $\sqrt{P_0} \leqslant 4 L E/(z \sqrt{g})$, $z e_1 e_2 \geqslant E^2/z$ and $(L W_0^{+})^{1/2} = (8 L R_0)^{1/2} E z^{-1/2}$, the contribution of these levels to \eqref{eq:PoulyBK}, for fixed $z, e_1, e_2, g$, is
$$
\ll x^{o(1)} \frac{K z}{E^2} \cdot \frac{L E}{z g^{1/2}} \cdot (g^3 z^2 W_H)^{\vartheta/2} \frac{L^2}{g} H (z V_H)^{1/2} \frac{(L R_0)^{1/2} E}{z^{1/2}} = x^{o(1)} K L^3 H (L R_0)^{1/2} V_H^{1/2} W_H^{\vartheta/2} g^{-3/2 + 3 \vartheta/2} z^{\vartheta}.
$$
We sum over the $\ll (E/z)^2$ pairs $(e_1, e_2)$, over $z \leqslant 2E$ and over $g \leqslant 2L$. Since $\vartheta < 1/3$, the series $\sum_z z^{-2 + \vartheta}$ and $\sum_g g^{-3/2 + 3\vartheta/2}$ converge, and the contribution of the distinct indices is
$$
\ll x^{o(1)} K^2 L^3 \cdot \frac{H (L R_0)^{1/2} E^2}{K} V_H^{1/2} W_H^{\vartheta/2}.
$$
The square of the last factor is
$$
\frac{H^2 L R_0 E^4}{K^2} V_H W_H^{\vartheta} \ll x^{o(1)} \frac{Q^2}{M^2} \cdot \frac{L N E^3}{Q K^2} V_H W_H^{\vartheta} \asymp x^{o(1)} \frac{Q K L^4 E^3}{x^2} V_H W_H^{\vartheta},
$$
since $H \leqslant H_2$, $R_0 \ll x^{o(1)} N/(Q E)$ and $M^2 K^2 \asymp x^2/L^2$. Now $V_H W_H^{\vartheta} = V_H^{1 - \vartheta} (V_H + H^2 K^2/(L^3 E^2))^{\vartheta}$ is non-decreasing in $H$, and for $H \leqslant H_2 \ll (\log x)^5 Q/M$ and $E \geqslant \mathfrak{d}$ we have $V_H \ll (\log x)^{10} \mathfrak{v}$ and $V_H + H^2 K^2/(L^3 E^2) \ll (\log x)^{10} \mathfrak{v} \mathfrak{w}$, so that $V_H W_H^{\vartheta} \ll (\log x)^{10} \mathfrak{v} \mathfrak{w}^{\vartheta}$. Since $E \leqslant x^{2 \nu_0} \mathfrak{d}$, \eqref{eq:PoulyTypeII3cond} shows that the square is $\ll x^{6 \nu_0 - \varepsilon + o(1)} = x^{-7 \varepsilon/10 + o(1)}$. Hence the distinct indices contribute $\ll x^{-7 \varepsilon/20 + o(1)} K^2 L^3$ to \eqref{eq:PoulyBK}.

\textbf{Conclusion.}
Collecting the contributions of the terms with $\mu = 0$, of the terms with $j = 0$, and of the equal and distinct indices, we obtain
$$
\mathscr{B} \ll x^{o(1)} K^2 L^3 \left(x^{-\nu_0} + x^{-1/14} + x^{\vartheta/2 - 1/7} + x^{-7 \varepsilon/20}\right).
$$
Since $\vartheta < 1/4$, this gives \eqref{eq:PoulyBtarget} with $\eta := \min(\nu_0, 1/56)/4$, say. Hence \eqref{eq:PoulyE12} holds with $\eta = \min(\nu_0, 1/56)/4$, and Proposition~\ref{prop:PoulyTypeII3} follows.
\end{proof}

\section{Improved Theorem 1.1 (II)(III) in Part 1: Proof of Theorem \ref{thm:main2}}\label{sec:improvedpart1}
In this section we prove Theorem~\ref{thm:main2}. Throughout this section we write $\theta_i := \log Q_i/\log x$ for $i = 1, 2$ and $\theta := \theta_1 + \theta_2$, and we use $S_n$ and $S_d(z)$ defined in Section~\ref{sec:main} with $q = q_1 q_2$. We mention again that when applying the arithmetic information, we often need [\cite{MaynardLargeModuliI}, Lemma 8.11] to remove the dependencies (cross conditions) between variables, and we shall omit the details of this process.

Theorem~\ref{thm:main2} (I) improves [\cite{LRBMultilinear1}, Theorem 1.1 (II)]. In the proof of [\cite{LRBMultilinear1}, Theorem 1.1 (II)] given in [\cite{LRBMultilinear1}, Section 9.2], the condition $Q_1^{16} Q_2^{107} \leqslant x^{41/2 - \varepsilon}$ comes from the Type-II estimate [\cite{LRBMultilinear1}, Proposition 9.2], where [\cite{LRBMultilinear1}, Theorem 1.3] is applied with $N \ll x^{1/2}$: it is the condition [\cite{LRBMultilinear1}, (15)] with $\vartheta = 7/32$ and $N \asymp x^{1/2}$, which comes from the exceptional spectrum. In the other parts of the proof it is only used through the inequalities [\cite{LRBMultilinear1}, (57)]. We apply Proposition~\ref{prop:PoulyBil} instead of [\cite{LRBMultilinear1}, Theorem 1.3], and replace this condition by $Q_1 Q_2^8 \leqslant x^{3/2 - \varepsilon}$ (for $Q_1 Q_2 \geqslant x^{1/2}$), which is the condition [\cite{LRBMultilinear1}, (14)] with $N = x^{1/2}$. Moreover, the inequality $Q_1^{11} Q_2^{12} \leqslant x^{6 - 1/546}$ in [\cite{LRBMultilinear1}, (57)], which is needed for the Type-I$_3$ estimate [\cite{Lichtman2}, Proposition 12.2], is not needed any more: where it fails, we use Myung's Type-I$_3$ estimate (Proposition~\ref{prop:typeI3}) for the factored moduli $q_2 q_1$.

Theorem~\ref{thm:main2} (II) improves [\cite{LRBMultilinear1}, Theorem 1.1 (III)], and its proof follows [\cite{LRBMultilinear1}, Section 13], with Heath-Brown identity with $J = 8$ and with Pouly's Type-II$_3$ estimate (Corollary~\ref{cor:PoulyTypeII3}) as an additional arithmetic information.

\subsection{Proof of part (I)}
Let $\cQ'_2 = \cQ'_2(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionimprovedII}
Q_1^2 Q_2 \leqslant x^{1 - \varepsilon_0}, \qquad Q_1 Q_2^8 \leqslant x^{3/2 - \varepsilon_0}, \qquad x^{1/2 - \varepsilon} \leqslant Q_1 Q_2 \leqslant x^{8/15 - \varepsilon_0},
\end{equation}
where $\varepsilon_0$ denotes the parameter $\varepsilon$ in Theorem~\ref{thm:main2}, and $\varepsilon \leqslant \varepsilon_0/1000$ is sufficiently small. By a dyadic decomposition, it suffices to consider $q_1 \sim Q_1$ and $q_2 \sim Q_2$, and the pairs with $Q_1 Q_2 < x^{1/2 - \varepsilon}$ are covered by the Bombieri--Vinogradov theorem \cite{BombieriBV} \cite{VinogradovBV} and Lemma~\ref{lem:mult} (i). For $(Q_1, Q_2) \in \cQ'_2$, we also have
\begin{align}\label{eq:conseqimprovedII}
\nonumber Q_2 = \left(\frac{Q_1 Q_2^8}{Q_1 Q_2}\right)^{1/7} \leqslant x^{1/7 + \varepsilon}, \qquad & Q_1^{1/2} Q_2^4 = (Q_1 Q_2^8)^{1/2} \leqslant x^{3/4 - \varepsilon_0/2}, \\
Q_1^3 Q_2^2 = (Q_1^2 Q_2) (Q_1 Q_2) \leqslant x^{23/15 - 2 \varepsilon_0}, \qquad & Q_1^{128} Q_2^{278} = (Q_1 Q_2^8)^{150/7} (Q_1 Q_2)^{746/7} \leqslant x^{9343/105 - 128 \varepsilon_0}.
\end{align}
These inequalities replace [\cite{LRBMultilinear1}, (57)], except for the inequality $Q_1^{11} Q_2^{12} \leqslant x^{6 - 1/546}$, which is not needed here (see the proof of Proposition~\ref{prop:improvedII4} below). By a Harman's sieve argument as in [\cite{MaynardLargeModuliI}, Chapter 7], we only need to show the following four propositions, which are [\cite{LRBMultilinear1}, Propositions 9.2--9.5] with $\cQ_2$ replaced by $\cQ'_2$:
\begin{proposition}[Type-II estimate]\label{prop:improvedII1}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ'_2$. Let $P_1, \ldots, P_J \geqslant x^{1/7 + 10 \varepsilon}$ be such that $P_1 \cdots P_J \ll x$ and
$$
x^{3/7 + \varepsilon} \leqslant \prod_{j \in \cJ} P_j \leqslant x^{4/7 - \varepsilon}
$$
for some subset $\cJ \subseteq \{1, \ldots, J\}$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J}(p_J) \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Sieve asymptotics]\label{prop:improvedII2}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ'_2$. Let $x^{3/7 + \varepsilon} \geqslant P_1 \geqslant \cdots \geqslant P_r \geqslant x^{1/7 + 10 \varepsilon}$ be such that $P_1 \cdots P_r \leqslant x^{5/7}$ and such that either $r = 1$ or $P_r \leqslant x^{1/4 + \varepsilon}$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_r \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_r}(x^{1/7 + 10 \varepsilon}) \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_r^{\alpha_r} \leqslant B$ for some constants $\alpha_1, \ldots, \alpha_r$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$. Moreover, we also have the related estimate
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} S_{1}(x^{1/7 + 10 \varepsilon}) \ll_{A} \frac{x}{(\log x)^A}.
$$
\end{proposition}

\begin{proposition}[Numbers with four or more prime factors]\label{prop:improvedII3}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ'_2$. Let $J \geqslant 4$ and $P_1 \geqslant \cdots \geqslant P_J \geqslant x^{1/7 + 10 \varepsilon}$ with $P_1 \cdots P_J \asymp x$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, \ldots, p_J \\ p_i \sim P_i \forall i}} S_{p_1 \cdots p_J} \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ indicates that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} \cdots p_J^{\alpha_J} \leqslant B$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proposition}[Numbers with three prime factors]\label{prop:improvedII4}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ'_2$. Let $P_1, P_2, P_3 \in [x^{1/4}, x^{3/7 + \varepsilon}]$ with $P_1 P_2 P_3 \asymp x$. Let $\lambda_q, \nu_q$ be complex sequences with $|\lambda_q|, |\nu_q| \leqslant \tau(q)^{B_0}$. Then we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_{q_1} \nu_{q_2} \sum^{*}_{\substack{p_1, p_2, p_3 \\ p_i \sim P_i \forall i}} S_{p_1 p_2 p_3} \ll_{A} \frac{x}{(\log x)^A}.
$$
Here $\sum^{*}$ means that the summation is restricted by $O(1)$ inequalities of the form $p_1^{\alpha_1} p_2^{\alpha_2} p_3^{\alpha_3} \leqslant B$ for some constants $\alpha_1, \alpha_2, \alpha_3$. The implied constant may depend on all such exponents $\alpha_i$, but none of the quantities $B$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:improvedII1}]
We can write $S_{p_1 \cdots p_J}(p_J)$ as a sum of $S_{p_1 \cdots p_{J'}}$ with $J \leqslant J' \leqslant 6$ by a splitting argument, hence we can assume that $P_1 \cdots P_J \asymp x$. Since $Q_1 Q_2 < x^{8/15} < x^{4/7 - \varepsilon}$, [\cite{MaynardLargeModuliI}, Lemma 8.13] (refined using [\cite{LRBMultilinear1}, Proposition 8.7]) gives the desired result for $Q_1 Q_2 x^{\varepsilon} < \prod_{j \in \cJ} P_j \leqslant x^{4/7 - \varepsilon}$. Now we can assume that $x^{1/2} \ll \prod_{j \in \cJ} P_j \leqslant Q_1 Q_2 x^{\varepsilon}$ by symmetry. In this case we apply Proposition~\ref{prop:PoulyBil} with $\vartheta = 7/32$, $Q = Q_1$, $R = Q_2$, $m = \prod_{j \in \cJ} p_j$ and $n = \prod_{j \notin \cJ} p_j$, instead of [\cite{LRBMultilinear1}, Theorem 1.3]. We have $N \ll x^{1/2}$ and $N^3 M^2 \asymp x^2 N \ll x^{5/2}$, and by \eqref{eq:regionimprovedII} and \eqref{eq:conseqimprovedII}, we have
\begin{align}
\nonumber & N \gg \frac{x^{1 - \varepsilon}}{Q_1 Q_2} \geqslant Q_1 x^{\varepsilon_0 - \varepsilon}, \qquad N Q_2^3 \ll x^{1/2} Q_2^3 \leqslant x^{13/14 + 3 \varepsilon}, \\
\nonumber & N^{1/2} Q_1^{1/2} Q_2^4 \ll x^{1/4} (Q_1 Q_2^8)^{1/2} \leqslant x^{1 - \varepsilon_0/2}, \\
\nonumber & N^{1/2} Q_1^{1/2} Q_2^4 \left(\frac{x^{5/2}}{Q_1^3 Q_2^{10}}\right)^{7/64} \ll x^{67/128} (Q_1 Q_2^8)^{25/64} (Q_1 Q_2)^{-7/32} \leqslant x^{1 - 25 \varepsilon_0/64 + \varepsilon}, \\
\nonumber & N Q_2^3 \left(\frac{x^{5/2}}{Q_1^3 Q_2^{10}}\right)^{7/64} \ll x^{99/128} (Q_1 Q_2^8)^{143/448} (Q_1 Q_2)^{-145/224} \leqslant x^{13/14 + \varepsilon}, \\
\nonumber & N^{23/32} Q_1 Q_2^{107/32} M^{-1/2} \asymp \frac{N^{39/32} Q_1 Q_2^{107/32}}{x^{1/2}} \ll x^{7/64} (Q_1^2 Q_2)^{149/480} (Q_1 Q_2^8)^{91/240} \leqslant x^{949/960}.
\end{align}
Hence \eqref{eq:PoulyBil1}--\eqref{eq:PoulyBil3} hold, and Proposition~\ref{prop:improvedII1} follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:improvedII2}]
Note that Proposition~\ref{prop:improvedII2} is a combination of a Type-I/II estimate and a small factor Type-II estimate. As in the proof of [\cite{LRBMultilinear1}, Proposition 9.3], we first establish a small factor Type-II estimate using Type-II estimates of Fouvry \cite{FouvryA2} and Iwaniec--Pomyka{\l}a \cite{IwaniecPomykala}, and the refined Type-II estimate of Maynard \cite{MaynardLargeModuliI} proved in \textit{Part 1}.

\begin{lemma}[Small factor Type-II estimate]\label{lem:smallfactorimprovedII}
Let $A > 0$ and $(Q_1, Q_2) \in \cQ'_2$. Let $M N \asymp x$ with $x^{\varepsilon/2} \leqslant N \leqslant x^{1/7 + 11 \varepsilon}$. Let $\alpha_n, \beta_m, \lambda_q, \nu_r$ be complex sequences with $|\alpha_n|, |\beta_n|, |\lambda_n|, |\nu_n| \leqslant \tau(n)^{B_0}$. Suppose that $\alpha_n$ is supported on $P^{-}(n) \geqslant z_0$ and satisfies the Siegel--Walfisz condition \eqref{eq:SW}. Then, with $\Delta(q)$ as in \eqref{eq:Delta}, we have
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2,a) = 1}} \lambda_{q_1} \nu_{q_2} \Delta(q_1 q_2) \ll_{a, \varepsilon, A, B_0} \frac{x}{(\log x)^A}.
$$
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:smallfactorimprovedII}]
Suppose first that $x^{\varepsilon/2} \leqslant N \leqslant (Q_1 Q_2)^2 x^{-1 + 5 \varepsilon}$. We apply [\cite{LRBMultilinear1}, Proposition 8.3 (44)] with $\vartheta = 1/2$, $Q = Q_1$ and $R = Q_2$. We need
$$
\max\left(Q_1^2 Q_2, N^{5/2} Q_1 Q_2^{5/2}, N^{5/4} Q_1^{3/2} Q_2^2 \right) \leqslant x^{1 - \varepsilon}.
$$
By \eqref{eq:regionimprovedII} and \eqref{eq:conseqimprovedII}, we have
\begin{align}
\nonumber & N^{5/2} Q_1 Q_2^{5/2} \leqslant (Q_1 Q_2)^{6} Q_2^{3/2} x^{-5/2 + 25 \varepsilon/2} \leqslant x^{16/5 + 3/14 - 5/2 - 6 \varepsilon_0 + 14 \varepsilon} = x^{32/35 - 6 \varepsilon_0 + 14 \varepsilon}, \\
\nonumber & N^{5/4} Q_1^{3/2} Q_2^2 \leqslant (Q_1 Q_2)^{4} Q_2^{1/2} x^{-5/4 + 25 \varepsilon/4} \leqslant x^{32/15 + 1/14 - 5/4 - 4 \varepsilon_0 + 7 \varepsilon} = x^{401/420 - 4 \varepsilon_0 + 7 \varepsilon},
\end{align}
and the required condition is satisfied.

Suppose next that $(Q_1 Q_2)^2 x^{-1 + 5 \varepsilon} < N \leqslant Q_2 x^{2 \varepsilon}$. Since $Q_1^{128} Q_2^{278} \leqslant x^{9343/105 - 128 \varepsilon_0} \ll x^{89 - 900 \varepsilon}$ by \eqref{eq:conseqimprovedII}, we have
$$
Q_2 x^{2 \varepsilon} < x^{89/150 - 4 \varepsilon} (Q_1 Q_2)^{-64/75}.
$$
Now [\cite{LRBMultilinear1}, Proposition 8.1] covers this case.

Suppose now that $Q_2 x^{2 \varepsilon} < N \leqslant x^{1/7 + 11 \varepsilon}$. We apply [\cite{LRBMultilinear1}, Proposition 8.4] with $\vartheta = 1/2$, $Q = Q_1$ and $R = Q_2$. We need
$$
Q_1^2 Q_2 < x^{1 - \varepsilon} N, \qquad N^3 Q_1 Q_2 < x^{1 - \varepsilon}, \qquad N^6 Q_1^4 Q_2^2 < x^{3 - \varepsilon}, \qquad N^3 Q_1^3 Q_2^2 < x^{2 - \varepsilon}, \qquad N^3 Q_1^4 Q_2^2 < x^{5/2 - \varepsilon}.
$$
By \eqref{eq:regionimprovedII} and \eqref{eq:conseqimprovedII}, we have
\begin{align}
\nonumber & Q_1^2 Q_2 \leqslant x^{1 - \varepsilon_0} < x^{1 - \varepsilon} N, \\
\nonumber & N^3 Q_1 Q_2 \leqslant x^{3/7 + 8/15 + 33 \varepsilon} = x^{101/105 + 33 \varepsilon} < x^{1 - \varepsilon}, \\
\nonumber & N^6 Q_1^4 Q_2^2 \leqslant x^{6/7 + 2 - 2 \varepsilon_0 + 66 \varepsilon} = x^{20/7 - 2 \varepsilon_0 + 66 \varepsilon} < x^{3 - \varepsilon}, \\
\nonumber & N^3 Q_1^3 Q_2^2 \leqslant x^{3/7 + 23/15 - 2 \varepsilon_0 + 33 \varepsilon} = x^{206/105 - 2 \varepsilon_0 + 33 \varepsilon} < x^{2 - \varepsilon}, \\
\nonumber & N^3 Q_1^4 Q_2^2 \leqslant x^{3/7 + 2 - 2 \varepsilon_0 + 33 \varepsilon} = x^{17/7 - 2 \varepsilon_0 + 33 \varepsilon} < x^{5/2 - \varepsilon},
\end{align}
and the required condition is satisfied. Now the proof of Lemma~\ref{lem:smallfactorimprovedII} is completed.
\end{proof}

With Proposition~\ref{prop:improvedII1} and Lemma~\ref{lem:smallfactorimprovedII}, Proposition~\ref{prop:improvedII2} can be proved in a same way of [\cite{MaynardLargeModuliI}, Proposition 7.2] with several modifications, as in the proof of [\cite{LRBMultilinear1}, Proposition 9.3]. The absolute values are replaced by bilinear weights, and the conditions on $(Q_1, Q_2)$ in \cite{MaynardLargeModuliI} are replaced by $(Q_1, Q_2) \in \cQ'_2$. In [\cite{MaynardLargeModuliI}, Lemma 10.4] we replace the condition $N \leqslant x^{3/7 + \varepsilon} x/(Q_1 Q_2)^{15/8}$ by $N \leqslant x^{3/7 + 2 \varepsilon}$, and we have
\begin{align}
\nonumber & K L \gg \frac{x}{N} \geqslant x^{4/7 - 2 \varepsilon} \gg Q_1 Q_2 x^{\varepsilon}, \\
\nonumber & K^3 Q_1 Q_2 = \frac{K^4 Q_1 Q_2 N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1 + 8/15 + 3/7 - \varepsilon_0 + 6 \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon}, \\
\nonumber & K (Q_1 Q_2)^2 = \frac{K^2 (Q_1 Q_2)^2 N}{x^{2 - 2 \varepsilon}} \cdot \frac{x^{2 - 2 \varepsilon}}{N K} \ll \frac{x^{1/2 + 16/15 + 3/7 - 2 \varepsilon_0 + 4 \varepsilon}}{x^{2 - 2 \varepsilon}} L x^{1 - 2 \varepsilon} < L x^{1 - 2 \varepsilon}.
\end{align}
In [\cite{MaynardLargeModuliI}, Proposition 10.1] we replace the condition $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ by $D E P > x^{\varepsilon}$. Proposition~\ref{prop:improvedII2} now follows from the arguments in [\cite{MaynardLargeModuliI}, Chapter 10].
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:improvedII3}]
Since $Q_1 Q_2 < x^{8/15} < x^{4/7 - 5\varepsilon}$, Proposition~\ref{prop:improvedII3} follows easily from the arguments in [\cite{MaynardLargeModuliI}, Chapter 9] using Proposition~\ref{prop:improvedII1} and [\cite{MaynardLargeModuliI}, Proposition 8.3], with only two modifications needed, as in the proof of [\cite{LRBMultilinear1}, Proposition 9.4]: In \textit{Case 1} ($J = 4$) we have
$$
Q_1 Q_2 K L^4 < x^{8/15} P_1 P_4 (P_2 P_3)^{3/2} \ll x^{8/15 + 1 + 3/14 + 2 \varepsilon} = x^{367/210 + 2 \varepsilon} < x^{57/32 - 10 \varepsilon}.
$$
In \textit{Case 2} ($J = 5$) we have
$$
Q_1 Q_2 K L^4 < x^{8/15} \frac{(P_1 P_2 P_3 P_4 P_5)^{4/3}}{(P_4 P_5)^{1/3}} \ll x^{8/15 + 4/3 - 2/21} = x^{62/35} < x^{57/32 - 10 \varepsilon}.
$$
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:improvedII4}]
As in the proof of [\cite{LRBMultilinear1}, Proposition 9.5], Proposition~\ref{prop:improvedII4} follows from Proposition~\ref{prop:improvedII3}, a variant of [\cite{MaynardLargeModuliI}, Proposition 10.1] proved using Lemma~\ref{lem:smallfactorimprovedII} (with absolute values replaced by bilinear weights, $D E P > x^{1 - 2 \varepsilon}/(Q_1 Q_2)^{15/8}$ replaced by $D E P > x^{\varepsilon}$, and conditions on $(Q_1, Q_2)$ in \cite{MaynardLargeModuliI} replaced by $(Q_1, Q_2) \in \cQ'_2$) and the arguments in [\cite{MaynardLargeModuliI}, Chapter 11], where we take $y_1 := x^{\varepsilon}$ instead of $y_1 := x^{1 - \varepsilon}/(Q_1 Q_2)^{15/8}$, provided that we can estimate the remaining sums $T^{(3)}$ in [\cite{MaynardLargeModuliI}, Chapter 11]. These are sums of $\Delta_K(q_1 q_2)$ (defined in \eqref{eq:DeltaI3}) with $M < x^{\varepsilon}$ and $x^{1/4 - \varepsilon} \ll N_1 \leqslant N_2 \leqslant N_3 \ll x^{3/7 + \varepsilon}$. In \textit{Part 1} they were estimated by [\cite{Lichtman2}, Proposition 12.2], which requires
$$
Q_1^3 Q_2^2 < x^{11/7 - 30 \varepsilon}, \qquad Q_1^{11} Q_2^{12} < x^{6 - 30 \varepsilon}, \qquad Q_1 Q_2 < x^{8/15 - 30 \varepsilon}.
$$
The second condition may fail for $(Q_1, Q_2) \in \cQ'_2$, and we argue as follows. Since the estimates below are for absolute values, they also give the bounds with the weights $\lambda_{q_1} \nu_{q_2}$ by the argument of Lemma~\ref{lem:mult} (ii) for pairs $(q_1, q_2)$, which applies verbatim to $\Delta_K$.

Suppose first that $11 \theta_1 + 12 \theta_2 \leqslant 6 - 8 \varepsilon_0$. We apply Corollary~\ref{cor:MaynardI3} with $k = 2$, $I = \{2\}$, $\mu = \varepsilon$ and $20 \varepsilon$ in place of $\varepsilon$. By \eqref{eq:regionimprovedII} and \eqref{eq:conseqimprovedII}, we have
$$
15 \theta + 8 \varepsilon \leqslant 8 - 15 \varepsilon_0 + 8 \varepsilon, \qquad 11 \theta + \theta_2 + 4 \varepsilon \leqslant 6 - 8 \varepsilon_0 + 4 \varepsilon, \qquad 3 \theta - \theta_2 + \varepsilon \leqslant \frac{23}{15} - 2 \varepsilon_0 + \varepsilon,
$$
and the right-hand sides are smaller than $8 - 20 \varepsilon$, $6 - 20 \varepsilon$ and $11/7 - 20 \varepsilon$, respectively. Hence \eqref{eq:MaynardI3window} holds, and Corollary~\ref{cor:MaynardI3} covers $1 \leqslant M \leqslant x^{\varepsilon}$ and $x^{20 \varepsilon} \leqslant N_1 \leqslant N_2 \leqslant N_3 \leqslant x^{3/7 + 2 \varepsilon}$.

Suppose next that $11 \theta_1 + 12 \theta_2 > 6 - 8 \varepsilon_0$. Since $15 \theta \leqslant 8 - 15 \varepsilon_0$, we have
$$
\theta_2 > 6 - 8 \varepsilon_0 - 11 \theta \geqslant 4 \theta - 2 + 7 \varepsilon_0.
$$
We apply Proposition~\ref{prop:typeI3} with $S = Q_2$, $R = Q_1$ and $20 \varepsilon$ in place of $\varepsilon$, that is, with the factored moduli $q_2 q_1$. By \eqref{eq:regionimprovedII} and \eqref{eq:conseqimprovedII}, we have
\begin{align}
\nonumber & S^4 R^3 M = (Q_1 Q_2)^3 Q_2 M \leqslant x^{8/5 + 1/7 + 2 \varepsilon} = x^{61/35 + 2 \varepsilon}, \\
\nonumber & S^{7/2} R^3 M^2 = (Q_1 Q_2)^3 Q_2^{1/2} M^2 \leqslant x^{8/5 + 1/14 + 3 \varepsilon} = x^{117/70 + 3 \varepsilon}, \\
\nonumber & S^{3/2} R^2 M = (Q_1 Q_2)^2 Q_2^{-1/2} M \leqslant x^{2 \theta - \theta_2/2 + \varepsilon} \leqslant x^{1 - 7 \varepsilon_0/2 + \varepsilon},
\end{align}
and $x^{20 \varepsilon} \leqslant S R \leqslant x^{1 - 20 \varepsilon}$, so that \eqref{eq:typeI3cond} holds with $20 \varepsilon$ in place of $\varepsilon$. Hence Proposition~\ref{prop:typeI3} covers $1 \leqslant M \leqslant x^{\varepsilon}$ and all $x^{20 \varepsilon} \leqslant N_1 \leqslant N_2 \leqslant N_3$.

In both cases the sums $T^{(3)}$ are $\ll x/(\log x)^A$, and Proposition~\ref{prop:improvedII4} follows.
\end{proof}
Now the proof of Theorem~\ref{thm:main2} (I) is completed.

\subsection{Proof of part (II)}
In the proof of [\cite{LRBMultilinear1}, Theorem 1.1 (III)] given in [\cite{LRBMultilinear1}, Section 13.1], the condition $Q_1 Q_2 \leqslant x^{473/896 - \varepsilon}$ enters only through the inequality $\rho_2 > 1/7$, where $\rho_2 = (89 - 128 \theta)/150$ is defined in Lemma~\ref{lem:improvedInformation} below, and this inequality is used in two places: it shows that the variables $m_i \leqslant 2 x^{1/7}$ coming from Heath-Brown identity with $J = 7$ are small, and it gives $\frac{7}{3}(1 - \rho_2) < 2$, which is needed to apply the Type-II$_3$ estimate [\cite{LRBMultilinear1}, Proposition 8.6] in the first of the three Type-II$_3$ cases. We use Heath-Brown identity with $J = 8$, for which $\rho_2 > 1/8$ is enough, and in the first Type-II$_3$ case we use Corollary~\ref{cor:PoulyTypeII3} instead of [\cite{LRBMultilinear1}, Proposition 8.6]. All the other inequalities used in [\cite{LRBMultilinear1}, Section 13.1] remain valid in the region \eqref{eq:Part1region3}.

Following [\cite{LRBMultilinear1}, Section 13], by partial summation and a dyadic decomposition of the ranges of $q_1$ and $q_2$, we only need to prove that
$$
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \sum_{\substack{n \sim x \\ P^{-}(n) \geqslant z_0}} \Lambda(n) S_n \ll \frac{x}{(\log x)^A}
$$
for all $Q_1, Q_2 \geqslant 1$ satisfying \eqref{eq:Part1region3} and all complex sequences $\lambda_1, \lambda_2$ with $|\lambda_i(q)| \leqslant \tau(q)^{B_0}$. If $Q_1 Q_2 < x^{1/2}$, this follows from [\cite{LRBMultilinear1}, Theorem 1.1 (III)]. Hence we may assume that $\theta \geqslant 1/2$. Using Heath-Brown identity
$$
\Lambda(n) = \sum_{j = 1}^{J} (-1)^{j - 1} \binom{J}{j} \sum_{\substack{n = n_1 \cdots n_j m_1 \cdots m_j \\ m_1, \ldots, m_j \leqslant (2 x)^{1/J}}} \mu(m_1) \cdots \mu(m_j) \log(n_1)
$$
with $J = 8$, we expand $\Lambda(n)$ into various subsums, and put each variable into one of $O\left((\log x)^{16(A+1)}\right)$ intervals. Thus, we reduce the problem to showing that
\begin{equation}\label{eq:HB8decomposed}
\sum_{\substack{q_1 \sim Q_1 \\ q_2 \sim Q_2 \\ (q_1 q_2, a) = 1}} \lambda_1(q_1) \lambda_2(q_2) \sum_{\substack{n = n_1 \cdots n_j m_1 \cdots m_j \\ n_i \in \cN_i \forall i,\ m_i \in \cM_i \forall i \\ P^{-}(n_i), P^{-}(m_i) \geqslant z_0 \forall i}} \mu(m_1) \cdots \mu(m_j) S_n \ll \frac{x}{(\log x)^A},
\end{equation}
where $1 \leqslant j \leqslant 8$, $M_1 \cdots M_j N_1 \cdots N_j \asymp x$, $M_i \leqslant (2 x)^{1/8}$, $\cM_i = [(1 - (\log x)^{-A}) M_i, M_i)$ and $\cN_i = [(1 - (\log x)^{-A}) N_i, N_i)$. Write $M_i = x^{\mu_i}$ and $N_i = x^{\nu_i}$, so that $0 \leqslant \mu_i \leqslant 1/8$ and $\sum \mu_i + \sum \nu_i = 1$. A \textit{partial sum} is the sum of a sub-multiset of $\{\mu_1, \ldots, \mu_j, \nu_1, \ldots, \nu_j\}$, which is the exponent of the convolution of the corresponding factors. In this notation, our Type-II, Type-II$_3$ and Type-I/II estimates needed to prove \eqref{eq:HB8decomposed} can be written as the following lemma, which is [\cite{LRBMultilinear1}, Lemma 13.1] with the additional case $\operatorname{(i)}$ coming from Pouly's Type-II$_3$ estimate (Corollary~\ref{cor:PoulyTypeII3}).
\begin{lemma}[Available arithmetic information]\label{lem:improvedInformation}
Let $\vartheta$ be admissible. Let $\theta \geqslant \frac{1}{2}$ and $\varepsilon < 1/100$.  Define
$$
\rho_1 := 2 \theta - 1, \qquad \rho_2 := \frac{89 - 128 \theta}{150},
$$
$$
\rho_3 = \rho_3(\vartheta) := \min\left(\frac{1}{2} + \frac{\theta_2}{2} - \theta_1,\ \frac{2(1 - \theta_1)}{5},\ \frac{2 - (2 + 2 \vartheta) \theta_1}{5 - 2 \vartheta} \right),
$$
$$
\rho'_3 = \rho'_3(\vartheta) := \min\left(\frac{1}{2} + \frac{\theta_1}{2} - \theta_2,\ \frac{2(1 - \theta_2)}{5},\ \frac{2 - (2 + 2 \vartheta) \theta_2}{5 - 2 \vartheta} \right),
$$
$$
\rho_4 = \rho_4(\vartheta) := \min\left(\frac{1 - \theta_2}{2},\ 2 - \theta_1 - 5 \theta_2,\ \frac{2 - \theta_1 - (5 - 2 \vartheta) \theta_2}{1 + 2 \vartheta} \right),
$$
$$
\rho'_4 = \rho'_4(\vartheta) := \min\left(\frac{1 - \theta_1}{2},\ 2 - 5 \theta_1 - \theta_2,\ \frac{2 - (5 - 2 \vartheta) \theta_1 - \theta_2}{1 + 2 \vartheta} \right),
$$
$$
\rho_5 := \max\left(\theta_1,\ \theta_1 + 4 \theta_2 - 1,\ 3 \theta_1 + 4 \theta_2 - 2,\ \frac{\theta_1}{2} + \theta_2 \right),
$$
Then \eqref{eq:HB8decomposed} holds in each of the following cases:

$\operatorname{(a)}$. Some partial sum lies in $[\rho_1 + \varepsilon, \rho_2 - \varepsilon]$;

$\operatorname{(b1)}$. Some partial sum lies in $[\theta_2 + \varepsilon, \rho_3 - \varepsilon]$;

$\operatorname{(b2)}$. Some partial sum lies in $[\theta_1 + \varepsilon, \rho'_3 - \varepsilon]$;

$\operatorname{(c1)}$. Some partial sum lies in $[\theta_1 + \varepsilon, \rho_4 - \varepsilon]$;

$\operatorname{(c2)}$. Some partial sum lies in $[\theta_2 + \varepsilon, \rho'_4 - \varepsilon]$;

$\operatorname{(d)}$. $\nu_i \geqslant \rho_5 + \varepsilon$ for some $i$;

$\operatorname{(e)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta + \varepsilon < \kappa + \ell, \qquad 2 \kappa + 3 \ell < 1 + \theta - \varepsilon, \qquad 5 \kappa + 2 \ell < 2 - \varepsilon, \qquad (5 - 2 \vartheta) \kappa + (2 + 2 \vartheta) \ell < 2 - \varepsilon;
$$

$\operatorname{(f)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta + \varepsilon < \kappa + \ell, \qquad \kappa + 2 \ell + 2 \theta < 2 - \varepsilon, \qquad 5 \kappa + 2 \ell < 2 - \varepsilon;
$$

$\operatorname{(g)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\theta < \frac{7}{10} - \varepsilon, \qquad \theta + \varepsilon < \kappa + \ell, \qquad \theta + \kappa < 1 - \varepsilon, \qquad \kappa + \ell + \frac{\theta}{7} < \frac{153}{224} - \varepsilon, \qquad \kappa + 4 \ell + \theta < \frac{57}{32} - \varepsilon;
$$

$\operatorname{(h)}$. For some $i$, the multiset with $\nu_i$ removed splits into two parts with sums $\kappa \geqslant \varepsilon$ and $\ell = 1 - \nu_i - \kappa \geqslant \varepsilon$, such that
$$
\ell + \theta < 1 - \varepsilon, \qquad 4 \kappa + \ell + \theta < 2 - \varepsilon, \qquad (4 - 4 \vartheta) \kappa + \ell + (1 + 2 \vartheta) \theta < 2 - \varepsilon.
$$

$\operatorname{(i)}$. The multiset splits into three parts with sums $\kappa, \ell, 1 - \kappa - \ell \geqslant \varepsilon$ such that
$$
\ell \leqslant \kappa, \qquad \theta + \varepsilon < \kappa + \ell, \qquad \theta + \kappa < 1 - \varepsilon, \qquad \theta + \frac{5}{2}(\kappa + \ell) < 2 - \varepsilon.
$$
\end{lemma}

With the help of Lemma~\ref{lem:improvedInformation}, we can prove Theorem~\ref{thm:main2} (II). In the rest of this subsection the parameter $\varepsilon$ in Theorem~\ref{thm:main2} is denoted by $\varepsilon_0$, and we assume that $\varepsilon_0 < 1/100$. Let $\cQ'_3 = \cQ'_3(\varepsilon_0)$ be the set of pairs $(Q_1, Q_2)$ of real numbers $Q_1, Q_2 \geqslant 1$ with
\begin{equation}\label{eq:regionimprovedIIIproof}
Q_1 \leqslant x^{1/3 - \varepsilon_0}, \qquad Q_2 \leqslant x^{1/5 - \varepsilon_0}, \qquad Q_1 Q_2 \geqslant x^{1/2},
\end{equation}
and put $\varepsilon := \varepsilon_0/1000$, so that $100 \varepsilon < 1/1000$. By the above reduction, it suffices to prove \eqref{eq:HB8decomposed} for $(Q_1, Q_2) \in \cQ'_3$. By a simple verification, one can see that for $(Q_1, Q_2) \in \cQ'_3$ we have
$$
\theta_1 + 3 \theta_2 < 1 - 100 \varepsilon, \qquad 2 \theta_1 + \theta_2 < 1 - 100 \varepsilon, \qquad 2 \theta_1 + 9 \theta_2 < 3 - 100 \varepsilon,
$$
$$
6 \theta_1 + 5 \theta_2 < 3 - 100 \varepsilon, \qquad 3 \theta_1 + 5 \theta_2 < 2 - 100 \varepsilon;
$$
indeed, the left-hand sides are at most $14/15 - 4 \varepsilon_0$, $13/15 - 3 \varepsilon_0$, $37/15 - 11 \varepsilon_0$, $3 - 11 \varepsilon_0$ and $2 - 8 \varepsilon_0$ respectively. Since $\theta \geqslant 1/2$, we have $\rho_3(1/2) \geqslant 1/4 + \min(3 \varepsilon_0/4, 1/60) > 1/4 + 100 \varepsilon$. Moreover, for $(Q_1, Q_2) \in \cQ'_3$ we have
$$
2 \rho_1 < \rho_2 - 100 \varepsilon, \qquad 2 \rho_2 > \theta_2 + 100 \varepsilon, \qquad \rho_2 > \frac{1}{8} + 100 \varepsilon, \qquad \theta < 4 \rho_2 - 100 \varepsilon,
$$
$$
\frac{1}{2}(1 - \rho_2) + \frac{3}{2}\theta_1 + 2 \theta < 2 - 100 \varepsilon, \qquad \theta + \frac{5}{3}(1 - \rho_2) < 2 - 100 \varepsilon,
$$
$$
7\left(\theta - \frac{1}{4}\right) < 2 - 100 \varepsilon, \qquad 5\left(\theta - \frac{1}{4}\right) < 1 + \theta - 100 \varepsilon.
$$
Indeed, since $\rho_1 = 2 \theta - 1$, $\rho_2 = (89 - 128 \theta)/150$ and $\theta_2 < 1/5$, the differences between the right-hand sides and the left-hand sides of these eight inequalities, without the terms $100 \varepsilon$, are at least
$$
\frac{389 - 728 \theta}{150}, \qquad \frac{74 - 128 \theta}{75}, \qquad \frac{281 - 512 \theta}{600}, \qquad \frac{178 - 331 \theta}{75},
$$
$$
\frac{539}{300} - \frac{182}{75} \theta - \frac{3}{2} \theta_1, \qquad \frac{119}{90} - \frac{109}{45} \theta, \qquad \frac{15}{4} - 7 \theta, \qquad \frac{9}{4} - 4 \theta
$$
respectively. Since $\theta_1 < 1/3$ and $\theta < 8/15$, these are larger than
$$
\frac{11}{2250}, \qquad \frac{86}{1125}, \qquad \frac{119}{9000}, \qquad \frac{22}{1125}, \qquad \frac{11}{4500}, \qquad \frac{41}{1350}, \qquad \frac{1}{60}, \qquad \frac{7}{60}
$$
respectively, and all of them are larger than $1/1000 > 100 \varepsilon$. Compared with [\cite{LRBMultilinear1}, Section 13.1], the inequalities $\rho_2 > 1/7$ and $\frac{7}{3}(1 - \rho_2) < 2$, which are equivalent to each other and fail for $\theta \geqslant 473/896$, are replaced by $\rho_2 > 1/8$ and $\theta + \frac{5}{3}(1 - \rho_2) < 2$.

Now suppose that $(Q_1, Q_2) \in \cQ'_3$. We have $\min(1/3 - \theta_1, 1/5 - \theta_2, \rho_2 - 1/8) > 0$. Since $2 \theta_1 + 9 \theta_2 < 3$ and $\theta_1 + 3 \theta_2 < 1$, we have
$$
\frac{1 - \theta_2}{2} < \min\left(2 - \theta_1 - 5 \theta_2,\ \frac{2 - \theta_1 - 4 \theta_2}{2} \right),
$$
hence $\rho_4(1/2) = \frac{1 - \theta_2}{2}$. Since $\theta_1 + 3 \theta_2 < 1 - 100 \varepsilon$ and $2 \theta_1 + \theta_2 < 1 - 100 \varepsilon$, we have
$$
\max\left(\theta_1,\ \frac{\theta_1}{2} + \theta_2 \right) < \frac{1 - \theta_2}{2} - 50 \varepsilon = \rho_4(1/2) - 50 \varepsilon.
$$
Since the two other entries of $\rho_5$ are smaller than $\theta_1$, we have $\rho_5 + 2 \varepsilon < \rho_4(1/2)$. By $\operatorname{(c1)}$ and $\operatorname{(d)}$, we can assume that every $\nu_i$ is $< \theta_1 + \varepsilon$.

Call an element in $\{\mu_1, \ldots, \mu_j, \nu_1, \ldots, \nu_j\}$ \textit{small} if it is $< \rho_2 - \varepsilon$ and \textit{large} otherwise. By $\operatorname{(a)}$, we can assume that every small element is $< \rho_1 + \varepsilon$. Since $2 \rho_1 < \rho_2 - 100 \varepsilon$, we have $2(\rho_1 + \varepsilon) < \rho_2 - \varepsilon$. Adding the small elements one at a time, the first partial sum exceeding $\rho_1 + \varepsilon$ will lie in $[\rho_1 + \varepsilon, \rho_2 - \varepsilon]$, hence $\operatorname{(a)}$ applies. Now we can assume that the sum of all small elements, denoted by $\tau$, is $< \rho_1 + \varepsilon$. Since $\mu_i \leqslant 1/8 < \rho_2 - \varepsilon$, every $\mu_i$ is small; this is the only place where we use $J = 8$. We can assume that all large elements are $\nu_i \in [\rho_2 - \varepsilon, \theta_1 + \varepsilon)$. By $\operatorname{(b1)}$, we can assume that all large elements are in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ or $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. If $\nu', \nu'' \in [\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ are two of them, then
$$
\theta_2 + \varepsilon < 2(\rho_2 - \varepsilon) \leqslant \nu' + \nu'' < 2(\theta_2 + \varepsilon) < \frac{1 - \theta_2}{2} - \varepsilon,
$$
since $\theta_2 < 1/5 - 100 \varepsilon$ and $2 \rho_2 > \theta_2 + 100 \varepsilon$. By $\operatorname{(b1)}$ and $\operatorname{(c1)}$, we can assume that $\nu' + \nu'' \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. If a partial sum $\lambda$ consisting of large elements lies in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, then
$$
\rho_3(1/2) - \varepsilon \leqslant \tau + \lambda < \rho_1 + \theta_1 + 2 \varepsilon = 2 \theta - 1 + \theta_1 + 2 \varepsilon < \frac{1 - \theta_2}{2} - \varepsilon,
$$
since $6 \theta_1 + 5 \theta_2 < 3 - 100 \varepsilon$. By $\operatorname{(c1)}$, we can assume that $\tau + \lambda \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$. Pairing the elements of $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$ (one may remain), and then adding $\tau$ to one part in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, we partition the multiset into parts whose sums lie in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, except for at most one in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$. A part in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$ exists, since otherwise $1 \leqslant \tau + \theta_2 + \varepsilon < \rho_1 + \theta_2 + 2 \varepsilon < 1$. Let $k$ be the number of parts. If all sums lie in $[\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon)$, then $k(\rho_3(1/2) - \varepsilon) \leqslant 1 < k(\theta_1 + \varepsilon)$, which is impossible since $\rho_3(1/2) - \varepsilon > 1/4$ and $\theta_1 < 1/3 - 100 \varepsilon$, giving $3 < k < 4$. Hence exactly one sum lies in $[\rho_2 - \varepsilon, \theta_2 + \varepsilon)$, and
$$
(k - 1)(\rho_3(1/2) - \varepsilon) + (\rho_2 - \varepsilon) \leqslant 1 < (k - 1)(\theta_1 + \varepsilon) + (\theta_2 + \varepsilon).
$$
The second inequality and $2 \theta_1 + \theta_2 + 5 \varepsilon < 1$ give $k - 1 \geqslant 3$, while the first inequality and $\rho_3(1/2) - \varepsilon > 1/4$ give $k - 1 < 4$. Hence $k = 4$. Write the sums as $\lambda_1, \lambda_2, \lambda_3, \lambda_4$, we have
$$
\lambda_1 \geqslant \lambda_2 \geqslant \lambda_3, \qquad \lambda_1, \lambda_2, \lambda_3 \in [\rho_3(1/2) - \varepsilon, \theta_1 + \varepsilon), \qquad \lambda_4 \in [\rho_2 - \varepsilon, \theta_2 + \varepsilon), \qquad \lambda_1 + \lambda_2 + \lambda_3 = 1 - \lambda_4 \leqslant 1 - \rho_2 + \varepsilon.
$$

Now we shall apply Type-II$_3$ estimates. If $\lambda_2 + \lambda_3 > \theta + \varepsilon$, we use $\operatorname{(i)}$ with $(\kappa, \ell) = (\lambda_2, \lambda_3)$. We have $\ell \leqslant \kappa$, $1 - \kappa - \ell = \lambda_1 + \lambda_4 \geqslant \varepsilon$,
$$
\theta + \lambda_2 < \theta + \theta_1 + \varepsilon = 2 \theta_1 + \theta_2 + \varepsilon < 1 - \varepsilon
$$
and, since $\lambda_2 + \lambda_3 \leqslant \frac{2}{3}(\lambda_1 + \lambda_2 + \lambda_3)$,
$$
\theta + \frac{5}{2}(\lambda_2 + \lambda_3) \leqslant \theta + \frac{5}{3}(1 - \lambda_4) \leqslant \theta + \frac{5}{3}(1 - \rho_2 + \varepsilon) < 2 - \varepsilon.
$$

If $\lambda_2 + \lambda_3 \leqslant \theta + \varepsilon < \lambda_1 + \lambda_3$, we use $\operatorname{(f)}$ with $(\kappa, \ell) = (\lambda_3, \lambda_1)$. We have
$$
\lambda_3 + 2 \lambda_1 = \frac{1}{2}(\lambda_1 + 2 \lambda_3) + \frac{3}{2} \lambda_1 \leqslant \frac{1}{2}(1 - \rho_2 + \varepsilon) + \frac{3}{2} (\theta_1 + \varepsilon) < 2 - 2 \theta - \varepsilon
$$
and
\begin{align}
\nonumber 5 \lambda_3 + 2 \lambda_1 =&\ 2 (\lambda_1 + \lambda_2 + \lambda_3) + (3 \lambda_3 - 2 \lambda_2) \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \lambda_3 \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \frac{1}{2}(\lambda_2 + \lambda_3) \\
\nonumber \leqslant&\ 2(1 - \rho_2 + \varepsilon) + \frac{1}{2}(\theta + \varepsilon) \\
\nonumber <&\ 2(1 - \rho_2 + \varepsilon) + (2 \rho_2 - 40 \varepsilon) \\
\nonumber <&\ 2 - \varepsilon.
\end{align}

If $\lambda_1 + \lambda_3 \leqslant \theta + \varepsilon$, we use $\operatorname{(e)}$ with $\vartheta = 1/2$ and $(\kappa, \ell) = (\lambda_2, \lambda_1)$. We have
$$
\lambda_2 = 1 - \lambda_4 - (\lambda_1 + \lambda_3) \geqslant 1 - \theta_2 - \theta - 2 \varepsilon,
$$
hence
$$
\lambda_1 + \lambda_2 \geqslant 2 \lambda_2 \geqslant 2 - (2 \theta_2 + 2 \theta) - 4 \varepsilon = 2 + \theta - (3 \theta_1 + 5 \theta_2) - 4 \varepsilon > \theta + \varepsilon.
$$
Moreover $\lambda_2 \leqslant \lambda_1 \leqslant \theta + \varepsilon - \lambda_3 < \theta - \frac{1}{4} + 2 \varepsilon$, so
$$
2 \lambda_2 + 3 \lambda_1 \leqslant 5 \lambda_1 < 5\left(\theta - \frac{1}{4}\right) + 10 \varepsilon < 1 + \theta - \varepsilon, \qquad 5 \lambda_2 + 2 \lambda_1 \leqslant 4 \lambda_2 + 3 \lambda_1 \leqslant 7 \lambda_1 < 7\left(\theta - \frac{1}{4}\right) + 14 \varepsilon < 2 - \varepsilon.
$$
Now the proof of Theorem~\ref{thm:main2} (II) is completed.

\section*{AI declaration}
Claude Opus 5.5 (Anthropic) was used in the proof of parts of Section~\ref{sec:PoulyLargesieve}, numerical calculations in Section~\ref{sec:main} and in the preparation of the manuscript, including language editing and formatting. The author would like to thank Woojae Myung for sending me his unpublished manuscript \cite{Myung2}.

\bibliographystyle{plain}
\bibliography{bib}
\end{document}